\documentclass[11pt,reqno]{amsart}

\ifdefined\pdftexversion\usepackage[utf8]{inputenc}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,left=29mm,right=29mm,top=30mm,bottom=30mm]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,booktabs,enumitem,array}
\usepackage{tikz}
\usetikzlibrary{positioning,arrows.meta,calc}
\usepackage[hyphens]{url}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\allowdisplaybreaks[3]
\definecolor{closedgreen}{RGB}{214,238,214}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksdepth=2,pdfauthor={Santiago Pineda Montoya},bookmarksnumbered=true]{hyperref}
\newcommand{\namedref}[2]{\hyperref[#2]{#1~\ref*{#2}}}
\tikzset{articlemap/.style={x=1mm,y=1mm,every node/.style={font=\footnotesize,align=center},
box/.style={draw=black!65,line width=.45pt,inner sep=1.0mm,minimum height=14mm,text width=41mm,fill=white},
inputwide/.style={box,text width=141mm,fill=blue!4},
result/.style={box,fill=closedgreen!66},cond/.style={box,fill=yellow!12},
condwide/.style={cond,text width=137mm},arr/.style={-{Stealth[length=1.6mm,width=1.2mm]},line width=.45pt,black!78}}}

\tikzset{proofdetail/.style={x=1mm,y=1mm,
 every node/.style={font=\footnotesize,align=center},
 half/.style={draw=black!60,rounded corners=1pt,line width=.45pt,inner sep=1.45mm,
 minimum height=16mm,text width=65mm,fill=white},
 band/.style={half,text width=137mm,fill=blue!4},
 flow/.style={-{Stealth[length=1.7mm,width=1.3mm]},line width=.5pt,black!75}}}
\newtheorem{central}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\U}{\mathcal U}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\loc}{\operatorname{loc}}
\newcommand{\red}{\operatorname{red}}
\newcommand{\Sh}{\mathrm{Sh}}
\newcommand{\lam}{\lambda}
\newcommand{\Lam}{\Lambda}
\newcommand{\GQ}{G_{\Q}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}

\title[Congruences modulo 31 to CM elliptic curves]{Congruences modulo 31 to elliptic curves\\ with complex multiplication}
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\date{December 14, 2026}
\hypersetup{pdftitle={Congruences modulo 31 to elliptic curves with complex multiplication}}

\begin{document}
\begin{abstract}
Let $E/\Q$ be an elliptic curve with complex multiplication (CM). We show that an elliptic
curve $A/\Q$ has $A[31]\simeq E[31]$ as Galois modules if and only
if it is $\Q$-isogenous to $E$. This covers every rational CM order
and every twist, with no restriction on the conductor, height or
endomorphisms of $A$. We determine the rational points on both
Weil-pairing twists of the full-level modular curve $X(31)$ attached to $E$.
For split $31$ the key input is the split Cartan theorem of Bilu,
Parent and Rebolledo. For inert $31$ we mark a line of the residual
module and descend on $J_0(31)$ by an endomorphism whose square is
multiplication by five. When reduction at five is supersingular,
allowing independent local cusp corrections leaves every anti-invariant
direction possible. Traces of marked CM points determine the actual
eight-dimensional image inside the sixteen-dimensional space.
For five projective division fields we use a discriminant identity to compute
the Mordell--Weil rank of $J_0(31)$ over each subfield $M$
with $s_M$ archimedean places. This rank is $2(s_M-1)$.
For every primitive solution of $x^2+y^3=z^{31}$ with $xyz\ne0$,
we exclude projective congruences of the Frey curve to any rational CM curve.
\end{abstract}
\maketitle
\raggedbottom
\setlength{\abovedisplayskip}{7.75pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7.75pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 2pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}
\setlength{\jot}{3pt}
\setlist[enumerate]{topsep=4pt,itemsep=3pt,parsep=0pt,partopsep=0pt}
\tableofcontents
\clearpage

\section{Introduction}\label{sec:intro}
Consider the elliptic curves
\[
   Y^2=X^3+3X \qquad\text{and}\qquad Y^2=X^3-12X .
\]
The quotient of the first by the subgroup generated by $(0,0)$
is the second. The degree-two quotient map identifies their
$31$-torsion groups compatibly with the Galois action.
Could a third rational isomorphism class have the same $31$-torsion?
\namedref{Corollary}{cor:projective288} shows that these are the
only two. Both have $j$-invariant $1728$. Our aim is to recover the
entire rational isogeny class in this way for every elliptic curve
with complex multiplication (CM) over $\Q$.

An elliptic curve $E/\Q$ has CM if its endomorphisms over an
algebraic closure form an order in an imaginary quadratic field $F$.
Write $D$ for the discriminant of that order, so $F=\Q(\sqrt D)$.
For a curve $B$ let $j(B)$ denote its $j$-invariant. Throughout,
rationality refers to $\Q$ unless another field is specified.

\subsection{The question and its significance}
Fix an algebraic closure $\overline{\Q}$ of $\Q$ and, for a number field
$M$ inside it, put $G_M=\Gal(\overline{\Q}/M)$. For an elliptic curve
$B/\Q$ and an integer $N>1$, write $B[N]$ for the kernel of multiplication
by $N$ on $B(\overline{\Q})$ and $\rho_{B,N}$ for the action of $\GQ$ on
this free module of rank two over $\Z/N\Z$. We call two curves
$N$-congruent if their modules are isomorphic by a linear map commuting
with $\GQ$. An isogeny over $\Q$ of degree prime to $N$ gives such a map.
How much of a rational isogeny class can be recovered from a single
torsion module? We call a congruence trivial if the curves admit a
rational isogeny of degree prime to the level.

Write $\F_q$ for the field of $q$ elements, with $q$ a prime power.
For an odd prime $p$ let $e_{p,B}$ be the Weil pairing on $B[p]$,
with values in the group $\mu_p$ of $p$th roots of unity.
For an isomorphism $\iota:E[p]\to A[p]$, its Weil multiplier is the
unique $m(\iota)\in\F_p^\times$ satisfying
\[
 e_{p,A}(\iota P,\iota Q)=e_{p,E}(P,Q)^{m(\iota)}
                    \quad(P,Q\in E[p]).
\]
The terms symplectic and anti-symplectic refer to square and nonsquare
multipliers, respectively.

Mazur's question on congruent curves was originally phrased
with a symplectic level structure \cite[p.~133]{MazIsog}. Frey's related conjecture
\cite[Conjecture~5]{Frey} and the curve-wise formulation recorded
by Darmon \cite[Conjecture~4.3]{Darmon} ask how the answer changes
as the prime increases with one reference curve fixed.
The uniform Frey--Mazur
conjecture over $\Q$ predicts a bound independent of the two curves.
Its strong form predicts triviality at every prime $p\ge19$
\cite{Studnia}. At level $17$ the anti-symplectic example of
Cremona, also studied by Billerey \cite{Billerey}, and the symplectic
example of Fisher \cite{Fisher17} illustrate the significance of this
threshold. Cremona and
Freitas \cite[Theorem~1.3]{CF} established the isogeny conclusion for
$p>17$ when both conductors are at most $500\,000$. Here the prime is
fixed at $31$ and the conductor of the unknown curve is unrestricted.

One source of this question is the modular method for Diophantine
equations. Level lowering can identify the representation of a Frey curve
with the representation of a curve of much smaller conductor. The remaining
problem is to recover arithmetic information about the Frey curve itself.
If the smaller curve has CM, an isogeny theorem
for that particular residual module replaces an unrestricted search by a
finite list of rational isomorphism classes. Our starting example was
the curve $y^2=x^3+3x$ in the investigation of $x^2+y^3=z^{31}$.
For a primitive nonzero triple we require $\gcd(x,y,z)=1$ and
$xyz\ne0$. At $31\equiv7\pmod{24}$ the list of Freitas,
Naskr\k{e}cki and Stoll \cite[Theorem~5.1]{FNS} contains seven
labels. Their Lemma~6.1(1) removes the class of conductor $27$
since $31\equiv1\pmod3$. Of the six remaining classes, the one
represented by $Y^2=X^3+3X$ is the only CM case.
Jaswal \cite[Section~18.1, p.~107]{Jaswal} explains the obstruction
at this level. The descent prime $5$ ramifies in the Hecke ring,
so the argument using two distinct primes above it requires a
replacement.

\namedref{Corollary}{cor:frey} excludes even a
projective congruence to a CM curve for the curve
$Y^2=X^3+3yX-2x$ attached to any primitive nonzero solution of
$x^2+y^3=z^{31}$. Poonen, Schaefer and Stoll
\cite[Section~4.6]{PSS} used this Frey model at exponent $7$.
The corollary concerns precisely the CM alternatives.
\namedref{Section}{sec:proofI} also treats the primitive triples $(\pm3,-2,1)$
with non-CM Frey curves as an illustration of its scope.

The central issue is how to recognize a known point inside its
own residue disc. Reducing a congruence gives only finitely many
possibilities, but a disc containing a known isogeny will pass any
test that depends only on reduction. We determine the first-order
directions of global divisor classes and compare them with the
directions of these discs. At supersingular reduction this requires
a correction that varies from one place to another. Computing the
correction on a set of global generators is what makes the comparison
effective.

\subsection{Main results}\label{sec:mainresults}
For $d\in\Q^\times/\Q^{\times2}$ write $E^{(d)}$ for the quadratic twist
by the character of $\Q(\sqrt d)$, including the trivial twist. Write
$\mathbb P\rho_{B,31}$ for the action modulo scalar matrices. All isogenies
in the statements below are over $\Q$ unless specified otherwise.

The first question concerns the entire module. The second concerns
its action on lines, which is unchanged by scalar twists. Here
$\mathrm{PGL}_2$ denotes the quotient of the group of invertible
two-by-two matrices by the scalar matrices.

\begin{central}[Congruences to a CM curve at $31$]\label{main:classification}
Let $E/\Q$ have complex multiplication and let $A/\Q$ be any elliptic
curve. The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $A[31]\simeq E[31]$ as $\F_{31}[\GQ]$-modules.
\item $A$ and $E$ are isogenous.
\item There is an isogeny $A\to E$ of degree prime to $31$.
\item $A[31^n]\simeq E[31^n]$ as Galois modules for every $n\ge1$.
\end{enumerate}
In \textup{(iv)} one may equivalently require the isomorphism at
a single exponent $n\ge1$.
Moreover, $\mathbb P\rho_{A,31}$ and $\mathbb P\rho_{E,31}$ are
conjugate in $\mathrm{PGL}_2(\F_{31})$ exactly when $A$ is isogenous
to some quadratic twist of $E$.
\end{central}

The arithmetic content lies in the passage from \textup{(i)} to
\textup{(ii)}. For example, equality of traces modulo $31$ at all
common good primes alone gives no immediate equality of those traces
as integers. Here the congruence determines the rational Tate modules
at \emph{every} prime, all Euler factors and the Mordell--Weil rank
(\namedref{Corollary}{cor:globalinvariants}). The conclusion about
ranks is an equality between two curves. Computing the value of the
common rank is a separate problem. The statement about higher powers
also distinguishes the existence of a congruence from the choice of
a particular map on torsion (\namedref{Corollary}{cor:powers}).

For an odd prime $p$ let $(D/p)$ be the Legendre symbol. Write $j_D$
for the rational singular modulus of discriminant $D$ when it exists.
At level $31$ a split Cartan consists of the invertible diagonal
matrices in a suitable basis. A nonsplit Cartan is the group
$\F_{31^2}^\times$ acting by multiplication on the plane over
$\F_{31}$. The sign of $(D/31)$ separates the two problems.
For the five positive rows of \namedref{Table}{tab:D} one can first
force $A$ to have CM, using a theorem on the split Cartan quotient,
and then compare two CM characters. For the eight negative rows
we use a local calculation at $5$ which distinguishes the following
two cases. The reduction type refers to a good reference model
after twisting or a change of order by an isogeny. The statement
for the original curves has no reduction hypothesis.

\begin{central}[Ordinary reduction at the auxiliary prime]\label{main:ordinary}
Let $E/\Q$ have CM of discriminant $-4,-16$ or $-19$.
If $A/\Q$ is an elliptic curve with $A[31]\simeq E[31]$, then $A$ is
isogenous to $E$.
\end{central}

For the base models in these rows, the field of definition of
a cyclic subgroup of order $31$ has a unique nonidentity
automorphism (Lemma~\ref{lem:lines}). This involution fixes the places
above $5$. Projecting to its negative eigenspace removes the
contribution of the cusps. There is a further issue at $j=1728$.
A fourth root used to compare two models can change a marked line,
but preserves its unordered pair with the image under multiplication
by $i$, where $i^2=-1$. This leads to a single argument for all quartic twists.

The situation changes when $5$ is inert. The same involution then
exchanges places. In the negative eigenspace the space of allowed
unit classes and the space of independent cusp corrections have
dimension eight each and together fill the ambient space of
dimension sixteen. The next result requires determining which
corrections occur together on a global divisor.

\begin{central}[Supersingular reduction at the auxiliary prime]\label{main:supersingular}
Let $E/\Q$ have CM of discriminant $-7,-28,-8,-67$ or $-163$.
If $A/\Q$ is an elliptic curve with $A[31]\simeq E[31]$, then $A$ is
isogenous to $E$.
\end{central}

The distinction between the two tests can be seen on the curve
$y^2=x^3+4x^2+2x$ of invariant $8000$. The first test leaves one
marked residue disc. Even in this simplest case it leaves infinitely
many local parameters in that disc. In \namedref{Section}{sec:worked}
we compare the tangent of the disc with the corrected global image.
The division argument then recovers the exact parameter of the known
point.

\paragraph{A second arithmetic consequence.}
The global classes used to compute the correction also determine
Mordell--Weil ranks. Write $X_0(31)$ for the compact modular curve of
cyclic subgroups of order $31$ and $J=J_0(31)$ for its Jacobian.
For a number field $M$, let $r_1(M)$ be its number of real embeddings
and $r_2(M)$ its number of pairs of complex embeddings. A line $C_0$
in $E[31]$ is a cyclic subgroup, and $\Q(C_0)$ denotes the fixed
field of its setwise stabilizer. The projective division field is
the fixed field of $\ker(\mathbb P\rho_{E,31})$.

\begin{central}[Ranks over projective division fields]\label{main:ranks}
Let $D\in\{-7,-8,-19,-67,-163\}$, let $E/\Q$ have CM of discriminant
$D$ and let $L$ be its projective division field at $31$.
For every intermediate field $\Q\subseteq M\subseteq L$ one has
\[
 \operatorname{rank}_{\Z} J(M)=2\bigl(r_1(M)+r_2(M)-1\bigr).
\]
In particular the rank is $62$ over $L$ and $32$ over the field
$K=\Q(C_0)$ of any line. It is $16$ over the fixed field of the
unique nonidentity automorphism of $K$. These statements also
hold for $D=-28$, with the same projective field as for $D=-7$.
\end{central}

For these five discriminants the geometric automorphisms of $E$
are $\{1,-1\}$. Quadratic twisting therefore accounts for all rational
forms and leaves $L$ unchanged. The proof of
\namedref{Theorem}{main:ranks} relates the discriminant of a quotient
curve to the product of the squared ordinates on its kernel.
It identifies the full global Kummer quotient even when a unit
becomes a fifth power locally at $5$. The rank measures the size of
the global group. Locating the image of that group inside the space
of local directions requires the additional reduction calculation of
\namedref{Theorem}{th:traces}.

The same field arises for $-28$ and $-7$, as explained in
the proof of \namedref{Theorem}{main:ranks}. At $1728$
the pairs of lines lead to a different field. Its rank is $30$,
and the rank over the field of one pair is $16$
(\namedref{Proposition}{prop:gaussrank}). The argument in this
case computes ranks over the splitting field of the pairs and
its subfields. It leaves open the rank over the full field of lines.

\paragraph{The two twists of the full level curve.}
Write $X(31)$ for the compact connected modular curve of full level
$31$ over $\overline{\Q}$, with the Weil pairing fixed.
For a fixed multiplier $+1$ or $-1$, the noncuspidal rational points
of its corresponding twist describe pairs consisting of a target
curve and a torsion isomorphism with that multiplier,
up to isomorphism of pairs. Since $-1$ is a nonsquare modulo $31$,
these choices represent both types. The curves have genus $1001$.
Finiteness follows from Faltings' theorem \cite{Faltings}.
\namedref{Corollary}{cor:modularpoints} gives the actual sets,
including the check at the cusps. For inert $31$ all points occur
on the positive twist. For split $31$ the two twists have the same
number of rational points. The lists of models are given in
\namedref{Proposition}{prop:sextic}, \namedref{Lemma}{lem:quadratic},
\namedref{Theorem}{th:quartic}, \namedref{Theorem}{th:19} and
\namedref{Corollary}{cor:ssmodels}.

\begin{table}[htbp]\centering\small
\begin{tabular}{@{}rrccl@{}}
\toprule
$D$ & $j_D$ & $(D/31)$ & $(D/5)$ & Result\\\midrule
$-3$ & $0$ & $+$ & $-$ & Prop.~\ref{prop:split31}\\
$-12$ & $54000$ & $+$ & $-$ & Prop.~\ref{prop:split31}\\
$-27$ & $-12288000$ & $+$ & $-$ & Prop.~\ref{prop:split31}\\
$-11$ & $-32768$ & $+$ & $+$ & Prop.~\ref{prop:split31}\\
$-43$ & $-884736000$ & $+$ & $-$ & Prop.~\ref{prop:split31}\\
\midrule
$-4$ & $1728$ & $-$ & $+$ & Thm.~\ref{main:ordinary}\\
$-16$ & $287496$ & $-$ & $+$ & Thm.~\ref{main:ordinary}\\
$-19$ & $-884736$ & $-$ & $+$ & Thm.~\ref{main:ordinary}\\
\midrule
$-7$ & $-3375$ & $-$ & $-$ & Thm.~\ref{main:supersingular}\\
$-28$ & $16581375$ & $-$ & $-$ & Thm.~\ref{main:supersingular}\\
$-8$ & $8000$ & $-$ & $-$ & Thm.~\ref{main:supersingular}\\
$-67$ & $-5280^3$ & $-$ & $-$ & Thm.~\ref{main:supersingular}\\
$-163$ & $-640320^3$ & $-$ & $-$ & Thm.~\ref{main:supersingular}\\
\bottomrule
\end{tabular}
\caption{The rational singular moduli $j_D$. The two signs describe
the splitting of $31$ and $5$ in the CM field. The last column locates
the proof for an unrestricted target.}\label{tab:D}
\end{table}

Figure~\ref{fig:mainCM} records which conclusion each family supplies. The rank formula uses the global Kummer calculation inside the inert cases. Its field of definition explains the separate statement for the Gaussian pairs.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[articlemap]
\node[inputwide] (top) at (0,0) {Thirteen rational CM invariants, with an arbitrary second elliptic curve over $\Q$};
\node[result] (split) at (-47,-22) {Five orders split at $31$\\Split Cartan quotient and CM characters};
\node[result] (ord) at (0,-22) {Three ordinary rows\\Theorem~\ref{main:ordinary}\\$D=-4,-16,-19$};
\node[result] (ss) at (47,-22) {Five supersingular rows\\Theorem~\ref{main:supersingular}\\$D=-7,-28,-8,-67,-163$};
\node[condwide,fill=closedgreen!66] (a) at (0,-47) {Theorem~\ref{main:classification}. The $31$-torsion determines the rational isogeny class.\\Its projectivization determines that class up to quadratic twist.};
\node[result] (lev) at (-47,-74) {Higher torsion, Euler factors and rational points on the two twists};
\node[result] (ferm) at (0,-74) {Frey curves\\Exclusion of all CM candidates for $(2,3,31)$};
\node[result] (rank) at (47,-74) {Parallel rank result\\Theorem~\ref{main:ranks} and the Gaussian pair-field variant};
\foreach \n in {split,ord,ss}{\draw[arr] (top.south -| \n.north) -- (\n.north);
\draw[arr] (\n.south) -- (a.north -| \n.south);}
\foreach \n in {lev,ferm}{\draw[arr] (a.south -| \n.north) -- (\n.north);}
\node[box,text width=41mm,minimum height=9mm] (units) at (47,-95) {Global Kummer image and descent by traces};
\draw[arr] (units.north) -- (rank.south);
\end{tikzpicture}
\caption{Main results and their scope. The rank calculation also uses ordinary unit data, including $D=-19$. Theorem~\ref{main:ranks} lists the projective fields covered by the formula. Proposition~\ref{prop:gaussrank} identifies the field used at $1728$.}\label{fig:mainCM}
\end{figure}

\subsection{Relation to prior work and the scope of the result}
The classification of rational CM invariants and the description of their
residual images underlie \namedref{Table}{tab:D}. See Silverman
\cite[Chapter~II]{Silverman} for the CM theory and Zywina
\cite[Propositions~1.14 and 1.16]{Zywina} for explicit image results.
For the class number one problem and the passage to orders see
\cite{Cox}. We distinguish three questions because they impose
different restrictions on the unknown curve.

\paragraph{When both curves have CM.}
Leyland studied this question systematically in his thesis
\cite[Theorems~1.1.1, 1.1.3, 1.2.1, 1.2.2, 6.3.3 and 6.3.4]{Leyland}.
At $N=31$ his Theorem~1.1.1 already counts all CM targets
in the eight rows $-7,-28,-8,-11,-19,-43,-67,-163$.
Counting the given curve, there are four such classes in the
first two rows and two in each of the other six. For the two exceptional CM fields
$\Q(i)$, where $i^2=-1$, and $\Q(\sqrt{-3})$,
Leyland's Theorems~1.1.3 and~6.3.4 give lower bounds,
including the square and cube conditions for the larger lists.
We give the exact counts for an arbitrary rational target in
\namedref{Corollary}{cor:modularpoints}. In particular
all five rows of \namedref{Theorem}{main:supersingular} have a CM-to-CM predecessor.
The additional assertion in that theorem excludes every non-CM target. We include the character comparison at $31$
in \namedref{Section}{cm:character} to handle the changes of order, the
exceptional automorphisms and the descent of an isogeny in one argument.
This comparison alone does not imply that a curve with the prescribed
module has CM.

\paragraph{When only the projective image is constrained.}
Prescribing the type of Cartan
normalizer containing the image leads to a modular curve.
In the split Cartan case Bilu and Parent \cite{BP} and then Bilu, Parent
and Rebolledo \cite{BPR} give the decisive geometric input. We apply
the latter result with $p=31$ and $r=2$. In the nonsplit case, the
integral-point calculation of Bajolet, Bilu and Matschke
\cite[Theorem~1.1 and Table~1]{BBM} already covers level $31$. In
particular a rational point in our nonsplit problem with integral
$j$ has CM. Thus an essential issue is to handle potential targets with
\emph{nonintegral} $j$. We make no integrality assumption on the target.
For context, see Baran's isomorphism at level $13$ \cite{Baran} and the
work of Balakrishnan, Dogra, M\"uller, Tuitman and Vonk at levels $13$
and $17$ \cite{BDMTV13,BDMTV17}, as well as the approach of Hashimoto,
Lido, Lombardo, Mascot and Parent \cite{HLLMP}.
Our argument for an individual module does not determine the full set
$X_{\rm ns}^+(31)(\Q)$.

\paragraph{When the residual module is prescribed.}
Studnia \cite{Studnia} bounds conductors for the family $y^2=x^3-p$
with $p\equiv5\bmod 9$ and proves triviality for $p=23$.
Li \cite[Theorem~1.1]{Li} considers
$y^2=x^3+b$ for $p\ge19$ and $b\in p^\alpha\Q^{\times3}$,
with $\alpha=2,1$ for $p\equiv2,5\bmod9$, respectively.
Here $31\equiv4\bmod9$ and the $j=0$ case is split. The conditional
large-prime bound of Zhang and Yang
\cite[Theorem~1.1 and Hypothesis~2.1]{ZY}
treats two varying curves under an integer Jacobian inequality.
Its threshold does not include the prime considered here.
Over geometric function fields, Bakker and Tsimerman
\cite[Theorem~1]{BT} prove the corresponding result for non-isotrivial
families in characteristic zero at primes sufficiently large in terms
of the gonality of the base. In the present problem the base field is
$\Q$ and both the module and the prime are specified.

\paragraph{Scope of the Diophantine application.}
Of the six classes left by the reduction at $31$, only
$288\mathrm a1$ has CM. \namedref{Corollary}{cor:fivebranches}
identifies the five remaining alternatives. One of them,
$864\mathrm b1$, contains the known solutions. Jaswal reports that its field of a line
has class number divisible by $5$ \cite[Remark~18.1, pp.~107--108]{Jaswal}.
For the CM fields needed for the descent we prove the
class group assertion using elliptic units and an index calculation.
No generalized Riemann hypothesis, $abc$ estimate or conjectural
height inequality is used in the CM classification. The exclusion
of further solutions in the five remaining alternatives is a
different Diophantine problem.

\subsection{Method of proof and organization}
There are two places where forgetting part of the given information
would change the problem. A single marked subgroup gives a point on a
curve of genus two, but its conjugates must all arise from the same
linear map. Even after imposing that restriction, reducing the point
modulo $5$ leaves an entire residue disc. We recover the missing
information from the reduction of global divisor classes. The need
to distinguish these two steps is most visible when $5$ is inert,
where every tangent direction passes the test with independent
local corrections.

Section~\ref{sec:strategy} gives the dependency diagrams.
Section~\ref{sec:cm} treats the CM characters and the split case.
Sections~\ref{sec:descent}--\ref{sec:units} supply the descent, local
division and class number results. Section~\ref{sec:marked} converts
a congruence into simultaneous local data. Section~\ref{sec:split5}
handles the ordinary cases. Sections~\ref{app:model} and
\ref{sec:inert5} give the special-fibre calculation, the trace
argument and the rank theorem. Section~\ref{sec:proofI} assembles the
classification and its applications. The final two sections discuss
the scope of the results and reproducibility.

\section{Method of proof and dependencies}\label{sec:strategy}

The three routes to \namedref{Theorem}{main:classification} share
the comparison of CM characters in \namedref{Section}{cm:character}.
For split $31$, \namedref{Proposition}{prop:split31} completes the
argument at once. For inert $31$ the first step is to replace the
curve of genus $1001$ by a genus-two curve over a larger field.
A point over that field may have forgotten almost all the original
level structure. The simultaneous marking condition retains the part
that we need.

\subsection{The geometry of a marking}
Write $X=X_0(31)$ for the compact modular curve parametrizing, away
from the cusps, an elliptic curve with a cyclic subgroup of order $31$.
Write $J=J_0(31)$ for its Jacobian and $\infty$ for the standard
rational cusp. For $31$ inert in $F$, choose a line $C_0$ of $E[31]$,
write $K=\Q(C_0)$ for its field of definition as a subgroup and put
$L=KF$. A congruence $\iota:E[31]\to A[31]$ gives the marked point
$P=(A,\iota C_0)$ on $X$ over $K$. We follow this point through all
embeddings of $K$. This passage to a field of degree one more
than the level is used by Freitas, Naskr\k{e}cki and Stoll
\cite[Section~7.2]{FNS} and Jaswal \cite[Proposition~2.12, pp.~17--18]{Jaswal}. The same linear isomorphism must carry all $32$
markings. \namedref{Section}{sec:marked} describes this constraint locally
by a single label and one variable on a residue disc.

\subsection{Two successive tests}
The descent uses the modular divisor method of Jaswal
\cite[Sections~3.5--3.7 and 5.5]{Jaswal}, the Eisenstein structure
of the Jacobian studied by Mazur \cite{Maz} and the description
of descent by functions on curves due to Schaefer \cite{Schaefer}.
We work with $\lambda=2T_2-1$, where $T_2$ is the Hecke operator
at $2$ acting on $J$. Its square is multiplication by $5$.
Here $[P-\infty]$ denotes the degree-zero divisor class in $J$.
The first test asks whether its local values can come from a global
class modulo $\lambda$.
\namedref{Section}{sec:units} constructs enough elliptic units to bound
the global Kummer image and to control the class group. The test
selects a short list of labels, each represented by a rational
isogeny. A second test must rule out \emph{other} points of the
same residue disc. This is the purpose of the division argument
in \namedref{Section}{sec:reslog}.

The local divisibility argument originates in Stoll's method of
Chabauty without the Mordell--Weil group \cite{Stoll}. Freitas,
Naskr\k{e}cki and Stoll use it at level $11$
\cite[Lemma~7.8]{FNS}. Jaswal adapts it to division by a Hecke
endomorphism at levels $23$ and $29$ \cite[Section~5.5, Lemma~5.9]{Jaswal}.
Here one endomorphism serves twice, because $\lambda^2=[5]$.
The issue is to divide globally without allowing an independent
translation by cuspidal torsion at each place.

Let $\tau$ be the automorphism of $K$ induced by the unique involution
of $\Gal(L/F)$. We call a vector anti-invariant when $\tau$ acts
on it by $-1$. At ordinary reduction, passing to the anti-invariant
part eliminates the local cuspidal ambiguity. The exceptional
automorphisms at $j=1728$ require a separate treatment with pairs of
markings. At supersingular reduction the local ambiguity is large
enough to make that bound vacuous. We retain the cuspidal component
of each reduction before division. The resulting residual logarithm
can be evaluated on global traces of CM points. \namedref{Theorem}{th:traces}
gives the exact image needed in the four base cases. It occupies
eight of the sixteen anti-invariant dimensions. The final test compares
the direction of each surviving disc with this image.

\subsection{How the arguments fit together}

Figure~\ref{fig:proof} separates the three cases. The local tests in
Sections~\ref{sec:split5} and~\ref{sec:inert5} supply the ranks
required by the unit criterion in \namedref{Section}{sec:units}.
These ranks come from evaluating explicit products before making any
assumption about the class group. The direction of this implication
is important. Once the ranks have been computed, the regulator
identity proves the class group assertion and only then does the
Kummer injection constrain an unknown curve.

There is a separate use of these same units. On a maximal-order
model with only the two automorphisms $\pm1$, a ratio of modular
unit values agrees modulo fifth powers with a fourth power of an
elliptic unit. Consequently the global Kummer map is onto over the
projective field. Descent by traces gives the rank statement over
its subfields. For the local test it is enough to compare the
negative part of the image with each tangent, as shown directly by
the minors in \namedref{Lemma}{lem:ssminors}.

\subsection{External inputs and their scope}

Three results about modular curves enter the argument in different
ways. We indicate where each is applied, since the distinction
between a bound for a family of curves and a classification for a
fixed module matters here.

\paragraph{A rational point on a quotient.}
Theorem~1.1 of Bilu, Parent and Rebolledo \cite{BPR} is used at
$p=31$ only after constructing a rational point on $X_0^+(p^2)$.
The two subgroups are distinct, their unordered pair is stable,
and the point is noncuspidal. The construction and the return from
the quotient to the original target are in
\namedref{Proposition}{prop:split31}. In the inert case there is no
such pair of eigenspaces over $\F_{31}$.

\paragraph{An isogeny at the descent prime.}
Mazur's results on the Eisenstein kernel \cite{Maz} give its
constituents. We need the particular operator, its factorization
over $\Z_5$ and the local image at $31$.
Lemmas~\ref{lem:heckebasis}--\ref{descent:details} establish these
three facts, using finite flat uniqueness over the unramified base
and a separate calculation on the torus at $31$.
\namedref{Proposition}{prop:kummer} then specifies the class group
hypothesis needed for the injection. It is discharged for the CM
fields by \namedref{Proposition}{prop:classno} and the local ranks.
The index calculation in \namedref{Proposition}{prop:reg} includes
characters of composite conductor.

\paragraph{A list after level lowering.}
The list in \cite[Theorem~5.1]{FNS} applies to the Frey curve of a
primitive nonzero solution. Its sole use in the deductions of
\namedref{Section}{sec:proofI} is to name the remaining reference
classes. The exclusion in \namedref{Corollary}{cor:frey} follows
from the projective classification and integrality of CM invariants
before one invokes that list. In particular the list supplies no
restriction on the target $A$ in \namedref{Theorem}{main:classification}.

\subsection{Notation for the dependency diagrams}\label{sec:notation}
For a good prime $p$ of $B$ put $a_p(B)=p+1-\#\widetilde B(\F_p)$,
where a tilde denotes reduction. We use arithmetic Frobenius on torsion.
For a place $v$ of $K$ write $K_v,\OO_v,k_v$ for its completion,
valuation ring and residue field. Normalized discrete valuations have
value one on uniformizers. On rational numbers $v_p$ denotes the
$p$-adic valuation, with $v_p(p)=1$. A line always means a one-dimensional
$\F_{31}$-subspace, or equivalently its cyclic subgroup. The symbol
$C_0$ denotes the chosen line. We distinguish the discriminant $D$
of a CM order from $\Delta$, the discriminant of an elliptic equation
or the modular discriminant with the specified differential.
The two rational cusps of $X$ are denoted by $0$ and $\infty$.
For a divisor of degree zero, square brackets indicate its class in $J$. For $u$ in an endomorphism ring, $[u]$ denotes
the corresponding endomorphism and $J[u]$ its kernel in the
case of $J$. The meaning of brackets is specified by their argument.
For a number field $M$, $\OO_M$ is its ring of integers, $h_M$
its class number and $\Cl$ the ordinary ideal class group of
the indicated ring. We write $\mu_n$ for the group of $n$th roots
of unity, viewed as a group scheme when the residue characteristic
divides $n$.

Throughout the inert calculation, the letters $K$ and $L$ specify
the fields of the chosen good base model. The rank $r_L$ counts
independent localized elliptic unit classes modulo fifth powers. For
$S=\{v:v\mid31\}$ we use $\OO_{K,S}$ for the ring of elements
integral outside $S$ and $\U_K$ for its group of units modulo
fifth powers. At every $v\mid5$ the unit logarithm
$\ell_v(a)=(a^{\#k_v-1}-1)/5\bmod5$ takes values in $k_v$.
Write $V=\bigoplus_{v\mid5}k_v$ and write $\Sigma$ for the image
of $\U_K$ in $V$. The subspace $\Theta=\bigoplus_{v\mid5}\F_5$
records arbitrary local cuspidal corrections. Write $\Xi$ for the
image of the residual logarithm on $J(K)$, obtained by evaluating
the formal component at every such place (Definition~\ref{def:reslog}).
A superscript $-$ denotes the negative eigenspace for $\tau$,
with the analogous convention for the field of a pair.
The lower-case $\lambda$ denotes the endomorphism of $J$,
and the upper-case $\Lambda$ denotes that residual logarithm.
For a short model $y^2=x^3+ax+B$ in the ordinary calculation,
$B$ is a coefficient. Its square is a local parameter for the
even family of pairs. A subscript on a space of units or local
values specifies its field when several fields are in use.

Figure~\ref{fig:proof} gives the three routes to the classification.
Figure~\ref{fig:globalroute} isolates the class group input and
the branch leading to the rank formula.
Figure~\ref{fig:directions} follows the local tests down to the
last nonzero determinant. The cited results give the definitions
and proofs in the order required within each argument.

\subsection{Where the field hypotheses enter}
The two operations on global classes use different information at
$31$. For a number field $M$ let $S_M$ be the primes above $31$ and let $\OO_{M,S_M}$ denote its ring of $S_M$-integers.
Kummer evaluation is injective under the class group assumption
in the first row below. A separate reduction argument extracts one
cuspidal coordinate at each place above $5$. Its hypotheses are
stronger. In particular the proof of the rank theorem can take
place over $L$ even though the reduction argument used over $K$
does not apply there.

\begin{center}
\small\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{34mm}>{\raggedright\arraybackslash}p{62mm}>{\raggedright\arraybackslash}p{48mm}@{}}
\toprule
Step & Hypotheses used & Where they hold\\
\midrule
Kummer injection\newline
Prop.~\ref{prop:kummer}
& $\Cl(\OO_{M,S_M})[5]=0$. This means that no nontrivial ideal
class of the ring of $S_M$-integers is killed by $5$.
& $L$ and each subfield $M$ by Prop.~\ref{prop:classno} and the norm, since $[L:M]$ divides $64$.\\
\addlinespace
Cuspidal coordinate\newline
Lem.~\ref{lem:cuspidal}
& $5\nmid h_M[M:\Q]$, one prime over $31$ of residue degree one,
and $5$ unramified with residue degrees prime to $5$.
& $K$ and the Gaussian pair field by Lemmas~\ref{lem:lines}, \ref{lem:pairfield} and~\ref{lem:pairdivision}. The residue degree at $31$ in $L$ is two.\\
\addlinespace
Division for fixed places\newline
Cor.~\ref{cor:regimes}(a)
& The conditions in the second row and injective localization on
negative $S_M$-unit classes. The involution fixes the places over $5$.
& Ordinary single lines and Gaussian pairs. For $D=-19$ the lost
unit direction is fixed by the involution.\\
\addlinespace
Division for exchanged places\newline
Thm.~\ref{th:traces}
& Under the conditions in the second row, compute the cuspidal coordinate on the same global
classes that give the unit rows. The corrected rows have negative
rank eight.
& The four supersingular base models. The $D=-28$ case follows from
$-7$ by an isogeny of degree two (Lemma~\ref{lem:ss28}).\\
\addlinespace
Ranks over subfields\newline
Thm.~\ref{th:rankfields}
& Surjectivity of global Kummer evaluation and descent by trace of
degree prime to $5$. No localization on a full unit space is required.
& The fields of Theorem~\ref{main:ranks}. For Gaussian models use
the splitting field of pairs in Prop.~\ref{prop:gaussrank}.\\
\bottomrule
\end{tabular}
\end{center}

\smallskip\noindent The appearance of a one-dimensional kernel after
localization for $D=-7,-8,-19$ is consistent with the global rank
formula. The field, eigenspace and map must all be specified when
stating an injectivity assertion.

\begin{figure}[p]
\centering
\begin{tikzpicture}[x=1mm,y=1mm,
 every node/.style={font=\small,align=center},
 bx/.style={draw=black!65,line width=.45pt,inner sep=1.1mm,
 minimum height=14mm,text width=44mm,fill=white},
 inp/.style={bx,fill=blue!4},
 result/.style={bx,fill=closedgreen!66},
 ar/.style={-{Stealth[length=1.7mm,width=1.3mm]},line width=.5pt,black!78}]
\node[inp,text width=144mm] (start) at (0,0)
 {The thirteen CM orders, inertia and comparison of characters\\
 Lemmas~\ref{lem:reference}--\ref{lem:converse}};
\node[bx] (split) at (-50,-21) {Split at $31$\\Stable pair of lines};
\node[bx,text width=94mm] (lines) at (25,-21) {Inert at $31$. A line defines a degree-$32$ field\\
 \namedref{Lemma}{lem:lines} and \namedref{Proposition}{prop:label}};
\node[bx] (character) at (-50,-42) {Cyclic $31^2$-isogeny\\up to duality};
\node[bx] (descent) at (0,-42) {Eisenstein isogeny\\ $\lambda^2=[5]$ and Kummer\\
 \namedref{Section}{sec:descent}};
\node[bx] (unit) at (50,-42) {Unit index and local ranks\\
 Props.~\ref{prop:reg}, \ref{prop:ordinaryunits}, \ref{prop:sssieve}\\Class group, Prop.~\ref{prop:classno}};
\node[inp] (bpr) at (-50,-64) {Bilu--Parent--Rebolledo\\on $X_0^+(31^2)$\\\cite[Thm.~1.1]{BPR}};
\node[bx,text width=94mm] (test) at (25,-64) {Common marking, cuspidal correction and exact division\\
 \namedref{Section}{sec:marked}, Prop.~\ref{prop:division} and Thm.~\ref{th:tangent}};
\node[bx] (cm) at (-50,-86) {The target has CM\\in the same field\\Lem.~\ref{lem:recover}};
\node[bx] (ord) at (0,-86) {Ordinary at $5$\\Single lines and pairs\\Props.~\ref{prop:ordinarytests}, \ref{prop:pairtests}};
\node[bx] (ss) at (50,-86) {Supersingular at $5$\\Model and 12 reductions\\Props.~\ref{prop:modelcoords}, \ref{prop:modelrr}};
\node[bx] (char) at (-50,-108) {Descent of an isogeny\\via CM characters\\Lem.~\ref{lem:twist}};
\node[bx] (q) at (0,-108) {Parameter $B^2$ at $1728$\\ and the order $-19$\\Thms.~\ref{th:quartic}, \ref{th:19}};
\node[bx] (tr) at (50,-108) {CM traces and tangents\\$\dim\Xi^-=8$ in $16$\\Thm.~\ref{th:traces}};
\node[result] (p) at (-50,-131) {Five split orders\\Prop.~\ref{prop:split31}};
\node[result] (b) at (0,-131) {Three ordinary orders\\\namedref{Theorem}{main:ordinary}};
\node[result] (c) at (50,-131) {Five supersingular orders\\\namedref{Theorem}{main:supersingular}};
\node[result,text width=144mm] (a) at (0,-152)
 {All rational CM curves at level $31$, powers and projective classes\\
 \namedref{Theorem}{main:classification} and \namedref{Corollary}{cor:powers}};
\node[bx] (global) at (-50,-173) {Tate modules, Euler factors and rank\\Cor.~\ref{cor:globalinvariants}};
\node[bx] (twists) at (0,-173) {Both twists of $X(31)$\\Cor.~\ref{cor:modularpoints}};
\node[bx] (frey) at (50,-173) {Frey curve and labels\\Cors.~\ref{cor:frey}--\ref{cor:fivebranches}};
\foreach \x in {split,lines}{\draw[ar] (start.south -| \x.north)--(\x.north);}
\draw[ar](split)--(character);\draw[ar](character)--(bpr);\draw[ar](bpr)--(cm);
\draw[ar](cm)--(char);\draw[ar](char)--(p);
\foreach \x in {descent,unit}{\draw[ar](lines.south -| \x.north)--(\x.north);
\draw[ar](\x.south)--(test.north -| \x.south);}
\foreach \x in {ord,ss}{\draw[ar](test.south -| \x.north)--(\x.north);}
\draw[ar](ord)--(q);\draw[ar](ss)--(tr);\draw[ar](q)--(b);\draw[ar](tr)--(c);
\foreach \x in {p,b,c}{\draw[ar](\x.south)--(a.north -| \x.south);}
\foreach \x in {global,twists,frey}{\draw[ar](a.south -| \x.north)--(\x.north);}
\node[bx] (rankstart) at (-50,-196) {Unit basis and quotient\\Prop.~\ref{prop:classno}, Lem.~\ref{lem:ssdiscquot}};
\node[bx] (rankmid) at (0,-196) {Kummer generators\\Thm.~\ref{th:rankfields}};
\node[result] (rank) at (50,-196) {Ranks in subfields\\\namedref{Theorem}{main:ranks}, Prop.~\ref{prop:gaussrank}};
\draw[ar](rankstart)--(rankmid);\draw[ar](rankmid)--(rank);
\end{tikzpicture}
\caption{Dependencies of the classification and its consequences. The
bottom row uses global descent and the unit ranks. It does not
require uniqueness in a residue disc. The scalar test of
\namedref{Lemma}{lem:scalarprime} is independent of the classification.}
\label{fig:proof}
\end{figure}
\begin{figure}[p]
\centering
\begin{tikzpicture}[proofdetail]
\node[band] (in) at (0,0) {A maximal-order reference model with $31$ inert, good at $5$ and $31$\\
 The line field $K$ has degree $32$. Its normal closure $L=KF$ has degree $64$ (Lemma~\ref{lem:lines}).};
\node[half] (prod) at (-37,-23) {Ratios $U_a$ of products on lines\\
 Ordinates for $D\ne-4$, auxiliary torsion for $D=-4$ (Definition~\ref{def:lineproducts})};
\node[half] (iso) at (37,-23) {Eisenstein isogeny $\lambda=2T_2-1$\\
 $\lambda^2=[5]$, with constant and multiplicative factors (Lemma~\ref{lem:kernelfactors})};
\node[half] (reg) at (-37,-47) {Global index of the $31$ units\\
 Its $5$-adic valuation equals $v_5(h_L)$ by the regulator formula (Proposition~\ref{prop:reg}).};
\node[half] (inj) at (37,-47) {Kummer injection if the $S$-class group has trivial $5$-torsion (Proposition~\ref{prop:kummer})\\
 $S$ consists of the places over $31$.};
\node[band,fill=blue!4] (local) at (0,-72) {Independent input from the explicit local products before applying the sieve\\
 Compute the rank $r_L$ of the localized unit rows modulo fifth powers.\\
 Ordinary matrices (Proposition~\ref{prop:ordinaryunits}) and supersingular rows (Lemma~\ref{lem:ssunitrows}, Proposition~\ref{prop:sssieve})};
\node[half] (full) at (-37,-98) {$r_L=31$ for the four Gaussian models and for $D=-67,-163$\\
 All unit classes are independent locally.};
\node[half] (loss) at (37,-98) {$r_L=30$ for $D=-7,-8,-19$\\
 The quadratic unit is locally invisible and globally nonzero (Lemmas~\ref{lem:unitstar}--\ref{lem:unitrelation}).};
\node[band,fill=closedgreen!55] (both) at (0,-123) {Proposition~\ref{prop:classno} combines the index with independence of all $31$ classes over $L$.\\
 $5\nmid h_Lh_K$. Norms of the $U_a$ and $31$ span the $S$-unit quotient over $K$.\\
 The injection above now applies. Localization is injective on the negative part.};
\node[half] (mark) at (-37,-149) {Classification uses local directions\\
 Test all labels for membership, then compare tangents in Figure~\ref{fig:directions}.};
\node[half] (rank) at (37,-149) {Rank uses global generators\\
 The discriminant identity gives Kummer generators on the field of lines or of pairs (Lemma~\ref{lem:ssdiscquot}, Proposition~\ref{prop:gaussrank}).};
\node[half,fill=closedgreen!55] (bc) at (-37,-176) {Uniqueness in the surviving discs\\
 Theorems~\ref{main:ordinary} and~\ref{main:supersingular}};
\node[half,fill=closedgreen!55] (d) at (37,-176) {Trace to subfields and remove torsion\\
 Theorems~\ref{th:rankfields} and~\ref{main:ranks},\\
 Proposition~\ref{prop:gaussrank}};
\foreach \b in {prod,iso}{\draw[flow] (in.south -| \b.north)--(\b.north);}
\draw[flow] (prod)--(reg); \draw[flow] (iso)--(inj);
\foreach \b in {full,loss}{\draw[flow] (local.south -| \b.north)--(\b.north);
\draw[flow](\b.south)--(both.north -| \b.south);}
\draw[flow] (reg.west) -- (-75,-47) |- (both.west);
\draw[flow] (inj.east) -- (75,-47) |- (both.east);
\foreach \b in {mark,rank}{\draw[flow](both.south -| \b.north)--(\b.north);}
\draw[flow](mark)--(bc); \draw[flow](rank)--(d);
\end{tikzpicture}
\caption{How the unit calculation enters the two proofs. The side arrows carry the index formula and the conditional injection. The central calculation uses only explicit products. In particular the rank of a local matrix is computed before its row space is identified with the localization of all global units.}
\label{fig:globalroute}
\end{figure}

\begin{figure}[p]
\centering
\begin{tikzpicture}[proofdetail]
\node[band] (start) at (0,0) {One torsion isomorphism gives simultaneous markings at all places over $5$\\
 Good reduction, one projective label and one parameter digit (Lemma~\ref{lem:good}, Proposition~\ref{prop:label})};
\node[band,fill=white] (membership) at (0,-23) {Evaluate the modular unit on the marked divisor, using the quotient discriminant.\\
 Its vector of local logarithms must lie in $\Sigma$ by Propositions~\ref{prop:kummer} and~\ref{prop:fclosed}.};
\node[half] (ord) at (-37,-48) {Ordinary reduction\\
 $7\cdot32\cdot5=1120$ single-line inputs, $20$ survive (Proposition~\ref{prop:ordinarytests}).\\
 $3\cdot32\cdot5=480$ pair inputs, $12$ survive (Proposition~\ref{prop:pairtests}).};
\node[half] (ss) at (37,-48) {Supersingular reduction\\
 $4\cdot32\cdot5=640$ inputs, $5$ survive.\\
 $D=-7$ contributes two labels, each of $-8,-67,-163$ contributes one (Proposition~\ref{prop:sssieve}).};
\node[half] (fixed) at (-37,-77) {The field involution fixes the places.\\
 The cuspidal coordinate vanishes on the negative part (Corollary~\ref{cor:regimes}). For pairs use the involution of the pair field (Lemma~\ref{lem:pairdivision}).};
\node[half] (free) at (37,-77) {The involution exchanges places.\\
 Both unit and cusp directions have dimension $8$ in a space of dimension $16$. Compute the cusp of each trace from the special fibre (Proposition~\ref{prop:modelrr}).};
\node[half] (ob) at (-37,-106) {Project the tangent off the unit space.\\
 For an even family use $z=B^2$ and the coefficient read modulo $125$ (Lemma~\ref{lem:evenprecision}). All $32$ augmented minors are nonzero.};
\node[half] (sb) at (37,-106) {Subtract three times the cusp coordinate.\\
 Eight trace rows span $\Xi^-$. Adjoining the projected tangent gives determinants $4,2,1,1,3$ in $\F_5$ (Lemma~\ref{lem:ssminors}).};
\node[band,fill=white] (compare) at (0,-133) {Compare with the known global divisor in the same marked family.\\
 A nonzero displacement $t=5^s u$ with $u\in\Z_5^\times$ would, after division by $\lambda^{2(s-1)}$, give the projected tangent times $u\bmod 5$ (Lemma~\ref{lem:discscale}, Proposition~\ref{prop:division}).};
\node[band,fill=closedgreen!55] (end) at (0,-159) {The tangent criterion (Theorem~\ref{th:tangent}) forces $t=0$.\\
 Identify the target by its invariant and the comparison of CM characters.\\
 Theorems~\ref{th:19}, \ref{th:quartic} and~\ref{th:traces}, Corollary~\ref{cor:ssmodels}};
\draw[flow](start)--(membership);
\foreach \b in {ord,ss}{\draw[flow](membership.south -| \b.north)--(\b.north);}
\draw[flow](ord)--(fixed);\draw[flow](fixed)--(ob);
\draw[flow](ss)--(free);\draw[flow](free)--(sb);
\foreach \b in {ob,sb}{\draw[flow](\b.south)--(compare.north -| \b.south);}
\draw[flow](compare)--(end);
\end{tikzpicture}
\caption{From a finite list to uniqueness over a whole residue disc. Counts refer to labelled inputs. For the pair calculation the rows are compared after restriction to the line field. For supersingular reduction the determinants are ordered by $(D,e)=(-8,0),(-7,0),(-7,22),(-67,0),(-163,0)$, where $e$ indexes the marking.}
\label{fig:directions}
\end{figure}
\clearpage

\section{CM orders, Galois actions and fields of lines}\label{sec:cm}

Throughout this section $E/\Q$ has complex multiplication by an order
in $F=\Q(\sqrt D)$ of discriminant $D$. We fix an embedding
$\overline\Q\hookrightarrow\mathbb C$ and write
$\operatorname{End}^0(E)=\operatorname{End}_{\overline\Q}(E)\otimes_{\Z}\Q$.
Two pieces of information in $E[31]$ play different roles. The
projective representation records the field over which the CM
endomorphisms act. The linear representation detects which twists in
that field can be isogenous over $\Q$. We first separate these two
arguments. We then use the action on cyclic subgroups in two ways.
An invariant pair of lines suffices at a split prime, while in the
inert case a single line determines the number field over which we
will carry out the descent.

\subsection{Rational singular moduli and good reference models}
Write $\OO_F$ for the maximal order of $F$, $d_F$ for its discriminant,
and $\OO_{F,r}=\Z+r\OO_F$ for its order of conductor $r$. Its discriminant
is $D=r^2d_F$. We use $\OO=\OO_F$ when the field is clear.

\begin{lemma}[The reference list]\label{lem:reference}
The possible orders and invariants are those of \namedref{Table}{tab:D}.
Each order is maximal at $31$ and $5$. For each invariant there is
a model with good reduction at both primes.
\end{lemma}
\begin{proof}
Write $R=\OO_{F,r}$. By complex uniformization
\cite[Sections~VI.4--5]{SilvermanAEC} the period lattice
of the curve is homothetic to a proper fractional $R$-ideal
$\mathfrak a$. Indeed its rational span is a line over $F$, and
scaling this line to $F$ gives a lattice with multiplier ring
$\{\alpha\in F:\alpha\mathfrak a\subseteq\mathfrak a\}=R$.
This equality is the properness condition. Such an ideal is invertible \cite[Proposition~7.4]{Cox}.
The ring class field theorem \cite[Theorem~11.1]{Cox} identifies
$F(j(\mathfrak a))$ with the ring class field of $R$, of degree
$|\operatorname{Pic}(R)|$ over $F$, where $\operatorname{Pic}(R)$
denotes the group of invertible fractional ideals modulo principal ones. Since $j(\mathfrak a)\in\Q$,
this degree is one. In particular $\mathfrak a$ is principal.
Extension of ideals induces a surjection onto $\Cl(\OO_F)$ because
each class has an integral representative prime to $r$, and such
an ideal is the extension of its contraction to $R$
\cite[Section~7]{Cox}. By the class
number one theorem of Heegner, Baker and Stark
\cite[Theorem~7.30]{Cox}, the possible fundamental discriminants
are $-3,-4,-7,-8,-11,-19,-43,-67,-163$.
For $r>1$ the class number formula for orders \cite[Theorem~7.24]{Cox}
requires
\[
 \prod_{p^e\parallel r}p^{e-1}\bigl(p-(d_F/p)\bigr)
   =[\OO_F^\times:\OO_{F,r}^\times].
\]
At $2$ the symbol is Kronecker's. For odd $d_F$ it is $1$ in the
class $1$ modulo $8$ and $-1$ in the class $5$. The right hand side
is one except for $-4$ and $-3$, where it is two and three respectively.
A factor one is possible only for $p=2$, $e=1$ and $2$ split. This adds
only $d_F=-7$, $r=2$. For $-4$ the factors at $2$ and $3$ start at two
and four, and larger primes contribute at least four. Only $r=2$ works.
For $-3$ the factors at $2$ and $3$ both start at three, allowing
precisely $r=2,3$. In particular $5$ and $31$ divide neither $r$
nor $d_F$. The singular moduli are tabulated in
\cite[Table~1]{Zywina}, where the positive number denoted by $D$
is $-d_F$ in our notation and the conductor is listed separately.
Euler's criterion at $31$ and $5$ gives
the signs in \namedref{Table}{tab:D}. More explicitly, the nonzero
squares modulo $31$ and $5$ respectively are
\[
 \{1,2,4,5,7,8,9,10,14,16,18,19,20,25,28\}
 \quad\text{and}\quad \{1,4\}.
\]

Here are explicit models, in the convention
$y^2+a_1xy+a_3y=x^3+a_2x^2+a_4x+a_6$ of \cite{SilvermanAEC,LMFDB}.
In the last column $a_{31}$ is the Frobenius trace of the model in
the same row.
\[
\begin{array}{r|r|rr|r}
D&(a_1,a_2,a_3,a_4,a_6)&\Delta\bmod31&\Delta\bmod5&a_{31}\\ \hline
-3&(0,0,1,0,0)&4&3&-4\\
-12&(0,0,0,-15,22)&30&2&-4\\
-27&(0,0,1,-30,63)&5&2&-4\\
-11&(0,-1,1,-7,10)&2&4&-5\\
-43&(0,0,1,-860,9707)&8&3&-9\\
-4&(0,0,0,1,0)&29&1&0\\
-16&(0,0,0,-11,14)&16&2&0\\
-19&(0,0,1,-38,90)&23&1&0\\
-7&(1,-1,0,-2,-1)&29&2&0\\
-28&(1,-1,0,-37,-78)&2&3&0\\
-8&(0,4,0,2,0)&16&2&0\\
-67&(0,0,1,-7370,243528)&30&2&0\\
-163&(0,0,1,-2174420,1234136692)&15&3&0\\
\end{array}
\]
For clarity, set $b_2=a_1^2+4a_2$, $b_4=a_1a_3+2a_4$,
$b_6=a_3^2+4a_6$ and $b_8=(b_2b_6-b_4^2)/4$. Our conventions are
\[
 c_4=b_2^2-24b_4,\qquad
 c_6=-b_2^3+36b_2b_4-216b_6.
\]
The entries follow from
\[
 \Delta=-b_2^2b_8-8b_4^3-27b_6^2+9b_2b_4b_6,\qquad
 j=(b_2^2-24b_4)^3/\Delta .
\]
Completing the square gives
$a_{31}=-\sum_{x\in\F_{31}}((4x^3+b_2x^2+2b_4x+b_6)/31)$
with zero summand at a root. For instance at $D=-12$ the polynomial
is $4x^3-60x+88$. The discriminant of the curve is
$-16(-13500+13068)=6912$ and $c_4=720$, giving $j=54000$.
Among the $31$ polynomial values, $17$ are nonzero squares, $13$ are
nonsquares and one vanishes, so the trace is $13-17=-4$. The two
discriminant columns are nonzero throughout. By the trace criterion \cite[Ch.~V]{SilvermanAEC}
the curves are supersingular at $31$ exactly in the inert rows.
\end{proof}

\subsection{The two CM characters}\label{cm:character}

Fix the embedding of the endomorphism algebra given by its action
on differentials. This makes the ordering of the characters on two
different curves comparable. The key point is that the order of
their quotient cannot divide the number of roots of unity in $F$.

The full images at this prime can also be read from
\cite[Propositions~1.14 and 1.16]{Zywina}. We give the local
argument because we will need the action of inertia on lines.
Fix a place of $\overline{\Q}$ above $31$ and use its inertia group
throughout the next proof. Since $31\nmid d_F$, inertia lies in $G_F$.

\begin{lemma}[Inertia and absolute irreducibility]\label{lem:inertia}
Over $\overline{\F}_{31}$ the restriction of $\rho_{E,31}$ to $G_F$
is a sum of two characters. In the split case their quotient has
order divisible by $5$. In the inert case inertia at $31$ maps onto
$(\OO_F/31\OO_F)^\times$, and the quotient has order $32$.
In both cases $E[31]$ is absolutely irreducible over $\GQ$.
\end{lemma}
\begin{proof}
An endomorphism acts on a rational invariant differential by a scalar.
In characteristic zero this gives an embedding of the endomorphism
algebra into $\overline\Q$ which commutes with Galois. Its image is
$F$. Thus all endomorphisms are defined over $F$, and complex
conjugation acts on them by the nonidentity automorphism of $F$.
By complex uniformization the curve is given by a lattice homothetic
to $\OO_{F,r}$, since this order has class number one. Hence
the identification
\[
 E[31]\simeq (31^{-1}\OO_{F,r})/\OO_{F,r}
       \xrightarrow{\ \times31\ }\OO_{F,r}/31\OO_{F,r}
       \simeq\OO_F/31\OO_F
\]
makes $E[31]$ a free rank-one module over the last algebra.
The last isomorphism follows from $[\OO_F:\OO_{F,r}]=r$ prime to $31$. Over $F$ Galois acts by multiplication. The two
$\F_{31}$-algebra maps from this quadratic algebra to
$\overline{\F}_{31}$ give the two characters by composition, and complex conjugation interchanges the two
eigenlines.

First use the model of \namedref{Lemma}{lem:reference}. If $31$ splits,
the reduction is ordinary. Over a completion of $F$ at $31$,
specialization of $31$-torsion onto the geometric points of the
special fibre has kernel and image of order $31$ each. Indeed the
ordinary formal group has height one and the special fibre has
$31$ geometric points killed by $31$. More explicitly, the
multiplication series in the formal group has first nonzero term
modulo $31$ in degree $31$. Weierstrass preparation therefore
counts $31$ roots in the open unit disc, all simple by separability
in characteristic zero. These are exactly the kernel of reduction.
The image is an unramified
quotient since inertia acts trivially on the residue field. The
two CM characters already diagonalize the representation on this
decomposition group. The determinant is cyclotomic by the Weil pairing, so the
inertial characters are $1$ and the mod-$31$ cyclotomic character
\cite[Section~1]{SerreGal}. The latter has order $30$ since the
completion of $F$ is $\Q_{31}$ and
$\big((1+T)^{31}-1\big)/T$ is Eisenstein there, giving a totally
ramified cyclotomic extension of degree $30$.

If $31$ is inert, the completion is unramified quadratic. The special
fibre is supersingular, so every $31$-torsion point reduces to the
identity and the formal group has height two
\cite[Chs.~IV--V]{SilvermanAEC}. In a formal coordinate $t$,
$[31](t)/t$ has constant coefficient $31$ and reduction of order
$31^2-1=960$. Weierstrass preparation over the completed maximal
unramified extension gives a distinguished polynomial of degree
$960$ times a unit. Its constant term has valuation one, so this
polynomial is Eisenstein. To see the implication for inertia, the
minimal polynomial of a nonzero torsion parameter over the maximal
unramified extension has degree at least $960$, since the degree
after completion is $960$. Its conjugates are among the $960$
nonzero torsion parameters. Thus inertia acts transitively.
The image lies in the multiplicative group of order $960$
and therefore fills it. Write $\chi_{\rm in}$ for the character of $G_F$ given by multiplication
in $\F_{31^2}^{\times}$ for this model. The characters after extending
scalars are $\chi_{\rm in}$ and $\chi_{\rm in}^{31}$. Their quotient is $\chi_{\rm in}^{-30}$,
of order $960/\gcd(960,30)=32$, already on inertia.

Now pass to any rational twist at the same invariant. The twisting
cocycle on $G_F$ is a character, since the automorphisms of the
reference curve are defined over $F$. Specifically, for a geometric isomorphism $v$ from the reference
model to the twist, put $\xi(g)=v^{-1}g(v)$ for $g\in G_F$.
The identity $\xi(gh)=\xi(g)g(\xi(h))$ gives multiplicativity, and the
action transported back by $v$ is $\xi(g)\rho_{\rm ref}(g)$, where
$\rho_{\rm ref}$ denotes the action on the reference model.
The order of $\xi$ divides the number of units of the CM order.
In a split row this number divides six. The two values of $\xi$
on the eigenlines are reciprocal, as their product is the norm
of a unit in an imaginary quadratic field. Thus the ratio changes
by a character of order dividing six and its $5$-part is unchanged. In an inert row the number divides four.
On inertia the twisting character takes values in $\mu_4$ and is tame,
since wild inertia is pro-$31$. Tame inertia is procyclic
\cite[Section~1]{SerreGal}. On a topological generator $\chi_{\rm in}$
has order $960$, so $\chi_{\rm in}^{240}$ generates the four possible
values. The character on the first eigenline is therefore changed
from $\chi_{\rm in}$ to $\chi_{\rm in}^{1+240j}$ on inertia for some integer $j$. The new exponent
$1+240j$ is prime to $960$, whose only prime factors are $2,3,5$.
Surjectivity and the order of the quotient persist. Finally an
invariant line over $\overline{\F}_{31}$ would have to be one of the
two distinct $G_F$-eigenlines, whereas complex conjugation exchanges
them. This proves absolute irreducibility.
\end{proof}

\begin{lemma}[Recovery of the quadratic field]\label{lem:recover}
Two CM curves with conjugate projective representations at $31$
have the same CM field.
\end{lemma}
\begin{proof}
In a basis of eigenlines the projective image over $F$ is the cyclic
group of ratios of the characters. Write its order as $m$. Conjugation
interchanges the lines, acts by inversion and lies outside this group,
so the full projective image is dihedral of order $2m$.
Every subgroup of index at most two is normal with quotient
of exponent dividing two and hence contains the squares of all
rotations. These squares contain an element of order greater than two
because $5\mid m$ or $m=32$. No reflection commutes with that element.
Thus the rotation group is the unique abelian subgroup of index at
most two. Its inverse image under the projective representation is
exactly $G_F$. Conjugacy of representations identifies these inverse
images and hence their fixed fields.
\end{proof}

\begin{lemma}[Comparison within a CM field]\label{lem:twist}
Let $E,E'$ be elliptic curves over $\Q$ with CM by orders of $F$, $31$ inert or split in $F$ and
prime to the conductors. If $E'[31]\simeq E[31]$, then $E'$ is $\Q$-isogenous to $E$.
Moreover every geometric homomorphism $E\to E'$ is defined over $F$.
\end{lemma}
\begin{proof}
This argument gives a direct comparison at $31$. For the
classification of CM-to-CM congruences in the fields with
only two roots of unity see \cite[Theorem~6.3.3]{Leyland}.
Let $f_1,f_2$ be the conductors of the orders of $E,E'$ in the same field $F$.
There is an isogeny $u:E\to E'$ over $\overline{\Q}$ of degree $f_1f_2$.
Indeed the two lattices are homothetic to the orders $\Z+f_i\OO_F$, since the orders
in question have class number one. The inclusions into $\OO_F$ give isogenies
of degrees $f_i$ to the same maximal-order curve. Compose the first isogeny with
the dual of the second. The maps descend to $\overline{\Q}$ since the kernels
consist of algebraic torsion points and the target identifications are algebraic
\cite[Proposition~III.4.12 and Section~VI.4]{SilvermanAEC}.
In particular $u$ identifies the torsion modules at $31$ over the
algebraic closure. The differential embeddings agree under
conjugation by $u$ since conjugating a scalar on a one-dimensional
space leaves it unchanged. After tensoring both endomorphism rings
with $\Z_{31}$, each becomes $\OO_F\otimes\Z_{31}$, and $u$
intertwines those actions on the $31$-torsion.

Composition with $u^{-1}=\widehat u/(f_1 f_2)$ on the left
identifies $\operatorname{Hom}_{\overline{\Q}}(E,E')\otimes\Q$
with $F$. Write $g(u)=u\varepsilon_u(g)$ with $\varepsilon_u(g)\in F^\times$ for $g\in G_F$. The group $G_F$
fixes $\operatorname{End}^0(E):=\operatorname{End}_{\overline{\Q}}(E)\otimes\Q=F$, so $g(h(u))=u\varepsilon_u(g)\varepsilon_u(h)$,
making $\varepsilon_u$ a character. The stabilizer of $u$ has finite index
because $u$ is defined over a number field. Thus $\varepsilon_u$ takes values
in the roots of unity of $F$. Even when a root of unity does not
belong to the smaller order, it lies in
$\OO_{F,f_1}\otimes\Z_{31}=\OO_F\otimes\Z_{31}$, so its reduction
on torsion is defined. The two reductions are reciprocal because
the norm of a root of unity is one.
On the two residual eigenlines of $G_F$ the characters $\chi_1,\chi_2$ of $E$
become $\chi_1\varepsilon_{u,31},\chi_2\varepsilon_{u,31}^{-1}$ for $E'$, where $\varepsilon_{u,31}$ denotes
reduction in the first of the two embeddings. This follows from
$\rho_{E',31}(g)u\rho_{E,31}(g)^{-1}=g(u)$ on torsion.
The unordered pairs of characters agree by the assumed linear congruence.
Reversing the order would make $\chi_1/\chi_2$ have order dividing $|\OO_F^\times|$,
which contradicts the orders just established. Thus $\varepsilon_{u,31}=1$ and $\varepsilon_u=1$.
Indeed, the roots of $X^{|\OO_F^\times|}-1$ reduce to distinct
roots at either embedding, since $31\nmid|\OO_F^\times|$.
Thus $G_F$ fixes $u$ and its entire $F$-span, including every
geometric homomorphism. For complex conjugation $\iota$,
$u+\iota(u)$ is fixed by $G_F$ (which is normal) and by $\iota$,
so it is rational. If nonzero it is an isogeny. If it vanishes, choose a nonzero imaginary element
$\eta$ of the CM order of $E$ with $\bar\eta=-\eta$. Then $u\eta$ is fixed by
$\iota$ and $G_F$, hence is a nonzero rational isogeny.
\end{proof}
\begin{lemma}[Removing factors of $31$ from an isogeny]\label{lem:converse}
Let $E/\Q$ have CM by an order of conductor prime to $31$ in a field unramified at $31$, and let
$A$ be $\Q$-isogenous to $E$. Then there is a $\Q$-isogeny $A\to E$ of degree prime to $31$, and
$A[31^n]\simeq E[31^n]$ for all $n$.
\end{lemma}
\begin{proof}
Take an isogeny $u:E\to A$ defined over $\Q$. If $31$ divides its
degree, its kernel meets $E[31]$ nontrivially. This intersection is
Galois stable. The module $E[31]$ is absolutely irreducible by
\namedref{Lemma}{lem:inertia}, so the intersection is all of $E[31]$.
Applying \cite[Corollary~III.4.11]{SilvermanAEC} to the separable
map $[31]$ gives a unique factorization $u=u_1\circ[31]$. Galois
conjugation preserves $u$ and $[31]$, so uniqueness makes $u_1$
defined over $\Q$. The degree decreases
by a factor $31^2$. Iterating yields a degree prime to $31$. Its dual
has the same degree and has the required direction. Such an isogeny
has trivial kernel on every $31^n$-torsion group and identifies groups
of the same order.
\end{proof}

\subsection{The field of a line in the inert case}

We next describe the fields of definition of cyclic subgroups.
This description is needed at both primes of the descent. The
ramification at $31$ determines how many local conditions occur
there, while the permutation of the primes above $5$ controls the
effect of the involution on the local Kummer maps.

\begin{lemma}[The dihedral extension and its local degrees]\label{lem:lines}
Suppose $31$ is inert in $F$ and $E$ has good reduction at $5$.
Let $G=(\OO/31)^\times/\F_{31}^\times$, a cyclic group of order $32$, and let $C_0\subset E[31]$
be a line, $K=\Q(C_0)$, $L=KF$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The image of $\rho_{E,31}$ has order $1920$ and equals the
normalizer of a nonsplit Cartan. The group $\Gal(L/F)=G$ acts
simply transitively on the $32$ lines. The group $\Gal(L/\Q)$
is dihedral of order $64$, the degree of $K$ is $32$, and
$E[31]$ is an irreducible $\GQ$-module.
\item The class $\tau$ of $\sqrt D$ is the element of order two of $G$. It is central in
$\Gal(L/\Q)$ and induces an automorphism of $K$ of order two. $K$ has signature $(2,15)$.
\item $31$ is totally ramified in $K$, with one prime $\mathfrak p$ of residue field
$\F_{31}$. $K$ and $L$ are unramified at $5$.
\item If $(D/5)=+1$, Frobenius at $5$ is an element $\pi\in G$ of projective order $m$. $K$ has $32/m$ places
above $5$ of degree $m$, and $\tau$ fixes each of them when $m$ is even. If $(D/5)=-1$, Frobenius
is a reflection without fixed line. $K$ has $16$ places above $5$, of degree $2$, and $\tau$
permutes them freely.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{The group and the orbit.} By \namedref{Lemma}{lem:inertia} the image
over $F$ is the whole multiplicative group of $\F_{31^2}$.
Complex conjugation acts on it by the other field automorphism, so
adjoining it gives the normalizer, of order $2\cdot960$. Modulo
scalars that automorphism is inversion, since $u^{31}u$ is a norm.
Each line is a nonzero vector modulo scalars. Multiplication by $G$
on the lines is therefore simply transitive. In the projective
division field the stabilizer of $C_0$ has order two, generated by a
reflection $\sigma_0$. Its intersection with $G$ is trivial.
The fixed field of the stabilizer is $K$, and that of $G$ is $F$ by
\namedref{Lemma}{lem:recover} and its proof.
Thus their compositum $L$ is the projective division field, and
$[K:\Q]=32$.

\emph{The involution and the embeddings.} The class of $\sqrt D$
is nonscalar because $D$ is nonsquare modulo $31$, and its square
is scalar. It is the unique involution $\tau$ of $G$ and is invariant
under inversion. It centralizes $\sigma_0$ and acts nontrivially on
$K$. In fact the rotations normalizing $\langle\sigma_0\rangle$ are
exactly those whose square is one. Each remaining normalizing element
is such a rotation times $\sigma_0$. Thus $\tau$ induces the only
nonidentity automorphism of $K$. Complex conjugation has determinant
$-1$ and square one on $E[31]$. Its two eigenlines are exactly the
real embeddings of $K$ under the orbit identification. The other
thirty embeddings give fifteen conjugate pairs.

\emph{Ramification.} At $31$ inertia acts transitively on the $32$
embeddings because its projective image is $G$. To make the ramification assertion precise, write
$\mathcal G=\Gal(L/\Q)$ and $H_0=\langle\sigma_0\rangle$.
Identify the embeddings of $K$ with $\mathcal G/H_0$.
For a chosen prime of $L$ with decomposition group $U$ and
inertia $I$, the orbit of $gH_0$ under $U$ has size
$[U:U\cap gH_0g^{-1}]$, the local degree of $g(K)$ by the tower
law for completions. By the same tower law for ramification indices
the index is $[I:I\cap gH_0g^{-1}]$, the inertia orbit size. Hence there is a unique prime with
index $32$ and residue degree one. At $5$, good reduction makes
the action on this prime-to-$5$ torsion unramified \cite{ST}.
This also holds on the projective field and all its subfields.

\emph{Places above five.} These places are the Frobenius orbits on
the embeddings. If $5$ splits, arithmetic Frobenius acts by a
rotation $\pi$ of order $m$. Every orbit has length $m$. When $m$
is even, $\pi^{m/2}=\tau$, so $\tau$ preserves each orbit.
For $5$ inert, Frobenius lies outside $G_F$ and interchanges the
CM eigenlines over $\overline{\F}_{31}$. Its
matrix has trace zero and determinant $5$, hence characteristic
polynomial $X^2+5$ over $\F_{31}$. This is irreducible, since
$-1$ is a nonsquare and $5=6^2\bmod31$. In additive coordinates
on $\Z/32\Z$ (origin $C_0$, step a generator of $G$) the
corresponding reflection has the form
$x\mapsto a-x$ with $a$ odd, as it fixes no line. There are
sixteen orbits of length two. Translation by $16$ cannot exchange
the two members of one orbit, since $2x=a-16$ has no solution.
This proves the last assertion.
\end{proof}

\subsection{The split Cartan argument}\label{sec:split31}
In the split case the two eigenlines are already defined over
$\F_{31}$. Forgetting their order removes the action of complex
conjugation. We give the passage to the Fricke quotient explicitly
to specify which rational point theorem is used.

\begin{prop}[A split Cartan at $31$]\label{prop:split31}
Suppose $31$ splits in the CM field of $E$. Every $A/\Q$ with
$A[31]\simeq E[31]$ is $\Q$-isogenous to $E$.
\end{prop}
\begin{proof}
The split quadratic algebra acts with two eigenlines defined over
$\F_{31}$. Transport to $A[31]$ gives a Galois-stable unordered pair
of distinct lines $\{C_1,C_2\}$. Write $q_i:A\to A/C_i$ for the
quotient. Consider the chain
\[
 A/C_1 \xrightarrow{\ \widehat q_1\ } A
       \xrightarrow{\ q_2\ } A/C_2 ,
\]
where a hat denotes the dual isogeny. Its kernel has order $31^2$.
If it were noncyclic it would contain all the $31$-torsion of $A/C_1$.
The kernel of $\widehat q_1$ has order $31$ and is contained in
$(A/C_1)[31]$. Thus the image of this torsion under $\widehat q_1$
has order $31^2/31=31$ and
lies in $\ker q_1$, by $q_1\widehat q_1=[31]$. Thus $C_1$ would be
contained in $C_2$, contrary to distinctness. Interchanging the
lines replaces the cyclic isogeny by its dual. We therefore have a
noncuspidal rational point of $X_0^+(31^2)$, the quotient by the
Fricke involution. This argument concerns a Galois-invariant geometric
point on the coarse quotient, so it applies also in the presence of
extra automorphisms.

Bilu, Parent and Rebolledo \cite[Theorem~1.1 and Corollary~1.2]{BPR} prove that the
rational points of $X_0^+(p^r)$ are cuspidal or CM for $p\ge11$,
$p\ne13$ and $r>1$. Here $p=31$ and $r=2$. A CM point on this
quotient has a CM lift, and the lifts form one orbit under duality.
Consequently $A/C_1$ has CM. More explicitly, conjugation by $q_1$
identifies the geometric endomorphism algebra of $A$ with that
of $A/C_1$ since $q_1^{-1}=\widehat q_1/31$ in the rational
isogeny category. Thus $A$ has CM.
\namedref{Lemma}{lem:recover} identifies its field with $F$, and
\namedref{Lemma}{lem:twist} supplies the rational isogeny.
\end{proof}

\subsection{Explicit models in the split rows}\label{cm:sextic}

To count curves in the resulting isogeny class we first hold $j$
fixed and then change the order. The first step is quadratic unless
the invariant is exceptional. In the field $\Q(\sqrt{-3})$, sextic
twisting and a change of order have to be tracked simultaneously.

\begin{lemma}[Quadratic twists at a fixed invariant]\label{lem:quadratic}
If $j(E)\ne0,1728$, the curves with this same invariant and with
torsion module $E[31]$ are exactly $E$ and $E^{(D)}$, up to rational
isomorphism. For $D=-11,-43$ this is the complete list even without
requiring the invariants to agree.
\end{lemma}
\begin{proof}
The geometric automorphism group is $\{\pm1\}$, so forms over $\Q$ are
quadratic twists \cite[Proposition~X.5.4]{SilvermanAEC}. If a character $\chi$
preserves the residual module, its restriction to $G_F$ preserves the
unordered pair of eigencharacters by simultaneous multiplication.
An interchange would give a quotient of order at most two, excluded by
\namedref{Lemma}{lem:inertia}. Thus $\chi$ is trivial on $G_F$. The two
possibilities are the trivial character and that of $F$. For the latter
$\sqrt D=r\sqrt{d_F}$ belongs to the order. Its degree is the
index of $\sqrt D\OO_{F,r}$ in $\OO_{F,r}$, namely
$\sqrt D\,\overline{\sqrt D}=|D|$. If $\theta:E\to E^{(D)}$ is the twisting
isomorphism, both $\theta$ and $[\sqrt D]$ change sign on the
nonidentity coset of $G_F$. Hence $\theta\circ[\sqrt D]$ is
rational and of degree prime to $31$.
The two twists are distinct because $D$ is a nonsquare and the
only geometric automorphisms are $1,-1$. For the two stated fields \namedref{Proposition}{prop:split31} and
\namedref{Table}{tab:D} force the invariant to agree.
\end{proof}

\begin{prop}[The sextic twists]\label{prop:sextic}
Put $B_b:y^2=x^3+b$ for $b\in\Q^\times$. Up to rational
isomorphism the curves with module
$B_b[31]$ are $B_b,B_{-27b}$ and, for each applicable row below,
the indicated quotient and its $(-3)$-twist. Every reference curve
of discriminant $-12$ or $-27$ can first be transported to such a
$B_b$ by a rational isogeny of degree two or three, respectively.
\end{prop}
\begin{proof}
The lower bounds and cube tests for CM targets are already in
\cite[Theorems~1.1.3(a) and 6.3.4]{Leyland}. To prove completeness,
let $F=\Q(\sqrt{-3})$. By \namedref{Proposition}{prop:split31} the target has CM in $F$. First suppose that
the curve being compared to $B_b$ has $j=0$ and write it as $B_{b'}$.
For $\gamma^6=b'/b$, the scaling $(x,y)\mapsto(\gamma^2x,\gamma^3y)$ is an
isomorphism over $\overline{\Q}$. The character comparison of
\namedref{Lemma}{lem:twist} applied to this isomorphism makes it
defined over $F$, so $\gamma^2,\gamma^3\in F$ and hence $\gamma\in F$.
Since $\bar\gamma/\gamma\in\mu_6$, multiplication by a sixth root of unity can
arrange $\bar\gamma/\gamma=\pm1$, since such a multiplication changes the ratio by
an arbitrary element of $\mu_3$. Hence $\gamma$ is rational or belongs to
$\sqrt{-3}\Q^\times$ after that multiplication. Thus $B_{b'}$ is rationally
isomorphic to $B_b$ or $B_{-27b}$. These curves are distinct since
$-27$ is not a rational sixth power. Both occur. For clarity, on $Y^2=X^3+\alpha X+\beta$ a finite
point $P=(X,Y)$ with $Y\ne0$ has order three if and only if its
double has the same abscissa. Indeed $2P=P$ would imply $P=0$.
By the tangent formula, the condition is
\[
 (3X^2+\alpha)^2=12X(X^3+\alpha X+\beta)
 \ \Longleftrightarrow\
 3X^4+6\alpha X^2+12\beta X-\alpha^2=0 .
\]
At a root of the cubic the left equality would force a multiple
root, excluded by smoothness. For $B_b$ the polynomial on the right
is $3X(X^3+4b)$, and the two points of abscissa zero form, with
the identity, a rational subgroup of order three. Its normalized quotient has linear coefficient
zero and constant term $b-7(2b+2b)=-27b$ by V\'elu's formula
\cite{Velu}.

There are two further possible invariants in this field. The table lists
the quotients of $B_b$ producing them when the indicated condition on $b$ holds.
The displayed coefficients $(\alpha,\beta)$ mean $y^2=x^3+\alpha x+\beta$.
Write $t$ for the common abscissa of the nonzero kernel points.
\[
\begin{array}{c|c|c|c}
 j & \text{condition on }t\in\Q & \text{kernel order} & (\alpha,\beta)\\ \hline
 54000 & t^3=-b & 2 &(-15t^2,22b)\\
 -12288000 & t^3=-4b & 3 &(-30t^2,253b)
\end{array}
\]
In the first row $(t,0)$ is rational. In the second row the division polynomial
$3X(X^3+4b)$ shows that the two points with abscissa $t$ are opposite points of order
three and define a rational subgroup. The coefficients follow from the quotient
formulas of V\'elu \cite{Velu}. In fact for a short equation with
linear coefficient zero the changes in the two coefficients are
$-5\sum 3x_Q^2$ and $-7\sum(5x_Q^3+2b)$ over the nonzero
kernel points $Q$. The first row has one such point with $x_Q^3=-b$,
and the second has two with $x_Q^3=-4b$. Thus the new constant coefficients are
$b-7(-5b+2b)=22b$ and $b-14(-20b+2b)=253b$.
The pairs $(4\alpha^3,27\beta^2)/b^2$ are respectively
$(-13500,13068)$ and $(-1728000,1728243)$. Their sums are
$-432$ and $243$. Dividing the first coordinate by the sum and
multiplying by $1728$ gives the first column.

Every rational model of invariant $54000$ is a quadratic twist of the first quotient
at $b=1$, $t=-1$. Every rational model of invariant $-12288000$ is a quadratic
twist of the second quotient at $b=2$, $t=-2$. Twisting the dual
isogeny by the same $d\in\Q^\times$ brings such a model to
$B_{d^3}$ or $B_{2d^3}$ respectively, since the constant coefficient
is multiplied by $d^3$. Denote this curve by $B_{b'}$.
If the model is congruent to $B_b$, the preceding comparison gives
$b'\in b\Q^{\times6}\cup(-27b)\Q^{\times6}$. The cube tests in the table are
invariant under both of these changes and mutually exclusive since $4$ is not
a rational cube. Quotienting $B_{-27b}$ yields the $(-3)$-twist of the corresponding
quotient of $B_b$, by replacing $t$ by $-3t$ in the table. Replacing $b$ by $b v^6$ for
$v\in\Q^\times$ changes $t$ to $tv^2$ and the quotient coefficients
to $(\alpha v^4,\beta v^6)$, giving an isomorphic quotient.
Conversely each listed quotient is linked to a curve with the
prescribed module by a map of degree $2$ or $3$. This accounts for
all models in either extra row. The two quotient curves in that row are distinct up to
$\Q$-isomorphism since $-3$ is a nonsquare and their invariant is neither $0$
nor $1728$. This proves the explicit list and also shows how to start with a curve
in either of the two extra rows using its dual isogeny.
\end{proof}

\section{The Eisenstein descent on \texorpdfstring{$J_0(31)$}{J0(31)}}\label{sec:descent}

The descent on divisor classes in Jaswal
\cite[Sections~3.5--3.7 and 5.5]{Jaswal} uses two different primes
of a quadratic Hecke ring at levels $23$ and $29$. At level $31$ the
prime $5$ is ramified in the Hecke field. We will write $[5]$
as the square of a single endomorphism. Our first task is to show that a
single modular function still detects divisibility by this common
factor on global points under a class group hypothesis.
The endomorphism has two distinguished
subgroups of order five in its kernel. Evaluation detects the multiplicative
quotient of the kernel. We control the remaining constant subgroup
by working at the bad prime and then applying class field theory.
We finish by computing precisely what evaluation detects on the
formal subgroup at $5$.

\subsection{Integral differentials and the Eisenstein isogeny}

Write $X=X_0(31)$ for the compact modular curve and $J=\operatorname{Pic}^0 X$
for its Jacobian. Denote the two rational cusps by $\infty$ and $0$, and
write $w_{31}$ for the Fricke involution, given on the upper half-plane
by $z\mapsto-1/(31z)$. Put $q=e^{2\pi iz}$. We identify a cusp form $g$
of weight two with the differential $g(q)\,dq/q$.
Here $\Gamma_0(31)$ is the subgroup of $\mathrm{SL}_2(\Z)$
with lower left entry divisible by $31$ and $S_2(\Gamma_0(31))$
is its space of holomorphic cusp forms of weight two.
For a prime $p\ne31$, $T_p$ is the correspondence summing the
degree-$p$ quotients with the induced marking. At $31$ we use
$U_{31}(\sum a_nq^n)=\sum a_{31n}q^n$. We use the induced
operators on the Jacobian and on differentials \cite{DS}.

\begin{lemma}[A basis at level 31]\label{lem:heckebasis}
For $(m,n)\in\Z^2$ put
\[
 Q_1(m,n)=m^2+mn+8n^2,\qquad Q_2(m,n)=2m^2+mn+4n^2,
 \qquad \theta_i=\sum_{m,n}q^{Q_i(m,n)}.
\]
With $h=(\theta_1-\theta_2)/2$, the forms
$g_1=h\theta_1-h^2$ and $g_2=h^2$ are a basis of $S_2(\Gamma_0(31))$
and span its lattice of integral Fourier expansions. In this ordered basis
the Hecke operators and the Fricke involution satisfy
\[
 T_2=\begin{pmatrix}0&1\\1&1\end{pmatrix},\qquad
 T_5=U_{31}=I,\qquad w_{31}=-I .
\]
The Hecke ring acting on $J$ is
$\mathbb T=\Z[T_2]\simeq\Z[(1+\sqrt5)/2]$, the ring of integers of
$\Q(\sqrt5)$, with $T_2$ corresponding to $(1+\sqrt5)/2$. The endomorphism $\lam=2T_2-1$ is self-adjoint for the
canonical polarization and satisfies $\lam^2=[5]$.
\end{lemma}
\begin{proof}
The index of $\Gamma_0(31)$ is $32$. There are two cusps, no elliptic
points of order two and two of order three, since $-1$ is a nonsquare
and $-3$ is a square modulo $31$. The genus formula
\cite{DS} gives $1+32/12-2/3-2/2=2$. There are no oldforms since
$X_0(1)$ has genus zero.

The two even Gram matrices are
$\left(\begin{smallmatrix}2&1\\1&16\end{smallmatrix}\right)$ and
$\left(\begin{smallmatrix}4&1\\1&8\end{smallmatrix}\right)$.
Each has determinant $31$, and multiplying its inverse by $31$ gives
an even integral matrix. The theta transformation law
\cite[Corollary~4.9.5(3)]{Miyake} gives weight one and character
$\left(\frac{-31}{\,\cdot\,}\right)$ for both series.
At $\infty$ their constant terms are one. At $0$, Poisson summation
expresses $\theta_j(-1/(31z))$ as $-\mathrm{i}\sqrt{31}\,z$ times
the theta series of the adjugate of the $j$th matrix, where
$j\in\{1,2\}$ and $\mathrm{i}^2=-1$.
For each binary form the adjugate is
obtained by the substitution $(m,n)\mapsto(-n,m)$. Thus the two series
have the same transformed constant term as well. Their difference
vanishes at both cusps. Pairing $(m,n)$ with $(-m,-n)$ shows that $h$
has integral coefficients. Both $g_i$ are cusp forms with trivial
character. Their coefficients at $q,q^2$ form the identity matrix,
so they give the asserted basis. In fact the coordinates of an
arbitrary cusp form are its first two Fourier coefficients. This
proves the assertion about the integral lattice.

At $5$ this lattice, tensored with $\Z_5$, is also the full
lattice of regular differentials of the smooth proper model.
To see this, the rational expansions give rational differentials
by the expansion principle \cite[Chapter~II, Sections~3--4]{Maz}.
The special fibre is geometrically integral and the cusp has
completed local ring $\Z_5[[q]]$ \cite[Chapters~VI--VII]{DR}.
Take either differential and multiply it by the least nonnegative
power $5^m$ making it integral. Such an $m$ exists by flat base
change to the generic fibre. If $m>0$, reduction of the expansion
at the smooth cusp $\infty$ is zero. A regular differential with
zero formal germ vanishes on the integral special fibre. By the
exact sequence for reduction of differentials modulo $5$, our
section would then be divisible by $5$, contrary to minimality.
Conversely an integral differential has integral expansion in
the cusp parameter $q$, so both its coordinates belong to $\Z_5$.

For clarity, writing $a_j$ for the coefficient of $q^j$, the entries
used in the operator calculation are
\[
\begin{array}{c|rrrrrrr}
 j&1&2&4&5&10&31&62\\ \hline
 a_j(g_1)&1&0&-1&1&0&1&0\\
 a_j(g_2)&0&1&1&0&1&0&1
\end{array}
\]
Indeed, if $r_i(j)$ counts the representations by $Q_i$, including
$r_i(0)=1$, set $d_j=(r_1(j)-r_2(j))/2$. The two rows are obtained by
summing $d_a(r_1(j-a)-d_{j-a})$ and $d_a d_{j-a}$ over $0\le a\le j$.
To compute $r_i(j)$ one can use
$4Q_1=(2m+n)^2+31n^2$ and $8Q_2=(4m+n)^2+31n^2$, retaining both
signs of each nonzero square root that give integral $m$.
For $j\le62$ the bounds on $|n|$ are $2$ and $4$, respectively,
since $4\cdot62/31=8$ and $8\cdot62/31=16$. Thus the two
convolutions include every term even at $j=62$.
For $\ell\nmid31$ the coefficient at $q^j$ of $T_\ell g$ is
$a_{\ell j}(g)+\ell a_{j/\ell}(g)$, with nonintegral indices read as zero.
For $U_{31}$ it is $a_{31j}(g)$. Taking $j=1,2$ gives the three
matrices. In particular the rows of $T_2$ are
$(a_2(g_i))_{i=1,2}=(0,1)$ and
$(a_4(g_i)+2a_1(g_i))_{i=1,2}=(-1+2,1+0)=(1,1)$.
For $T_5$ and $U_{31}$ the pairs of row indices are $(5,10)$
and $(31,62)$, respectively. To check the Fricke sign, the
transformation just computed gives
$g_i(-1/(31z))=-31z^2g_i(z)$. Pullback of the differential
multiplies this by $1/(31z^2)$, so $w_{31}=-I$.
These values agree with the newform
data in \cite{LMFDB}.

The action on differentials detects endomorphisms in characteristic
zero. The polynomial of $T_2$ is $x^2-x-1$. Its centralizer on this
two-dimensional rational space is $\Q[T_2]$ since any commuting map is
determined by the image of the cyclic vector $g_1$. The Hecke operators
commute and preserve the integral lattice, so the ring they generate
lies in the ring of integers of this field. Already $\Z[T_2]$ has
discriminant $5$, hence is maximal. Transposition of the degree-two
isogeny correspondence sends an isogeny to its dual and recovers the
same correspondence on $X_0(31)$. Indeed, the composite with the
dual acts by $[2]$, which preserves every cyclic subgroup of order
$31$. The transpose induces the Rosati adjoint on $J$
\cite[Chapter~II, Section~6]{Maz}.
Consequently $T_2$ and $\lam$ are self-adjoint. Finally
$(2T_2-1)^2=4(T_2^2-T_2)+1=5$.
\end{proof}

The conjugates of $2T_2-1$ are $\pm\sqrt5$, so its norm in
the Hecke field is $-5$. It is an isogeny because its kernel lies in
$J[5]$ and its image contains $[5]J$. Its degree on the surface $J$ is
$\sqrt{\deg[5]}=\sqrt{5^4}=25$. We now identify the two
order-five subgroups of the kernel used in the descent.

\begin{lemma}[The two kernel factors]\label{lem:kernelfactors}
Set $D_0=(0)-(\infty)$, $t_0=[D_0]$ and $C=\langle t_0\rangle$.
Let $\Sh$ denote the Shimura subgroup, the kernel over $\Q$ of
pullback $J\to J_1(31)$ along the map forgetting the generator
of a cyclic subgroup. Here $J_1(31)$ is the Jacobian of the modular
curve $X_1(31)$ with a marked point of order $31$. Over $\Z_5$
we take the schematic closures of $C$ and $\Sh$.
Over $\Q$ and over $\Z_5$ one has
\begin{equation}\label{eq:kernel}
 J[\lam]=C\oplus\Sh,\qquad C\simeq\Z/5\Z,\qquad \Sh\simeq\mu_5.
\end{equation}
Write $u^\vee$ for the dual of a homomorphism $u$ of abelian
varieties. If $\psi\colon J\to J'=J/C$ is the quotient, then
$\lam=\varphi\psi$ for an isogeny $\varphi\colon J'\to J$ with
$\ker\varphi=\psi(\Sh)$ and $\ker\varphi^\vee=C$, identifying
$J$ with its dual.
\end{lemma}
\begin{proof}
For prime level $N=31$ the integer
$n=\operatorname{num}((N-1)/12)$, the reduced numerator
of $30/12=5/2$, is $5$.
Mazur's ideal $\mathcal I$, generated by $1+w_{31}$ and
$1+\ell-T_\ell$ for primes $\ell\ne31$, has quotient $\Z/n\Z$
\cite[Chapter~II, Proposition~9.7]{Maz}.
Reduction of $x^2-x-1$ modulo $5$ gives $(x-3)^2$.
Thus $\mathbb T$ has exactly one ideal of index five, necessarily
$(\lam)$ since the norm of $\lam$ is $-5$.
Explicitly $\mathbb T/5\mathbb T\simeq\F_5[x]/((x-3)^2)$,
and its sole maximal ideal is generated by the reduction of
$2x-1=2(x-3)+5$. Thus $\mathcal I=(\lam)$ and
$\mathcal I^2=(5)$.

For clarity, Mazur defines the Shimura subgroup using the
maximal \'etale intermediate cover $X_2(31)\to X_0(31)$
of the map $X_1(31)\to X_0(31)$
\cite[Chapter~II, (11.5)]{Maz}. The two kernels agree.
Indeed, work over $\overline{\Q}$ and let a degree-zero line
bundle $\mathcal A$ become trivial on $X_1(31)$. Taking the norm
shows that its order $m$ divides the degree of the map.
Choose a trivialization of $\mathcal A^m$. The algebra
$\bigoplus_{j=0}^{m-1}\mathcal A^j$ defines an \'etale cyclic
cover trivializing $\mathcal A$. It is connected since
$H^0(X,\mathcal A^j)=0$ for $0<j<m$. A trivialization on
$X_1(31)$ can be scaled by a constant to respect the chosen
$m$th power, so the cyclic cover is dominated by $X_1(31)$.
It is therefore dominated by $X_2(31)$, and $\mathcal A$
is already trivial there. The reverse inclusion follows by
pullback. This proves equality of the kernels in characteristic
zero since they are finite and \'etale.

By
\cite[Chapter~II, Propositions~11.1, 11.6 and 11.7]{Maz},
$C$ is constant of order $n$, $\Sh$ is the Cartier dual of a
constant cyclic group of order $n$, and both are annihilated by
$\mathcal I$. Their intersection over $\Q$ is zero because the
cyclotomic character modulo $5$ is nontrivial. As
$(\deg\lam)^2=\deg[5]=5^4$, this proves the generic assertion.

The modular curve and its Jacobian have good reduction away from
$31$ \cite{DR}. The endomorphism $\lam$ extends to the abelian scheme
over $\Z_5$ and still squares to $[5]$. Its kernel is closed in
the finite group $J[5]$. In each fibre $\lam$ is surjective
with finite kernel and has degree $25$ by the same degree computation.
The coordinate algebra of the kernel thus has generic rank $25$
and special fibre of dimension $25$ over $\F_5$. The structure
theorem over the discrete valuation ring shows that it is free.
Raynaud's uniqueness theorem
\cite[Th\'eor\`eme~3.3.3 and Corollaire~3.3.6]{Raynaud} applies to a finite commutative
group killed by $5$ over this mixed-characteristic ring of
ramification index $1<5-1$. Both sides of \eqref{eq:kernel} are
finite flat models of the same generic group. The isomorphism
therefore extends, including the specified identification of $C$.
One can also use the closed immersion of the two factors in
\cite[Chapter~II, Proposition~11.11]{Maz}, since $n$ is odd,
and compare their product of ranks with $25$.

Over $\Q$, the quotient property gives $\varphi$ with
$\ker\varphi=J[\lam]/C=\psi(\Sh)$. Both $\psi$ and $\varphi$
have degree five. Dualizing embeds
$\ker\varphi^\vee$ in $J[\lam^\vee]=J[\lam]$. This kernel is
Cartier dual to $\mu_5$ \cite[Chapter~I, Theorem~9.1]{MilneAV},
hence constant. As $\mu_5(\Q)=\{1\}$, the only constant subgroup
of order five in $J[\lam]$ is $C$.

For the integral assertion, $J'$ also has good reduction at $5$.
Indeed $\psi$ identifies the rational Tate modules at any
auxiliary prime different from $5$, so the good reduction
criterion \cite{ST} applies to $J'$. The two isogenies extend
to the good models \cite[Section~7.3, Proposition~6]{BLR}.
On these proper models their kernels are finite flat and hence
equal to the closures of their generic fibres. In particular
$\ker\psi=C$ is constant and $\psi$ is finite \'etale at $5$.
The equality $\varphi\psi=\lam$ extends by separatedness, so
$\ker\varphi=J[\lam]/C\simeq\mu_5$ over $\Z_5$ as well.
The same closure argument applies to $\ker\varphi^\vee$.
\end{proof}

\subsection{The modular unit and its Kummer class}

For a point $P$ on the modular curve we want to measure the
divisibility of $[P-\infty]$. The divisor representing $t_0$
provides an explicit function for this purpose. We fix its scalar
at the cusp because the value at $t_0$ will be used twice, first
via a valuation at $31$ and later via a unit logarithm at $5$.

\begin{lemma}[The modular unit at the two cusps]\label{lem:unit31}
Let $\eta(z)=q^{1/24}\prod_{n\ge1}(1-q^n)$ be Dedekind's function.
The rational modular unit
\[
 f(z)=\left(\frac{\eta(z)}{\eta(31z)}\right)^4
     =q^{-5}\prod_{n\ge1}\left(\frac{1-q^n}{1-q^{31n}}\right)^4
\]
satisfies $\operatorname{div}(f)=5D_0$ and $f\circ w_{31}=31^2/f$.
Its leading coefficients in the parameters $q$ at $\infty$ and
$q\circ w_{31}$ at $0$ are $1$ and $31^2$, respectively.
\end{lemma}
\begin{proof}
The exponents $4,-4$ sum to zero. Their two weighted sums are
$4-124$ and $124-4$, each divisible by $24$, and the character
factor $31^{-4}$ is a square. The eta-quotient criterion
\cite[Proposition~3.2.1]{Ligozat} gives a modular function of trivial character. Its
Fourier expansion is rational and the cusp $\infty$ is rational, so
the expansion principle gives descent to $\Q$. The product has no
zeros or poles in the upper half-plane. Applying
$\eta(-1/z)=\sqrt{-\mathrm{i}z}\,\eta(z)$ in the numerator
and denominator gives
\[
 f(-1/(31z))
 =\left(\frac{\sqrt{-\mathrm{i}31z}\,\eta(31z)}
                   {\sqrt{-\mathrm{i}z}\,\eta(z)}\right)^4
 =\frac{31^2}{f(z)} .
\]
This transforms the leading term
$q^{-5}$ at $\infty$ into $31^2 q^5$ at the other cusp.
\end{proof}

\begin{lemma}[Evaluation on divisors]\label{lem:eval31}
Let $M$ be a field of characteristic zero. There is an injection
\[
 \delta_M\colon J(M)/\varphi J'(M)\longrightarrow M^\times/M^{\times5}
\]
given on a degree-zero divisor $B$ by evaluating $f$ multiplicatively
at its points, with norms from the residue fields. At either cusp
use the leading coefficient in a local parameter. Thus
$\delta_M([P-\infty])=f(P)$ for a noncuspidal point $P\in X(M)$
and $\delta_M(t_0)=31^2$ in $M^\times/M^{\times5}$.
\end{lemma}
\begin{proof}
We give the pairing calculation underlying the evaluation method of
Schaefer \cite[Theorem~2.3]{Schaefer}, specializing the descent
identity of Jaswal \cite[Lemma~3.4(c), pp.~20--21]{Jaswal} with $\lam$ itself
as the auxiliary endomorphism. Here is the argument with
the normalization of $f$ fixed above. Write $e_5$ for the Weil
pairing under the canonical polarization, with the divisor convention
$e_5([D],[E])=f_D(E)/f_E(D)$ when the divisors are disjoint and
$\operatorname{div}(f_D)=5D$, $\operatorname{div}(f_E)=5E$.
Over an algebraic closure $\overline M$, multiplication by $\lam$
maps $J[5]$ onto $J[\lam]$. Indeed its kernel there has order $25$
and $J[5]$ has order $625$. For $T,U\in J[\lam]$ put
\[
 e_\lam(T,U)=e_5(T,W),\qquad \lam W=U,\quad W\in J[5].
\]
Changing $W$ adds an element $\lam W'$ with $W'\in J[5]$.
It contributes $e_5(T,\lam W')=e_5(\lam T,W')=1$ by
self-adjointness. The resulting pairing is bilinear. An element
of its left kernel pairs trivially under $e_5$ with every
$W\in J[5]$, since $\lam W$ runs over $J[\lam]$. Perfection of
$e_5$ forces that element to vanish. Also $e_5(\lam W,W)=e_5(W,\lam W)$
is equal to its inverse and has odd order, so $e_\lam$ is
alternating. It follows that $U\mapsto e_\lam(t_0,U)$ has kernel
exactly $C$ and identifies $\psi(J[\lam])=\ker\varphi$ with
$\mu_5$ over $M$. Indeed $e_\lam$ commutes with Galois action
by its independence of the lift $W$, and $t_0$ is rational.
With this identification the cohomology sequence of $\varphi$
and the Kummer sequence, using Hilbert's Theorem~90, give
\[
  0\longrightarrow J(M)/\varphi J'(M)
  \longrightarrow H^1(M,\ker\varphi)
  \simeq H^1(M,\mu_5)\simeq M^\times/M^{\times5}.
\]

Every class in $J(M)$ has an $M$-rational divisor representative.
Indeed, rigidification at $\infty$ gives a line bundle on $X/M$
\cite[Chapter~III, Theorem~1.2]{MilneAV},
and the divisor of any nonzero section at the generic point
represents that bundle. First move the divisor $B$ away
from the cusps by weak approximation. Choose $Z\in J(\overline M)$
with $5Z=[B]$ and a divisor $H$ representing $Z$ away from the
cusps. The divisor $5H-B$ is principal, so choose a function
$a$ with this divisor. For any divisor $B=\sum_P b_P(P)$ disjoint
from the cusps we use
\[
 f(B)=\prod_P N_{M(P)/M}\!\left(f(P)\right)^{b_P},
\]
where $P$ runs over closed points and $M(P)$ is the residue field.
Over $\overline M$ this is just the product over geometric points.
Weil reciprocity gives
\[
 f(H)^5/f(B)=f(\operatorname{div}a)
 =a(\operatorname{div}f)=a(D_0)^5,
\]
so $\alpha=f(H)/a(D_0)$ satisfies
$\alpha^5=f(B)$. For $\sigma\in\Gal(\overline M/M)$ we have
\[
 \frac{\sigma\alpha}{\alpha}
 =\frac{f(\sigma H-H)}{(\sigma a/a)(D_0)}
 =e_5(t_0,\sigma Z-Z)
 =e_\lam(t_0,\lam(\sigma Z-Z)).
\]
Indeed $\varphi\psi(\lam Z)=\lam^2Z=[B]$. The connecting
cocycle at $\sigma$ computed with the lift $\psi(\lam Z)$ is
$\psi(\lam(\sigma Z-Z))$. Its image under our chosen
identification $\ker\varphi\simeq\mu_5$ is $\sigma\alpha/\alpha$.
This fixes the sign in the evaluation formula.

Finally, a change of parameter multiplies the leading coefficient
of $f$ by a fifth power since its orders are multiples of five.
Write $f_P$ and $a_P$ for the leading coefficients of $f$
and a nonzero rational function $a$ at $P$ in the same parameter.
Set $m_P=\operatorname{ord}_P(f)$ and $r_P=\operatorname{ord}_P(a)$.
Weil reciprocity in tame-symbol form, as in \cite[Lemma~3.4(a)]{Jaswal}, gives
\[
 \prod_P N_{M(P)/M}
 \bigl((-1)^{m_Pr_P} f_P^{r_P}a_P^{-m_P}\bigr)=1 .
\]
Since $5\mid m_P$ and $-1=(-1)^5$, this says precisely that
the evaluation of $f$ on $\operatorname{div}(a)$ is a fifth
power. This proves invariance
under moving $B$ even when its support contains cusps. The two
evaluations now follow from \namedref{Lemma}{lem:unit31}.
\end{proof}

\subsection{The local quotient at 31 and global injectivity}

Over any characteristic-zero field $M$ the remaining obstruction
is visible in the sequence
\[
 J'(M)/\psi J(M)\xrightarrow{\ \varphi\ }J(M)/\lam J(M)
 \longrightarrow J(M)/\varphi J'(M)\longrightarrow0 .
\]
The second arrow is the quotient map since
$\lam J(M)=\varphi\psi J(M)\subset\varphi J'(M)$.
Its kernel is $\varphi J'(M)/\varphi\psi J(M)$, precisely the
image of the first arrow. To make evaluation
injective on the middle group over a number field we will show
that the first group vanishes. The key local input is valid over
arbitrarily ramified extensions of $\Q_{31}$.

\begin{lemma}[Division by the cuspidal isogeny at 31]\label{descent:details}
For every finite extension $M/\Q_{31}$ the map
$\psi\colon J(M)\to J'(M)$ is surjective.
\end{lemma}
\begin{proof}
By Deligne and Rapoport
\cite[Chapter~VI, Th\'eor\`eme~6.9(ii)--(iii)]{DR}, the special fibre
has two rational components with intersections indexed by the
supersingular points. Orient all edges of its dual graph from the
first component to the second.

The character group of the toric
part of the Jacobian is the first homology of this graph
\cite{BLR}, here the degree-zero sums of edges. More explicitly, if $s$ is the number of nodes, the boundary map
on $\Z^s$ takes $(a_1,\ldots,a_s)$ to
$(-\sum_i a_i,\sum_i a_i)$. Its kernel has rank $s-1$.
By the genus formula in \cite[Chapter~VI, Corollaire~6.11]{DR} we have
$2=2\cdot 0+s-1$, hence $s=3$. Resolving a node
subdivides its edge and leaves this homology unchanged. The
boundary condition at each added vertex forces the coefficients
on successive subedges to agree. The two
components have genus zero, so the reduction is entirely toric.

The Fricke involution interchanges the components and acts by
Frobenius on the supersingular labels. It therefore acts as minus
Frobenius on homology, as in the proof of the prime-level
reduction theorem of Mazur and Rapoport
\cite[Appendix, Theorem~A.1(a) and Section~3]{Maz}.
By \namedref{Lemma}{lem:heckebasis}, $w_{31}=-1$.
Frobenius on the character lattice is therefore the identity
and the torus is split.

Write $T=\mathbb G_m^2$ over $\Q_{31}$. The toric
uniformization theorem \cite{BL}, in the form
\cite[Section~3.1 and Theorem~3.2]{PapRab}, gives a Galois-equivariant
exact sequence
\[
 0\longrightarrow\mathcal L\longrightarrow
 T(\overline{\Q}_{31})\longrightarrow
 J(\overline{\Q}_{31})\longrightarrow0,
\]
where $\mathcal L\subset T(\Q_{31})$ is a free period lattice of
rank two. Coordinatewise valuation $v$, normalized by $v(31)=1$
on each factor, is injective on $\mathcal L$. It gives a homomorphism
\[
  \operatorname{val}\colon J(\overline{\Q}_{31})
       \longrightarrow \Q^2/v(\mathcal L)
\]
whose target has trivial Galois action. Every point in $J(\Q_{31})$
has a lift in $T(\Q_{31})$. Indeed the differences of any lift
and its conjugates define a continuous homomorphism into the discrete
group $\mathcal L$, whose only finite subgroup is zero.

We claim that $\operatorname{val}$ is injective on $C$.
If $\operatorname{val}(it_0)=0$ for some $1\le i\le4$, take a
rational lift and multiply it by a period so that both coordinates
are units. Their fifth roots exist over a finite unramified
extension of $\Q_{31}$ by adjoining residue field roots and applying
Hensel's lemma. Thus $it_0$ is divisible by five there and its
$\varphi$-Kummer class vanishes since $[5]=\varphi\psi\lam$.
But \namedref{Lemma}{lem:eval31} gives the class of $31^{2i}$,
of valuation $2i\not\equiv0\bmod5$ over that unramified extension.

Finally, for $x'\in J'(M)$ choose $x$ over $\overline{\Q}_{31}$
with $\psi x=x'$. Each $\sigma\in\Gal(\overline{\Q}_{31}/M)$
satisfies
\[
 \sigma x-x\in C,\qquad
 \operatorname{val}(\sigma x-x)=0 .
\]
The second equality holds because $\operatorname{val}$ is
Galois-equivariant with trivial action on its target.
The claim forces $\sigma x=x$. This proves $x\in J(M)$.
In particular the argument uses the valuation of $31^{2i}$
only over an unramified field, even when $5$ divides the
ramification index of $M$.
\end{proof}

\begin{prop}[Kummer injection]\label{prop:kummer}
Let $K$ be a number field, $S$ its set of places over $31$, and
$\OO_{K,S}$ its ring of $S$-integers. If $\Cl(\OO_{K,S})[5]=0$,
evaluation gives an injection
\[
 \delta\colon J(K)/\lam J(K)\hookrightarrow
 \U_K:=\OO_{K,S}^\times/(\OO_{K,S}^\times)^5,\qquad
 \delta([P-\infty])=f(P),\qquad \delta(t_0)=31^2
\]
for $P\in X(K)$ noncuspidal. Here the equations for $\delta$
are identities in $K^\times/K^{\times5}$, with $\U_K$ viewed
as a subgroup. At any finite place $v\notin S$,
write $\OO_v$ for the valuation ring of $K_v$. The local map
$\delta_v=\delta_{K_v}$ on $J(K_v)/\varphi J'(K_v)$ is injective
with image in $\OO_v^\times/(\OO_v^\times)^5$.
\end{prop}
\begin{proof}
Away from $31$ the isogenies extend to the good models as in
\namedref{Lemma}{lem:kernelfactors}. For $v\mid5$ we first use the
models over $\Z_5$ and then base change to $\OO_v$. This permits
ramified completions without any assumption on their ramification
indices. In particular the generic identification
$\ker\varphi\simeq\mu_5$ of \namedref{Lemma}{lem:eval31} extends
over $\Z_5$ by \cite[Corollaire~3.3.6]{Raynaud} before base
change. Elsewhere away from $31$ the two kernels are finite
\'etale, and their generic identifications with $C$ and $\mu_5$
extend by normality of the local ring. By properness,
a local point is an integral section. Its $\varphi$-fibre defines
a flat $\mu_5$-torsor over $\OO_v$. The flat Kummer sequence gives
$H^1_{\mathrm{fppf}}(\OO_v,\mu_5)=\OO_v^\times/(\OO_v^\times)^5$
since $\operatorname{Pic}(\OO_v)=0$. In fact the sequence
$1\to\mu_5\to\mathbb G_m\xrightarrow{(\cdot)^5}\mathbb G_m\to 1$
is exact for the faithfully flat topology even at $5$. A unit
$u$ acquires a fifth root on the finite free cover given by
$T^5-u$, and the Picard group of the local ring is trivial
because an invertible module over it is free. A unit which is a fifth power
in $K_v$ has a unit root. This proves the local assertion using
\namedref{Lemma}{lem:eval31}.

For $x\in J'(K)$, the $\psi$-fibre gives a character of the absolute
Galois group of $K$ with values in $C$. Explicitly, choose a preimage
$P_x\in J(\overline K)$ and send $\sigma$ to $\sigma P_x-P_x$.
The difference lies in $C$. It is independent of the chosen
preimage and additive in $\sigma$ because the action on $C$
is trivial. This character is unramified
at every finite place outside $S$, since the fibre there is an
\'etale torsor over $\OO_v$, including at $5$. It vanishes at
each place of $S$ by \namedref{Lemma}{descent:details}. At real places it
vanishes by odd order. By the Hilbert class field theorem
\cite[Chapter~VI, Proposition~6.9]{Neukirch} the character factors
through $\Cl(\OO_K)$. For each $v\in S$ its value on the ideal
class of $v$ is zero, since it vanishes on the whole decomposition
group. In fact for an unramified character this value is the
image of a Frobenius element at $v$, up to the choice of
reciprocity convention. The resulting quotient
$\Cl(\OO_K)/\langle[v]:v\in S\rangle=\Cl(\OO_{K,S})$
has order prime to five. The character is therefore trivial and
a geometric preimage of $x$ is rational over $K$. In particular
$\varphi J'(K)=\lam J(K)$.

Take $a\in K^\times$ representing the evaluation of a global
point. The local assertion gives $5\mid v(a)$ for $v\notin S$
finite. In $\OO_{K,S}$ we have $(a)=\mathfrak a^5$ for a fractional
ideal $\mathfrak a$. Its class is killed by five, so
$\mathfrak a=(b)$ and $a/b^5$ is an $S$-unit. If an $S$-unit is
a fifth power in $K$, its root is also an $S$-unit. This realizes
the target as the indicated subgroup of $K^\times/K^{\times5}$
and proves the claim. We also use $\delta$ and $\delta_v$
for the maps on points obtained by precomposing with the
quotient maps. The formation of the connecting cocycle commutes
with field extension, so localizing $\delta(y)$ gives
$\delta_v(y)$ for each $y\in J(K)$.
\end{proof}

\subsection{The formal subgroup and local units}

The global injection measures divisibility modulo $\lam$.
Near the identity of $J$ we need a local analogue that also
allows division by arbitrarily high powers of $\lam$. Two maps
play different roles here. The formal group logarithm keeps the
full $5$-adic precision, while a unit logarithm records only the
first nontrivial digit of a Kummer class.

Suppose now that $5$ is unramified in $K$. For a place $v\mid5$ put
$k_v=\OO_v/5\OO_v$ and $f_v=[k_v:\F_5]$. Use $\red_v$ for reduction
on $J(K_v)$, $J^1(K_v)$ for its kernel, and $\mathfrak j_v$ for the tangent
space at the identity of the good model of $J$ over $\OO_v$, viewed
as a free $\OO_v$-module of rank two.

\begin{lemma}[Two logarithms]\label{lem:twologs}
The formal logarithm gives a functorial isomorphism of groups
$\log\colon J^1(K_v)\to 5\mathfrak j_v$. For a unit $a$ of $\OO_v$ the formula
\[
 \ell_v(a)=\frac{a^{5^{f_v}-1}-1}{5}\pmod5
\]
induces an isomorphism
$\OO_v^\times/(\OO_v^\times)^5\to k_v$ with the additive group.
It satisfies $\ell_v(1+5x)=-\bar x$ and $\ell_v(31^2)=3$.
\end{lemma}
\begin{proof}
Choose parameters at the identity and invariant differentials
dual to the resulting basis of $\mathfrak j_v$. Integrating these
differentials along the line from the origin to the variable
point gives a vector of formal series with linear term the identity
and homogeneous terms of degree $n$ with coefficients in
$n^{-1}\OO_v$. In characteristic zero the invariant differentials
are closed, so the differential of this integral is the given
vector of differentials. Pulling back by addition gives the sum of
their two pullbacks. Integration with zero constant term proves
additivity, and the same argument gives functoriality for homomorphisms.
Use the minimum of the valuations of the coordinates for vectors,
with $v_5(5)=1$. For a monomial $H$ of degree $n$ and inputs
$x,y\in5\mathfrak j_v$, replacing one factor at a time gives
\[
 v_5\bigl(H(x)-H(y)\bigr)\ge n-1+v_5(x-y).
\]
Division by $n$ costs $v_5(n)$, and
$n-1-v_5(n)\ge1$ for $n\ge2$. This lower bound tends to
infinity with $n$. Thus the nonlinear part converges on $5\mathfrak j_v$
and improves the valuation of a difference by at least one. For a prescribed output
in $5\mathfrak j_v$, subtracting that nonlinear part from the prescribed
output defines a contraction. Its unique fixed point proves the
isomorphism.

Every unit is the product of a root of unity of order dividing
$5^{f_v}-1$ and a principal unit. Raising to the fifth power is
bijective on the first factor. On the second it carries
$1+5\OO_v$ onto $1+25\OO_v$, by the ordinary logarithm, or the
same formal argument for the multiplicative group. Modulo $25$,
$(1+5x)^{5^{f_v}-1}\equiv1-5x$. The quotient of the two
principal unit groups is identified additively with $k_v$ by
$1+5x\mapsto-\bar x$, as multiplication adds the first digits.
This gives the asserted isomorphism. Under an unramified extension
the prime-to-five root of unity remains such a root of unity and
$-\bar x$ maps to its residue field image, proving compatibility.
Finally $31^2\equiv11=1+5\cdot2\pmod{25}$.
\end{proof}

\begin{lemma}[Reduction and the local Kummer map]\label{lem:J5}
The Frobenius endomorphism $\Phi$ of $J_{\F_5}$ satisfies
$\Phi^2-\Phi+[5]=0$ and has characteristic polynomial $(x^2-x+5)^2$.
If $5\nmid f_v$, the group $M_v=J(k_v)[5^\infty]$ is free of
rank one over $\F_5[\lam]/(\lam^2)$, with
\[
 \lam M_v=M_v[\lam]=\red_v(C).
\]
Here $\lam$ in the coefficient ring denotes a formal
variable acting by the indicated endomorphism. For every
$v\mid5$, regardless of $f_v$, the group $J^1(K_v)$ is
torsion free, $J(K_v)[\lam^\infty]:=\bigcup_{m\ge1}J(K_v)[\lam^m]=C$,
and the map induced by evaluation is an isomorphism
\[
 \delta_v\colon J^1(K_v)/\lam J^1(K_v)
       \xrightarrow{\ \sim\ }\OO_v^\times/(\OO_v^\times)^5 .
\]
\end{lemma}
\begin{proof}
As $5\nmid31$, the Eichler--Shimura relation on the reduction
of the prime-level Jacobian \cite[Chapter~II, Section~6]{Maz}
gives $\Phi^2-T_5\Phi+[5]=0$, with trivial diamond operator. By
\namedref{Lemma}{lem:heckebasis}, $T_5=1$. The degree-four characteristic
polynomial has rational coefficients and its only possible roots
are the two conjugates of the irreducible polynomial $x^2-x+5$.
Each occurs twice. The polynomial $x^2-x+5$ reduces to
$x(x-1)$ modulo $5$, so by Hensel's lemma its roots
$\alpha,\beta$ in $\Z_5$ lift $1,0$
respectively, with $\alpha=1-5/\alpha\equiv1-5\bmod25$.
Assume first that $5\nmid f_v$. Then
\[
 \#J(k_v)=\bigl((1-\alpha^{f_v})(1-\beta^{f_v})\bigr)^2,\qquad
 v_5(1-\alpha^{f_v})=1,\qquad v_5(1-\beta^{f_v})=0.
\]
Indeed $1-\Phi^{f_v}$ has identity differential and geometric
kernel $J(k_v)$. It is a separable isogeny, so the point count
equals its degree. This is its determinant on a Tate module of
auxiliary prime different from $5$
\cite[Chapter~I, Proposition~10.20]{MilneAV}. By the binomial theorem
$1-\alpha^{f_v}\equiv1-(1-5)^{f_v}\equiv5f_v\bmod25$ and
$1-\beta^{f_v}\equiv1\bmod5$. Thus $M_v$ has order $25$.
Already $J(\F_5)$ has order $25$ and is killed by $[5]=\Phi-\Phi^2$.
It follows that $M_v=J(\F_5)$ and $\lam^2 M_v=0$.
The special fibre of \eqref{eq:kernel} has exactly five geometric
points, all in $\red_v(C)$. Hence $\ker(\lam|_{M_v})$ has order
five. The image has order $25/5=5$ and lies in the kernel
since $\lam^2M_v=0$, so the two subgroups coincide. If $x$
lies outside the kernel and $ax+b\lam x=0$ with $a,b\in\F_5$,
applying $\lam$ gives $a\lam x=0$, whence $a=0$ and then $b=0$.
Thus $x,\lam x$ are an $\F_5$-basis, proving freeness.

We now drop the condition on $f_v$.
Torsion-freeness of the formal group follows from
\namedref{Lemma}{lem:twologs}. An unramified extension of $\Q_5$ contains
no primitive fifth root of unity, since
$((1+T)^5-1)/T=T^4+5T^3+10T^2+10T+5$ is Eisenstein at $5$.
Consequently $J(K_v)[\lam]=C$ by \eqref{eq:kernel}. The value
$\ell_v\delta_v(t_0)=3$ shows that no nonzero multiple of $t_0$
in $C$ is in $\varphi J'(K_v)$, hence none is divisible by $\lam$.
If a point had exact $\lam$-power order $\lam^r$ with $r\ge2$,
applying $\lam^{r-1}$ would give just such a nonzero multiple.
This proves the torsion assertion. In particular
\begin{equation}\label{eq:pullC}
 x\in J(K_v),\quad \lam x\in C\quad\Longrightarrow\quad x\in C.
\end{equation}

For $y\in J^1(K_v)$ with trivial Kummer class, write
$y=\varphi x'$ using \namedref{Lemma}{lem:eval31}. The special kernel
of $\varphi$ is $\mu_5$, which has only the identity as a
geometric point, so $x'$ reduces to the identity. The isogeny
$\psi$ is \'etale and sends the identity to the identity.
It induces an isomorphism on their completed local rings, since
both identities have the same residue field. Hence $x'=\psi x$ with $x\in J^1(K_v)$, giving $y=\lam x$.
Conversely every such multiple is killed by the Kummer map.
By the formal logarithm the index of $\lam J^1(K_v)$ equals
the index of $(d\lam)5\mathfrak j_v$ in $5\mathfrak j_v$. Since $(d\lam)^2=5I_2$,
we get $2v_5(\det(d\lam))=2$. Thus the two elementary divisors
have valuations $0,1$, and the index is $\#k_v=5^{f_v}$,
which equals the order of the unit quotient by
\namedref{Lemma}{lem:twologs}. This proves surjectivity.
\end{proof}

\begin{definition}[Localization and the cuspidal directions]\label{def:localspaces}
Write all spaces of classes modulo fifth powers as $\F_5$-vector
spaces, using multiplication of representatives for addition.
Define
\[
 V=\bigoplus_{v\mid5} k_v,\qquad
 \loc\colon\U_K\longrightarrow V,\quad a\longmapsto(\ell_v(a))_v,
 \qquad
 \Sigma=\loc(\U_K),\qquad \Theta=\bigoplus_{v\mid5}\F_5\subset V .
\]
Here the copy of $\F_5$ in the $v$-coordinate is the prime subfield.
Each coordinate of $\Theta$ allows an independent multiple of the
local class of $t_0$.
\end{definition}

The next argument isolates the loss from allowing a different
multiple of $t_0$ in each completion. The condition on
$\Sigma\cap\Theta$ makes those multiples agree at each division
step. We will later see why it can be necessary to track the
corrections themselves.

\begin{lemma}[Division up to cuspidal torsion]\label{lem:weakdivision}
Assume $\Cl(\OO_{K,S})[5]=0$, and suppose that $\loc$ is injective
on $\U_K$ and $\Sigma\cap\Theta=\F_5\loc\delta(t_0)$.
Let $m\ge0$ and $R\in J(K)$. If $Y_v\in J(K_v)$ satisfy
$R-\lam^m Y_v\in C$ at all $v\mid5$, then
\[
                  (\ell_v\delta_v(Y_v))_v\in\Sigma+\Theta .
\]
\end{lemma}
\begin{proof}
Suppose
$R_j\in J(K)$ satisfies $R_j-\lam^j Y_v\in C$ at every $v$,
starting with $R_m=R$. If $j>0$, then $\delta_v$ kills $\lam^j Y_v$.
Consequently $\loc\delta(R_j)$ belongs to $\Sigma\cap\Theta$.
There is a single integer $a$ such that
$\loc\delta(R_j-at_0)=0$. Injectivity of $\loc$ followed by
\namedref{Proposition}{prop:kummer} gives
$R_j-at_0=\lam R_{j-1}$ for a global point $R_{j-1}$. At each $v$,
\[
 \lam(R_{j-1}-\lam^{j-1}Y_v)=R_j-at_0-\lam^jY_v\in C.
\]
By \eqref{eq:pullC} the parenthesized difference belongs to $C$.
Descending to $j=0$ gives $R_0-Y_v\in C$ everywhere. The vector
in the assertion differs from $\loc\delta(R_0)$ by an element of
$\Theta$, as claimed.
\end{proof}

\section{Residual logarithm and exact division}\label{sec:reslog}

\namedref{Lemma}{lem:weakdivision} allows unrelated cuspidal corrections
at the different places over $5$. To determine which corrections
come from one global point, we first describe the reduction of
global points using the constant factor of the isogeny kernel.

For the assertions about the cuspidal correction and the
anti-invariant part we impose the following hypotheses.
The field $K$ is a number field unramified at $5$, with $5\nmid f_v$
for every $v\mid5$. Assume that $5\nmid[K:\Q]$, that
$\Cl(\OO_K)[5]=0$, and that $K$ has a unique place $\mathfrak p$
above $31$, of residue field $\F_{31}$. Use $S=\{\mathfrak p\}$.

\subsection{The cuspidal part of a reduction}

The full $5$-primary subgroup of $J(k_v)$ has order $25$.
To get a single cuspidal coordinate we must first exclude one
of its two directions. Put $G_K=\Gal(\overline K/K)$.
The obstruction is a character of $G_K$,
obtained by projecting the connecting cocycle to the constant
factor of $J[\lam]$. Its conductor and its value on Frobenius at
$5$ will determine the reduction of every global point.

\begin{lemma}[The reduction of a global divisor class]\label{lem:cuspidal}
We have $\Cl(\OO_{K,S})[5]=0$, so \namedref{Proposition}{prop:kummer}
applies. For $y\in J(K)$ the $5$-primary part of $\red_v(y)$ lies in
$\red_v(C)$ at every $v\mid5$. More precisely, writing
$J(K_v)_{5'}$ for torsion of order prime to $5$, we have
\[
 J(K)\subset J(K_v)_{\mathrm{cusp}}
 :=J^1(K_v)\oplus C\oplus J(K_v)_{5'}.
\]
There is a unique expression
\begin{equation}\label{eq:decomp31}
 y=y^1_v+n_v(y)t_0+y'_v,\qquad
 y^1_v\in J^1(K_v),\quad n_v(y)\in\F_5,\quad y'_v\in J(K_v)_{5'}.
\end{equation}
\end{lemma}
\begin{proof}
The $S$-class group is a quotient of $\Cl(\OO_K)$, of order prime
to five. For the assertion about reduction, choose $W\in J(\overline K)$ with $\lam W=y$.
Project the cocycle $\sigma W-W$ onto $C$ using \eqref{eq:kernel},
identifying $t_0$ with $1\in\F_5$. Since $C$ is constant the result
is a homomorphism $\kappa_y\colon G_K\to\F_5$. Replacing $W$ by another preimage adds
a coboundary whose projection to $C$ is zero. Thus $\kappa_y$ is
independent of this choice.

Away from $5$ and $\mathfrak p$ the preimage is an \'etale torsor
over the local ring, so $\kappa_y$ is unramified. At $v\mid5$,
properness gives a reduction of $W$ over the algebraic closure
of $k_v$. For inertia elements $\sigma$ this reduction is unchanged.
The kernel of specialization on $J[\lam](\overline K_v)$ is $\Sh$,
by the two factors in \namedref{Lemma}{lem:kernelfactors}. Therefore
$\kappa_y$ vanishes on inertia here as well. At $\mathfrak p$ wild
inertia is pro-$31$ and maps trivially to $\F_5$. The conductor
exponent is at most one. There is no contribution at real places.

By global reciprocity and the conductor criterion
\cite[Chapter~VI, Sections~1 and 6]{Neukirch}, $\kappa_y$ factors
through the ray class group $\Cl_{\mathfrak p}(K)$. Here the
modulus has finite part $\mathfrak p$ and no real places. Indeed
the local reciprocity image of $1+\mathfrak p\OO_{K_{\mathfrak p}}$
is killed by the character, since this unit group is pro-$31$.
The exact sequence
\[
 \OO_K^\times\longrightarrow \F_{31}^\times
 \longrightarrow \Cl_{\mathfrak p}(K)
 \longrightarrow \Cl(\OO_K)\longrightarrow 1
\]
gives an injection
\[
 \operatorname{Hom}(\Cl_{\mathfrak p}(K),\F_5)
 \hookrightarrow
 \operatorname{Hom}(\F_{31}^\times,\F_5).
\]
Indeed a character trivial on the image of $\F_{31}^\times$
factors through $\Cl(\OO_K)$, of order prime to $5$.
The target has dimension one because $\F_{31}^\times$ is cyclic
of order $30$. Take a nonzero
additive character $\omega_5\colon\GQ\to\F_5$ through
$\Gal(\Q(\zeta_{31})/\Q)=(\Z/31\Z)^\times$, with $\zeta_{31}$
a primitive $31$st root of unity. Its restriction to $G_K$ is
nonzero, for otherwise $K$ would contain the corresponding quintic
field, contrary to $5\nmid[K:\Q]$. This restriction is unramified
away from $\mathfrak p$ and at most tamely ramified there, so it
spans the character space. To compute the value of this generator
observe that $7^5=16807=31\cdot542+5$. Thus $\omega_5(5)=5\omega_5(7)=0$
in the additive group $\F_5$. The arithmetic
Frobenius at $v\mid5$ thus has image
$f_v\,\omega_5(5)=0$, writing $\omega_5$ also for the character
on the residue classes modulo $31$. Since Frobenius generates the
unramified quotient topologically, $\kappa_y$ vanishes on each full
decomposition group at $5$.

It follows that $\sigma W-W\in\Sh$ on that decomposition group.
Its reduction is zero, so $\red_v(W)$ is fixed by the residue
Galois group and belongs to $J(k_v)$. Consequently
$\red_v(y)=\lam\red_v(W)$ has $5$-primary component in
$\lam M_v=\red_v(C)$ by \namedref{Lemma}{lem:J5}. This determines
$n_v(y)$ uniquely since specialization is injective on $C$.
The prime-to-five component has a unique lift of the same order
by Hensel's lemma on the finite \'etale torsion group of that order.
After subtracting the two lifts, the remaining point reduces to
zero. This proves existence and uniqueness in \eqref{eq:decomp31}.
\end{proof}

\begin{definition}[The residual logarithm]\label{def:reslog}
The \emph{residual logarithm} and its image are
\[
 \Lam\colon J(K)\longrightarrow V,\qquad
 \Lam_v(y)=\ell_v\delta_v(y_v^1),\qquad
 \Lam(y)=(\Lam_v(y))_v,\qquad \Xi=\Lam(J(K)).
\]
Put $n(y)=(n_v(y))_v\in\Theta$.
For $\gamma\in\operatorname{Aut}(K)$ we act on $V$ by
$(\gamma b)_v=\gamma(b_{\gamma^{-1}v})$, using the induced maps
of residue fields.
\end{definition}

\begin{lemma}[The correction term and equivariance]\label{lem:reslog}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Lam=\loc\circ\delta-3n$, and $\Xi\subset\Sigma+\Theta$.
\item Both $\Lam$ and $n$ are homomorphisms killing $\lam J(K)$.
One has $\Lam(t_0)=0$ and $n(t_0)=(1,\ldots,1)$.
\item For every $y\in J(K)$ one has $(\lam y)^1_v=\lam y^1_v$.
\item Both maps commute with all automorphisms of $K$.
\end{enumerate}
\end{lemma}
\begin{proof}
The components in \eqref{eq:decomp31} add separately by uniqueness.
The Kummer map to a group of exponent five kills the prime-to-five
component, and the cuspidal generator has local value $3$ under
$\ell_v\delta_v$. Subtracting its contribution gives (a). For
$\lam y$ the cuspidal summand disappears because $\lam t_0=0$.
The formal summand stays formal and $\lam y'_v$ has order prime
to five. This proves (c), gives $n(\lam y)=0$, and yields
$\Lam_v(\lam y)=\ell_v\delta_v(\lam y^1_v)=0$. Taking $y=t_0$
in the decomposition gives the remaining values in (b).
Transport of fields respects reduction, $t_0$ is rational, and
the unit logarithm uses only the residue field order. These facts
and uniqueness give (d).
\end{proof}

\subsection{Removing the cuspidal ambiguity}

We next pass from local formal points to a global division.
There are two different issues. First, a class on which an
involution acts by $-1$ must have a representative with that
property in $J(K)$ itself. Second, division of such a representative
must recover the prescribed formal points at \emph{all} places.
The identity $\lam^2=[5]$ gives an integral lift. For the
second step we also need injectivity of the residual logarithm
on the anti-invariant quotient.

Let $\tau$ be an automorphism of $K$ of order two. For an additive
group $N$ with this involution write $N^-=\{a\in N:\tau a=-a\}$,
and $N^+=\{a\in N:\tau a=a\}$,
using the vector space convention of \namedref{Definition}{def:localspaces}
for units. We use $J(K)/\lam$ as shorthand for $J(K)/\lam J(K)$.

\begin{lemma}[Lifting an anti-invariant class]\label{lem:minuslift}
The natural map and the residual logarithm satisfy
\[
 J(K)^-/\lam J(K)^-\ \xrightarrow{\ \sim\ }\ (J(K)/\lam)^-,
 \qquad \Lam(J(K)^-)=\Xi^-.
\]
The map $\lam$ is injective on $J(K)^-$.
\end{lemma}
\begin{proof}
The displayed map is induced by the inclusion $J(K)^-\subset J(K)$,
since $\lam$ is rational over $\Q$ and commutes with $\tau$.
The quotient is killed by $[5]=\lam^2$. If the class of $y$ is
anti-invariant, then $3(y-\tau y)$ belongs to $J(K)^-$ and represents
the same class because $3(y-\tau y)\equiv6y\equiv y$
modulo $\lam J(K)$. The same operation on a preimage of any element of $\Xi^-$ proves the second assertion
using equivariance. For injectivity of the displayed map,
suppose $R\in J(K)^-$ is $\lam Q$ in $J(K)$. Set
\[
 Q^*=3(Q-\tau Q)-\lam R.
\]
Then $\tau Q^*=-Q^*$ and $\lam Q^*=3(R-\tau R)-5R=R$.
Thus $J(K)^-\cap\lam J(K)=\lam J(K)^-$. The correction
$-\lam R$ replaces $6R$ by $R$ in the group
before passing to the quotient. Finally $J(K)[\lam]=C$ by localization at
one place over $5$ and \namedref{Lemma}{lem:J5}. Since $\tau$ acts
trivially on $C$ and $C$ has odd order, its intersection with
$J(K)^-$ is zero.
\end{proof}

\begin{cor}[The residual image as a graph and the rank]\label{cor:graph}
Suppose that $\loc$ is injective on $\U_K^-$ and
$\Sigma^-\cap\Theta^-=0$. Set
\[
 W=\loc\delta\bigl((J(K)/\lam)^-\bigr)\subset\Sigma^-,
 \qquad K^+=K^{\langle\tau\rangle}.
\]
There is a unique linear map $\nu\colon W\to\Theta^-$ with
$\nu(\loc\delta(y))=n(y)$ for $y\in J(K)^-$. Then
\[
 \Xi^-=\{s-3\nu(s):s\in W\},\qquad
 \Lam\colon(J(K)/\lam)^-\longrightarrow\Xi^-
 \text{ is an isomorphism}.
\]
In particular
\begin{equation}\label{eq:minus-rank}
 \operatorname{rank}_{\Z}J(K)-\operatorname{rank}_{\Z}J(K^+)
 =\operatorname{rank}_{\Z}J(K)^-=2\dim_{\F_5}\Xi^- .
\end{equation}
\end{cor}
\begin{proof}
The map $\delta$ is equivariant because the function $f$ is
rational over $\Q$. By \namedref{Proposition}{prop:kummer} and
injectivity of localization on the negative part, $\loc\delta$
identifies $(J(K)/\lam)^-$ with $W$. By \namedref{Lemma}{lem:reslog},
$n$ factors through this quotient on the negative part. Transport
along the identification defines $\nu$. The formula for $\Lam$
in the same lemma gives the graph assertion, using
\namedref{Lemma}{lem:minuslift} to choose negative representatives.
The projection of $\Sigma^-\oplus\Theta^-$ onto $\Sigma^-$ sends
$s-3\nu(s)$ to $s$. This proves injectivity independently of the
choice of generators used to evaluate the graph.

The Mordell--Weil theorem \cite[Chapter~I, Theorem~16.7]{MilneAV} applies
to the abelian surface $J$ over the number field $K$. Hence
$N=J(K)^-$ is finitely generated. Its torsion subgroup $H$ has
order prime to five. Indeed, by \namedref{Lemma}{lem:J5} any point
of $5$-power order belongs to $C$ after localization at one
place above five, hence already belongs to $C$ over $K$.
The intersection $N\cap C$ is zero. Thus $\lam^2=[5]$ acts
invertibly on $H$ and so does $\lam$. Passing to the free lattice
$N/H$ preserves the quotient by $\lam$. If $r$ is its rank
and $A$ represents $\lam$ on this lattice, then
\[
 A^2=5I_r,\qquad
 (\det A)^2=5^r,\qquad
 \#(N/\lam N)=|\det A|=5^{r/2}.
\]
By \namedref{Lemma}{lem:minuslift} and the first assertion this
order is $5^{\dim_{\F_5}\Xi^-}$. Finally $J(K)^+=J(K^+)$.
The sum of the two eigensubgroups contains $2J(K)$, since
$2y=(y+\tau y)+(y-\tau y)$, and their intersection is killed
by two. Taking ranks gives \eqref{eq:minus-rank}.
\end{proof}

The following division statement uses only injectivity of the
residual logarithm on the negative quotient. The graph criterion
is one way of proving that hypothesis.

\begin{prop}[Exact division]\label{prop:division}
Suppose that $\Lam$ is injective on $(J(K)/\lam)^-$. Let
$R\in J(K)^-$ and suppose that $m\ge0$ and $Y_v\in J^1(K_v)$
satisfy $R^1_v=\lam^m Y_v$ at all $v\mid5$. There is a unique
$Z\in J(K)^-$ with $\lam^m Z=R$. Its formal components are
$Z^1_v=Y_v$. In particular
\[
                  (\ell_v\delta_v(Y_v))_{v\mid5}\in\Xi^- .
\]
\end{prop}
\begin{proof}
Uniqueness follows by repeated use of \namedref{Lemma}{lem:minuslift}.
For existence we induct on $m$. If $m=0$, take $Z=R$.
For $m>0$ the assumed divisibility of $R^1_v$ gives
$\Lam_v(R)=0$ at every $v$. The class of $R$ modulo $\lam$ is
anti-invariant, so injectivity makes this class zero. The
isomorphism of \namedref{Lemma}{lem:minuslift} gives
$R_1\in J(K)^-$ with $\lam R_1=R$. By
\namedref{Lemma}{lem:reslog}(c) we have
$\lam\bigl((R_1)^1_v\bigr)=R^1_v=\lam^m Y_v$. To justify cancellation, the difference
$(R_1)^1_v-\lam^{m-1}Y_v$ lies in $J^1(K_v)$ and is killed
by $\lam$, hence by $[5]$. It vanishes by torsion-freeness
in \namedref{Lemma}{lem:J5}. Thus $(R_1)^1_v=\lam^{m-1}Y_v$ at every
place. The induction hypothesis applied to $R_1$ gives the
required $Z$. In particular no local preimage has been chosen
up to a separate element of $C$ at this stage. The displayed
vector equals $\Lam(Z)$, proving the last assertion.
\end{proof}

\subsection{From a first derivative to uniqueness on a disc}

Two points in one residue disc can agree to arbitrarily high
precision. Their difference then has trivial first Kummer class.
To detect the first possible nonzero digit, we divide a difference with
parameter valuation $s$ by $5^{s-1}$ in the formal group.
The tangent test will decide whether the digit survives. Exact division ensures that
the result still comes from one global point after projection
to the negative part.

For \namedref{Definition}{def:disc},
Lemmas~\ref{lem:discscale}--\ref{lem:evenprecision} and
\namedref{Corollary}{cor:weaktangent} we allow any number field
$K$ unramified at $5$, with $S$ the set of places above $31$.
The additional hypotheses at the start of this section resume
in \namedref{Theorem}{th:tangent}.

\begin{definition}[A simultaneous family of divisors]\label{def:disc}
For an integer $d\ge1$, let $\mathcal D$ be an effective divisor
of degree $d$ on $X$ over $K$. At each $v\mid5$ let
$\mathcal X_v$ denote the smooth proper model over $\OO_v$.
Choose an $\OO_v[[t]]$-valued point $\mathcal D_v(t)$
of $\operatorname{Sym}^d_{\OO_v}\mathcal X_v$ such that
$\mathcal D_v(0)$ has generic fibre the base change of $\mathcal D$. This formulation
allows conjugate points of the divisor to meet in the special
fibre. Define the degree-zero class and its first-order vector by
\[
 B_v(t)=[\mathcal D_v(t)-\mathcal D_v(0)],\qquad
 b_v=\ell_v\delta_v(B_v(5)),\qquad b=(b_v)_{v\mid5}\in V .
\]
In a specialization $t\in5\Z_5$ the same scalar in $\Q_5$
is used in every completion $K_v$.
\end{definition}

\begin{lemma}[Scaling in a residue disc]\label{lem:discscale}
In \namedref{Definition}{def:disc} let $t=5^s u$ with $s\ge1$ and $u\in\Z_5^\times$. For every
$v\mid5$ there is a unique $Y_v\in J^1(K_v)$ satisfying
\[
 \lam^{2(s-1)}Y_v=B_v(t),\qquad
 \ell_v\delta_v(Y_v)=\bar u\,b_v .
\]
The vector $b$ depends only on the derivative at zero of the
class maps $B_v$ modulo $5$. It is unchanged if one replaces
$B_v(t)$ by $B_v(a+t)-B_v(a)$ for $a\in5\Z_5$.
\end{lemma}
\begin{proof}
We first explain integrality, including at a multiple point.
The Abel map sends an effective divisor $\mathcal E$ to its
line bundle $\OO(\mathcal E)$
\cite[Chapter~III, Sections~3 and 5]{MilneAV}.
On the smooth model the divisor construction works over the base.
Locally at a cluster of $r$ coinciding geometric points, take a
smooth coordinate $x$ after an unramified extension. In the
completed neighbourhood the equation of the universal divisor is
\[
 \prod_{i=1}^r(x-x_i)
   =x^r-e_1x^{r-1}+\cdots+(-1)^r e_r,
\]
where $e_i$ are the elementary symmetric functions in the
coordinates $x_i$. These are integral coordinates on the
symmetric power, by the symmetric polynomial theorem applied
degree by degree. The monic equation gives a relative effective
Cartier divisor, including on the diagonal. These local divisors
agree under changes of coordinate, since the equation changes by
a unit. Thus the difference line bundle
$\OO(\mathcal D_v(t)-\mathcal D_v(0))$ has relative degree zero
and specializes at $t=0$ to the trivial line bundle. The relative
degree-zero Picard scheme is the good model of $J$
\cite[Sections~9.4--9.5]{BLR}. This gives an integral formal
arc at the identity. For $t\in5\Z_5$ its value is in $J^1(K_v)$.
Pulling back integral invariant differentials and integrating with
zero constant term gives
\[
 \log B_v(t)=\sum_{j\ge1} c_{v,j}\frac{t^j}{j},\qquad c_{v,j}\in \mathfrak j_v.
\]
Here $c_{v,1}$ is the derivative at zero. For $j\ge2$,
$v_5(j)\le j-2$ and therefore
$js-v_5(j)\ge s+1$. The valuations also tend to infinity since
$v_5(j)\le\log_5 j$. Thus the logarithm belongs to $5^s\mathfrak j_v$ and
\[
 \log B_v(t)\equiv5^su\,c_{v,1}\pmod{5^{s+1}\mathfrak j_v},\qquad
 \log B_v(5)\equiv5c_{v,1}\pmod{25\mathfrak j_v}.
\]
By \namedref{Lemma}{lem:twologs} the vector
$5^{1-s}\log B_v(t)$ determines a unique formal point $Y_v$.
Multiplication by $5^{s-1}=\lam^{2(s-1)}$ carries it to $B_v(t)$.
Choose an integer $a_u\equiv u\bmod5$. The logarithm of
$Y_v-a_u B_v(5)$ lies in $25\mathfrak j_v$, so this difference is in
$5J^1(K_v)\subset\lam J^1(K_v)$. This proves the Kummer identity.
The same congruence at $t=5$ shows that $c_{v,1}\bmod5\mathfrak j_v$
determines $b_v$. After translation by $a$ the new coefficient
is $\sum_{j\ge1}c_{v,j}a^{j-1}$, congruent to $c_{v,1}$ modulo
$5\mathfrak j_v$, as asserted.
\end{proof}

\begin{lemma}[Precision for an even parameter]\label{lem:evenprecision}
Let $B$ be a scalar variable, distinct from the class
map $B_v$. Suppose that one local family is expressed in
the parameter $z=B^2$ and that its multiplicative evaluation divided by the
evaluation at $z=0$ is represented by
$F(z)\in1+z\OO_v[[z]]$. Here $F(z)$ denotes the actual
normalized unit series and the class of $F(z)$ equals
$\delta_v(B_v(z))$ for $z\in5\Z_5$, with $B_v$ the class map
of \namedref{Definition}{def:disc}. Put
\[
 \kappa=\frac{F(25)-1}{25}\bmod5.
\]
Then for every $a\in5\Z_5$ and $u\in\Z_5$ one has
\[
 \ell_v\delta_v\bigl(B_v(a+5u)-B_v(a)\bigr)=-\bar u\,\kappa .
\]
Thus evaluation at $B=5$ modulo $125$ determines the first
variation in $z$, including on discs where $B$ is ramified.
\end{lemma}
\begin{proof}
Write $F(z)=1+cz+z^2G(z)$ with $G\in\OO_v[[z]]$.
Then $F(25)\equiv1+25c\bmod125$, so $\kappa=\bar c$.
For $a\in5\Z_5$ both $a^2$ and $(a+5u)^2$ lie in $25\Z_5$.
Consequently
\[
 \frac{F(a+5u)}{F(a)}
 \equiv (1+ca+5cu)(1-ca)
 \equiv 1+5cu\pmod{25}.
\]
Apply \namedref{Lemma}{lem:twologs}. This calculation takes place
entirely in the ring of the $z$-family. In particular $F(5)$
makes sense even when $\sqrt5\notin K_v$. The input at $25$
must be the series value modulo $125$. Its class modulo fifth
powers alone is trivial because $F(25)\in1+25\OO_v$.
\end{proof}

For a step of valuation $s>1$ the preceding precision calculation
by itself would give zero in the unit quotient. Applied to the
$z$-family, \namedref{Lemma}{lem:discscale} recovers the same
nonzero scalar multiple of the tangent vector after division by
$\lam^{2(s-1)}$. The next two tests distinguish the information
available about that divided point.

\begin{cor}[A criterion using localized units]\label{cor:weaktangent}
Suppose the hypotheses of \namedref{Lemma}{lem:weakdivision} hold.
If $b\notin\Sigma+\Theta$, no single divisor $\mathcal P$ over
$K$ equals $\mathcal D_v(t)$ at every $v\mid5$ for a common
$t\in5\Z_5\setminus\{0\}$.
\end{cor}
\begin{proof}
Such a divisor would give a global class $R=[\mathcal P-\mathcal D]$
whose localizations are $B_v(t)$. With the notation of
\namedref{Lemma}{lem:discscale}, apply \namedref{Lemma}{lem:weakdivision}
with $m=2(s-1)$. It yields $\bar u\,b\in\Sigma+\Theta$.
Since $\bar u\in\F_5^\times$, this contradicts the hypothesis.
\end{proof}

\begin{theorem}[Tangent criterion]\label{th:tangent}
For the family of \namedref{Definition}{def:disc}, suppose $\Lam$
is injective on $(J(K)/\lam)^-$. If
$(1-\tau)b\notin\Xi^-$, then no divisor $\mathcal P$ of degree
$d$ over $K$ satisfies $\mathcal P=\mathcal D_v(t)$ at all
$v\mid5$ for a common nonzero $t\in5\Z_5$.
\end{theorem}
\begin{proof}
Suppose such a divisor exists. Write $t=5^su$ with $u$ a unit
and use the formal points $Y_v$ of \namedref{Lemma}{lem:discscale}.
Put $R=(1-\tau)[\mathcal P-\mathcal D]\in J(K)^-$.
For any $x\in J(K)$ the formula
$(\tau x)_v=\tau(x_{\tau^{-1}v})$ uses the induced isomorphism
$K_{\tau^{-1}v}\to K_v$. This isomorphism fixes $t$ since it
fixes $\Q_5$. Thus both localizations in the difference defining
$R$ are formal, and rationality of $\lam$ gives
\[
 R^1_v=R_v=\lam^{2(s-1)}\bigl(Y_v-\tau Y_{\tau^{-1}v}\bigr).
\]
\namedref{Proposition}{prop:division} places the vector of local
Kummer values of the parenthesized points in $\Xi^-$. The
unit logarithm and evaluation commute with transport between
completions, and the scalar $\bar u$ belongs to the prime field
at every place. This vector is therefore $\bar u(1-\tau)b$.
Dividing by $\bar u$ contradicts the exclusion in the hypothesis.
\end{proof}

What remains in each application is to bound or compute $\Xi^-$.
The distinction between a fixed place and a pair of conjugate
places is decisive because the cuspidal coordinate belongs to the
prime field at every place.

\begin{cor}[Fixed and exchanged places]\label{cor:regimes}
Suppose that $\loc$ is injective on $\U_K^-$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\tau$ fixes every place over $5$, then $n$ vanishes
on $J(K)^-$, $\Lam=\loc\circ\delta$ there, $\Lam$ is injective
on $(J(K)/\lam)^-$ and $\Xi^-\subset\Sigma^-$. In particular
$(1-\tau)b\notin\Sigma^-$ suffices in \namedref{Theorem}{th:tangent}.
\item If $\tau$ acts freely on the places over $5$ and all
$f_v=2$, then $\dim V^-=\frac12\dim V$ and
$\dim\Theta^-=\frac12\#\{v\mid5\}$. The bound from localization
and cuspidal corrections is $\Xi^-\subset\Sigma^-+\Theta^-$.
\end{enumerate}
\end{cor}
\begin{proof}
In (a), the action of $\tau$ on each prime subfield is trivial.
For $y\in J(K)^-$, equivariance forces $n_v(y)=-n_v(y)$, hence
$n_v(y)=0$. By \namedref{Lemma}{lem:reslog}, $\Lam(y)=\loc\delta(y)$.
Every negative class has a negative representative by
\namedref{Lemma}{lem:minuslift}. Its Kummer value belongs to $\U_K^-$
by rationality of $f$. The asserted injectivity follows from
that of $\loc$ on this space and \namedref{Proposition}{prop:kummer}.
In (b), each pair of exchanged places contributes four dimensions
to $V$. Its negative vectors are determined by an arbitrary element
of the first residue field and the negative of its transport in
the second, hence give two dimensions. For $\Theta$ the corresponding
dimensions are two and one. Applying the projector $(1-\tau)/2$
to the inclusion in \namedref{Lemma}{lem:reslog}(a) gives the stated bound,
since both summands are stable under $\tau$.
\end{proof}

\section{Elliptic units and the class number}\label{sec:units}

Two different questions about $K$ enter the descent.
\namedref{Lemma}{lem:cuspidal} requires the vanishing of the ordinary
$5$-class group. To apply the tangent test we also need to know which
$S$-unit classes disappear in all the completions above $5$. We answer
both questions by constructing $31$ ordinary units in the larger field
$L$. There the cyclic action on the lines permits a character-by-character
calculation of their regulator. Their norms then give explicit generators
over $K$ modulo fifth powers.

The analytic method goes back to the Kronecker limit formulas
\cite[Chs.~1--2]{SiegelUnits}. For the construction of elliptic units
see Ramachandra \cite{Ramachandra} and Robert \cite[\S\S4--6]{Robert}.
For general abelian extensions of imaginary quadratic fields,
Gillard and Robert \cite{GillardRobert} relate the indices of two
groups of elliptic units to the class number. See also Kubert and
Lang \cite{KubertLang} for modular units. Robert's Theorem~16 in
\S6.5 concerns extensions of prime-power conductor. In our Gaussian
case some characters ramify at $2$ and $31$, and in two rows also
at $3$ (\namedref{Lemma}{lem:cmhecke}). We compute the index of the
specific products used for localization in \namedref{Proposition}{prop:reg},
without identifying their group with a larger group of elliptic units.
This matters when the rank of the
localized units is only $30$. A local relation could mean that the
global index is divisible by $5$, or that a nonzero global class has
become a fifth power everywhere above $5$. We distinguish these
possibilities by identifying the unit in the quadratic subfield.
\namedref{Proposition}{prop:classno} gives the resulting rank test.

\subsection{The base curves and the auxiliary torsion}\label{units:aux}

The construction uses points of order prime to $31$ to evaluate
functions on the $31$-torsion. The Gaussian case requires a choice of
two sets of such points. Indeed, replacing a line by its image under
$i$ preserves the absolute values of its abscissas. A product using
these absolute values alone would lose every character on which $i$
acts by $-1$. The two sets below are exchanged by $i$.

\begin{definition}[Base curves and primitive points]\label{def:baseunits}
Throughout this section $E$ is a maximal-order base curve of discriminant
$D\in\{-4,-7,-8,-19,-67,-163\}$, with good reduction at $5$ and $31$.
Write $\OO=\OO_F$ for its CM order. We use a short equation over $\Q$.
When $D=-4$ we take
\[
 E_c\colon y^2=x^3+cx,\qquad c\in\{1,2,3,6\}.
\]
Only these base curves enter the unit calculation. We keep the line
$C_0$, the fields $K=\Q(C_0)$ and $L=KF$, and the group
$G=\Gal(L/F)=(\OO/31\OO)^\times/\F_{31}^\times$ of
\namedref{Lemma}{lem:lines}. For $a\in G$ the line $aC_0$ is obtained by
multiplication by any lift of $a$ to $(\OO/31\OO)^\times$.
We write $\sigma_0$ for the reflection fixing $C_0$ and $\tau$ for
the involution of $G$. For $n\in\OO$ nonzero, $E[n]$ denotes the kernel
of $[n]$ and a primitive point of $E[n]$ is a point with annihilator
$n\OO$. We abbreviate $\OO/n\OO$ to $\OO/n$.
\end{definition}

\begin{lemma}[The auxiliary module]\label{lem:auxiliarymodule}
The $\OO/n$-module $E[n]$ is free of rank one, and a primitive
point corresponds to a unit of $\OO/n$ in any basis.
\end{lemma}
\begin{proof}
Under complex uniformization \cite[Corollary~VI.5.1.1]{SilvermanAEC},
the lattice is stable under $\OO$ acting via the chosen embedding of
$F$ on the tangent space. After division by a nonzero period the
rational span of the lattice contains $F$ and has dimension two over
$\Q$, hence equals $F$. The scaled lattice is therefore a fractional
$\OO$-ideal, principal since $F$ has class number one. This identifies
$E(\mathbb C)$ with $\mathbb C/\OO$ as an $\OO$-module. The map
$\alpha\mapsto\alpha/n\bmod\OO$ has kernel $n\OO$ and image $E[n]$.
The annihilator of this point is
$n\OO\,(n\OO+\alpha\OO)^{-1}$ by taking valuations at each prime.
It equals $n\OO$ precisely when $\alpha$ is a unit modulo $n$.
\end{proof}

\begin{definition}[Auxiliary polynomials]\label{def:auxpoly}
For the Gaussian curves fix $i$ by $[i](x,y)=(-x,iy)$ and put $d=1+i$.
The prime $(d)$ has norm two, with $d^2=2i$, and $(3)$ is prime
since $X^2+1$ has no root modulo $3$.
Use the moduli $m_c$ and monic polynomials $H_c$ in \namedref{Table}{tab:H}.
In that table the last two polynomials are defined by
\begin{align*}
 H_3(X)&=X^8-24X^7+132X^6-504X^5+918X^4\\
       &\hspace{12mm}{}-1512X^3+1188X^2-648X+81,\\
 R_c(X,b,t)&=(t-b)^2X^2-2(t+b)(tb+c)X+(tb-c)^2,\\
 H_6(X)&=\operatorname{monic}\!\left(
 \operatorname{Res}_{w}\!\left(
 \operatorname{Res}_{b}\!\left(
 \operatorname{Res}_{t}(R_6,t^2+6-4w),b^2-4iwb-6\right),w^2-3\right)\right).
\end{align*}
Here $\operatorname{monic}$ divides a polynomial by its leading coefficient
in $X$. We write $\eta_c=1$ for $c=1,3$ and $\eta_c=-1$ for $c=2,6$.
\end{definition}

\begin{table}[htbp]\centering\small
\begin{tabular}{@{}ccccc@{}}
\toprule
$c$ & $m_c$ & $H_c(X)$ & $\deg H_c$ & $\eta_c$\\
\midrule
$1$ & $d^3$ & $X-1$ & $1$ & $1$\\
$2$ & $d^4$ & $X^2-4iX-2$ & $2$ & $-1$\\
$3$ & $3d^3$ & $H_3(X)$ of \namedref{Definition}{def:auxpoly} & $8$ & $1$\\
$6$ & $3d^4$ & $H_6(X)$ of \namedref{Definition}{def:auxpoly} & $16$ & $-1$\\
\bottomrule
\end{tabular}
\caption{Auxiliary torsion for the Gaussian curves. The last column
records the action of coefficient conjugation on the two sets of roots.}
\label{tab:H}
\end{table}

\begin{lemma}[The two sets of primitive abscissas]\label{lem:auxroots}
The roots of $H_c(X)$ and $H_c(-X)$ partition the abscissas of the
primitive points of $E_c[m_c]$ into two sets of equal size, each without
repetitions. There is a quadratic character
$\xi_c\colon(\OO/m_c)^\times\to\{\pm1\}$ such that a multiplier preserves
both sets precisely when its character is $1$. It satisfies
$\xi_c(-1)=1$ and $\xi_c(i)=-1$, and is nontrivial on the local factor
at each prime dividing $m_c$. Conjugating coefficients preserves the
two sets if $\eta_c=1$ and exchanges them if $\eta_c=-1$.
\end{lemma}
\begin{proof}
First consider a point $Q_d$ of exact annihilator $d^k$, where $k=3$
or $4$, and set $b=x(Q_d)$. The unique nonzero point of $E_c[d]$ is
$(0,0)$. As $d^2=2i$, the point $2Q_d$ has exact annihilator $d^{k-2}$.
As $2Q_d\ne0$, the tangent formula
\cite[\S III.2]{SilvermanAEC} gives
\[
 x(2Q_d)=\frac{(3b^2+c)^2}{4b(b^2+c)}-2b
        =\frac{(b^2-c)^2}{4b(b^2+c)}.
\]
The number of generators of $E_c[d^k]$ is
$|\OO/d^k|-|d\OO/d^k\OO|=2^k-2^{k-1}$ by
\namedref{Lemma}{lem:auxiliarymodule}.
If $k=3$ we obtain $b^2=c$. There are four generators, and their two
abscissas are exchanged by $i$. The four residues $\pm1,\pm i$ exhaust
$(\OO/d^3)^\times$ and the stabilizer of either abscissa is $\{\pm1\}$.

If $k=4$ the double is a point of order two distinct from $(0,0)$,
so its abscissa is $a=\pm i\sqrt c$. Substituting $c=-a^2$ gives
\[
 (b^2-c)^2-4ab(b^2+c)=(b^2-2ab+c)^2=0.
\]
This gives the four values $\pm i\sqrt c(1\pm\sqrt2)$, grouped
into the two pairs
\[
 b^2-4i\sqrt{c/2}\,b-c=0,\qquad
 b^2+4i\sqrt{c/2}\,b-c=0.
\]
These account for the eight generators in four pairs modulo sign. Since
$[d^3]Q_d=(0,0)$, translation by this point replaces $b$ by $c/b$.
Indeed the secant through $(0,0)$ has squared slope $b+c/b$.
The multiplier $i(1+d^3)$ thus gives $-c/b$, the other root in the
same pair. The four distinct residues $\pm1,\pm i(1+d^3)$ preserve the
pairs, whereas $i$ exchanges them. Their subgroup has index two in
$(\OO/d^4)^\times$. For either $k$ denote the character of the action
on the two sets by $\kappa_{d,k}$. This proves the assertion for $c=1,2$.

If $3\mid c$, the other component $Q_3$ of a primitive point is a
nonzero point of $E_c[3]$. Its abscissa $t$ satisfies
$3t^4+6ct^2-c^2=0$, obtained by setting $x(2Q_3)=x(Q_3)$.
Thus $t^2=-c\pm2c/\sqrt3$. As $3$ is inert, $(\OO/3)^\times$ has
order eight. The stabilizer of $t^2$ consists of $\pm1,\pm i$,
because equal abscissas identify points up to sign and $i$ negates
the abscissa. Let $\kappa_{(3)}$ be the quadratic character with this
kernel. Its action records whether the two possible values of $t^2$
are interchanged.

The direct sum decomposition into the two primary groups permits us
to match a choice at $d$ with one at $3$. For $c=3$ take
$b^2=3,\ t^2=-3+2b$. For $c=6$ take
\[
 w^2=3,\qquad b^2-4iwb-6=0,\qquad t^2=-6+4w.
\]
In the first case the local sign at $d$ records the change
$b\mapsto-b$. In the second it records the change $w\mapsto-w$
in the equation for $b$ (the two equations cannot share a root,
since $b\ne0$). The sign at $(3)$ records the change of the same
parameter in the equation for $t^2$. Thus the matching is preserved
exactly when the two local characters agree. For fixed $b,t$ the two abscissas of $Q_d\pm Q_3$
are the roots of $R_c(X,b,t)$. Indeed the secant formula gives
\[
 X=\frac{(y(Q_3)\mp y(Q_d))^2}{(t-b)^2}-t-b.
\]
The two numerators after collecting terms over $(t-b)^2$ are
$(t+b)(tb+c)\mp2y(Q_3)y(Q_d)$. The identity
\[
 (t+b)^2(tb+c)^2-4tb(t^2+c)(b^2+c)=(t-b)^2(tb-c)^2
\]
gives the constant coefficient of the quadratic. The sum gives
its linear coefficient.
Here $t\ne b$ by the coprimality of the two orders. The primary
decomposition is unique, so two sums have the same abscissa only if
their two components agree up to simultaneous sign. For $c=3$ the
monic normalization of
\[
 \operatorname{Res}_b\!\left(
   \operatorname{Res}_t(R_3,t^2+3-2b),b^2-3\right)
\]
expands to the displayed $H_3$. The same elimination for $c=6$ gives
$H_6$. For example, each step eliminating a root of $Y^2-uY+v$
can be performed by reducing the previous polynomial to $A+BY$
and taking $A^2+uAB+vB^2$. The leading coefficients before monic
normalization are $576$ and $339738624$, respectively. For a check on
the signs, the coefficient vector of the monic $H_6$ in descending
powers of $X$ is
\[
\begin{aligned}
 (&1,48i,144,-2016i,35568,146880i,-461376,-2353536i,\\
  &8219232,14121216i,-16609536,-31726080i,46096128,\\
  &15676416i,6718464,-13436928i,1679616).
\end{aligned}
\]
These choices give respectively $2\cdot2\cdot2=8$ and
$2\cdot2\cdot2\cdot2=16$ abscissas. The other matching is obtained
by applying $i$.

It follows that $\xi_c=\kappa_{d,k}$ if $3\nmid c$, and
$\xi_c=\kappa_{d,k}\kappa_{(3)}$ on the two factors otherwise,
where $k=v_{(d)}(m_c)$. The kernels just
computed give the assertions on $-1$, $i$ and the local factors.
Finally the conditions for $c=1,3$ have rational coefficients. In the
other two cases conjugating $i$ exchanges the two $b$-equations without
changing the condition on $t$ when it is present.
\end{proof}

\subsection{Products on a line and their norms}\label{units:action}

We now form a product for each line. Ratios cancel the common
valuations of these products. The action of the reflection fixing
$C_0$ determines which ratios must be multiplied together to obtain
a unit of $K$.

\begin{definition}[Line products]\label{def:lineproducts}
For a line $C'\subset E[31]$ let $\mathcal P(C')$ consist of one
representative of each pair $\{P,-P\}$ of nonzero points of $C'$.
When $\OO^\times=\{\pm1\}$ put
\[
 W(C')=\prod_{P\in\mathcal P(C')}y(P)^2.
\]
In the Gaussian case put
\[
 \mathcal A(C')=\prod_{P\in\mathcal P(C')}x(P),\qquad
 \mathcal B(C')=\prod_{P\in\mathcal P(C')}
       \frac{H_c(x(P))}{H_c(-x(P))},\qquad
 W(C')=\mathcal A(C')\mathcal B(C').
\]
For $a\in G$ write $W_a=W(aC_0)$ and $U_a=W_a/W_1$.
\end{definition}

\begin{lemma}[Integrality and the reflection]\label{lem:lineintegral}
The products $W_a$ belong to $L^\times$ and $U_a\in\OO_L^\times$.
For $\OO^\times=\{\pm1\}$ we have
\[
 N_{L/K}U_a=W_aW_{a^{-1}}/W_1^2.
\]
In the Gaussian case, define for $s=\pm1$
\[
 T_s(a)=
 \frac{\mathcal A(aC_0)\mathcal B(aC_0)^s}
      {\mathcal A(C_0)\mathcal B(C_0)^s}.
\]
Then $N_{L/K}U_a=T_1(a)T_{\eta_c}(a^{-1})$. In particular, if
$q_{s,v}(a)=\ell_v(T_s(a))$ at a place $v$ of $L$ over $5$, using
$\ell_v(x)=(x^{|k_v|-1}-1)/5\bmod5$ for residue field $k_v$, the logarithm
of the norm, viewed at $v$, is $q_{1,v}(a)+q_{\eta_c,v}(a^{-1})$.
\end{lemma}
\begin{proof}
Every factor is unchanged by replacing $P$ by $-P$. The only possible
finite zeros or poles occur at the abscissas of
nonzero torsion points of order prime to $31$. Our points $P$ have
order $31$, so none occurs. An automorphism fixing $F$ and all
lines fixes the coefficients of the factors and permutes the
opposite pairs on each line. Its fixed products therefore lie in
the projective division field $L$ of \namedref{Lemma}{lem:lines}.
For $b\in G$ one has $b(W_a)=W_{ba}$.

We check valuations using differences of abscissas. On a short model,
\[
 y(P)^2=\prod_{Q\in E[2]\setminus\{0\}}(x(P)-x(Q)).
\]
In $\mathcal A$ the point $Q$ is $(0,0)$. In $\mathcal B$ each root
$x(Q)$ in the numerator corresponds to $x(iQ)$ in the denominator,
up to the constant leading sign. At any finite place pass to a field
where the curve has good reduction, possible because the CM
$j$-invariant is integral \cite[Proposition~VII.5.5]{SilvermanAEC}.
Enlarge this field further to contain all the points under consideration.
The change of abscissa $x=u^2x'+r$ multiplies every difference by
$u^2$. The number of
factors for each fixed $Q$ is the same for both lines in a ratio, so
the scalar cancels. This also permits residue characteristics $2$ and
$3$, where the good equation need not be short. In what follows
we use coordinates on the good model.

Away from $31$ a nonzero $P$ on either line reduces to a point
of order $31$ by injectivity of reduction on $E[31]$
\cite[Proposition~VII.3.1(b)]{SilvermanAEC}. If $Q$ reduces to
a nonzero point, its order divides
the original order of $Q$, so its reduction cannot equal either sign
of the reduction of $P$. On a smooth Weierstrass model the two
points of a fibre of the abscissa map, counted with multiplicity,
are opposites by the quadratic equation in the ordinate. The
difference is thus a unit even in residue characteristic two. If $Q$ reduces to
the origin, its abscissa has negative valuation while $x(P)$ is integral,
so the valuation depends only on $Q$. At $31$ the good reduction is
supersingular by \namedref{Lemma}{lem:inertia} and its proof.
In a formal parameter $T$ the first unit coefficient
of $[31](T)$ is in degree $31^2$ and the linear coefficient is $31$.
Over the unramified base, Weierstrass preparation applied to $[31](T)/T$
gives an Eisenstein polynomial of degree $960$. Thus every nonzero
$P\in E[31]$ has parameter of valuation $1/960$ for $v(31)=1$.
The abscissa has leading term $T^{-2}$, while the prime-to-$31$ point
$Q$ has integral abscissa. Again the valuation is independent of the
line. Taking the ratios proves the unit assertion, also for $T_s(a)$.

Finally $\sigma_0(aC_0)=a^{-1}C_0$. It conjugates the coefficients of
$H_c$, taking the quotient of polynomials to itself or its reciprocal
by \namedref{Lemma}{lem:auxroots}. Indeed, in the exchange case
$\overline H_c(X)=(-1)^{\deg H_c}H_c(-X)$, so the leading signs
cancel in the quotient. The two norm formulas follow by multiplying
by this conjugate. Applying the additive local logarithm gives the
last assertion.
\end{proof}

\subsection{The Hecke characters and the logarithmic identities}\label{units:reg}

The logarithms of the products are indexed by $G$. Their finite
Fourier transforms will be derivatives of Hecke $L$-functions over
$F$. Two normalizations are important here. A character on elements
must be trivial on global units to give a character on principal
ideals, and the set of omitted Euler factors must agree with that of
the primitive character. In the Gaussian case the same auxiliary
torsion that distinguishes a line from its $i$-translate supplies
the required correction to the character.

\begin{definition}[Characters on ideals]\label{def:unithecke}
Write $\widehat G$ for the complex characters of $G$, and evaluate
$\chi\in\widehat G$ on an element of $\OO$ prime to $31$ by reducing
to $G$. For $\chi\ne1$ define a modulus $n_\chi$ and a character
$\psi_\chi$ of $(\OO/n_\chi)^\times$ by
\[
 (n_\chi,\psi_\chi)=
 \begin{cases}
 (31m_c,\chi\xi_c)&D=-4\text{ and }\chi(i)=-1,\\
 (31,\chi)&\text{otherwise}.
 \end{cases}
\]
Here a product on relatively prime moduli uses the Chinese remainder
isomorphism. We use arithmetic Frobenius for Artin characters.
\end{definition}

\begin{lemma}[Identification and Euler factors]\label{lem:cmhecke}
The rule $(\alpha)\mapsto\psi_\chi(\alpha)$ on ideals prime to $n_\chi$
is well defined. Its associated primitive Hecke character
$\widetilde\chi$ is the character of $L/F$ obtained from $\chi$.
Its conductor $\mathfrak f_\chi$ and $n_\chi\OO$ have the same prime divisors.
More precisely, $\mathfrak f_\chi=n_\chi\OO$ except in the Gaussian
case with $\chi(i)=-1$ and $c=1,3$, where
$\mathfrak f_\chi=(n_\chi/d)\OO$.
\end{lemma}
\begin{proof}
All ideals of $\OO$ are principal. The scalars $\pm1$ act trivially
on $\chi$ and on every $\xi_c$. For $D=-4$, either $\chi(i)=1$ or
the extra factor $\xi_c(i)=-1$ cancels $\chi(i)=-1$. This proves
independence of the generator. The resulting multiplicative rule on
integral ideals extends by division to fractional ideals prime to
$n_\chi$. It is trivial on principal ideals with a generator
congruent to one modulo $n_\chi$, so gives a ray class character.
Since $\OO$ is principal and $F$ has no real places, this ray class
group is $(\OO/n_\chi)^\times$ modulo the image of $\OO^\times$.
Indeed every class is represented by a generator prime to $n_\chi$,
and two generators give the same ray class exactly when their
residues differ by the image of a unit.

The factor at $31$ is nontrivial because $\chi$ is. In the case with modulus $31m_c$, each additional
local factor is nontrivial by \namedref{Lemma}{lem:auxroots}. Residues at
one prime can be varied with the others fixed. Thus the conductor
exponents at $31$ and at $3$ when present are one. For $d^3$ the
kernel $\{\pm1\}$ is precisely that of reduction of units modulo
$d^2$, whereas the group of units modulo $d$ is trivial. For $d^4$,
$\kappa_{d,4}(i(1+d^3))=1$ and $\kappa_{d,4}(i)=-1$ give
$\kappa_{d,4}(1+d^3)=-1$, so the character does not descend
modulo $d^3$. In particular the exceptional conductor drop at $d$
is by one exponent and never removes the prime. For $\chi(i)=-1$
the full list in the Gaussian case is
\[
\begin{array}{c|cccc}
 c & 1 & 2 & 3 & 6\\ \hline
 n_\chi/31 & d^3 & d^4 & 3d^3 & 3d^4\\
 \mathfrak f_\chi/(31) & (d^2) & (d^4) & (3d^2) & (3d^4)
\end{array}
\]
where the last row consists of ideals.

Fix the identification of $\OO$ with the CM endomorphisms by their
action on the tangent space. Let $\mathfrak q$ be a good prime of $F$
away from $31$ and all auxiliary moduli. The endomorphisms are
defined over $F$ by the differential argument of
\namedref{Lemma}{lem:inertia}. They extend to the abelian scheme at
$\mathfrak q$ by the N\'eron mapping property
\cite[\S1.2, Proposition~8]{BLR}.
Their reductions thus commute with the $N\mathfrak q$-power
Frobenius endomorphism $\Phi$.

Here the centralizer can be checked directly at $31$. Specialization
identifies the two $31$-adic Tate modules, since the $31^j$-torsion is
finite \'etale for every $j$. By \namedref{Lemma}{lem:auxiliarymodule}
the rational Tate module is one-dimensional over
$F\otimes\Q_{31}$, a field since $31$ is inert. Its algebra of
endomorphisms commuting with this field has dimension two over
$\Q_{31}$. The injection of the geometric endomorphism algebra after
tensoring with $\Q_{31}$ into the endomorphisms of this Tate module
\cite[Theorem~III.7.4]{SilvermanAEC} bounds the dimension over $\Q$
of the centralizer of $F$ by two. It already contains $F$, so
$\Phi$ is the image of an element $\alpha\in F$. On the Tate module
$\Phi$ has integral trace and determinant $N\mathfrak q$
\cite[Proposition~III.8.6]{SilvermanAEC}. Acting by
multiplication, $\alpha$ satisfies the characteristic polynomial of
$\Phi$ and has determinant $N_{F/\Q}\alpha$. The monic
polynomial $X^2-\operatorname{tr}(\Phi)X+N\mathfrak q$ thus
proves $\alpha\in\OO$ and $N_{F/\Q}\alpha=N\mathfrak q$.
The differential of $[\alpha]$ on the special fibre is multiplication
by $\alpha\bmod\mathfrak q$. As the differential of $\Phi$ is zero,
$\alpha\in\mathfrak q$, and equality of ideal norms gives
$(\alpha)=\mathfrak q$.

Reduction on the relevant torsion is injective, and arithmetic
Frobenius acts there as multiplication by $\alpha$. In the Gaussian
case the two sets of auxiliary abscissas are separately defined over
$F$ by the polynomials $H_c(\pm X)$. The reduction map on the
auxiliary module is injective since $\mathfrak q\nmid m_c$.
Consequently the action of $[\alpha]$ on this module preserves
both sets, so $\xi_c(\alpha)=1$ by \namedref{Lemma}{lem:auxroots}. The value of $\psi_\chi(\alpha)$ is
therefore precisely the value of $\chi$ on Frobenius acting on the
lines. To see that this determines the primitive character, use
ideal-theoretic Artin reciprocity \cite[Ch.~VI, \S6 and Theorem~7.1]{Neukirch}
for the finite abelian extension $L/F$. It realizes $\chi$ as a ray
class character, with value $\chi(\operatorname{Frob}_{\mathfrak q})$
at primes outside a modulus of definition. Enlarge the modulus to a
common multiple of this modulus and $n_\chi\OO$, including every
prime of bad reduction and every auxiliary prime. The two characters
agree on every prime ideal outside this common modulus. Such prime
ideals generate the group of fractional ideals prime to the modulus,
which surjects onto the ray class group. The induced characters
therefore coincide, hence have the same primitive character.
\end{proof}

\begin{definition}[Lattice functions]\label{def:lattice}
Let $\wp$ be the Weierstrass function of $\OO$ and let $v_{\OO}$ be
the Euclidean area of a fundamental parallelogram. Write
$\pi_{\rm an}$ for the circle constant. For $z\in\mathbb C\setminus\OO$
put
\[
 Z(z,s)=\sum_{\alpha\in\OO}|z+\alpha|^{-2s}\quad(\Re s>1),\qquad
 g(z)=-\tfrac12\,\partial_s Z(z,0),
\]
using continuation at $s=0$ as justified below. Both functions are
periodic in $z$ with lattice $\OO$ and even by reindexing the sum. Torsion in the lattice formulas
is taken on $\mathbb C/\OO$.
\end{definition}

\begin{lemma}[Green function identities]\label{lem:cmgreen}
The continuation has $Z(z,0)=0$. For nonzero $\beta\in\OO$ and
where all terms are defined, one has
\begin{equation}\label{eq:green}
\begin{aligned}
 \sum_{t\in E[\beta]}g(z+t)&=g(\beta z),\\
 \log|\wp(z)-\wp(w)|&=g(z+w)+g(z-w)-2g(z)-2g(w)+b_{\OO},
\end{aligned}
\end{equation}
where $b_{\OO}$ is independent of $z,w$.
\end{lemma}
\begin{proof}
Use the Mellin transform of the shifted theta series, as in the
lattice approach to the Kronecker limit formulas
\cite[Part~IV]{LangElliptic}.
For $\Re s>1$, termwise integration gives
\[
 \Gamma(s)\pi_{\rm an}^{-s}Z(z,s)=
 \int_0^\infty\left(\sum_{\alpha\in\OO}
       e^{-\pi_{\rm an}u|z+\alpha|^2}\right)u^{s-1}\,du .
\]
The series in parentheses decays exponentially at infinity.
At $u=0$, Poisson summation on the real plane expresses it as
$1/(u v_{\OO})$ plus $O(u^{-1}\exp(-b/u))$ for some $b>0$,
since every nonzero dual lattice vector has length bounded away from
zero. More precisely, with $\langle\ ,\ \rangle$ the Euclidean
inner product and $\OO^\vee=\{\nu:\langle\nu,\OO\rangle\subseteq\Z\}$
in the real plane, the transformed expression is
\[
  \frac{1}{uv_{\OO}}\sum_{\nu\in\OO^\vee}
   e^{-\pi_{\rm an}|\nu|^2/u}
   e^{2\pi_{\rm an}i\langle\nu,z\rangle}.
\] For a derivative of order $j$ the additional factor on the
dual side is bounded by a constant times the $j$th power of the
dual length. The same estimate holds with a smaller $b$ by Gaussian
decay. Subtract the leading term on $(0,1)$ and add its integral
$1/(v_{\OO}(s-1))$. The remaining integrals are entire and locally
uniform with all spatial derivatives away from $\OO$. Hence $Z$
has residue $\pi_{\rm an}/v_{\OO}$ at $1$ and vanishes at $0$ by
the pole of $\Gamma$. Near $z=0$ omit $\alpha=0$ from the theta
series. On $(0,1)$ the two leading terms are now
$(u v_{\OO})^{-1}-1$, with remainder $O(u)$ uniformly with all
spatial derivatives on a sufficiently small closed disc. Their
Mellin transforms are $1/(v_{\OO}(s-1))-1/s$, whose pole at zero
is cancelled on dividing by $\Gamma(s)$. The integral over
$[1,\infty)$ decays uniformly in the same disc. Restoring
$|z|^{-2s}$ therefore gives $g(z)=\log|z|+O(1)$ with smooth
remainder at zero.

Partitioning $\beta^{-1}\OO$ into cosets modulo $\OO$ gives
\[
 \sum_{t\in E[\beta]}Z(z+t,s)=|\beta|^{2s}Z(\beta z,s).
\]
Differentiation at zero proves the first identity, since the value at
zero vanishes. For the second, write $\Delta_{\rm eucl}$ for the Euclidean Laplacian.
For $r>0$ the radial operator $\partial_r^2+r^{-1}\partial_r$
sends $r^{-2s}$ to $4s^2r^{-2s-2}$. Hence
\[
 \Delta_{\rm eucl} Z(z,s)=4s^2 Z(z,s+1)
      =\frac{4\pi_{\rm an}}{v_{\OO}}s+O(s^2)
      \quad(s\to0),
\]
first by termwise differentiation in $\Re s>1$, then by continuation
and the residue at one. Thus $\Delta_{\rm eucl}g=-2\pi_{\rm an}/v_{\OO}$
off the lattice. The $z$-dependent terms on the right of the second
identity have total Laplacian zero off their singularities. Their
logarithmic singularities agree with those on the left, since
$\wp(z)-\wp(w)$ has a double pole at zero and zeros at $\pm w$,
coalescing to a double zero when $2w=0$ on the torus. The difference
extends harmonically and is constant in $z$ by compactness.
Evenness of $g$ makes the difference symmetric in $z,w$, so the
constant is independent of $w$ as well.
\end{proof}

\begin{lemma}[The finite character sum]\label{lem:cmkronecker}
Write $L_F(s,\widetilde\chi)$ for the finite Hecke $L$-function
of the primitive character, without archimedean factors.
For $n=n_\chi$ and $\psi_\chi$ as in \namedref{Definition}{def:unithecke},
one has $L_F(0,\widetilde\chi)=0$ and
\begin{equation}\label{eq:kronecker}
 \sum_{\beta\in(\OO/n)^\times}\psi_\chi(\beta)\,g(\beta/n)
       =-\frac{|\OO^\times|}{2}\,L_F'(0,\widetilde\chi).
\end{equation}

\end{lemma}
\begin{proof}
For $\Re s>1$ expand the sum with $Z$ in place of $g$ and write
$\gamma=\beta+n\alpha$. This gives
\begin{align*}
 \sum_{\beta\in(\OO/n)^\times}\psi_\chi(\beta)Z(\beta/n,s)
 &=|n|^{2s}\!\!\sum_{\substack{0\ne\gamma\in\OO\\(\gamma,n)=1}}
                    \psi_\chi(\gamma)|\gamma|^{-2s}\\
 &=|\OO^\times|\,|n|^{2s} L_F(s,\widetilde\chi).
\end{align*}
Each integral ideal prime to $n$ has exactly $|\OO^\times|$ generators
with the same character value. No Euler factor at a prime of $n$ must
be restored, by \namedref{Lemma}{lem:cmhecke}. This explains why equality
with the primitive function holds even if the modulus has a higher
prime exponent than the conductor. The left side vanishes at zero
by \namedref{Lemma}{lem:cmgreen}. Differentiating the identity now gives
\eqref{eq:kronecker}.
\end{proof}

\subsection{The regulator and the index}

We compute the regulator with one complex embedding from each
conjugate pair. The factor two for a complex place and the factor
one half for identifying $P$ with $-P$ have different origins.
Keeping them separate also determines the exponent of the
quadratic unit used below.

\begin{definition}[Logarithmic sums]\label{def:unitlogs}
Fix a period generator $\omega$ for the lattice
$\omega\OO$ of $dx/(2y)$ on the short equation. The coordinates in
the variable $z$ on $\mathbb C/\OO$ are
$x(z)=\omega^{-2}\wp(z)$ and $y(z)=\omega^{-3}\wp'(z)/2$
\cite[\S VI.5]{SilvermanAEC}. Choose an embedding of $L$ over
$F$ taking $C_0$ to the line generated by $1/31$ on this torus.
Such an embedding exists since the rotations act simply transitively
on lines by \namedref{Lemma}{lem:lines}.
For every $\chi\ne1$ put
\[
 \mathcal S_\chi=\sum_{a\in G}\chi(a)\log|W_a|.
\]
Write $h_M$, $R_M$ and $\mu(M)$ for the ordinary class number,
regulator and group of roots of unity of a number field $M$.
Complex logarithmic coordinates in the regulator are doubled.
\end{definition}

\begin{prop}[Elliptic units and their index]\label{prop:reg}
The units of \namedref{Definition}{def:lineproducts} satisfy
$\mathcal S_\chi=c_\chi L_F'(0,\widetilde\chi)$ for all $\chi\ne1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\OO^\times=\{\pm1\}$, then $c_\chi=3$.
\item If $D=-4$ and $\chi(i)=1$, then
$c_\chi=-2(\chi(d)^{-1}-2)\in\{2,6\}$. If $\chi(i)=-1$, then
$c_\chi=\pm\chi(m_c)^{-1}\xi_c(31)^{-1}$.
\item The $31$ units $U_a$, $a\ne1$, are independent modulo torsion.
Their subgroup together with $\mu(L)$ has index
\[
 [\OO_L^\times:\mu(L)\langle U_a:a\ne1\rangle]
 =2^{31}\frac{|\OO^\times|h_L}{|\mu(L)|}
            \prod_{\chi\ne1}|c_\chi|.
\]
Explicitly the index is $6^{31}h_L$ when $\OO^\times=\{\pm1\}$ and
$2^{38}6^8h_L$ when $D=-4$. In both cases its $5$-adic valuation is
$v_5(h_L)$.
\end{enumerate}
\end{prop}
\begin{proof}
\emph{Passage from lines to points.}
Every nonzero residue $\alpha$ modulo $31$ represents a point
$z=\alpha/31$. Its line has label the image of $\alpha$ in $G$.
Consequently a sum of logarithms over line products becomes one half
of a sum over $(\OO/31)^\times$, weighted by $\chi(\alpha)$. The
factor $1/2$ identifies opposite points. Every summand independent
of the point contributes zero by orthogonality, in particular any
logarithm from the homothety $\omega$.

\emph{Part (a).}
Apply the second identity of \eqref{eq:green} to the three factors of
$y^2$ against nonzero $2$-torsion. For each such $w$ one has
$g(z+w)=g(z-w)$. The sum of $g(z+w)$ over $w\ne0$ in $E[2]$ equals
$g(2z)-g(z)$ by the first identity. Thus, up to a constant,
\[
 \log|y(z)^2|=2(g(2z)-g(z))-6g(z)=2g(2z)-8g(z).
\]
Multiplication by $2$ permutes the residues without changing their
weights, since $\chi(2)=1$. Equation~\eqref{eq:kronecker} gives the
coefficient $\frac12(2-8)(-2/2)=3$.

\emph{Part (b), the abscissa product.}
Multiplication by $i$ changes the signs of all abscissas and replaces
$\mathcal B$ by its reciprocal. Hence $\log|\mathcal A|$ is invariant
and $\log|\mathcal B|$ is anti-invariant. Only the first contributes
when $\chi(i)=1$. The point with abscissa zero is the nonzero point
of $E_c[d]$. As above the two Green identities give, up to a constant,
\[
 \log|x(z)|=2(g(dz)-g(z))-2g(z).
\]
Changing $\alpha$ to $d\alpha$ in the first term contributes
$\chi(d)^{-1}$. The factor from \eqref{eq:kronecker} is now $-4/2$,
giving $\tfrac12(2\chi(d)^{-1}-4)(-2)$ as asserted. The relation
$d^2=2i$ implies $\chi(d)^2=1$.

\emph{Part (b), the quotient of auxiliary products.}
For $\chi(i)=-1$ only $\mathcal B$ contributes. Temporarily write
$m=m_c$ and $\xi=\xi_c$. Let $\epsilon_c$ be $1$ if the abscissa
of the point $1/m$ is a root of $H_c$ and $-1$ otherwise.
By \namedref{Lemma}{lem:auxroots} the sign attached to the abscissa of
$\beta/m$ in $\log|\mathcal B|$ is $\epsilon_c\xi(\beta)$. A factor with sign $-1$ occurs in the denominator. Replacing
$H_c(-X)$ by its monic associate has no effect on the absolute
value. The two independent identifications of opposite points give
\[
 \mathcal S_\chi=\frac{\epsilon_c}{4}
 \sum_{\alpha,\beta}\chi(\alpha)\xi(\beta)
          \log|\wp(\alpha/31)-\wp(\beta/m)|,
\]
where $\alpha,\beta$ run over the units modulo $31,m$ respectively.
The terms of \eqref{eq:green} in just one variable vanish because
both characters are nontrivial. Those in the sum and the difference
give equal contributions since $\xi(-1)=1$. Thus
\[
 \mathcal S_\chi=\frac{\epsilon_c}{2}
 \sum_{\alpha,\beta}\chi(\alpha)\xi(\beta)
          g\!\left(\frac{m\alpha+31\beta}{31m}\right).
\]
The residue $\gamma=m\alpha+31\beta$ runs once through the units
modulo $31m$. Its weight satisfies
$\psi_\chi(\gamma)=\chi(m)\xi(31)\chi(\alpha)\xi(\beta)$.
Equation~\eqref{eq:kronecker} gives
$c_\chi=-\epsilon_c\chi(m)^{-1}\xi(31)^{-1}$. In particular
$|c_\chi|=1$, independently of the choice of auxiliary generator.

\emph{Part (c), the determinant.}
We use the group determinant argument of
\cite[Lemma~5.26]{Washington} on the hyperplane of coordinate sum
zero. Put $M_{b,a}=\log|W_{ba}|$ for $a,b\in G$.
The column sums are constant, so $M$ preserves the hyperplane of
vectors whose coordinate sum is zero. In the basis $e_a-e_1$,
$a\ne1$, the matrix on this hyperplane has entries
$M_{b,a}-M_{b,1}=\log|b(U_a)|$ for $a,b\ne1$.
For each nontrivial character the vector with entries $\chi(a)$ is
sent to the vector with entries $\chi(b)^{-1}\mathcal S_\chi$.
These vectors form a basis, and inversion permutes the characters.
The absolute determinant is therefore $\prod_{\chi\ne1}|\mathcal S_\chi|$.
The $32$ embeddings above the fixed embedding of $F$ represent the
$32$ complex places of $L$ exactly once, since conjugation changes
the embedding of $F$. Doubling each logarithmic row gives the
determinant $R_U=2^{31}\prod_{\chi\ne1}|\mathcal S_\chi|$ in absolute
value.

\emph{Part (c), the Euler factors.}
We check the zeta quotient also at ramified primes. For a prime
$\mathfrak q$ of $F$ let $I\subset G$ be its inertia group, $e=|I|$,
and let $b\in G/I$ be Frobenius, of order $f$. Set
$X=(N\mathfrak q)^{-s}$. A character contributes a nontrivial Euler
factor precisely when it is trivial on $I$. Indeed this is the
unramified condition in the cyclic extension fixed by its kernel,
equivalent to the absence of $\mathfrak q$ from its conductor
\cite[Corollary~VI.6.6]{Neukirch}. On the characters of $G/I$,
evaluation at $b$ assumes each $f$th root of unity exactly
$32/(ef)$ times, because $G/I$ is cyclic. Including the trivial
character gives the product
\[
 \prod_{\chi\in\widehat{G/I}}(1-\chi(b)X)^{-1}
     =(1-X^f)^{-32/(ef)}.
\]
This is the factor of $\zeta_L$ above $\mathfrak q$, since there are
$32/(ef)$ primes of residue degree $f$. Removing the trivial character
divides by the corresponding factor of $\zeta_F$.

\emph{Part (c), the leading coefficient.}
To specify the normalization, let $M$ have signature $(r_1,r_2)$,
absolute discriminant $d_M$ and $w_M=|\mu(M)|$. For its completed
Dedekind zeta function use
\[
 \mathcal Z_M(s)=d_M^{s/2}
 \bigl(\pi_{\rm an}^{-s/2}\Gamma(s/2)\bigr)^{r_1}
 \bigl(2(2\pi_{\rm an})^{-s}\Gamma(s)\bigr)^{r_2}\zeta_M(s).
\]
The functional equation and residue formula
\cite[Corollaries~VII.5.10--5.11]{Neukirch}
give $\mathcal Z_M(s)=\mathcal Z_M(1-s)$ and
\[
 \operatorname{Res}_{s=1}\mathcal Z_M(s)=
 d_M^{1/2}\pi_{\rm an}^{-r_2}
 \frac{2^{r_1}(2\pi_{\rm an})^{r_2}h_M R_M}{w_M d_M^{1/2}}
 =\frac{2^{r_1+r_2}h_M R_M}{w_M}.
\]
At zero each archimedean factor has
leading term $2/s$, and the residue of $\mathcal Z_M$ changes sign.
Consequently
\begin{equation}\label{eq:unitleading}
 \lim_{s\to0}s^{1-r_1-r_2}\zeta_M(s)=-h_MR_M/w_M .
\end{equation}
For $L$ and $F$ the signatures are $(0,32)$ and $(0,1)$,
respectively, and $h_F=R_F=1$. We obtain
\[
 \frac{\zeta_L(s)}{\zeta_F(s)}
   =\prod_{\chi\ne1}L_F(s,\widetilde\chi),\qquad
 \lim_{s\to0}s^{-31}\frac{\zeta_L(s)}{\zeta_F(s)}
   =\frac{|\OO^\times|\,h_LR_L}{|\mu(L)|}.
\]
The product identity, first proved for $\Re s>1$, continues to zero
by the lattice formula. Each of the $31$ factors vanishes by
\namedref{Lemma}{lem:cmkronecker},
so every zero is simple. Parts (a) and (b) now show $R_U\ne0$,
and hence prove independence. Dividing by $R_L$ gives the index
formula, since the determinant of a full-rank sublattice scales by
its index.

\emph{Part (c), the remaining factors.}
The commutator subgroup of $\Gal(L/\Q)$ is $G^2$, since
$\sigma_0 a\sigma_0^{-1}a^{-1}=a^{-2}$ and the quotient by
$G^2$ is abelian of exponent two. Every cyclotomic subfield is
therefore contained in $L^{G^2}$. If a primitive $p$th root of unity
for an odd prime $p$ belongs to $L$, its cyclic Galois group over
$\Q$ has order $p-1$ dividing two, so $p=3$. The quadratic fields
$\Q(\sqrt{-3})$, $\Q(i)$ and $\Q(\sqrt2)$ are all unramified at
$31$. Any such subfield of $L$ is fixed by inertia at $31$, which
is $G$ by \namedref{Lemma}{lem:lines}, and must thus equal $F$.
Our list excludes $\Q(\sqrt{-3})$ and $\Q(\sqrt2)$, so $L$
contains neither a primitive cube root nor a primitive eighth root
of unity (the latter would give $\sqrt2$). This leaves precisely
$\mu(L)=\OO^\times$. In the non-Gaussian case the product of
absolute constants is $3^{31}$. For $D=-4$, the class of $i$ has
order two, and $d^2=2i$ gives the class of $d$ order four.
Among the $32$ characters, $16$ have $\chi(i)=-1$ and contribute
absolute value one. The other $16$ split equally between
$\chi(d)=1$ and $\chi(d)=-1$. Dropping the trivial character gives
$2^7 6^8$ for the product in this case. Multiplication by $2^{31}$
gives the two asserted indices.
\end{proof}

\subsection{The quadratic unit}\label{units:quad}

The unique quadratic character of $G$ singles out an explicit product
of our units. Its absolute logarithm can be calculated in two ways.
The regulator calculation gives a Hecke derivative, while the
biquadratic subextension expresses the same derivative through the
regulator of a real quadratic field. We will also determine the local
class of this unit directly in the three cases of deficient rank.

\begin{definition}[The quadratic character and its unit]\label{def:quadraticunit}
Let $\chi_0$ be the unique nontrivial quadratic character of the cyclic
group $G$ of order $32$. Put
\[
 K_0=\Q(\sqrt{-31D}),\qquad h_0=h_{K_0},\qquad
 U_*=\prod_{a\in G} U_a^{\chi_0(a)} .
\]
Choose a fundamental unit $\varepsilon$ of $K_0$ greater than one
at a chosen real embedding.
\end{definition}

\begin{lemma}[The quadratic character and its unit]\label{lem:unitstar}
Suppose $\OO^\times=\{\pm1\}$. Then $K_0\subset K$, the unit
$U_*$ belongs to $K_0$ and is fixed by $\tau$, and
\[
 U_*=\pm\varepsilon^{\pm9h_0}.
\]
If $5\nmid h_0$, the class of $U_*$ in
$\OO_L^\times/\OO_L^{\times5}$ is nonzero.
\end{lemma}
\begin{proof}
The norm $\F_{31^2}^\times\to\F_{31}^\times$ is surjective and takes
scalars to squares. Its composition with the Legendre symbol is thus
$\chi_0$. Multiplication in $\F_{31^2}$ has determinant equal to the
norm. By the Weil pairing the determinant of the torsion action is
the cyclotomic character. To identify its quadratic quotient, let
$\zeta$ be a primitive $31$st root of unity, write
$\nu(a)=(a/31)$ for the Legendre symbol, and set
$g_{31}=\sum_{a\in\F_{31}^\times}\nu(a)\zeta^a$. The automorphism
$\zeta\mapsto\zeta^b$ sends $g_{31}$ to $\nu(b)g_{31}$. Moreover
$\overline{g}_{31}=-g_{31}$, and grouping terms by the ratio of
their indices gives
\[
 |g_{31}|^2=\sum_{u\in\F_{31}^\times}\nu(u)
           \sum_{a\in\F_{31}^\times}\zeta^{a(u-1)}
 =30-\sum_{u\ne0,1}\nu(u)=31.
\]
Thus $g_{31}^2=-31$. By the determinant rule, the action of $G_F$
on $g_{31}$ factors through $G$ via the nontrivial character
$\chi_0$. Hence $g_{31}\in L$ and the fixed field of $\ker\chi_0$
inside $L$ is $F(\sqrt{-31})$.

A matrix representing $\sigma_0$ fixes a rational line over $\F_{31}$
and has projective order two. Its square is scalar, and the existence
of the invariant line makes the two eigenvalues $r,-r$ with
$r\in\F_{31}^\times$. The determinant $-r^2$ is a nonsquare. Therefore
$\sigma_0$ negates $\sqrt{-31}$ as well as $\sqrt D$, and its fixed
field in the biquadratic field is $K_0$. This proves $K_0\subset K$.
Since $\sum_a\chi_0(a)=0$, the denominator $W_1$ disappears in $U_*$.
The remaining product is fixed by $\ker\chi_0$, as multiplication
by an element of that kernel preserves the exponents. It is fixed
by $\sigma_0$ since $\sigma_0(W_a)=W_{a^{-1}}$ and
$\chi_0(a^{-1})=\chi_0(a)$. The involution $\tau$ is the sixteenth
power of a generator of $G$, so $\chi_0(\tau)=1$.

Let $\chi_{-31}$ and $\chi_{K_0}$ denote the primitive quadratic
Dirichlet characters of $\Q(\sqrt{-31})$ and $K_0$. The three nontrivial
characters of $\Gal(F(\sqrt{-31})/\Q)$ are the characters of the quadratic
subfields $F$, $\Q(\sqrt{-31})$ and $K_0$. The Euler factor
argument in \namedref{Proposition}{prop:reg} applies also to this
group. Indeed, in the quotient by inertia each nonidentity element
has order two, and precisely half the characters take value $-1$
on it. Dividing the resulting factorization by $\zeta_F$ cancels
$\zeta_{\Q}$ and the character of $F$. Factoring over $F$
instead leaves the single character $\widetilde{\chi_0}$. Thus
\[
 L_F(s,\widetilde{\chi_0})
      =L(s,\chi_{-31})L(s,\chi_{K_0}).
\]
The reduced primitive positive binary quadratic forms of discriminant
$-31$ are $(1,1,8)$ and $(2,\pm1,4)$. Indeed the first coefficient
is at most $\sqrt{31/3}$, the middle one is odd and has absolute
value at most the first, and integrality of the last excludes first
coefficient $3$. The reduction convention takes a positive middle
coefficient at equality. Thus $h(-31)=3$ by the form-class
correspondence \cite[\S2 and Theorem~7.7]{Cox}. By
\eqref{eq:unitleading}, the two quadratic
zeta functions have leading coefficients $-3/2$ and
$-h_0\log\varepsilon/2$ at orders zero and one, respectively.
Dividing each by $\zeta_{\Q}(s)$, with $\zeta_{\Q}(0)=-1/2$, gives
\[
 L(0,\chi_{-31})=3,\qquad L(0,\chi_{K_0})=0,\qquad
 L'(0,\chi_{K_0})=h_0\log\varepsilon .
\]
By \namedref{Proposition}{prop:reg}(a) the embedding used there satisfies
\[
 \log|U_*|=\mathcal S_{\chi_0}
 =3L_F'(0,\widetilde{\chi_0})
 =3\cdot3\cdot h_0\log\varepsilon.
\]
The two real embeddings of a unit give opposite logarithms. The
assertion about $U_*$ follows since the torsion of $K_0^\times$ is
$\{\pm1\}$. Finally $[L:K_0]=32$. If $U_*$ were a fifth power in
$L$, its norm to $K_0$ would also be a fifth power. Its exponent on
$\varepsilon$ is $\pm32\cdot9h_0$, impossible if $5\nmid h_0$.
\end{proof}

\begin{lemma}[Small real quadratic class numbers]\label{lem:smallquadratic}
For $D=-7,-8,-19$ one has $h_0=1$.
\end{lemma}
\begin{proof}
The fundamental discriminant $\Delta_0$ of $K_0$ is $-31D$ in these
three cases. To see the precise bound, take an integral ideal
$\mathfrak a$ representing the inverse of the class in question.
Its lattice in the two real embeddings has covolume
$\sqrt{\Delta_0}N\mathfrak a$. The diamond $|u|+|v|\le T$ has area
$2T^2$. By Minkowski's convex body theorem \cite[Theorem~I.4.4]{Neukirch},
it contains a nonzero lattice element $\alpha$ as soon as
$T^2>2\sqrt{\Delta_0}N\mathfrak a$. Taking the limit by discreteness
and using $|uv|\le T^2/4$ gives
$|N\alpha|\le \sqrt{\Delta_0}N\mathfrak a/2$.
Thus $(\alpha)\mathfrak a^{-1}$ is integral, in the desired class,
of norm at most $\sqrt{\Delta_0}/2$. The following list covers all rational
primes at most this bound. In the last column $(x,y,n)$ denotes the
integral element $(x+y\sqrt{\Delta_0})/2$ of norm $n$.
\begin{center}\small
\begin{tabular}{@{}rrcl@{}}
\toprule
$D$ & $\Delta_0$ & Inert primes & Norm witnesses for the other primes\\
\midrule
$-7$ & $217$ & $5$ &
$(15,1,2),\ (766,52,-3),\ (7336,498,7)$\\
$-8$ & $248$ & $3,5,7$ & $(16,1,2)$\\
$-19$ & $589$ & $2,11$ &
$(1262,52,-3),\ (267,11,5),\ (73,3,7)$\\
\bottomrule
\end{tabular}
\end{center}
For clarity the integer parts of $\sqrt{\Delta_0}/2$ are $7,7,12$,
respectively. For each $p$ up to this bound the Kronecker symbols are
\[
\begin{array}{c|rrrrr}
 (\Delta_0/p)&2&3&5&7&11\\ \hline
217&1&1&-1&0&\text{--}\\
248&0&-1&-1&-1&\text{--}\\
589&-1&1&1&1&-1
\end{array}
\]
Here the column at $2$ uses $\Delta_0\bmod8$ and the odd columns
use $\Delta_0^{(p-1)/2}\bmod p$. The signs $1,-1$ and the value
$0$ denote splitting, inertness and ramification, respectively.
Each triple satisfies $x^2-\Delta_0y^2=4n$ and the integrality
condition $x\equiv\Delta_0y\bmod2$. Thus it supplies a principal
prime above $|n|$, and conjugation supplies the other prime in a split
pair. At an inert prime the prime ideal is already generated by $p$.
Every ideal class has an integral representative of norm at most the
bound, all of whose prime factors are principal.
\end{proof}

\begin{lemma}[Fifth powers in the completions above five]\label{lem:unitwitness}
For $D=-7,-8,-19$ the class of $U_*$ is nonzero modulo fifth powers
in $L$ and trivial modulo fifth powers at every place of $L$ above
$5$.
\end{lemma}
\begin{proof}
Global nonvanishing follows from \namedref{Lemma}{lem:unitstar} and
\namedref{Lemma}{lem:smallquadratic}. To determine the local class
it suffices to find a generator of the one-dimensional space
$\OO_{K_0}^\times/\OO_{K_0}^{\times5}$ with vanishing local class.
Here $\Delta_0=-31D$ as in \namedref{Lemma}{lem:smallquadratic}.
In each row put $u=(x+y\sqrt{\Delta_0})/2$. The prime $p$ and
residue $b$ specify reduction by $\sqrt{\Delta_0}\mapsto b\bmod p$.
\begin{center}\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$\Delta_0$ & $x$ & $y$ & $p$ & $b$ & $\bar u$ &
   $\bar u^{(p-1)/5}$\\
\midrule
$217$ & $7688126$ & $521904$ & $61$ & $41$ & $24$ & $34$\\
$248$ & $126$ & $8$ & $41$ & $17$ & $8$ & $16$\\
$589$ & $4359377$ & $179625$ & $101$ & $65$ & $20$ & $95$\\
\bottomrule
\end{tabular}
\end{center}
Indeed $x^2-\Delta_0y^2=4$ and $x\equiv\Delta_0y\bmod2$, so $u$
is an integral unit of norm one. In each row $b^2\equiv\Delta_0\bmod p$
and the last entry differs from one. A fifth power would give one
by Fermat's theorem. Thus $u$ generates the indicated quotient.

In the first two rows $x\equiv1\bmod25$, so
$u^2-xu+1=0$ gives
$u^3=(x^2-1)u-x\equiv-1\bmod25$. In the last row
$x\equiv2$ and $y\equiv0\bmod25$, hence $u\equiv1\bmod25$.
In all three rows $u^6\in1+25\OO_{K_0}$. At a place $w\mid5$ of
$L$, unramified over $\Q_5$, the logarithm on $1+5\OO_w$ is an
isomorphism onto $5\OO_w$, so $1+25\OO_w=(1+5\OO_w)^5$
by the local logarithm calculation in \namedref{Lemma}{lem:twologs}.
Since $6$ is coprime to $5$, $u$ is a local fifth power as well.
The same holds for $U_*$ because it is a unit of $K_0$.
\end{proof}

\subsection{From local ranks to the class group}

It remains to pass from a finite matrix over $\F_5$ to a statement
about the full unit lattice. We first explain why a single relation,
when it occurs for a non-Gaussian base curve, is forced by symmetry.
We then use its nonvanishing over $L$ to determine the index before
taking norms to $K$.

\begin{definition}[The local rank]\label{def:localunitrank}
For $M=K,L$ let $B_M=\OO_M^\times/\OO_M^{\times5}$ be the ordinary
unit classes. For $v\mid5$ of either field, use the same logarithm
$\ell_v(x)=(x^{|k_v|-1}-1)/5\bmod5$ on local units, with $k_v$
the residue field. Write $\loc_M$ for the direct sum of these maps
on $B_M$, and let
\[
 r_L=\dim_{\F_5}\langle \loc_L(U_a):a\ne1\rangle.
\]
For $K$ we retain $\loc$ for the map on all classes in $\U_K$,
where $S$ consists of the prime $\mathfrak p$ over $31$.
\end{definition}

\begin{lemma}[A unique relation is quadratic]\label{lem:unitrelation}
Suppose $\OO^\times=\{\pm1\}$. If $r_L=30$, the space of relations
among the $31$ rows $\loc_L(U_a)$, $a\ne1$, is generated by
$(\chi_0(a))_{a\ne1}$. In particular $\loc_L(U_*)=0$.
\end{lemma}
\begin{proof}
Write $e_a$ for the standard basis vectors of $\F_5^G$ and
$I=\{\sum_a n_a e_a:\sum_a n_a=0\}$. The vectors $e_a-e_1$ for
$a\ne1$ form a basis of $I$. Consider the composite
\[
 I\xrightarrow{\ \rho\ } B_L\xrightarrow{\ \loc_L\ }
      \bigoplus_{w\mid5}k_w,\qquad
 \rho\left(\sum_a n_a e_a\right)=
          \left[\prod_{a\ne1}U_a^{n_a}\right].
\]
Exponents can be lifted to integers arbitrarily. Give $I$ the
permutation action $b e_a=e_{ba}$, $\sigma_0 e_a=e_{a^{-1}}$ for
$b\in G$. Since $b(U_a)=U_{ba}/U_b$ and
$\sigma_0(U_a)=U_{a^{-1}}$, the first arrow is equivariant. The
second is equivariant by transport of all the places and their
residue fields. Its composite with $\rho$ therefore has a
one-dimensional kernel stable under the dihedral group.

Choose a generator $\gamma$ of $G$. Its scalar $t$ on this kernel
satisfies $t=t^{-1}$ by $\sigma_0\gamma\sigma_0=\gamma^{-1}$.
The case $t=1$ would give a constant vector in $I$, which is zero
since $32$ is invertible in $\F_5$. Thus $t=-1$. Comparing successive
coordinates shows that the kernel is generated by
$\sum_{j=0}^{31}(-1)^je_{\gamma^j}$. Its coefficients in the
difference basis are $\chi_0(a)$, $a\ne1$, and its image under
$\rho$ is the class of $U_*$.
\end{proof}

\begin{prop}[Class number certificate]\label{prop:classno}
The following two hypotheses each imply $5\nmid h_L$, $5\nmid h_K$
and $\dim_{\F_5}\U_K=17$. In either case the classes of $N_{L/K}U_a$
and $31$ span $\U_K$, and $\dim_{\F_5}\Sigma^-=8$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $r_L=31$, the map $\loc$ on $\U_K$ is injective.
\item Suppose $\OO^\times=\{\pm1\}$, $r_L=30$ and $5\nmid h_0$.
Then $\ker\loc$ on $\U_K$ is
the line spanned by $U_*=\pm\varepsilon^{\pm9h_0}$ in $\U_K^+$.
In particular $\loc$ is injective on $\U_K^-$.
\end{enumerate}
\end{prop}
\begin{proof}
\emph{The global rank over $L$.}
There are no fifth roots of unity other than $1$ in $L$. Its unit
rank is $31$ by Dirichlet's theorem \cite[Theorem~I.7.4]{Neukirch}
and its signature $(0,32)$. Consider the
map
\[
 \mathcal I\colon\F_5^{31}\longrightarrow B_L,\qquad
 (n_a)_{a\ne1}\longmapsto\left[\prod_{a\ne1}U_a^{n_a}\right].
\]
Its kernel lies in $\ker(\loc_L\circ\mathcal I)$. In case (a) the latter is
zero. In case (b) it is generated by $(\chi_0(a))_{a\ne1}$ by
\namedref{Lemma}{lem:unitrelation}. The image of that vector under
$\mathcal I$ is nonzero by \namedref{Lemma}{lem:unitstar}. Thus $\mathcal I$ is
injective in both cases, and hence an isomorphism. In a basis for
$\OO_L^\times/\mu(L)$ the corresponding integral matrix is invertible
modulo $5$. Its determinant is the index up to sign, so
\namedref{Proposition}{prop:reg}(c) gives $5\nmid h_L$. The kernel on
ordinary units over $L$ is zero in (a) and is generated by $U_*$ in (b).

\emph{Descent of ordinary units.}
Extension of ideals followed by norm multiplies classes by $2$.
Thus $\Cl(K)[5]$ injects into $\Cl(L)[5]$ and $5\nmid h_K$.
Likewise extension of units followed by norm is squaring, which is
invertible on $B_K$. Hence $B_K$ injects into $B_L$ and is spanned
by norms of the displayed units. Its dimension is $16$ by the
signature $(2,15)$ of $K$.

For a place $w$ of $L$ over $v\mid5$ of $K$, write
$q=|k_v|$ and $f=[k_w:k_v]$. On a unit $x$ from $K_v$, factoring
$x^{q^f-1}-1$ as a difference of powers gives
\[
 \ell_w(x)=(1+q+\cdots+q^{f-1})\ell_v(x)=\ell_v(x)
       \quad\text{in }k_w,
\]
since $q$ is divisible by $5$. Thus vanishing over all places above
$5$ is equivalent before and after restriction. In (b) the unit
$U_*$ lies in $K$ and is fixed by $\tau$ by \namedref{Lemma}{lem:unitstar}.
It is nonzero in $B_K$ and accounts for the entire kernel there.
In (a) the kernel remains zero.

\emph{The additional $S$-unit.}
The valuation map on $\OO_{K,S}^\times$ has kernel $\OO_K^\times$
and image a subgroup of $\Z$ containing
$v_{\mathfrak p}(31)=32$. The image is free of rank one, say $b\Z$ with $b>0$ dividing
$32$. Choosing a preimage of $b$ splits the valuation sequence.
In the extra cyclic factor the class of $31$ has coordinate
$32/b\not\equiv0\bmod5$. Reduction modulo fifth powers therefore
adds exactly one dimension, generated by $31$. In particular an
ordinary unit that is a fifth power of an $S$-unit is already a
fifth power of an ordinary unit.

It remains to check that adjoining this class creates no local
relation. On units of an unramified extension of $\Q_5$, the kernel
of $\ell_v$ consists of fifth powers. Indeed the roots of unity of
order dividing $|k_v|-1$ are fifth powers, and on $1+5\OO_{K_v}$
the logarithm identifies fifth powers with $1+25\OO_{K_v}$.
If $31^j u$ for an ordinary unit $u$ is a fifth power at every
$v\mid5$, the product of its local norms is a fifth power in
$\Q_5$. The decomposition $K\otimes\Q_5=\prod_{v\mid5}K_v$
identifies that product with the global norm
$31^{32j}N_{K/\Q}(u)=\pm31^{32j}$. Its fourth power must be $1$
modulo $25$, whereas
\[
 31^{128j}\equiv(1+5)^{128j}\equiv1+5\cdot128j\pmod{25}.
\]
Thus $5\mid j$. The kernels already obtained for ordinary
units are therefore the full kernels on $\U_K$. Since $2$ is
invertible modulo $5$, the plus and minus eigenspaces meet trivially,
which proves the last assertion in (b).

\emph{Dimension of the negative eigenspace.}
Put $M=K^{\langle\tau\rangle}$. Its embeddings are the pairs of
embeddings of $K$ interchanged by $\tau$. Label the latter by
$\Z/32\Z$ using a generator of $G$, with origin a real embedding.
Complex conjugation acts by $j\mapsto-j$ and $\tau$ by $j\mapsto j+16$,
so the embeddings of $M$ are indexed by $\Z/16\Z$ with conjugation
$j\mapsto-j$. Exactly two are real, giving signature $(2,7)$.
There is still one place over $31$ by total ramification.
Write $\U_M$ for the units of $\OO_M[1/31]$ modulo fifth powers.
Dirichlet's theorem and the valuation at that place therefore give
$\dim_{\F_5}\U_M=2+7-1+1=9$. Extension identifies $\U_M$ with
$\U_K^+$, since norm after extension is multiplication by two and
extension after norm is $1+\tau$. Thus $\dim\U_K^-=17-9=8$.
Localization commutes with the projector $(1-\tau)/2$ and is
injective on its image, so $\dim\Sigma^-=8$ as well.
\end{proof}

In particular, in the rows $D=-7,-8,-19$ the local vanishing in
\namedref{Lemma}{lem:unitwitness} gives $r_L\le30$ before any
matrix is formed. Finding $30$ independent rows suffices. The
explicit weighted sums in Sections~\ref{sec:split5} and~\ref{sec:inert5}
also check the identification of the line labels with $G$.

\section{Marked residue discs and the value of the modular unit}\label{sec:marked}

The unit calculation gives a linear space in which every global
Kummer value must lie. To use this restriction we need a simultaneous
description of the local values of a candidate point. A single
isomorphism on torsion ties the markings at all places together.
We first describe this constraint and then express the resulting
values in the coefficients of a Weierstrass equation. The distinction
between the value of $f$ and its class modulo fifth powers will matter
when we identify points on the supersingular fibre.

\subsection{The common special fibre}
Throughout this section $E/\Q$ has CM by an order in $F$, the
prime $31$ is inert in $F$, and $E$ has good reduction at $5$.
Keep the fields $K,L$ and the distinguished line $C_0$ of
\namedref{Lemma}{lem:lines}. Fix an embedding of $\overline\Q$ in
$\overline\Q_5$. A marking is a cyclic subgroup of order $31$.
We first determine what can be inferred about reduction before any
choice of a Weierstrass equation for the target.

\begin{lemma}[Good reduction of the target]\label{lem:good}
If $A/\Q$ and $A[31]\simeq E[31]$, then $A$ has good reduction at $5$
and $a_5(A)=a_5(E)$.
\end{lemma}
\begin{proof}
For an elliptic curve $H$ write
$T_{31}(H)=\varprojlim_n H[31^n]$ with transition maps $[31]$.
The good reduction criterion \cite[Theorem~1]{ST} makes $T_{31}(E)$
unramified at $5$. Reduction modulo $31$ and transport of structure
give the same conclusion for $A[31]$. Suppose first
that $v_5(j(A))<0$. By Tate uniformization
\cite[V.5.3--5.4]{Silverman}, a twist by a character $\epsilon$ of
order dividing two has the form $\overline{\Q}_5^\times/q^{\Z}$
on geometric points, with $q\in\Q_5$ and $v_5(q)>0$. Choose a $31$st root of $q$. The elements
killed by $31$ are represented by $\zeta q^{a/31}$ for
$\zeta\in\mu_{31}$ and $a\in\Z/31\Z$. Taking the exponent $a$ gives
a well-defined Galois-equivariant map since changing the root or
acting on it by Galois only changes the factor in $\mu_{31}$.
The resulting exact sequence of local Galois modules is
\[
 0\longrightarrow\mu_{31}\longrightarrow A[31]\otimes\epsilon
       \longrightarrow\Z/31\Z\longrightarrow0 .
\]
An arithmetic Frobenius lift $g$ acts on the outer terms by $5$
and $1$. Its trace on $A[31]$ is $6\epsilon(g)$ modulo $31$,
regardless of the extension class. Neither sign occurs in the
Hasse interval $[-4,4]$ for $a_5(E)$, even modulo $31$, because
$2\sqrt5<5$ and $6+4<31$ \cite[Theorem~V.1.1]{SilvermanAEC}.

Thus $j(A)$ is integral and $A$ has potentially good reduction
\cite[VII, Proposition~5.5]{SilvermanAEC}. In this case
inertia has finite image on the Tate module
$T_{31}(A)$ by \cite[Theorem~2(i)]{ST}.
This image lies in $1+31M_2(\Z_{31})$. To see that the latter group
has no torsion, write a nonidentity element as $I+31^sM$ with $s\ge1$
and $M$ nonzero modulo $31$. Raising to an exponent prime to $31$
leaves the valuation of the difference from $I$ equal to $s$.
Raising to $31$ increases it to $s+1$ by the binomial expansion.
No positive power is the identity. Thus inertia acts trivially, and
the N\'eron--Ogg--Shafarevich criterion \cite[Theorem~1]{ST}, applied
over $\Q_5$ with auxiliary prime $31\ne5$, gives good reduction
over $\Q_5$ itself. The traces now agree modulo $31$. Their difference
has absolute value at most eight, so they are equal.
\end{proof}

\begin{definition}[A marked family]\label{def:marked}
Let $B_t$ be a short Weierstrass equation over $\Z_5[[t]]$ whose
discriminant is a unit, with fibre $\widetilde B$ at $(5,t)$.
A marked family consists of $B_t$ and the lift of a line of
$\widetilde B[31]$ over a residue extension on which the line is
defined. For each residue field $k_v$ this lift, when defined, is
taken over $\OO_v[[t]]$. A specialization in the disc is made at
$t\in5\Z_5$.
\end{definition}

\begin{prop}[One label at all places]\label{prop:label}
Let $\pi$ denote $5$-Frobenius on $\widetilde E[31]$. Suppose
$a_5(E)\in\{0,\pm1,\pm2,\pm4\}$. Fix an identification of $A$
over $\Q_5$ with a specialization $B_t$ of a marked family and
a Frobenius-equivariant isomorphism
$\beta:\widetilde E[31]\to\widetilde B[31]$.
For a congruence $\iota:E[31]\to A[31]$ put $P=(A,\iota C_0)$.
Then $P\in X(K)$. Write $P_{C'}$ for its image under the embedding
of $K$ indexed by the reduction $C'$ of a translate of $C_0$.
One common label $\alpha$ suffices in
\begin{equation}\label{eq:label}
 P_{C'}=(B_t,\ \text{lift of }\beta\alpha C'),\qquad
 \alpha\in G_\pi:=\F_{31}[\pi]^\times/\F_{31}^\times ,
\end{equation}
simultaneously for all $32$ embeddings of $K$.
The group $G_\pi$ has order $32$. Using all its elements tests
both square classes of Weil multiplier.
\end{prop}
\begin{proof}
The stabilizer of $C_0$ preserves $\iota C_0$, giving the claimed
rationality. By \namedref{Lemma}{lem:lines} the embeddings of $K$ correspond
to all translates of the line. For the passage from a full
level structure to a cyclic subgroup over a field of degree at
most $p+1$, compare the level-$11$ construction of Freitas,
Naskr\k{e}cki and Stoll \cite[Section~7.2]{FNS}. Here we work
with the entire orbit of subgroups, even if distinct subgroups
produce a common coarse point. Since $31$ is invertible over
$\Z_5$, the $31$-torsion is finite \'etale. Specialization therefore identifies
the geometric $31$-torsion with that of the special fibre and respects
the Frobenius action and the Weil pairing. Finite \'etale schemes over
the complete local ring $\OO_v[[t]]$ are equivalent to those over its
residue field \cite[Tags 04GM and 04GK]{StacksLift}. The equivalence
respects products, and full faithfulness lifts the group law and
the inclusion of a subgroup along with the underlying schemes.
This gives the uniqueness of
the lifted subgroup, even when its individual generators require
a larger unramified field.

Let $\widetilde\iota$ be the congruence transported to special fibres.
Then $\beta^{-1}\widetilde\iota$ commutes with $\pi$. The discriminant
of the characteristic polynomial $X^2-a_5(E)X+5$ is one of
$-20,-19,-16,-4$. Their residues $11,12,15,27$ all have fifteenth
power $-1$ modulo $31$, so the polynomial is irreducible. Therefore a nonzero
vector and its image under $\pi$ form a basis. An endomorphism
commuting with $\pi$ is determined by its value on that vector and
is a polynomial of degree at most one in $\pi$. The centralizer
algebra is the field of $31^2$ elements. Taking the class of
$\beta^{-1}\widetilde\iota$ modulo scalars gives $\alpha$ in
\eqref{eq:label}. We take the centralizer in the linear group before
passing to the quotient by scalars. In particular, when $a_5(E)=0$,
a map conjugating $\pi$ to $-\pi$ would commute projectively with
$\pi$ but could not come from this linear isomorphism.

More explicitly, extend an embedding of $K$ to an automorphism
$g$ of $\overline\Q$ followed by the fixed embedding into
$\overline\Q_5$. The transported subgroup is
$g(\iota C_0)=\iota(gC_0)$. Its reduction is
$\widetilde\iota C'$ for $C'=\widetilde{gC_0}$. The equation for
$A$ and the two identifications used to define
$\beta^{-1}\widetilde\iota$ are unchanged. Uniqueness of the lift
now gives the asserted equality at every embedding. Distinct
labels may represent the same coarse point when its underlying
curve has extra automorphisms.

In bases with the same value of the Weil pairing the multiplier is
the determinant. Indeed, if $P_1,P_2$ form a basis and the images
have coordinates $(a,b),(c,d)$ in the other basis, bilinearity
and alternation give pairing $e_{31}(P_1,P_2)^{ad-bc}$. A scalar changes it by a square. Multiplication in
the quadratic field has determinant the norm, which is onto
$\F_{31}^\times$ because the multiplicative group is cyclic. The
quotient by scalars has order $960/30=32$ and both square classes
occur. The fixed identification $\beta$ multiplies all determinants
by the same nonzero factor. For an identification induced by an
isogeny this factor is its degree modulo $31$, by compatibility
of the pairing with the dual isogeny \cite[Chapter~III, \S8]{SilvermanAEC}. This explains why
a change of special fibre does not remove a type of congruence.
\end{proof}

\subsection{A formula with no choice of sixth root}
The quotient curve determines $f^6$ immediately from discriminants.
For the Kummer map this suffices since $6\equiv1\bmod5$. To recover
the actual value of $f$ we compute a second expression of coprime
exponent from the kernel of the isogeny.

\begin{prop}[Evaluation on a short model]\label{prop:fclosed}
Let $B:y^2=x^3+ax+b$ be nonsingular in characteristic zero and
let $C'$ be a line
of $B[31]$. Equip $B/C'$ with the normalized equation of
V\'elu \cite{Velu}, so the pullback of the invariant differential
is the original differential. Put
\[
 h_{C'}(T)=\prod_{Q\in(C'\setminus\{0\})/\{\pm1\}}(T-x(Q)).
\]
For the modular unit $f$ of \namedref{Lemma}{lem:unit31} we have
\begin{equation}\label{eq:f6}
 f(B,C')^6=31^{12}\,\frac{\Delta(B)}{\Delta(B/C')},\qquad
 f(B,C')=31^{2}\,\frac{\operatorname{disc}(h_{C'})\,\Delta(B/C')}{\Delta(B)^{36}}.
\end{equation}
These identities hold in characteristic zero and specialize at $5$
for a good integral model with a lifted marking.
\end{prop}
\begin{proof}
\emph{Normalization of the quotient.}
For use in both identities the quotient coefficients are
\[
 a'=a-5\sum_{Q\ne0}(3x(Q)^2+a),\qquad
 b'=b-7\sum_{Q\ne0}(5x(Q)^3+3ax(Q)+2b),
\]
where the sums run over all thirty nonzero elements of $C'$.
Here $\Delta(B)=-16(4a^3+27b^2)$ and the same formula with
$a',b'$ gives $\Delta(B/C')$.

We derive the coefficients to specify the convention in
\cite{Velu}. Over $\mathbb C$ use the local variable $u$ with
$du=dx/(2y)$ and $u=0$ at the origin. The functions $x(u)$ and
$y(u)=x'(u)/2$ satisfy
\[
 x''=6x^2+2a,\qquad
 x(u)=u^{-2}-\tfrac a5 u^2-\tfrac b7 u^4+O(u^6).
\]
Indeed, if $x=u^{-2}+c_0+c_2u^2+c_4u^4+O(u^6)$, the coefficients
of $u^{-4},u^{-2},u^0$ in $(x')^2=4(x^3+ax+b)$ give
$12c_0=0$, $-8c_2=12c_2+4a$ and $-16c_4=12c_4+4b$, in turn.
Here $x$ is even because negation preserves abscissas. On the quotient the
normalized abscissa pulls back to
\[
 x(u)+\sum_{Q\in C'\setminus\{0\}}\bigl(x(u+Q)-x(Q)\bigr).
\]
Indeed this function is invariant under translation by $C'$, has
only a double pole at the quotient origin and has constant term
zero there. Its leading coefficient and constant term determine
the normalized abscissa uniquely, since the difference would be
a holomorphic function vanishing at the origin. The contribution
at $u^2$ from $Q$ is $x''(Q)/2=3x(Q)^2+a$. At $u^4$ it is
\[
 \frac{x^{(4)}(Q)}{24}
 =\frac{x'(Q)^2+x(Q)x''(Q)}{2}
 =5x(Q)^3+3ax(Q)+2b .
\]
Comparing with the Laurent series for the quotient gives both
coefficients. The same derivation works for the order-two kernels
used in \namedref{Section}{sec:split5}, where the single nonzero
point is counted once.

\emph{The two powers of the modular unit.}
By complex uniformization \cite[Chapter~VI, \S5]{SilvermanAEC}
choose periods $1,z$ up to homothety, with $C'$ generated by
$1/31$. Such a basis exists because elementary matrices generate
$\mathrm{SL}_2(\F_{31})$, lift to integral elementary matrices
and act transitively on the lines. For the lattice $\Z+z\Z$ the
functions $x=\wp$, $y=\wp'/2$ give $a=-g_2/4$, $b=-g_3/4$, with
$g_2,g_3$ the Weierstrass invariants. Thus
\[
 \Delta(B)=g_2^3-27g_3^2=(2\pi)^{12}\eta(z)^{24}
\]
by Jacobi's formula \cite[Theorem~C.12.5]{SilvermanAEC}. The quotient
lattice is $31^{-1}(\Z+31z\Z)$, with the differential unchanged.
Scaling a lattice by $\gamma$ scales the discriminant by
$\gamma^{-12}$. Hence
$\Delta(B/C')=31^{12}(2\pi)^{12}\eta(31z)^{24}$ in these coordinates.
A common homothety cancels in the ratio and gives the first formula
by \namedref{Lemma}{lem:unit31}.

For the second formula the discriminant of the fifteen
abscissas has weight $2\cdot15\cdot14=420$, since each abscissa
has weight two and each of the $\binom{15}{2}$ differences is
squared. Thus $\operatorname{disc}(h_{C'})/\Delta(B)^{35}$ has weight
zero. It is algebraic on the full level curve by construction from
torsion coordinates. A change of basis preserving $C'$ permutes
the unordered pairs in the product, so the ratio descends to a
rational function on the compact modular curve $X$. It
has neither zero nor pole on the open curve, since the abscissas are
distinct there. At the cusp $\infty$ put $\zeta_{31}=\exp(2\pi i/31)$
and write
$z_a=\zeta_{31}^a+\zeta_{31}^{-a}$ for $1\le a\le15$.
As $\operatorname{Im}z\to\infty$, the partial fraction expansion
of $\wp$ gives $\pi^2/\sin^2(\pi a/31)$ up to a common additive
constant, or $-(2\pi i)^2/(2-z_a)$ up to that constant.
Indeed, grouping the absolutely convergent series of differences
by the coefficient of $z$ in the period lattice gives, up to the
constant independent of $u$,
\[
 \sum_{n\in\Z}\sum_{m\in\Z}(u-m-nz)^{-2}
 =\sum_{n\in\Z}\frac{\pi^2}{\sin^2(\pi(u-nz))}.
\]
For $u=a/31$ the terms with $n\ne0$ are
$O(\exp(-2\pi |n|\operatorname{Im}z))$ as $\operatorname{Im}z$
tends to infinity, so their sum tends to zero. The term with $n=0$
gives the stated value since $4\sin^2(\pi a/31)=2-z_a$.

Here is a direct check of the cyclotomic discriminant
\cite{Washington}. Write
$\Phi_{31}(X)=\prod_{a=1}^{15}(X^2-z_aX+1)$.
Evaluation at $1,-1$ gives $\prod_a(2-z_a)=31$ and
$\prod_a(2+z_a)=1$. The absolute discriminant of $\Phi_{31}$
is $31^{29}$, by multiplying the derivatives
$31\zeta^{-1}/(\zeta-1)$ over the nontrivial roots $\zeta$.
For two different quadratic factors the resultant is
$(z_a-z_b)^2$, by evaluation at the reciprocal pair of roots of
the first. Hence
\[
 31^{29}=\prod_a(4-z_a^2)\prod_{a<b}(z_a-z_b)^4
         =31\left(\prod_{a<b}(z_a-z_b)^2\right)^2 .
\]
The discriminant of the real numbers $z_a$ is thus $31^{14}$.
Replacing the
roots by reciprocals of $2-z_a$ divides this by $31^{28}$.
Each of the fifteen factors occurs in fourteen pairwise differences,
and the discriminant squares those differences. The factor
$(2\pi i)^{420}$ cancels against the leading differential factor
in $\Delta(B)^{35}$. Consequently the leading coefficient of the ratio above is
$31^{-14}$ and the pole order is $35$. Dividing by $f^7$ removes
that pole because $f=q^{-5}(1+O(q))$. The divisor of the quotient
is supported at the other cusp alone. It has degree zero, so
the quotient is constant with value $31^{-14}$. We obtain
\begin{equation}\label{eq:fclosed}
 \operatorname{disc}(h_{C'})=31^{-14}f(B,C')^7\Delta(B)^{35}.
\end{equation}
Dividing the seventh power by the sixth yields
\[
 f=\frac{31^{14}\operatorname{disc}(h_{C'})}{\Delta(B)^{35}}
       \frac{\Delta(B/C')}{31^{12}\Delta(B)},
\]
which gives the second identity of \eqref{eq:f6}. This step fixes the
constant as well as the sign. The identities descend from the
complex modular curve because the rational functions involved
are defined over $\Q$. At $5$ the isogeny is \'etale, both
discriminants are units and the fifteen reduced abscissas remain
distinct. Thus these identities specialize and hold in families.
\end{proof}

\begin{cor}[The first variation]\label{cor:firstvariation}
For a marked family write $w(t)=f(B_t,C'_t)^6$ and fix a place
$v\mid5$ where the marking is defined. If $k\in\Z_5$, then
\[
 \ell_v(f(B_{5k},C'_{5k}))=\ell_v(w(0))-
 \bar k\,\overline{w'(0)/w(0)} .
\]
Translation by a parameter in $5\Z_5$ does not change the slope.
\end{cor}
\begin{proof}
The quotient discriminant is a unit in $\OO_v[[t]]$.
Modulo $25$ we have $w(5k)/w(0)=1+5k\,w'(0)/w(0)$.
Use \namedref{Lemma}{lem:twologs} on this principal unit and note that
multiplication by six is the identity in $k_v$. Translation within
the disc does not change the reductions of the value or its derivative.
The sixth power therefore suffices for local Kummer classes, whereas
the second formula in \eqref{eq:f6} also locates the reduced point.
\end{proof}

\section{Ordinary reduction at five and the Gaussian twists}\label{sec:split5}

When $5$ splits in the CM field, the involution $\tau$ fixes every
place above $5$ of the field of a line. This allows us to use the
localized units twice. First we test the value of the modular unit on
a marked curve. Then we test the difference between the first variations
at two markings exchanged by $\tau$. The second test will determine a
parameter in an entire residue disc. To treat quartic twists we will
carry out both tests on unordered pairs of markings.

\subsection{Models and markings}\label{ordinary:lines}

In this section $B$ without a subscript denotes the constant
coefficient of a short equation. We write $\mathcal E(a,B)$ for
the nonsingular curve $y^2=x^3+ax+B$. A subscript on $B_v(t)$
continues to indicate the local divisor class of
\namedref{Definition}{def:disc}.

The trace at $5$ will select the special fibres. It leaves two
different isomorphism classes in one case, so we specify the
identification of their torsion before assigning labels. This
also explains why two reference curves with the same reduction
can lead to different global restrictions.

\begin{definition}[The five reference curves]\label{def:ordinarymodels}
We use the curves
\[
 E_c=\mathcal E(c,0)\quad(c\in\Q^\times),\qquad
 D_\pm=\mathcal E(-44,\pm112),\qquad
 E_{[-19]}\colon y^2+y=x^3-38x+90 .
\]
Completing the square gives $\mathcal E(-38,361/4)$ for the last
curve. We write $i$ for a square root of $-1$ and also for the
automorphism $(x,y)\mapsto(-x,iy)$ of $E_c$. The five reference curves
for the calculations with single lines are $E_3,E_2,E_1,E_6$ and
$E_{[-19]}$. Their CM fields are $\Q(i)$ in the first four cases and
$\Q(\sqrt{-19})$ in the last, as seen from their invariants in
\namedref{Table}{tab:D}. For the model of CM discriminant $-19$ see also
the elliptic curve tables in \cite{LMFDB}.
\end{definition}

\begin{lemma}[Ordinary reductions and their normalizations]\label{lem:ordinarytrace}
Let $E$ be a reference curve and $\iota:E[31]\to A[31]$ a Galois
module isomorphism. Over $\Q_5$ the curve $A$ has a model
$\mathcal E(a_*,B_*+t)$ with $t\in5\Z_5$, in one of the following rows.
The third column lists all the short reductions before normalization.
\[
\begin{array}{cccc}
 E & a_5 & (a,B)\bmod 5 & (a_*,B_*)\\ \hline
 E_3 & -4 & (3,0) & (3,0)\\
 E_2 & 4 & (2,0) & (2,0)\\
 E_1,E_6 & 2 & (1,0),(1,2),(1,3) & (1,0),(1,2)\\
 E_{[-19]} & -1 & (2,1),(2,4) & (-38,361/4)
\end{array}
\]
In each family there is a fixed Frobenius-equivariant identification
of the $31$-torsion of the reference reduction with that of the
target reduction.
\end{lemma}
\begin{proof}
All five reference discriminants are units at $5$.
\namedref{Lemma}{lem:good} gives good reduction and equality of the traces.
Completing the square and removing the quadratic term of the
cubic are integral changes at $5$ since $2$ and $3$ are units.
They put a good Weierstrass model in short form with unit
discriminant \cite[Chapter~III, \S1]{SilvermanAEC}.
For $a,B=0,\ldots,4$ discard $4a^3+27B^2=0$ in $\F_5$ and compute
\[
 -\sum_{x=0}^4\left(\frac{x^3+ax+B}{5}\right).
\]
Indeed each $x$ contributes one plus the Legendre symbol to
the affine count and the point at infinity contributes one more.
For clarity, in the order $B=0,1,2,3,4$, the five rows of this
calculation, with a dash for a singular equation, are
\[
 \begin{pmatrix}
 -&0&0&0&0\\
 2&-3&2&2&-3\\
 4&-1&-&-&-1\\
 -4&-&1&1&-\\
 -2&-2&3&3&-2
 \end{pmatrix}.
\]
The coordinate change $(x,y)\mapsto(u^2x,u^3y)$ changes the
coefficients to $(u^4a,u^6B)$. A fourth root of unity with square
$-1$ changes the sign of $B$. In the third row this takes
$3$ to $2$ and in the fourth row it takes $1$ to $4=361/4\bmod5$.
Since $a$ is a unit and $a_*/a\equiv1\bmod5$, Hensel's lemma
applied to $u^4-a_*/a$ at $u=1$ provides $u\in1+5\Z_5$
setting the first coefficient equal to $a_*$ and preserving
the reduction of the second.
In particular the fourth root of $1/6$ congruent to $1$ normalizes
$E_6$ without changing any reduced marking.

Use the identity on coincident special fibres. For the family
$(1,2+t)$ take the quotient of $\mathcal E(1,0)$ over $\F_5$ by the
point $(3,0)$. In V\'elu's formula \cite{Velu} the derivative of the
cubic at $3$ is $28$, and the map on the affine open is
\[
 (x,y)\longmapsto
 \left(x+\frac{28}{x-3},\ y\left(1-\frac{28}{(x-3)^2}\right)\right).
\]
Its target coefficients reduce to
$(1-5\cdot28,-7\cdot3\cdot28)=(1,2)$ in $\F_5$.
For a direct check, put $X=x+28/(x-3)$ and
$Y=y(1-28/(x-3)^2)$. The identity
$Y^2-X^3-X-2=0$ follows after multiplying by $(x-3)^4$ and
substituting $y^2=x^3+x$ in characteristic five. The poles of $X$
are the origin and $(3,0)$, both of order two. As the target
abscissa has a double pole at its origin, the induced map of
smooth projective curves has degree two and preserves the origin.
The map is defined on every nonzero point of order $31$ and is an
isomorphism on $31$-torsion since it has degree two. Its coefficients
are rational over $\F_5$, which proves Frobenius equivariance.
\end{proof}

\begin{definition}[Projective labels and their product]\label{def:ordinarylabels}
Let $\pi$ be arithmetic Frobenius on the reference $31$-torsion
over $\overline{\F}_5$. With $a_5$ as above use the rule
$\pi^2=a_5\pi-5$ and set
\[
 \upsilon_j=1+j\pi\quad(0\le j<31),\qquad \upsilon_{31}=\pi .
\]
Label multiplication $r\star j$ and inversion $r^\vee$ refer to the
classes of $\upsilon_r \upsilon_j$ and $\upsilon_r^{-1}$ modulo $\F_{31}^\times$. Thus
$0$ is the identity label. Choose a nonzero point $U$ of order
$31$ on the reference reduction and put $L_j=\langle \upsilon_jU\rangle$.
For the selected row of \namedref{Lemma}{lem:ordinarytrace} let $P_j(B)$
be the point of $X$ represented by $\mathcal E(a_*,B)$ with the
lift of the image of $L_j$ under the specified identification.
Here $B-B_*$ is the variable of the formal family. The identification
is applied \emph{after} the multiplier on the source.
\end{definition}

\begin{lemma}[Frobenius orbits and the common label]\label{lem:ordinaryorbits}
The $L_j$ are all the lines. In each row below $m$ is the projective
order of $\pi$, the $j_v$ are representatives for its orbits, and
$j_{\tau}$ is the label of $\tau$. The two columns of powers give
coefficients in the basis $1,\pi$ modulo $31$.
\[
\begin{array}{c|rr|cc|c|c}
 E&a_5&m&\pi^{m/2}&\pi^m&(j_v)_{v\mid5}&j_{\tau}\\ \hline
 E_3&-4&16&(21,26)&(6,0)&0,2&16\\
 E_2&4&16&(21,5)&(6,0)&0,2&15\\
 E_1,E_6&2&16&(18,13)&(6,0)&0,3&30\\
 E_{[-19]}&-1&8&(20,9)&(26,0)&0,3,5,7&2
\end{array}
\]
For the point $(A,\iota C_0)$ over $K=\Q(C_0)$ the local points
at these representatives are $P_{r\star j_v}(B_*+t)$ for one label
$r$ and one $t$. Under $\tau$ the label becomes $j_{\tau}\star r$.
All $32$ labels together account for both Weil multiplier classes.
\end{lemma}
\begin{proof}
The discriminants $a_5^2-20$ are $-4,-16,-19$, all nonsquares
modulo $31$. Hence $U,\pi U$ form a basis, and a linear endomorphism
commuting with $\pi$ is determined by its value on $U$. The
centralizer algebra is the field $\F_{31}[\pi]$. Since $5$ splits
in $F$, Frobenius commutes with the reduced CM action. The action of $\OO_F/31$ on the reduction is faithful by
specialization on $31$-torsion. It lies in this centralizer,
and both algebras have dimension two over $\F_{31}$. They
therefore agree, so $G_\pi$ of \eqref{eq:label} identifies with $G$. Its regular action on lines
gives the assertion about $L_j$. In coordinates the multiplication is
\[
 (u,v)(w,z)=(uw-5vz,uz+vw+a_5vz).
\]
Dividing by the first coordinate when it is nonzero gives the
label as the second coordinate, and a zero first coordinate gives
label $31$. Repeated multiplication by $(0,1)$ gives the powers
in the table. For instance, at trace $-4$ the successive squares
of $(0,1)$ are $(26,27),(7,7),(21,26),(6,0)$, and
$26/21=16$ in $\F_{31}$. Since $m$ is a power of two, a nonscalar
half power and a scalar full power prove the projective order.
Both $6$ and $26$ have cube $-1$ and square different from $1$
modulo $31$. A linear power giving the identity must be a multiple
of $m$ with quotient divisible by six. Thus the linear orders
are $96$ and $48$.
Starting at the least unused label and removing its $m$ successive
Frobenius translates gives the listed representatives.

By \namedref{Lemma}{lem:lines} these orbits give the completions of $K$,
all unramified of degree $m$. The unique involution of $G$ is the
class of $\pi^{m/2}$, so it fixes each place and shifts the marking
by $j_{\tau}$. For the Gaussian traces $-4,4,2$ this is the class of
$\pi+2,\pi-2,(\pi-1)/2$, respectively. In each case the indicated
element squares to $-1$ and represents the class of $i$.
The transported map on the special fibres, composed with
the inverse of the fixed identification, commutes with $\pi$.
Formula~\eqref{eq:label} now gives one label at all embeddings,
because they vary the source line while keeping $\iota$ fixed.
The determinant of $u+v\pi$ is $u^2+a_5uv+5v^2$. It is the norm
of a quadratic finite field extension and is surjective on units.
Scalars change it by squares. Thus sixteen classes give each
square class, also after composition with any fixed identification.
\end{proof}

\subsection{The local unit matrices}

All the ranks below concern vectors of total length $32$ over
$K$ and $64$ over $L$. To compare the rows for units and for
candidate points, we use one field containing generators of all
the reduced lines. We specify both the basis and a choice of
generator, so that individual minors can be checked without a
choice of splitting field or ordering of roots.

\begin{lemma}[Lifts and quotient coefficients]\label{lem:ordinaryarithmetic}
The following finite arithmetic computes the evaluations on the
marked families modulo $25$ and $125$. For $1\le e\le3$ put
\[
 \mathfrak R_e=(\Z/5^e\Z)[T]/(T^{96}+T^{48}+2).
\]
All the reduced generators can be taken in $\mathfrak R_1$, and abscissas
of generators of their lifted lines can be computed in $\mathfrak R_e$.
For a point on $\mathcal E(a,B)$ generating a lifted line, write
$x_n$ for the abscissa of its $n$-fold multiple. With
$s_d=\sum_{n=1}^{15}x_n^d$, the coefficients of the normalized
quotient are
\[
 a'=a-10(3s_2+15a),\qquad B'=B-14(5s_3+3as_1+30B).
\]
Consequently \eqref{eq:f6} computes the required sixth power
using just these coefficients and the discriminant formula.
\end{lemma}
\begin{proof}
For $p(T)=T^{96}+T^{48}+2$ over $\F_5$, successive fifth powers
of $T$ reduced by $T^{96}=-T^{48}-2$ give $T^{5^{96}}=T$ modulo
$p$. The Euclidean algorithm gives
$\gcd(p,T^{5^d}-T)=1$ for $d=32,48$. The first identity implies that $p$ divides the separable
polynomial $T^{5^{96}}-T$, so every factor
degree divides $96$. Every proper divisor of $96$ divides $32$
or $48$, and the two gcd computations exclude both possibilities.
Thus $p$ is irreducible. The ring $\Z_5[T]/(p)$ is finite free
and \'etale over $\Z_5$ with this residue field, hence is the
degree-$96$ unramified integer ring. Its reduction modulo $5^e$
is $\mathfrak R_e$. The linear
orders in \namedref{Lemma}{lem:ordinaryorbits} show that all the torsion
is rational over $\mathfrak R_1$. For example, to obtain $U$ one can take
a root of the $31$-division polynomial and either ordinate of the
resulting point. Changing $U$ translates the whole list of lines by
one multiplier, so it permutes the embeddings and possibly changes
their Frobenius representatives. This changes the local coordinates
simultaneously for the unit and point evaluations. It preserves every
rank and membership test below.

Here are explicit abscissas for the numerical minors in this
section. In each row let
$x(U)=T^d\sum_{i=0}^{23}e_iT^{4i}\in\mathfrak R_1$, with the digits
$e_i$ read from left to right, and choose either ordinate.
\begin{equation}\label{eq:ordinaryseed}
\begin{array}{c|r|l}
 E&d&e_0e_1\cdots e_{23}\\ \hline
 E_3&2&410431341432032333301240\\
 E_2&2&312023340422234122104011\\
 E_1,E_6&2&110332101241101332214443\\
 E_{[-19]}&0&134341212312033433000221
\end{array}
\end{equation}
For each of the four rows, raising $x(U)^3+ax(U)+B$ to
$(5^{96}-1)/2$ gives $1$. In the recurrence below the denominators
for $n\le15$ are nonzero and $x_{16}-x_{15}=0$ modulo $5$.
These tests use only the reduction $T^{96}=-T^{48}-2$.
They certify the order since $[16]U=[15]U$ would give $U=0$,
whereas $[16]U=-[15]U$ gives $[31]U=0$. Changing the sign of $U$
changes the signs of both basis vectors and leaves every line
unchanged.

Lift the abscissa arbitrarily and solve for the ordinate by Hensel's
lemma, since $2y$ is a unit. The $31$-fold multiple of the lift
reduces to the origin. In the formal group, multiplication by five
has linear term $5X$ and all remaining terms have degree at least
two. It takes the $d$th congruence subgroup into the $(d+1)$st for
$d\ge1$. Multiplying the lift by $5^{e-1}$ thus gives a point
killed by $31$ whose reduction still generates the prescribed line,
since $31$ is prime to $5$. Denote the resulting generator by $P$.
The tangent formula, followed by addition and subtraction of the
generator, gives
\[
\begin{aligned}
 x_2&=\frac{x_1^4-2ax_1^2-8Bx_1+a^2}{4(x_1^3+ax_1+B)},\\
 x_{n+1}&=\frac{2((x_1+x_n)(x_1x_n+a)+2B)}{(x_1-x_n)^2}
              -x_{n-1}\qquad(2\le n\le15).
\end{aligned}
\]
Write $y_n$ for the ordinate of $[n]P$. For the first equality
subtract $2x_1$ from the square of the tangent slope
$(3x_1^2+a)/(2y_1)$ and replace $y_1^2$ by the cubic. For the
second equality the two secants give
\[
 \begin{aligned}
 x_{n+1}+x_{n-1}
 &=\frac{(y_n-y_1)^2+(y_n+y_1)^2}{(x_n-x_1)^2}-2(x_n+x_1)\\
 &=\frac{2\bigl(x_n^3+x_1^3+(x_n+x_1)a+2B
                  -(x_n+x_1)(x_n-x_1)^2\bigr)}{(x_n-x_1)^2}.
 \end{aligned}
\]
The two pure cubes cancel and the two mixed terms give
$x_1x_n(x_n+x_1)$ inside the parentheses.
None of the denominators vanishes on
reduction, since $[n]P\ne\pm P$ in the indicated range. One obtains
$x_{16}=x_{15}$ and $32\cdot15=480$ distinct reduced abscissas for
$n=1,\ldots,15$ across the lines. In V\'elu's formula \cite{Velu},
the contributions of $P$ and $-P$ together are $2(3x^2+a)$ and
$2(5x^3+3ax+2B)$ to the sums subtracted with factors $5$ and $7$.
Summing gives the asserted coefficients.

For each $m$ in \namedref{Lemma}{lem:ordinaryorbits} use the basis
$1,\theta_m,\ldots,\theta_m^{m-1}$ with $\theta_m=T^{96/m}$.
The element $\theta_m$ satisfies $X^m+X^{m/2}+2=0$. Its reduction
has degree at least $m$ since adjoining $T$ over it has degree at
most $96/m$, whereas $T$ has degree $96$ over $\F_5$. This proves
irreducibility of the degree-$m$ equation after reduction. Lifting
gives the unramified subring of degree $m$ modulo $5^e$. The line
products and the quotient coefficients belong to this subring
because Frobenius to the power $m$ permutes the points of the line,
and uniqueness of the lift preserves this permutation.
For a unit of
this subring, the exponent $5^{96}-1$ gives the same logarithm
modulo $5$ as $5^m-1$, since their quotient is $1$ modulo $5$.
Finally $\ell_v(f^6)=6\ell_v(f)=\ell_v(f)$ in characteristic five.
\end{proof}

\begin{prop}[The localized units at ordinary reduction]\label{prop:ordinaryunits}
For all five reference curves, $5\nmid h_K$ and $\loc$ is injective
on $\U_K^-$. Writing $\Sigma_K=\Sigma$ to specify the field, the localized space $\Sigma_K$ has dimension $17$
for the Gaussian curves and $16$ for $E_{[-19]}$.
\end{prop}
\begin{proof}
Use the products of \namedref{Definition}{def:lineproducts}. For
$E_c$ put $\mathcal W_s=\mathcal A\mathcal B^s$ for $s=\pm1$ and let
$\eta_c=1$ for $c=1,3$ and $\eta_c=-1$ for $c=2,6$.
For $E_{[-19]}$ set both products equal to $W$ and take sign $+1$.
Write $\eta$ for the applicable sign. For each $j$, let
$\widehat L_j$ be the lift of $L_j$ on the \emph{reference} model,
using $c=6$ itself when computing its units. For the Gaussian
embeddings use $i\equiv7\bmod25$. In the order of places in
\namedref{Lemma}{lem:ordinaryorbits} form the concatenations
\[
 q_s(r)=\left(
   \ell_v\left(\frac{\mathcal W_s(\widehat L_{r\star j_v})}
                     {\mathcal W_s(\widehat L_{j_v})}\right)
          \right)_{v\mid5}.
\]
All factors are units at $5$, since the auxiliary torsion and the
points of order $31$ have coprime orders preserved by reduction.
Since $5$ splits in $F$ and $L=KF$, each $v$ splits into two
places in $L$. For the first extension of each embedding, prescribe
the same embedding of $F$ as in the reduction of the CM action.
This is possible because $K\cap F=\Q$ and $[KF:K]=2$.
Such an extension acts on lines by a rotation carrying $C_0$
to the line reducing to $L_{j_v}$. It commutes with every
multiplier in $G$. Thus if $a\in G$ has label $r$, the embedded
line $aC_0$ reduces to $L_{r\star j_v}$. In particular the first
block of localizations of $U_a$ is exactly $q_1(r)$.

For the other extension precompose with the reflection $\sigma_0$
fixing $C_0$. It takes the multiplier to $a^{-1}$, whose label
is $r^\vee$, and conjugates the coefficients of the auxiliary
polynomial. It therefore changes the exponent of $\mathcal B$
from $1$ to $\eta$ in the Gaussian case. In the other case the
coefficients are rational. Order the columns by the two blocks of
extensions and within each block by $j_v$ as above.
By \namedref{Lemma}{lem:lineintegral} the rows over $L$ and the rows of
the norms over $K$ are therefore
\[
 \mathcal R_r=(q_1(r),q_\eta(r^\vee)),\qquad
 \mathcal N_r=q_1(r)+q_\eta(r^\vee),\qquad 1\le r\le31.
\]
The local logarithm of $31$ is the constant $4$ at each place,
as $31^4\equiv21\bmod25$ and $(5^m-1)/4\equiv1\bmod5$.
Let $\mathcal S$ have the $31$ rows $\mathcal N_r$ and this
constant row. Write $\Theta_K=\Theta$ as in
\namedref{Definition}{def:localspaces}. To adjoin $\Theta_K$ append, for each $v$, the
row with field element $1$ at $v$ and $0$ elsewhere.

Here is the elimination in terms of the entries, with all ranks over
$\F_5$. Evaluate the products in $\mathfrak R_2$ by \namedref{Lemma}{lem:ordinaryarithmetic},
replacing $y^2$ by $x^3-38x+361/4$ in the last case. For each
unit $w$ take the coefficients of $(w^{5^{96}-1}-1)/5$ modulo
$5$ in the indicated subfield basis. In the order $r=1,\ldots,31$
reduce a new row by the retained rows in increasing order of pivot
column, subtracting the entry in that column times the normalized
row. If nonzero, divide by its first nonzero entry and insert at
that pivot. Apply the same rule to the additional rows. The numbers
of pivots are
\[
\begin{array}{c|rrrr}
 E&(\mathcal R_r)_r&(\mathcal N_r)_r&\mathcal S&
                 \mathcal S\text{ with }\Theta_K\\ \hline
 E_3&31&16&17&17\\
 E_2&31&16&17&17\\
 E_1&31&16&17&17\\
 E_6&31&16&17&17\\
 E_{[-19]}&30&15&16&18
\end{array}
\]
We record square submatrices witnessing the ranks. Number columns
from zero in the concatenation order above, with powers increasing
within each place. For the matrix with rows $\mathcal R_r$ use
the first $31$ rows and the columns
$\{0,\ldots,32\}\setminus\{16,24\}$ in the Gaussian cases.
For $E_{[-19]}$ use the first $30$ rows and the columns
\[
 \bigl(\{0,\ldots,32\}\setminus\{12,16,20,24,28\}\bigr)
     \cup\{36,40\}.
\]
For $\mathcal S$ retain the original, unscaled row whenever
the elimination above adds a pivot, preserving the order of the rows.
Call the resulting matrix $H_E$, write $d_E$ for its row count
and put $J_E=\{0,\ldots,d_E-1\}$. Let $H_E[J_E]$ be its square
submatrix in columns $J_E$ and let $H_E[j]$ denote column $j$.
For the matrix with rows $\mathcal N_r$
delete the constant row of $H_E$ and take the first $16$ columns
in the Gaussian cases and columns $\{0,\ldots,15\}\setminus\{12\}$
in the remaining case. With the abscissas of \eqref{eq:ordinaryseed},
the determinants in increasing row and column order are
\begin{equation}\label{eq:ordinaryminors}
\begin{array}{c|rrrrr}
 &E_3&E_2&E_1&E_6&E_{[-19]}\\ \hline
 (\mathcal R_r)_r&2&4&2&2&2\\
 (\mathcal N_r)_r&1&1&2&1&1\\
 H_E[J_E]&3&3&1&3&4
\end{array}
\end{equation}
For example, to obtain the second line one may divide each pivot
row by its leading entry and subtract multiples below it. Multiply
the leading entries before division, with a change of sign for
each row exchange. This computes the determinant in $\F_5$.
The upper bounds for the first three columns also follow without
eliminating the remaining norm rows. There are only $31$ rows over
$L$. The space of ordinary units over $K$ has dimension $16$
modulo fifth powers by the signature $(2,15)$ and Dirichlet's
theorem. Adjoining $31$ adds at most one dimension. For the last
row these three bounds improve by one using the relation below
and the nonzero global unit class identified in
\namedref{Proposition}{prop:classno}(b).

For $E_{[-19]}$ the extra check is the vanishing of the following
weighted sum of the same entries before elimination,
\[
 \sum_{r=1}^{31}\chi_0(\upsilon_r)\mathcal R_r=0,\qquad
 \chi_0(u+v\pi)=
       \left(\frac{u^2-uv+5v^2}{31}\right).
\]
The norm formula identifies this as the quadratic character of
$G$. Rank $30$ shows that the relation spans the left kernel.

For the Gaussian curves apply Propositions~\ref{prop:reg}
and~\ref{prop:classno}(a). For $D=-19$ the field
$K_0=\Q(\sqrt{589})$ has class number one by
\namedref{Lemma}{lem:smallquadratic}. Thus the product $U_*$ of
\namedref{Proposition}{prop:classno}(b) is $\pm\varepsilon^{\pm9}$,
where $\varepsilon$ is a fundamental unit of $K_0$. Its nonzero
global class accounts for the single missing local direction
and is fixed by $\tau$. Part (b) gives the claimed injectivity on
the negative eigenspace. In both cases the norms and $31$ span
$\U_K$, so $\mathcal S$ has row space precisely $\Sigma_K$.
\end{proof}

\subsection{The first variation at a marked line}

We now compare two rows from a candidate family with the same
matrix $H_E$. The first row records its initial Kummer value,
and the second records the change in that value under a step of
five. Subtracting the conjugate of the second row from that row
will eliminate possible local translations by the cusp.

\begin{definition}[Kummer values and tangent rows]\label{def:ordinaryvectors}
For one of the families of \namedref{Lemma}{lem:ordinarytrace} put
\[
 V_{r,k}=\left(\ell_v\bigl(f^6(P_{r\star j_v}(B_*+5k))\bigr)
              \right)_{v\mid5},\qquad
 b_r=V_{r,1}-V_{r,0},\qquad k\in\F_5 .
\]
In evaluation we use any integral representative of $k$. A
subscript $r$ on $b_r$ always denotes a projective label, so
the resulting vector already has one block per place. Write
$d_r=\dim_{\F_5}(\Sigma_K+\F_5(b_r-b_{j_{\tau}\star r}))$.
\end{definition}

\begin{prop}[Membership and the tangent test]\label{prop:ordinarytests}
A congruence to the reference curve requires
$V_{r,k}\in\Sigma_K$ for its common label $r$ and $k=t/5\bmod5$.
\namedref{Table}{tab:cert} gives all such pairs and the value of $d_r$
for every label listed. If a $K$-rational reference point occurs
in the same marked family with that label and parameter $t_{\rm ref}$
in $5\Z_5$, then $t=t_{\rm ref}$.
\end{prop}

\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lcrrrclc@{}}
\toprule
$E$&$(a_*,B_*)$&$a_5$&$r_L$&$\dim\Sigma_K$&$k$&$r$&$d_r$\\
\midrule
$E_3$&$(3,0)$&$-4$&31&17&0&$0,1,16,21$&18\\
$E_2$&$(2,0)$&4&31&17&0&$0,10,15,30$&18\\
$E_1$&$(1,0)$&2&31&17&0&$0,1,10,30$&18\\
$E_1$&$(1,2)$&2&31&17&4&$1,10$&18\\
$E_6$&$(1,0)$&2&31&17&0&$0,1,10,30$&18\\
$E_6$&$(1,2)$&2&31&17&---&$\varnothing$&---\\
$E_{[-19]}$&$(-38,361/4)$&$-1$&30&16&0&$0,2$&17\\
\bottomrule
\end{tabular}
\caption{Membership and the projected first variation for single
lines when $5$ splits in the CM field. The identity label is $0$.
The column $r_L$ is the rank of the localized units over $L$.}
\label{tab:cert}
\end{table}

\begin{proof}
At each representative take the lifted line with label $r\star j_v$.
The quotient is smooth at $5$ since the kernel has order prime to
$5$. Formula~\eqref{eq:f6} thus gives an integral unit series in
$t=B-B_*$. If the series is $w(t)=w(0)(1+\beta t+O(t^2))$,
then $\ell_v(w(5k))=\ell_v(w(0))-k\bar\beta$, since
$5^m-1\equiv-1\bmod5$. This proves independence of the lift of $k$
and gives $V_{r,k}=V_{r,0}+kb_r$. The involution on places and
markings computed in \namedref{Lemma}{lem:ordinaryorbits} gives
$\tau b_r=b_{j_{\tau}\star r}$. When $B_*=0$ the scaling by a primitive
fourth root identifies $P_{j_{\tau}\star j}(B)$ with $P_j(-B)$ on $X$,
so here $\tau b_r=-b_r$. In the family through $2$ one must take
the difference of the two separately computed variations.

For precision, form two arrays indexed by $j=0,\ldots,31$ and
$k=0,1$ using the coefficients $a_*,B_*+5k$ in $\mathfrak R_2$. At each
entry compute $a',B'$ by \namedref{Lemma}{lem:ordinaryarithmetic} and take
the logarithm of
\[
 31^{12}\frac{4a_*^3+27(B_*+5k)^2}{4(a')^3+27(B')^2}.
\]
For fixed $r$ concatenate the entries at $r\star j_v$ in both
arrays. Subtract the first concatenation from the second to get
$b_r$. For $k=0,\ldots,4$ reduce $V_{r,0}+kb_r$ against the
pivots of $\mathcal S$ in \namedref{Proposition}{prop:ordinaryunits}.
The zero remainders among these $32\cdot5$ trials per family
give the two columns $k,r$ of \namedref{Table}{tab:cert}.
For a more explicit check, let $x[J_E]$ denote the entries of
a row in the columns used for $H_E[J_E]$ in
\eqref{eq:ordinaryminors}. The linear map
\begin{equation}\label{eq:ordinaryrem}
 \Pi_E(x)=x-x[J_E]H_E[J_E]^{-1}H_E
\end{equation}
has kernel $\Sigma_K$, since the subtracted row lies in $\Sigma_K$
and equals $x$ for $x\in\Sigma_K$. For each label compute the projected rows
$u_r=\Pi_E(V_{r,0})$ and $v_r=\Pi_E(b_r)$.
In every row $v_r\ne0$. At the first nonzero coordinate $i$ of
$v_r$, the equation $u_r+kv_r=0$ forces $k=-u_{r,i}/v_{r,i}$.
Checking $u_{r,j}v_{r,i}=u_{r,i}v_{r,j}$ for all $j$ leaves
respectively $4,4,4,2,4,0,2$ labels in table order. This is a
check on all $1120$ pairs without a search over lifts.

For a row $x$ and column $j\ge d_E$ define
\begin{equation}\label{eq:ordinaryaug}
 D_E(x,j)=\det
 \begin{pmatrix} H_E[J_E]&H_E[j]\\ x[J_E]&x_j \end{pmatrix}
 =\det(H_E[J_E])\,\Pi_E(x)_j .
\end{equation}
The last equality follows by subtracting the combination of rows
in \eqref{eq:ordinaryrem} from the bottom row. With
$x_r=b_r-b_{j_{\tau}\star r}$, the following entries are in the order
of surviving labels in \namedref{Table}{tab:cert}.
\[
\begin{array}{cc|r|l}
 E&B_*&j&(D_E(x_r,j))_r\\ \hline
 E_3&0&17&1,2,4,3\\
 E_2&0&17&1,4,4,1\\
 E_1&0&17&2,2,3,3\\
 E_1&2&19&2,3\\
 E_6&0&21&1,4,1,4\\
 E_{[-19]}&361/4&17&3,2
\end{array}
\]
Each determinant is nonzero. Appending one row can raise the
rank by at most one, proving the last column of the table.

\emph{One row from the lifted line to the augmented minor.}
Consider $E_3$, $B_*=0$, $r=0$ and the place $j_v=0$.
Set $\theta=\theta_{16}=T^6$, so $\theta^{16}=-\theta^8-2$.
Use the abscissa in \eqref{eq:ordinaryseed}, multiply a lift by
$5$ and sum the powers of the abscissas of the first fifteen multiples as in
\namedref{Lemma}{lem:ordinaryarithmetic}. For $B=0$ the three sums
modulo $25$ are
\[
\begin{aligned}
s_1&=10\theta+18\theta^3+15\theta^5+15\theta^7
       +11\theta^9+10\theta^{11}+5\theta^{15},\\
s_2&=19+10\theta^2+8\theta^4+21\theta^6+11\theta^8
       +15\theta^{10}+6\theta^{12}+15\theta^{14},\\
s_3&=\theta+9\theta^3+18\theta^7+2\theta^9+16\theta^{11}
       +13\theta^{13}+6\theta^{15}.
\end{aligned}
\]
Substitution of $a'=3-10(3s_2+45)$ and
$B'=-14(5s_3+9s_1)$ in the discriminant ratio yields
\[
 f^6=22+6\theta^2+13\theta^4+13\theta^6+20\theta^8
            +15\theta^{10}+23\theta^{12}+10\theta^{14}\pmod{25}.
\]
Raising to $5^{16}-1$, subtracting $1$ and dividing by $5$ gives
$4\theta^4+\theta^6+\theta^8+4\theta^{12}+2\theta^{14}$ modulo $5$.
The same calculation at $B=5$ adds $\theta^3+2\theta^9$ to this
logarithm. To display both places, read each string below as sixteen
successive digits in the power basis, starting with the constant.
For $j_v=0,2$ one obtains
\[
 \begin{array}{c|cc}
 &0&2\\ \hline
 V_{0,0}&\mathtt{0000401010004020}&\mathtt{0030002030002010}\\
 b_0&\mathtt{0001000002000000}&\mathtt{0300010404030404}\\
 \Pi_{E_3}(b_0)&\mathtt{0000000000000000}&\mathtt{0103030400030202}
 \end{array}
\]
The retained norm rows, indexed by $r$, are
$1,2,3,4,5,6,8,9,11,12,13,14,15,16,17,25$ in that order,
followed by the constant row. The coefficient vector of
$V_{0,0}$ in this basis is $(1,4,\ldots,4,1)$ with fifteen
entries equal to $4$, so its projection vanishes. The projection
of $b_0$ has entry $1$ in column $17$. Thus $k=0$ is forced
and, since $x_0=2b_0$, \eqref{eq:ordinaryaug} gives
$D_{E_3}(x_0,17)=3\cdot2\cdot1=1$ in $\F_5$.

\emph{From the test to uniqueness.}
By \namedref{Proposition}{prop:kummer}, the Kummer image of
$[(A,\iota C_0)-\infty]$ has localization in $\Sigma_K$.
Evaluation on the marked curve and the equality of the classes
of $f$ and $f^6$ give exactly $V_{r,k}$. Now translate the parameter
by $t_{\rm ref}$ so the new origin is the global reference point.
A step of five there still gives $b_r$ by the affine formula.
Since $\tau$ fixes the places, \namedref{Proposition}{prop:ordinaryunits}
and \namedref{Corollary}{cor:regimes}(a) apply. If
$t-t_{\rm ref}=5^s u$ with $s\ge1$ and $u\in\Z_5^\times$,
\namedref{Theorem}{th:tangent} with degree one would put
$\bar u(b_r-b_{j_{\tau}\star r})$ in $\Sigma_K^-$. The last column
excludes this even in $\Sigma_K$, proving the assertion.
\end{proof}

\subsection{Identifying the global points}

The finite tests are necessary conditions. To turn their output
into a classification we must exhibit a global point in every
surviving marked family. For discriminant $-19$ conjugation over
the field of a line supplies the second point. For the Gaussian
curves we also need isogenies that change the CM order.

\begin{theorem}[The order of discriminant $-19$]\label{th:19}
If $A[31]\simeq E_{[-19]}[31]$, then $j(A)=-96^3$.
Up to $\Q$-isomorphism the possibilities are $E_{[-19]}$ and its
quadratic twist by $-19$. They are $\Q$-isogenous.
\end{theorem}
\begin{proof}
Put $E=E_{[-19]}$. The only labels in \namedref{Table}{tab:cert}
are $0$ and $2$. The latter is the class of $1+2\pi$, whose square
is $-19$. Thus $(E,C_0)$ and its $\tau$-conjugate $(E,\tau C_0)$
give $K$-rational points at $t_{\rm ref}=0$ for these two labels.
\namedref{Proposition}{prop:ordinarytests} gives $t=0$. Substitution of
$(-38,361/4)$ in the invariant gives $j(A)=-96^3$.

Indeed $4(-38)^3=-219488$ and
$4(-38)^3+27(361/4)^2=6859/16$, so the ratio defining $j$ gives
$1728\cdot(-219488)\cdot16/6859=-884736$.
As this invariant is different from $0$ and $1728$, $A$ is a
quadratic twist of $E$ \cite[X.5.4]{SilvermanAEC}. Over $F=\Q(\sqrt{-19})$ the two characters
on $E[31]$ after extending scalars have quotient of order $32$
by \namedref{Lemma}{lem:lines}. A quadratic character preserving their
unordered set cannot interchange them, since it would then equal
their quotient. Thus it restricts trivially to $\Gal(\overline\Q/F)$,
leaving the trivial character and the one cutting out $F$.
The endomorphism $\sqrt{-19}$ has degree $19$ and is conjugated
to its negative. The isomorphism from $E$ to its $-19$ twist over
$F$ changes by the same sign. Their composite descends to $\Q$
and is an isogeny of degree $19$, which also proves occurrence.
\end{proof}

\begin{lemma}[Isogenies between the two Gaussian invariants]\label{lem:gaussianclasses}
For $a\in\Q^\times$ the rational curves with $j=1728$ congruent
to $E_a$ are, up to rational isomorphism, $E_a$ and $E_{-4a}$.
Among curves with $j=66^3$ the possibilities are
\[
 \begin{array}{c|c}
 a&\text{curves}\\ \hline
 d^2&D_+^{(d)},\ D_-^{(d)}\\
 -d^2&D_+^{(2d)},\ D_-^{(2d)}
 \end{array}
 \qquad(d\in\Q^\times).
\]
There are no others with either invariant. All the displayed curves
are rationally isogenous to $E_a$ by isogenies of degree prime to
$31$. Here the superscript denotes a quadratic twist.
\end{lemma}
\begin{proof}
The quotient by $(0,0)$ gives a rational $2$-isogeny
$\phi_a:E_a\to E_{-4a}$. Indeed, for a rational point $(x_0,0)$
of order two the derivative $w=3x_0^2+a$ contributes $5w$ and
$7x_0w$ to the two subtractions in V\'elu's formula \cite{Velu}.
For $a=1$ the next curve $E_{-4}$ has two further kernels generated
by $(2,0)$ and $(-2,0)$. Here $w=8$, giving coefficients $-44$
and $\mp112$, respectively. Denote the composites with $\phi_1$
by $\psi_\mp:E_1\to D_\mp$. They have degree four. The identity
\[
 j(\mathcal E(a,B))=1728\,\frac{4a^3}{4a^3+27B^2}
\]
gives $j(D_\pm)=66^3$, since $4(-44)^3=-340736$ and
$27\cdot112^2=338688$, with sum $-2048$. For use below,
a quadratic twist by $d$ replaces $(a,B)$ by $(d^2a,d^3B)$
\cite[X.5.4]{SilvermanAEC}.

For the converse classification work over $F=\Q(i)$. A fourth
root scaling from $E_1$ to $E_a$ changes the representation
there by a character with values in $\{1,-1,i,-i\}$, acting by
CM. Projectively this character has values in $\langle\tau\rangle$,
where $\tau$ is the class of $i$. The original image is $G$ by
\namedref{Lemma}{lem:lines}, so the new image maps onto
$G/\langle\tau\rangle$. Since $G$ is cyclic of order $32$, every
proper subgroup lies in the subgroup of squares and has image of
order at most eight in that quotient. The new projective image is
therefore again all of $G$. In particular the ratio of the two
characters on the CM eigenlines over $\overline{\F}_{31}$ has
order $32$.

Every rational curve with invariant $1728$ has equation $E_{a'}$
for some $a'\in\Q^\times$. Choose $\gamma$ with $\gamma^4=a'/a$.
The scaling by $\gamma$ modifies the two eigencharacters by mutually
inverse characters of order dividing four, arising from
$g(\gamma)/\gamma$ for $g\in\Gal(\overline\Q/F)$. Both eigenvalues
of the action of the fourth roots of unity give faithful characters
of that group of roots of unity. If the unordered character pair is
preserved, interchange would make the order-$32$ ratio a character
of order dividing four. Hence both changes are trivial and
$\gamma\in F$. Now $\bar\gamma/\gamma\in\{1,-1,i,-i\}$. Writing
$\gamma=x+iy$ with $x,y\in\Q$ gives $xy=0$ or $x=\pm y$. Thus
\[
 a'/a\in\Q^{\times4}\ \cup\ (-4)\Q^{\times4},
\]
which gives exactly the two classes of the assertion.

A curve of invariant $66^3$ is $D_+^{(v)}$ for some $v\in\Q^\times$.
Twist $\psi_+$ by $v$ to see that its module is that of
$E_{v^2}$. The preceding comparison requires $v^2/a$ to lie in
the same union. This forces $a$ to be a square or the negative of
a square. When $a=d^2$, positivity gives $v/d\in\pm\Q^{\times2}$,
and twisting by $-1$ exchanges $D_+$ and $D_-$. When $a=-d^2$,
first apply $\phi_a$ to replace $a$ by $-4a=(2d)^2$. The same
argument now uses $2d$. The isogenies just constructed give every
listed possibility.
\end{proof}

\begin{lemma}[Reference points for the surviving labels]\label{lem:gaussianreferences}
Every Gaussian label in \namedref{Table}{tab:cert} has a global reference
point with that marking. The points through $B_*=0$ have $B=0$.
Those through $B_*=2$ come from $\psi_\pm$ and have normalized
coefficient $B\equiv22\bmod25$.
\end{lemma}
\begin{proof}
For $B_*=0$, the labels $0,j_{\tau}$ stand for $1,i$ in $G$.
They describe the same coarse point $(E_c,C_0)$ since $i$ is an
automorphism. The classes of $1+i$ and $1-i$ are precisely the
two square roots of the class of $i$ in $G$. Squaring by the rule
of \namedref{Lemma}{lem:ordinaryorbits} gives the other two labels in
each row through zero. The quotient $\phi_c$ has the same kernel
as $1+i$, since $i$ fixes $(0,0)$ and $1+i$ has degree two.
The ratio $-4\equiv1\bmod5$ is a fourth power in $\Q_5$.
After identifying $E_{-4c}$ with $E_c$ locally, the quotient is
$1+i$ up to an automorphism of the target. Its class is therefore
$1+i$ or $1-i$ modulo scalars, and $i$ interchanges the two.
This proves that the $K$-point $(E_{-4c},\phi_c C_0)$ supplies
both markings. For $c=6$ one uses also the common normalization
to first coefficient $1$ of \namedref{Lemma}{lem:ordinarytrace}.

Only $E_1$ has surviving labels through $B_*=2$. Normalize the
targets of $\psi_-$ and $\psi_+$ with $u\equiv8$ and $6\bmod25$,
respectively. Direct substitution gives
\[
 (-44\cdot8^4,-112\cdot8^6)\equiv
 (-44\cdot6^4,112\cdot6^6)\equiv(1,22)\pmod{25}.
\]
The derivative of $-44u^4$ is a unit, so each choice lifts to
$-44u^4=1$ exactly. The resulting points $(D_\pm,\psi_\pm C_0)$
are both defined over $K$. Since the isogenies identify $31$-torsion,
their labels must be among the two in the table, by
\namedref{Proposition}{prop:ordinarytests}.

To see that both labels occur, observe that $i$ commutes with
$\phi_1$ for the compatible actions on $E_1$ and $E_{-4}$, as one
also sees from the abscissa $x+1/x$ of $\phi_1$. On the latter
curve it exchanges the two further kernels. It therefore induces
an isomorphism between the targets making the two composite maps
agree after precomposition on the source by $i$. The normalized
reductions have invariant $66^3\equiv1$ in $\F_5$, different from $0$ and
$1728\bmod5$. Their only automorphisms are the signs, which are
scalar on the marked module. Thus the projective labels differ by
$j_{\tau}$, so are distinct and exhaust $1,10$.
\end{proof}

\begin{theorem}[The four Gaussian base curves]\label{th:Ec}
For $c\in\{1,2,3,6\}$ and $A[31]\simeq E_c[31]$, the possibilities
up to $\Q$-isomorphism are $E_c,E_{-4c}$ and, only when $c=1$,
also $D_+,D_-$. All are $\Q$-isogenous to $E_c$.
\end{theorem}
\begin{proof}
Lemmas~\ref{lem:ordinarytrace} and~\ref{lem:ordinaryorbits} locate
the point on a single marked family. \namedref{Table}{tab:cert} and
\namedref{Lemma}{lem:gaussianreferences} furnish a reference there.
In the family through $2$ use the exact normalized coefficient
$B_{\rm ref}=\pm112u^6$ and $t_{\rm ref}=B_{\rm ref}-2$.
The congruence $B_{\rm ref}\equiv22\bmod25$ identifies the row
$k=4$. \namedref{Proposition}{prop:ordinarytests} identifies the exact
parameter with the reference parameter in every case.
The invariant is consequently $1728$, or $66^3$ for the second
family with $c=1$. \namedref{Lemma}{lem:gaussianclasses} gives the lists
and the isogenies.
\end{proof}

\subsection{A common field for unordered pairs}\label{ordinary:pair}

The preceding calculation used the field of one line on a fixed
curve. Changing the quartic twist can change this field. The
ambiguity in identifying two twists acts on the lines through an
involution, so that its orbits give a common field. This replaces a
point by a divisor of degree two and changes the parameter at the
diagonal of the symmetric square.

\begin{lemma}[The field of an unordered pair]\label{lem:pairfield}
On each $E_a$ pair every line $C'$ with $iC'$. The resulting set of
sixteen unordered pairs is canonically identified, as a Galois set,
with that on $E_c$ for $c=1$ or $2$. Write $K_c$ for the field of
$C_0$ on $E_c$. The corresponding pair has field of definition
$M=K_c^{\langle\tau\rangle}$ of degree $16$. This field has two
unramified completions of degree eight at $5$. Its nontrivial
automorphism $\sigma$ acts at both by the fourth power of
Frobenius.
\end{lemma}
\begin{proof}
A fourth root scaling between the curves identifies their modules
geometrically. Another choice differs by a fourth root of unity,
which either fixes each line or switches the two members of every
pair. This proves independence. Conjugation carries $i$ to $\pm i$,
so the pairing operation is Galois equivariant and conjugating the
scaling gives the same map on pairs. The group $G$ is regular on
lines and its subgroup $\langle\tau\rangle$ interchanges the two
members. Thus the orbit has size $16$ and the pair field is the
specified fixed field inside $K_c$.

On pairs the Galois group of the normal closure acts as the
dihedral group with rotations $G/\langle\tau\rangle$ of order $16$.
The stabilizer is a reflection. A rotation normalizes this reflection
exactly when its square is trivial, since the reflection acts by
inversion. The quotient of the normalizer by the stabilizer therefore
has order two. Its nontrivial element is induced by the class of
$1+i$, whose square is $\tau$ on lines. The projective Frobenius
has order $16$ on lines and $\pi^8$ exchanges the members.
The orbits on pairs have length eight, giving the two completions.
The image of $\pi^4$ is the unique rotation of order two on pairs.
In the notation of \namedref{Definition}{def:ordinarylabels}, the
chosen lift of $\sigma$ to the action on lines is $\pi^4$.
Write $h$ for its label. Squaring $\pi^2=a_5\pi-5$ gives
$\pi^4=(25-5a_5^2)+(a_5^3-10a_5)\pi$. For $c=1$ and $2$
the respective coordinates are $(5,19)$ and $(7,24)$ modulo $31$.
Thus $h=19/5=10$ and $h=24/7=30$ in the two cases. Each completion thus embeds in the
degree-$16$ completion of $K_c$ with the same representative $j_v$.
\end{proof}

\begin{lemma}[Division over the field of a pair]\label{lem:pairdivision}
For a field $N$ in this lemma, subscripts on $\Sigma$ and $\Xi$
specify the field in Definitions~\ref{def:localspaces} and
\ref{def:reslog}. For $(M,\sigma)$ the hypotheses of \namedref{Corollary}{cor:regimes}(a)
hold. After restriction to the two completions of $K_c$ we have
$\Xi_M^-\subset\Sigma_{K_c}$. In particular, if
$R\in J(M)$ satisfies $\sigma R=-R$ and
$R_v=\lam^m Y_v$ with $\sigma Y_v=-Y_v$ at both places and the
same $m\ge0$, the local Kummer vector of the $Y_v$ belongs to
$\Sigma_{K_c}$.
\end{lemma}
\begin{proof}
Extension of ideals followed by norm multiplies the class by two,
so $5\nmid h_{K_c}$ gives $5\nmid h_M$. The same composition
on $S$-units modulo fifth powers and on their localizations is
multiplication by two. Consequently restriction is injective in
both cases. Localization on $\U_{K_c}$ is injective by the full
rank in \namedref{Proposition}{prop:ordinaryunits}. This proves
injectivity on $\U_M$ and realizes $\Sigma_M$ as a subspace of
$\Sigma_{K_c}$. Indeed for $q=5^8$ and a unit $x\in M_v$,
factoring $x^{q^2-1}-1=(x^{q-1}-1)\sum_{j=0}^{q}x^{j(q-1)}$
shows that restriction identifies its two logarithms since
$q+1\equiv1\bmod5$. Total ramification at $31$ descends from
$K_c$ to $M$, so $M$ has one prime above $31$ with residue
field $\F_{31}$. Its degree $16$ and its local degrees $8$ at
$5$ are prime to $5$. Thus all the hypotheses on the base field
in \namedref{Section}{sec:reslog} hold. \namedref{Lemma}{lem:pairfield} and
\namedref{Corollary}{cor:regimes}(a) give the assertion on $\Xi_M^-$.

Here one can also track each division explicitly. If $m=0$ use
\namedref{Proposition}{prop:kummer} on $R$. For $m>0$ the local Kummer
classes of $R$ vanish after restriction to $K_c$. By global
Kummer injectivity and injective localization there,
$R=\lam Q$ for $Q\in J(K_c)$. Put
\[
 Q'=3\operatorname{Tr}_{K_c/M}(Q)-\lam R,\qquad
 Q''=3(Q'-\sigma Q')-\lam R .
\]
The first point belongs to $J(M)$ and the second is anti-invariant
there. As $\lam^2=[5]$, both images under $\lam$ equal $6R-5R=R$.
Locally the kernel is $C$ by \namedref{Lemma}{lem:J5}, since
$M_v$ is unramified over $\Q_5$ of degree eight. It is fixed
pointwise by $\sigma$. Its
intersection with the negative eigenspace is zero, since $C$ has
order five. Thus $Q''_v=\lam^{m-1}Y_v$ at both places. Induction
on $m$ proves the last assertion.
\end{proof}

\subsection{The local parameter for a quartic twist}

The coefficient of a good equation may now lie in a ramified
extension at $5$. We determine its valuation from inertia and then
descend the sum of the two markings to an integral parameter over
the unramified field. Only after this descent can we apply the
formal division argument.

\begin{lemma}[Normalization in the ramified quartic case]\label{lem:quarticlocal}
Suppose $\iota:E_a[31]\to A[31]$ is a Galois module isomorphism.
After a common quadratic twist, keep the notation $A,E_a,\iota$
for the new data and write $a=5^n u$, where
$n=0,1$ and $u\in\Z_5^\times$ reduces to $c=1$ or $2$.
Over $\overline\Q_5$ the curve $A$ has a good model
$\mathcal E(c,B)$ with
\[
 \begin{array}{c|l}
 n & B\\ \hline
 0 & B\in5\Z_5,\ \text{or }c=1\text{ and }B\in2+5\Z_5,\\
 1 & B\in\sqrt5\,\Z_5 .
 \end{array}
\]
Write $M$ for the pair field on $E_c$ and choose a line $C_a$
on $E_a$ in the pair corresponding to $\{C_0,iC_0\}$ by
\namedref{Lemma}{lem:pairfield}. The effective
divisor
\[
 \mathcal P=(A,\iota C_a)+(A,\iota(iC_a))
\]
is defined over $M$. At the two places it is given by
$P_{r\star j_v}(B)+P_{j_{\tau}\star r\star j_v}(B)$ for a common $r$
and $B$, using the families for $E_c$.
\end{lemma}
\begin{proof}
Twisting by $d$ changes $a$ to $d^2a$ and twists both modules by
the same character. If the original valuation is $m_a$, take
$d=5^{-\lfloor m_a/2\rfloor}$, leaving valuation
$m_a-2\lfloor m_a/2\rfloor\in\{0,1\}$. A further twist by $2$,
if needed, multiplies the unit residue by $4=-1$ in $\F_5$. This
takes $4$ to $1$ and $3$ to $2$.

Choose an arithmetic Frobenius lift fixing $5^{1/12}$. This is
possible since the extension obtained by adjoining that root is
totally ramified and disjoint from the maximal unramified extension.
Divide the coordinates of $E_a$ by the square and cube of
$5^{n/4}(u/c)^{1/4}$, with the unit root in $1+5\Z_5$.
This identifies the curve with $E_c$ and commutes with that lift.
The trace on the module of $A$ is therefore $2$ or $4$ modulo $31$.
For potentially multiplicative reduction the Tate uniformization
\cite[V.5.3--5.4]{Silverman} gives, as in the exact sequence in
\namedref{Lemma}{lem:good}, up to a common sign, eigenvalues
$1,5$ on such a lift, and hence trace $\pm6$. This contradiction
gives potential good reduction and integrality of $j(A)$.

Take a short model $\mathcal E(\alpha,\beta)$ over $\Q_5$,
write $v_5(5)=1$, $v_5(0)=+\infty$, and put
\[
 s=\min\{v_5(\alpha)/4,v_5(\beta)/6\}.
\]
The discriminant has valuation at least $12s$. The formulas for
$j$ and $j-1728$ and their integrality give
$v_5(\Delta)\le3v_5(\alpha)$ and $v_5(\Delta)\le2v_5(\beta)$.
Indeed the numerators of $j$ and $j-1728$ are respectively
$1728\cdot4\alpha^3$ and $-1728\cdot27\beta^2$ with common
denominator $4\alpha^3+27\beta^2$. All displayed constants are
$5$-adic units.
Thus $v_5(\Delta)=12s$, and division of the coefficients by
$5^{4s}$ and $5^{6s}$ yields an integral model with unit discriminant.

Let $s=m_s/e$ in lowest terms with $e>0$, choose compatible
powers of $5^{1/12}$, and write $\gamma=5^s$. The good coordinates
are $x'=x/\gamma^2$, $y'=y/\gamma^3$. For $g$ in inertia define
$\xi_g=g(\gamma)/\gamma$. In the good coordinates the action
transported from the original curve is
\[
 (x',y')\longmapsto\bigl(\xi_g^2g(x'),\xi_g^3g(y')\bigr).
\]
As inertia acts trivially on the residue field this reduces to
scaling by $\bar\xi_g$. The integer $e$ divides $12$, so all
$e$th roots of unity belong to the maximal unramified extension
and remain distinct on reduction. Over that field adjoining
$5^{1/e}$ has degree $e$ by Eisenstein's criterion. The conjugates
of $\gamma$ give all $e$th roots as ratios because
$\gcd(m_s,e)=1$. The scalings are distinct since the exponents
$2$ and $3$ are coprime. These automorphisms act faithfully on
$31$-torsion. To see this, an automorphism trivial there has
matrix $I$ modulo $31$ on the Tate module. For a matrix
$I+31^d N$ with $d\ge1$ and $N$ nonzero modulo $31$, raising
to a power prime to $31$ preserves $d$ and raising to the
$31$st power increases $d$ by exactly one, by binomial expansion.
Such a matrix cannot have finite order. An automorphism trivial
on the whole Tate module fixes infinitely many torsion points
and must be the identity. The inertia orders on $E_a$ are $1$
for $n=0$ and $4$ for $n=1$ by the same scaling calculation.
The module isomorphism forces the same values for $e$.

Our Frobenius lift fixes $5^s$, so the reduced coefficients are in
$\F_5$. In the good coordinates the two scaling factors for this
lift equal $1$. Specialization identifies the prime-to-$5$ torsion
over the chosen extension with the torsion of the special fibre,
and the action of the lift there is arithmetic Frobenius.
Its trace agrees with that of $E_c$ modulo $31$. Hasse's bound
makes the equality exact as in \namedref{Lemma}{lem:good}.
For $e=1$ the normalization in \namedref{Lemma}{lem:ordinarytrace}
now applies. For $e=4$ the number $4s$ is an integer and $6s$
is half-integral. The new second coefficient therefore lies in
$\sqrt5\,\Z_5$, and the first is a unit by the discriminant
condition. Its residue is $c$ by the trace table. A principal
unit scaling over $\Q_5$ makes it exactly $c$ and preserves the
stated condition on $B$.

The Galois equivariance in \namedref{Lemma}{lem:pairfield} and that of
$\iota$ imply that the unordered sum is defined over $M$, including
when the two coarse points coincide. More precisely, fix an
embedding of $M$ into $\overline\Q_5$ and extend it to a Galois
transport $g$ using the fixed embedding of $\overline\Q$.
The source pair transported by $g$ is identified by the chosen
scaling with $\{gC_0,i(gC_0)\}$ on $E_c$, regardless of which
fourth root occurs under transport. The target pair is obtained
by applying the single map $\iota$ to the transported source pair.
This uses $g\iota=\iota g$ and does not assert that $\iota$ is
linear for the CM action. The chosen scalings commute
with the fixed Frobenius lift. Using also the fixed identification
of \namedref{Lemma}{lem:ordinarytrace}, the transported map on torsion
commutes with linear Frobenius. It therefore has a single projective
label $r$ by \namedref{Lemma}{lem:ordinaryorbits}. Varying the embedding
of $M$ varies the source pair while leaving this transported map
and the equation of $A$ fixed. Uniqueness of the lifts of the
lines gives exactly the two local expressions asserted.
\end{proof}

\begin{lemma}[Descent to a parameter on the symmetric square]\label{lem:pairseries}
Put $z=B^2$ for $B_*=0$ and $z=B-2$ for $B_*=2$.
At each place of $M$ the indicated sum of marked points is an
integral family on $\operatorname{Sym}^2 X$ over $\OO_{M_v}[[z]]$.
In both cases $z\in5\Z_5$ for the models of
\namedref{Lemma}{lem:quarticlocal}.
\end{lemma}
\begin{proof}
Over the degree-$16$ unramified ring the lifted markings are
defined by integral series in $B-B_*$ by finite \'etaleness of
the $31$-torsion. These series also converge at any argument of
positive valuation in a finite ramified extension, so they include
$B\in\sqrt5\,\Z_5$ when $B_*=0$. The eighth Frobenius power interchanges the
two terms since its label is $j_{\tau}$, with the formal parameter
held fixed. To justify descent, choose an affine open in the
symmetric square over $\OO_{M_v}$ containing the image of the
closed point. Its inverse image in the spectrum of the local
power series ring is the whole spectrum, since it contains the
closed point. The coordinate homomorphism on this affine open
has image fixed by the order-two Galois group of the degree-$16$
ring over the degree-eight ring. Taking invariants coefficient
by coefficient places that image in $\OO_{M_v}[[B-B_*]]$.
For $B_*=0$, scaling by a fourth root of unity
with square $-1$ gives $P_{j_{\tau}\star j}(B)=P_j(-B)$ on $X$.
Hence the map to the symmetric square is invariant under
$B\mapsto-B$. On the completed local ring at the image of the
closed point, every function pulls back into
$\OO_{M_v}[[B]]^{B\mapsto-B}=\OO_{M_v}[[B^2]]$.
This proof includes the diagonal, so multiplicities cause no
exception. Composing with the Abel--Jacobi morphism preserves
the same integral parameter. For $B_*=2$ the first descent already
suffices. The valuation assertions follow directly from the list
of coefficients in \namedref{Lemma}{lem:quarticlocal}, including
$v_5(B)=1/2$.
\end{proof}

\begin{prop}[The local tests for pairs]\label{prop:pairtests}
For a pair family $\mathcal D_v(z)$ of label $r$ let $W_{r,k}$
be the vector of local logarithms of the evaluation on
$\mathcal D_v(5k)-2\infty$, restricted to the completions of $K_c$.
Put $b^{(2)}_r=W_{r,1}-W_{r,0}$. The required membership
$W_{r,k}\in\Sigma_{K_c}$ holds precisely for the following entries,
where $k$ is taken modulo $5$.
\[
\begin{array}{c|c|cc|c|c|l}
 c&(j_v)_v&j_{\tau}&h&B_*&k&r\\ \hline
 1&0,3&30&10&0&0&0,1,10,30\\
 1&0,3&30&10&2&4&0,1,10,30\\
 2&0,2&15&30&0&0&0,10,15,30
\end{array}
\]
For each of the twelve labels counted by rows we have
\[
 \dim_{\F_5}\left(\Sigma_{K_c}+
       \F_5(b^{(2)}_r-b^{(2)}_{h\star r})\right)=18 .
\]
\end{prop}
\begin{proof}
The global class $[\mathcal P-2\infty]$ restricts to $J(K_c)$,
so \namedref{Proposition}{prop:kummer} gives the necessary membership.
By \namedref{Lemma}{lem:eval31}, evaluation of $f^6$ multiplies
the values on the two summands and contributes a factor $1$ at
$\infty$. This is the norm formula for a closed point of degree two and it
counts a coincident point twice. It also follows after restriction
to a splitting extension of degree at most two, which is injective
on fifth-power classes by the norm. For $B_*=2$ the local
logarithms thus add directly.

For $B_*=0$ put $w_j(B)=f^6(P_j(B))$. \namedref{Lemma}{lem:pairseries}
and the unit discriminants give an even unit series
\[
 \frac{w_j(B)w_j(-B)}{w_j(0)^2}
     =1+\widetilde\kappa_j B^2+O(B^4).
\]
In particular, if $w_j(B)/w_j(0)=1+a_jB+c_jB^2+O(B^3)$, then
$\widetilde\kappa_j=2c_j-a_j^2$. The product cancels the linear
term, which is why the first variation in $B$ alone cannot settle
this case.
To obtain $\kappa_j=\widetilde\kappa_j\bmod5$, compute in $\mathfrak R_3$
and form
\[
 \kappa_j=\frac{1}{25}
       \left(\frac{w_j(5)w_j(-5)}{w_j(0)^2}-1\right)\bmod5.
\]
Indeed terms of degree at least four at $B=5$ are divisible by
$5^4$, and knowing the quotient modulo $125$ determines its
difference from $1$ divided by $25$ modulo five. The calculation
in \namedref{Lemma}{lem:ordinaryarithmetic} here uses multiplication by
$25$ on the lifted point, which rescales all reduced generators
by the same unit modulo $31$. In the variable $z$ the quotient
is $1+\widetilde\kappa_j z+O(z^2)$. It represents the Kummer
class relative to $z=0$, since $f^6/f$ is a fifth power.
\namedref{Lemma}{lem:evenprecision} therefore gives the variation
$-k\kappa_j$ for a step of $5k$ in $z$ from any base point
in $5\Z_5$, even when a square root of $z$ does not lie in
the unramified field.

Writing $\boldsymbol\kappa(r)=(\kappa_{r\star j_v})_{v\mid5}$,
we obtain the two complete formulas
\[
 W_{r,k}=
 \begin{cases}
 V_{r,0}+V_{j_{\tau}\star r,0}-k\boldsymbol\kappa(r)& B_*=0,\\
 V_{r,k}+V_{j_{\tau}\star r,k}& B_*=2 .
 \end{cases}
\]
For each row reduce these expressions for $r=0,\ldots,31$
and $k=0,\ldots,4$ by the $17$ pivots of $\mathcal S$ from
\namedref{Proposition}{prop:ordinaryunits}, using the same order of
places in each summand. More precisely substitute $W_{r,0}$ and
$b_r^{(2)}$ for $V_{r,0}$ and $b_r$ in \eqref{eq:ordinaryrem}.
The second remainder is nonzero at each label. In each of the
three rows the two remainders are linearly independent for $28$
labels. For the other four they satisfy $u_r=0$, $u_r=-4v_r$,
and $u_r=0$, respectively, giving the table. With
$x^{(2)}_r=b_r^{(2)}-b_{h\star r}^{(2)}$, direct substitution in
\eqref{eq:ordinaryaug} gives, again in the displayed label order,
\[
\begin{array}{cc|r|l}
 c&B_*&j&(D_{E_c}(x^{(2)}_r,j))_r\\ \hline
 1&0&22&1,4,4,1\\
 1&2&18&2,3,3,2\\
 2&0&22&3,2,3,2
\end{array}
\]
For instance, in the first row at $r=0$ the calculation modulo
$125$ gives
\[
 \kappa_0=2\theta_{16}^2+2\theta_{16}^6+2\theta_{16}^{10}
                  +2\theta_{16}^{12}+4\theta_{16}^{14}.
\]
The two blocks of $b_0^{(2)}$ are $-\kappa_0$ and $-\kappa_3$.
Here $h=10$ and $10\star3=73/(-149)=11/6=7$ in the trace-$2$ multiplication
rule, so $x_0^{(2)}$ has blocks $\kappa_{10}-\kappa_0$ and
$\kappa_{7}-\kappa_3$. Its projection by \eqref{eq:ordinaryrem}
is, in the same digit convention as for single lines,
\[
  \bigl(\mathtt{0000000000000000},\ \mathtt{0000001000200020}\bigr).
\]
The entry in column $22$ is $1$, and $\det(H_{E_1}[J_{E_1}])=1$,
giving the first augmented minor above.

These twelve nonzero minors prove the rank increase.
By \namedref{Lemma}{lem:pairfield} the difference $x_r^{(2)}$ is exactly
$(1-\sigma)b_r^{(2)}$, since changing the chosen lift of $\sigma$
by $\tau$ would only interchange the summands.
\end{proof}

\begin{theorem}[All quartic twists of the Gaussian curve]\label{th:quartic}
For every $a\in\Q^\times$, a curve $A/\Q$ with
$A[31]\simeq E_a[31]$ is $\Q$-isogenous to $E_a$.
The precise list is that of \namedref{Lemma}{lem:gaussianclasses}.
\end{theorem}
\begin{proof}
Use the common twist of \namedref{Lemma}{lem:quarticlocal} and work
first with the twisted curves. The divisor $\mathcal P$ belongs at
both places to a family of \namedref{Lemma}{lem:pairseries} with common
parameter $z$. We construct a reference divisor $\mathcal P_0$
over $M$ for each row of \namedref{Proposition}{prop:pairtests}.

For $B_*=0$ use $(E_c,C_0)+(E_c,iC_0)$ at $z_0=0$.
It gives labels $0,j_{\tau}$ since the two choices just exchange
summands. Its $\sigma$-conjugate gives $h,j_{\tau}\star h$.
Equivalently the latter pair is supplied by $\phi_c$ as in
\namedref{Lemma}{lem:gaussianreferences}. These are the four labels
in the first and third rows. In the middle row take
\[
 (D_+,\psi_+ C_0)+(D_+,\psi_+(iC_0)).
\]
This divisor is defined over $M$ because $\psi_+$ is rational.
By \namedref{Lemma}{lem:gaussianreferences} the markings have labels
$1,10$, and $z_0=B_{\rm ref}-2$ satisfies $z_0/5\equiv4\bmod5$.
Its $\sigma$-conjugate supplies the other two labels. The reference
divisors depend only on $c$, so their existence places no condition
on the initial quartic twist.

Translate the integral family to its actual reference parameter
$z_0$. Write $k_0=z_0/5\bmod5$. Both formulas for $W_{r,k}$ are
affine in $k$, so $W_{r,k_0+1}-W_{r,k_0}=b_r^{(2)}$. We spell out why the fixed
precision $125$ suffices at every greater depth. Suppose
$z-z_0=5^s u\ne0$, with $s\ge1$ and $u\in\Z_5^\times$. For the
family $\mathcal D_v$ of \namedref{Lemma}{lem:pairseries} set
$B_v(t)=[\mathcal D_v(z_0+t)-\mathcal D_v(z_0)]$. Its formal
logarithm has linear coefficient $c_v$ and, by
\namedref{Lemma}{lem:discscale},
\[
 5^{1-s}\log B_v(5^s u)\equiv 5u c_v
                   \equiv u\log B_v(5)\pmod{25\mathfrak j_v}.
\]
Thus $B_v(5^su)=\lam^{2(s-1)}Y_v$ for a unique formal point $Y_v$,
whose Kummer vector after restriction is $\bar u b_r^{(2)}$.
The point $R=(1-\sigma)[\mathcal P-\mathcal P_0]$ is global over
$M$ and anti-invariant. Since $\sigma$ fixes both places, its
localizations satisfy
\[
 R_v=\lam^{2(s-1)}(Y_v-\sigma Y_v),\qquad
 \sigma(Y_v-\sigma Y_v)=-(Y_v-\sigma Y_v).
\]
The Kummer vector of these anti-invariant quotients is
$\bar u(b_r^{(2)}-b_{h\star r}^{(2)})$.
\namedref{Lemma}{lem:pairdivision} places this vector in $\Sigma_{K_c}$,
contrary to the rank increase of \namedref{Proposition}{prop:pairtests}.
Thus $z=z_0$. In the first and third rows $B^2=0$ gives $j=1728$.
In the middle row $B=B_{\rm ref}$ gives $j=66^3$.
A common quadratic twist preserves the invariants, and undoing
it recovers the original congruence. \namedref{Lemma}{lem:gaussianclasses}
on the original curves gives the isogenies and the full list.
\end{proof}

\begin{proof}[Proof of \namedref{Theorem}{main:ordinary}]
\namedref{Theorem}{th:quartic} handles every curve of invariant $1728$.
When $j(E)=66^3$, write $E\simeq D_+^{(v)}$ over $\Q$.
The twist of $\psi_+$ gives a rational isogeny of degree four
from $E_{v^2}$ to $E$, hence an isomorphism on $31$-torsion.
Apply \namedref{Theorem}{th:quartic} to $E_{v^2}$ and compose isogenies,
using the dual where necessary. Finally, for $j(E)=-96^3$ write
$E\simeq E_{[-19]}^{(d)}$. Twisting the congruence by $d$ gives
$A^{(d)}[31]\simeq E_{[-19]}[31]$. \namedref{Theorem}{th:19} supplies
a rational isogeny, and twisting it back proves the claim.
\end{proof}

\section{The modular curve and the reductions of marked points}\label{app:model}

For a marked point $P$ the formula for $\Lam_v([P-\infty])$ in
\namedref{Lemma}{lem:reslog} has two terms. The first comes from
the unit $f(P)$ and the second from the reduction of the divisor
class. When $5$ is inert in the CM field, the reduced invariant
is zero for all the models we shall use. Yet the $32$ lines give
twelve different points of the modular curve, and the second term
varies among them. We compute it by taking a Frobenius trace on a
genus-two model. In the end, both terms can be read off from the
fifteen abscissas of the marked subgroup modulo sign. The two
formulas are \eqref{eq:shortn} and \eqref{eq:modelKummer}.

\subsection{Coordinates and modular functions}

Ogg identified $w_{31}$ as the hyperelliptic involution of
$X_0(31)$ \cite[p.~451]{OggHyp}. The sextic used below appears
in Murabayashi \cite[Section~1, Table~1 and Remark~1.1]{Murabayashi},
who relates it to Fricke's equation by translation, and in
Galbraith \cite[Sections~4.1--4.3, Table~3]{Galbraith}.
We verify the normalization because exchanging the cusps changes
the sign of the correction in the descent.

The ratio of two independent regular differentials realizes the canonical
map of a genus-two curve. Here the differentials of
\namedref{Lemma}{lem:heckebasis} put the two cusps above the same
point of the canonical line. To distinguish the two sheets we use
a second coordinate whose sign is fixed by its expansion at $\infty$.

\begin{definition}[Normalized series and coordinates]\label{def:modelseries}
For $z$ in the complex upper half-plane put $q=\exp(2\pi i z)$.
Write $\sigma_r(m)=\sum_{d\mid m,\ d>0}d^r$ and use the normalizations
\[
\begin{aligned}
 \mathsf E_{2}(z)&=1-24\sum_{m\ge1}\sigma_1(m)q^m,&
 \mathsf E_{4}(z)&=1+240\sum_{m\ge1}\sigma_3(m)q^m,\\
 \mathsf E_{6}(z)&=1-504\sum_{m\ge1}\sigma_5(m)q^m,&
 \Delta_{\rm mod}(z)&=q\prod_{m\ge1}(1-q^m)^{24}.
\end{aligned}
\]
Let $\mathsf H_{31}(z)=\mathsf E_{2}(z)-31\mathsf E_{2}(31z)$. With $g_1,g_2$ as in
\namedref{Lemma}{lem:heckebasis}, set
\[
 x=g_1/g_2,\qquad y=\frac{dx}{g_2\,dq/q},\qquad
 \mathfrak H=\frac{\mathsf H_{31}^3}{\mathsf E_{6}},\qquad
 \mathfrak F=\frac{31^6 \mathsf E_{6}(31z)}{\mathsf E_{6}(z)}.
\]
Here $x,y$ are coordinates on the modular curve. We write $X_1,Y_1$
for coordinates on a short Weierstrass equation in this section.
The form $\mathsf H_{31}$ has weight two, whereas $\mathfrak H$
and $\mathfrak F$ are functions on $X$.
\end{definition}

\begin{prop}[An integral equation at $5$]\label{prop:modelcoords}
Define the polynomials
\begin{align*}
 s(x)&=x^6-8x^5+6x^4+18x^3-11x^2-14x-3,\\
 e(x)&=18+36x-30x^2,\\
 N_0(x)&=-14895x^8+148698x^7-468045x^6+460512x^5\\
       &\quad +279891x^4-626742x^3+51381x^2+156924x+17820,\\
 N_1(x)&=-14896x^5+89628x^4-171444x^3+91308x^2+35252x-20328.
\end{align*}
The smooth completion of $y^2=s(x)$ gives $X$ over $\Z_5$.
Denote by $O_-$ and $O_+$ the points where $y/x^3$ has value $-1$
and $+1$ above $x=\infty$. They are the cusps $\infty$ and $0$,
respectively. The involution $w_{31}$ is $(x,y)\mapsto(x,-y)$.
Writing $B_\pm=N_0(x)\pm N_1(x)y$, we have
\begin{equation}\label{eq:modelidentities}
\begin{aligned}
 2f&=x^5-14x^4+59x^3-57x^2-72x+46-(x^2-10x+24)y,\\
 \mathsf H_{31}/g_2&=e(x),\qquad (x-2)^2 \mathsf E_{6}/g_2^3=B_+.
\end{aligned}
\end{equation}
The two elliptic points of order three in characteristic zero are
$(2,\pm3\sqrt{-3})$.
\end{prop}

\begin{proof}
The differential $g_2\,dq/q$ has a simple zero at $\infty$ because
$g_2=q^2+O(q^3)$. The Fricke sign in \namedref{Lemma}{lem:heckebasis}
gives the same order at $0$. These zeros account for the degree two
of the canonical divisor. Since $g_1=q+O(q^3)$ and has the same
Fricke sign, $x$ has simple poles at the two cusps and no other
poles. Thus $x$ has degree two and is fixed by $w_{31}$.
The differential $dx$ has double poles there. Its quotient by
$g_2\,dq/q$ has triple poles at the cusps and is regular elsewhere.
It changes sign under $w_{31}$, so $x,y$ generate the function field.
These functions are defined over $\Q$ since the differentials have
rational expansions at the rational cusp in the parameter $q$.
At $\infty$ the leading terms are $x=q^{-1}+O(1)$ and
$y=-q^{-3}+O(q^{-2})$. Applying $w_{31}$ identifies the other sign.

The order computation at the cusps also explains the choice of
polynomials. An invariant function with poles only at the two cusps,
both of order at most $d$, is a polynomial in $x$ of degree at most
$d$. Indeed the degree-two quotient by $w_{31}$ is the $x$-line,
and the only allowed pole downstairs is its point at infinity.
In particular $y^2$ is a monic sextic in $x$. To verify the specific
coefficients and the three remaining identities we bound the poles
of the four differences. We use the classical Eisenstein and discriminant
identities in \cite[Sections~1.1, 1.4 and 4.1]{DS}. In particular $\mathsf H_{31}$ is the logarithmic
$q$-derivative of $\Delta_{\rm mod}(z)/\Delta_{\rm mod}(31z)$,
hence is holomorphic of weight two at level $31$. Indeed the ratio
is $f^6$, so the differential $d\log(f^6)$ has at most simple poles
at the cusps and is regular elsewhere. A simple pole of a differential
in a cusp parameter corresponds to a constant term of the form.
At a cusp $\mathsf H_{31}/g_2$ has pole order at most two. Away from the cusps
the quotient is regular, since the corresponding differentials are
regular there and the denominator differential is nonvanishing.
For the expression involving $\mathsf E_{6}$, the order of $g_2$ as a form
at either cusp is two. This gives the pole bound $2+3\cdot2=8$.
At a point with stabilizer of order three a local parameter on the
curve pulls back to a unit times the cube of a local parameter
upstairs. The pullback of a nonvanishing differential therefore
vanishes to order two. The order of $g_2$ upstairs is two, and
$\mathsf E_{6}/g_2^3$ has pole order at most $6/3=2$ downstairs.
There are two such points and no elliptic points of order two
by the genus computation in \namedref{Lemma}{lem:heckebasis}.
Away from elliptic points and cusps the uniformizing map is
unramified, so $g_2$ is nonzero there. These bounds require no
prior knowledge of the value of $x$ at the elliptic points.

In the following table the middle columns bound poles of the
difference at $O_+$ and in the complement of the cusps, respectively.
The last column is the inclusive range of coefficients of the
difference that vanish at $O_-$.
\begin{center}
\begin{tabular}{@{}lrrc@{}}
\toprule
Difference & $O_+$ & Away from cusps & Powers of $q$\\
\midrule
$y^2-s(x)$ &6&0&$-6,\ldots,6$\\
$2f$ minus its expression in \eqref{eq:modelidentities}&5&0&$-5,\ldots,5$\\
$\mathsf H_{31}/g_2-e(x)$&2&0&$-2,\ldots,2$\\
$(x-2)^2\mathsf E_{6}/g_2^3-B_+$&8&4&$-8,\ldots,20$\\
\bottomrule
\end{tabular}
\end{center}
Here are finite arithmetic instructions for the last column.
In the two theta series of \namedref{Lemma}{lem:heckebasis} retain the
representations of $0\le r\le100$ by $am^2+mn+cn^2$.
Completing the square in each variable gives the bounds
$31m^2\le400c$ and $31n^2\le400a$.
Form $g_1,g_2$ by convolution. Divide $g_1/q$ by $g_2/q^2$ to get
$qx$. For the next division multiply the coefficient of $q^i$
in $qx$ by $i-1$ and divide the resulting series by $g_2/q^2$
to get $q^3y$. For all divisions by a series $d$ with $d_0=1$,
the coefficients of $u=v/d$ are given by
$u_i=v_i-\sum_{r=1}^i d_r u_{i-r}$.
For instance these operations start with
\[
\begin{aligned}
 g_1/q&=1-q^3+q^4-2q^5+O(q^6),&
 g_2/q^2&=1-2q+q^2-2q^4+2q^5+O(q^6),\\
 qx&=1+2q+3q^2+3q^3+6q^4+O(q^5),&
 q^3y&=-1-2q+8q^3+32q^4+O(q^5).
\end{aligned}
\]
For $q^5f$ use the product of $(1-q^m)^4/(1-q^{31m})^4$ for
$1\le m\le100$. Compute $\mathsf H_{31},\mathsf E_{6}$ from the displayed divisor
sums. After multiplying each difference by $q$ to the power in
the first numerical column, the required coefficient lists have
lengths $13,11,5,29$, all within the retained precision.
For clarity, a term $x^i y^j$ in a row with first bound $d$ contributes
$q^{d-i-3j}(qx)^i(q^3y)^j$. Thus all the required products can
be computed modulo $q^{29}$ without negative powers. In particular
the two sides of the last test, after multiplication by $q^8$,
start with $1-498q-19629q^2-236278q^3-1768725q^4$.
The vanishing of the four differences through the stated powers
gives orders at least $7,6,3,21$ at $O_-$.
Each exceeds the sum of the two pole bounds, forcing equality
on the complete curve.

At either elliptic point $\mathsf E_{6}$ is nonzero, since there $j=0$
and $\mathsf E_{4}^3-\mathsf E_{6}^2=1728\Delta_{\rm mod}$ with
$\Delta_{\rm mod}\ne0$. Thus the two double poles must actually
be cancelled by $(x-2)^2$. Both points lie over $2$, and
$s(2)=-27$ gives the ordinates.
To check smoothness, factor the sextic as
\[
 s(x)=(x^3-2x^2-x+3)(x^3-6x^2-5x-1).
\]
Each cubic has discriminant $-31$ and their resultant has absolute
value $2^6\cdot31$. Hence
$-\operatorname{Res}(s,s')=2^{12}31^4$ is a $5$-adic unit.
The affine chart is smooth over $\Z_5$. On the chart with
coordinates $u=1/x$, $v=y/x^3$ the equation is
$v^2=u^6s(1/u)$ and $2v$ is a unit at $u=0$.
The charts define a smooth proper double cover of the projective
line. It remains to identify its special fibre with the curve
parametrizing the reductions of our pairs. For the integral modular
curve of \cite{DR}, take the open subgroup of
$\mathrm{GL}_2(\widehat{\Z})$ stabilizing a line modulo $31$.
It contains the principal subgroup of level $31$ and $31$ is
invertible in $\Z_5$. Also $\gcd(6,31)=1$, so both the
smoothness and the base-change hypotheses hold. By
\cite[Proposition~6.4(a),(b)]{CesModel}
the compactified coarse curve is smooth over $\Z_5$ and its
formation commutes with passage to $\F_5$ and $\overline{\F}_5$.
In particular the geometric noncuspidal points of the special fibre
classify isomorphism classes of the reduced pairs, including those
with extra automorphisms. Both smooth proper models are minimal
since their geometrically connected special fibres are smooth
curves of genus two and contain no exceptional component. The generic
fibre is geometrically integral, so its global functions are
$\Q_5$. Uniqueness of the minimal regular model in positive genus
\cite[Tag 0C6B]{StacksModel} extends the identification over $\Z_5$.
The leading terms at the cusps identify the two sections by
separatedness. The same argument identifies the Fricke action on the
model, since $(x,y)\mapsto(x,-y)$ extends to $(u,v)\mapsto(u,-v)$
on the chart over infinity.
\end{proof}

\begin{lemma}[The forgetful map]\label{lem:modelj}
Let $j$ denote the invariant of the source of the cyclic isogeny.
Then
\begin{equation}\label{eq:modelj}
 j=1728+B_+^2/f^3,\qquad
 \mathfrak H=\frac{e(x)^3(x-2)^2}{B_+},\qquad
 \mathfrak F=-31^3\,\frac{B_-}{B_+}.
\end{equation}
Define $j_A,j_B$ by reducing
\[
 1728+31^{-6} B_+^2 f(x,-y)^3=j_A(x)+j_B(x)y
 \quad\text{using }y^2=s(x).
\]
Then $j=j_A+j_By$, the degrees of $j_A,j_B$ are $31,28$,
and both polynomials have coefficients in $\tfrac12\Z$.
\end{lemma}

\begin{proof}
Consider the weight-zero function
\[
 R=(x-2)^4\Delta_{\rm mod}/g_2^6 .
\]
At the elliptic points $x-2$ has a simple zero since $s(2)\ne0$.
Its fourth power cancels the order $12/3=4$ pole of the quotient.
There are no other zeros or poles off the cusps.
The orders of $\Delta_{\rm mod}$ at $O_-,O_+$ are $1,31$,
the two cusp widths. The orders of $R$ are therefore $1-4-12=-15$
and $31-4-12=15$. The divisor equals that of $f^3$ and both
leading coefficients at $O_-$ are one. Thus $R=f^3$.
It follows that
\[
 \frac{B_+^2}{f^3}
 =\frac{(x-2)^4\mathsf E_6^2/g_2^6}
        {(x-2)^4\Delta_{\rm mod}/g_2^6}
 =\frac{\mathsf E_6^2}{\Delta_{\rm mod}}
 =\frac{\mathsf E_4^3}{\Delta_{\rm mod}}-1728=j-1728.
\]
The second follows from \eqref{eq:modelidentities}. For the third,
use $g_2(-1/(31z))=-31z^2g_2(z)$ and
$\mathsf E_{6}(-1/(31z))=(31z)^6\mathsf E_{6}(31z)$. Dividing the Fricke transform of
$\mathsf E_{6}/g_2^3$ by itself gives $B_-/B_+=-31^3 \mathsf E_{6}(31z)/\mathsf E_{6}(z)$.

The Fricke relation $f(x,y)f(x,-y)=31^2$ also follows by multiplying
the expressions in \eqref{eq:modelidentities}. This proves the
polynomial rule for $j_A,j_B$. The Fricke transform of $j(z)$ is
$j(-1/(31z))=j(31z)$ by invariance under inversion.
Now $2j_A=j(z)+j(31z)$ and
$2j_B y=j(z)-j(31z)$. The first sum has leading term $q^{-31}$
and the difference has leading term $-q^{-31}$. The leading
terms of $x,y$ give the two degrees. The expansions of $j(z)$,
$j(31z)$ and $x$ are integral, as is that of $1/y$ since the
leading coefficient of $y$ is $-1$. For a polynomial in $x$ with
integral Laurent expansion, the coefficient of its highest power
is the coefficient of the most negative power of $q$. Subtracting
that monomial and repeating proves integrality coefficient by
coefficient. Apply this argument to $2j_A$ and $2j_B$.
\end{proof}

\subsection{Line fields and defining polynomials}\label{app:fields}

The map $x$ forgets the direction of the cyclic isogeny, since it
identifies a point with its Fricke image. One must therefore check
that passing to $x$ preserves the field of a line before using this
coordinate as a generator. We give both a geometric argument and
finite irreducibility tests for the resulting polynomials.

\begin{prop}[The line polynomial]\label{prop:modelpolynomials}
Fix $D\in\{-7,-8,-19,-67,-163\}$ and let $j_D=j(E)$ for an elliptic
curve $E/\Q$ with CM by the order of discriminant $D$. For a fixed line
$C_0\subset E[31]$ the field $K$ of the line is $\Q(x(E,C_0))$.
The monic minimal polynomial of this generator is
\[
 P_D(T)=(j_A(T)-j_D)^2-s(T)j_B(T)^2\in\Z[T].
\]
For $D=-28$ one can use the field for $D=-7$ by transporting the line
under the rational $2$-isogeny between the two CM invariants
constructed in \namedref{Lemma}{lem:ss28}.
\end{prop}

\begin{proof}
The expression is the norm of $j-j_D$ to the $x$-line. Its expansion
at $O_-$ is the product of $j(z)-j_D$ and $j(31z)-j_D$. The leading
term is $q^{-32}$ and its coefficients are integral. The argument at
the end of \namedref{Lemma}{lem:modelj} gives a monic integral polynomial
of degree $32$. In particular the terms of degrees $33$ through $62$
in the formal expression all cancel.

To see geometrically why the degree is preserved, note that
$\operatorname{Aut}_{\overline{\Q}}(E)=\{\pm1\}$ in these five
rows \cite[Theorem~III.10.1]{SilvermanAEC}.
Every rational model with the same invariant is a quadratic twist
of the good reference model of \namedref{Lemma}{lem:reference}
\cite[Chapter~X, Section~5]{SilvermanAEC}.
The two geometric torsion spaces are identified by a twisting
isomorphism. Its Galois conjugates differ from it by a sign, so the
induced bijection on lines is Galois equivariant and the coarse
marked points have the same coordinates. We may thus apply
\namedref{Lemma}{lem:lines} to the reference model even if the given
twist has bad reduction at $5$.

Distinct lines on the same curve give distinct marked points. If
two of those points share an $x$-coordinate, they are exchanged by
$w_{31}$, so one of the quotients $E/C'$ is isomorphic to $E$
over $\overline{\Q}$. Composing with that isomorphism would give
an endomorphism of degree $31$. The degree on the CM order is the
field norm, and reduction of the order modulo $31$ is a field.
Thus an element with norm divisible by $31$ is itself in $31$
times the order, making its norm divisible by $31^2$. This rules
out such an endomorphism. It follows that the $32$ conjugate lines
of \namedref{Lemma}{lem:lines} give $32$ distinct conjugates of
$x(E,C_0)$. As this element lies in $K$, it generates $K$ and the
monic polynomial just obtained is its minimal polynomial.

We record a separate check which uses only the equation for $j$.
For each row of the following table let $\overline P_D$ denote
reduction modulo the indicated prime $p_0$. Starting with $\mathsf r_0=T$,
define $\mathsf r_{i+1}$ to be the remainder of $\mathsf r_i^{p_0}$ upon division
by $\overline P_D$. The entries needed for irreducibility are
\[
\begin{array}{r|r|r|cc}
 D&j_D&p_0&\mathsf r_{32}&\gcd(\mathsf r_{16}-T,\overline P_D)\\\hline
 -7&-15^3&11&T&1\\
 -8&20^3&3&T&1\\
 -19&-96^3&11&T&1\\
 -67&-5280^3&17&T&1\\
 -163&-640320^3&43&T&1
\end{array}
\]
One can compute the remainders entirely in degree below $32$
by replacing every occurrence of $T^{32}$ in a product by
$T^{32}-\overline P_D(T)$, beginning with the highest power.
Induction gives $\mathsf r_i\equiv T^{p_0^i}\pmod{\overline P_D}$.
The equality $\mathsf r_{32}=T$ proves that $\overline P_D$ divides
the separable polynomial $T^{p_0^{32}}-T$, whose derivative is $-1$.
Every root therefore lies in $\F_{p_0^{32}}$, so its degree over
$\F_{p_0}$ divides $32$. Every proper divisor of $32$ divides $16$.
A root of smaller degree would thus lie in $\F_{p_0^{16}}$ and
be a common root of the two polynomials in the last column.
This excludes every proper factor. Monicity now gives
irreducibility over $\Q$. The isogeny of degree two identifies
the two sets of lines equivariantly because $2$ is prime to $31$.
For quadratic twists the scalar twisting character has no effect
on the lines.

For clarity, the complete coefficient list in the case $D=-8$,
in ascending order within each pair of columns, is as follows.
Put $P_{-8}(T)=\sum_{i=0}^{32}c_iT^i$. Substitution of $j_D=8000$
in the norm gives
\begin{center}\small
\begin{tabular}{@{}rr@{\qquad}rr@{\qquad}rr@{}}
\toprule
$i$ & $c_i$ & $i$ & $c_i$ & $i$ & $c_i$\\
\midrule
$0$ & $2116000000$ & $11$ & $-11779560728760$ & $22$ & $5076141602424$\\
$1$ & $21859200000$ & $12$ & $-108661451916478$ & $23$ & $-2104653123936$\\
$2$ & $113073120000$ & $13$ & $98282679147560$ & $24$ & $657490079183$\\
$3$ & $144448096000$ & $14$ & $49934482301460$ & $25$ & $-159499663144$\\
$4$ & $-1013696602400$ & $15$ & $-144774207847000$ & $26$ & $28301145828$\\
$5$ & $-2215786662720$ & $16$ & $98734603143983$ & $27$ & $-3164800664$\\
$6$ & $5781929189296$ & $17$ & $-9904636540368$ & $28$ & $165400066$\\
$7$ & $10090458186704$ & $18$ & $-25098655987224$ & $29$ & $-3174648$\\
$8$ & $-25191008561183$ & $19$ & $12477099265232$ & $30$ & $648644$\\
$9$ & $-17678547956616$ & $20$ & $4122898994684$ & $31$ & $-7320$\\
$10$ & $71110250456628$ & $21$ & $-7991460375408$ & $32$ & $1$\\
\bottomrule
\end{tabular}
\end{center}
This description uses only the coordinate map and the degree of
the line field. In particular no assertion about a class group
enters the irreducibility test.
\end{proof}

\subsection{The twelve marked points above the supersingular invariant}

We now work in characteristic five. The forgetful map remains
of degree $32$, but some of the markings become isomorphic.
We first locate the geometric points in the coordinates $x,y$.
To recover the point from its subgroup we also need functions
that can be evaluated directly on a short elliptic equation.

\begin{lemma}[The model and its special fibre]\label{lem:model}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The coordinates of \namedref{Proposition}{prop:modelcoords} identify
$X$ at $5$ with the completion of $y^2=s(x)$, with $O_-=\infty$.
The three identities in \eqref{eq:modelj} describe the modular
functions on this model.
\item We have $\#X(\F_{25})=44$ and
$J(\F_{25})\simeq(\Z/35\Z)^2$. The fibre of $j$ above zero has
twelve geometric points, all rational over $\F_{25}$. Ten have
ramification index three and the two over $x=2$ are unramified.
\item The triples $(f,\mathfrak H,\mathfrak F)$ distinguish the
twelve points. Let $E'$ have short equation
$Y_1^2=X_1^3+a'X_1+b'$, let $C'$ be a line in $E'[31]$, and let
$a'',b''$ be the coefficients of the normalized V\'elu quotient
by $C'$. For $b'\ne0$, put $s_1=\sum_{P\in C'\setminus\{0\}} X_1(P)$.
Then $f(E',C')$ is given by \eqref{eq:f6} and
\begin{equation}\label{eq:modelHF}
 \mathfrak H(E',C')=\frac{2s_1^3}{31^3 b'},\qquad
 \mathfrak F(E',C')=\frac{b''}{b'} .
\end{equation}
These identities hold in characteristic zero and specialize at
good reduction above $5$ when $b'$ is a unit.
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), apply \namedref{Proposition}{prop:modelcoords} and
\namedref{Lemma}{lem:modelj}. More precisely, $2$ and $31$ are units
in $\Z_5$, and $f(x,y)f(x,-y)=31^2$. Thus $1728+B_+^2/f^3$
is regular on the entire affine chart over $\Z_5$. Its map to
the $j$-line agrees with the moduli map there, since they agree on
the dense generic fibre and the target is separated.
For (b) write $\Phi$ for Frobenius on
$J_{\F_5}$. By \namedref{Lemma}{lem:J5} we have
\[
 \Phi^2-1=\Phi-6,\qquad (\Phi-6)(\Phi+5)=-35.
\]
Thus $J(\F_{25})=\ker(\Phi^2-1)$ is killed by $35$. The sum and
product of the squares of the roots of $T^2-T+5$ are $-9$ and $25$.
The characteristic polynomial in that lemma gives
$\#J(\F_{25})=(1+9+25)^2=35^2$. Each primary part of $J(\F_{25})$
is killed by its prime and has dimension two over the corresponding
prime field. This proves the group structure.

Here is a direct count on $X$. In calculations over $\F_5$
we retain $s$ for the reduced sextic. Choose $w_2\in\F_{25}$ with
$w_2^2=2$, so $w_2^5=-w_2$. For $x=a+bw_2$, the norm
$s(x)s(a-bw_2)$ is unchanged by replacing $b$ by $-b$. Substitution
gives
\[
\begin{array}{c|ccccc}
 b\backslash a&0&1&2&3&4\\ \hline
 0&4&1&4&4&4\\
 1&4&4&4&2&4\\
 2&3&1&1&4&4
\end{array}
\]
A nonzero $z\in\F_{25}$ is a square precisely when its norm is
a square in $\F_5$, since $(z^6)^2=z^{12}$. There are therefore
$5+2\cdot4+2\cdot4=21$ abscissas with two points and four with none.
Adding $O_\pm$ gives $\#X(\F_{25})=2\cdot21+2=44$.

To check the ramification, let
\[
 U(T)=T(T+1)(T+2)(T^2+T+1)\in\F_5[T].
\]
There is a useful factorization on the affine chart of the special
fibre. By \namedref{Lemma}{lem:modelj},
\begin{equation}\label{eq:modeljmod5}
 \bar j\,\bar f^{\,3}=3\bar f^{\,3}+\bar B_+^2=U(x)^3(x-2).
\end{equation}
Here is a polynomial verification. Write $\bar f=A_f+C_fy$
and $\bar B_+=M_6+N_6y$. Reducing \eqref{eq:modelidentities} gives
\[
\begin{aligned}
 A_f&=-2x^5-2x^4+2x^3-x^2-x-2,& C_f&=2(x^2-1),\\
 M_6&=-2(x-2)^2 U(x),& N_6&=-(x-1)(x^2-2)(x^2-2x-1).
\end{aligned}
\]
The coefficient of $y$ and the constant coefficient with respect
to $y$ are, respectively,
\[
\begin{aligned}
 3(3A_f^2C_f+C_f^3s)+2M_6N_6&=0,\\
 3(A_f^3+3A_fC_f^2s)+M_6^2+N_6^2s&=U(x)^3(x-2).
\end{aligned}
\]
Since $\bar f(x,y)\bar f(x,-y)=1$, multiplication by $\bar f^{-3}$
is invertible over $\F_5[x]$ on the free module with basis $1,y$.
Its determinant is the norm of $\bar f^{-3}$, equal to one.
An invertible polynomial matrix preserves the ideal generated by
the two entries of a column. Taking the norm and the monic gcd of
the coefficients of $\bar f^{-3}U(x)^3(x-2)$ therefore gives
\[
 \bar j_A^2-s\bar j_B^2=U(x)^6(x-2)^2,\qquad
 \gcd(\bar j_A,\bar j_B)=U(x)^3(x-2).
\]
The six distinct roots of $U(x)(x-2)$ are $0,4,3,2\pm2w_2,2$.
At each root the table of norms shows that $s(x)$ is a nonzero
square in $\F_{25}$. Thus $x-a$ is a uniformizer at each point above a root $a$.
Equation~\eqref{eq:modeljmod5} gives order three at each point above
$U=0$ and order one at each point above $2$. Their sum $10\cdot3+2$
accounts for the whole fibre since the cusps lie over $j=\infty$.

For (c) choose the lattice $\Z+\Z z$ and the subgroup generated by
$1/31$, the analytic parametrization of $X_0(31)$
\cite[Section~1.5]{DS}. In complex uniformization take
$X_1=\wp$ and $Y_1=\wp'/2$.
The lattice equation \cite[Proposition~VI.3.6]{SilvermanAEC}
gives $b'=-35G_6(z)$, where
$G_6(z)=\sum_{(m,n)\ne(0,0)}(m+nz)^{-6}$.
Since $G_6=2\zeta(6)\mathsf E_6$ and $\zeta(6)=\pi^6/945$,
this is $b'=(2\pi i)^6 \mathsf E_{6}(z)/864$.
To evaluate the sum of abscissas,
write $u_a=\exp(2\pi i a/31)$. Grouping the defining series for
$\wp$ by translates of $\Z$ and using the partial fraction
expansion $\sum_{n\in\Z}(t+n)^{-2}=\pi^2/\sin^2(\pi t)$
\cite[Section~1.1]{DS} yields
\[
 \frac{\wp(a/31)}{(2\pi i)^2}
 =\frac1{12}+\frac{u_a}{(1-u_a)^2}
  +\sum_{m,r\ge1} r q^{mr}(u_a^r+u_a^{-r}-2).
\]
The row with $m=0$ contributes the sine term and the subtraction
$-2\zeta(2)/(2\pi i)^2=1/12$. For $m\ne0$ we pair the rows
$mz$ and $-mz$. Their terms expand by
$v/(1-v)^2=\sum_{r\ge1}rv^r$, and subtraction of the unshifted
rows gives the term $-2$. For the constant term let
$L(T)=1+T+\cdots+T^{30}=\prod_{a=1}^{30}(T-u_a)$.
Then $L(1)=31$, $L'(1)=465$, $L''(1)=8990$.
Logarithmic differentiation gives
\[
 \sum_{a=1}^{30}\frac{u_a}{(1-u_a)^2}
 =\left(\frac{L'(1)}{L(1)}\right)^2
 -\frac{L''(1)}{L(1)}-\frac{L'(1)}{L(1)}
 =-\frac{31^2-1}{12}.
\]
The sum of $u_a^r+u_a^{-r}-2$ over $a$ is $-62$ if $31\nmid r$
and zero otherwise. Consequently
\[
 \frac{s_1}{(2\pi i)^2}
 =\frac{31}{12}(1-31)-62\sum_{\substack{m,r\ge1\\31\nmid r}}r q^{mr}
 =\frac{31}{12}\mathsf H_{31}(z).
\]
Indeed the terms with $31\mid r$ form
$31\sum_{m,l\ge1}lq^{31ml}$ in the unrestricted divisor sum.
Cubing the last identity and dividing by $b'$ leaves the scalar
$31^3\cdot864/12^3=31^3/2$, proving the first equality in
\eqref{eq:modelHF}.
The normalized quotient has lattice $31^{-1}(\Z+31z\Z)$ with
the same differential \cite{Velu}. Homogeneity of weight six gives
$b''=(2\pi i)^6 31^6 \mathsf E_{6}(31z)/864$. These ratios are independent
of a scaling of the short equation. The formulas therefore hold
as rational functions on the moduli curve. The prime-to-$5$
subgroup is finite \'etale at good reduction. Its nonzero points
have integral abscissas and distinct pairs modulo sign retain
distinct abscissas. With unit $b'$ the expressions specialize
without a pole.

For the point tables and kernel vectors of this section, a
two-digit word $ab$ stands for $a+bw_2$ in the basis fixed above.
Substitution in \eqref{eq:modelidentities} and \eqref{eq:modelj}
gives the following list, with $\mathfrak F=1$ throughout.
\begin{equation}\label{eq:modelredtable}
\begin{array}{cc|cc@{\qquad}cc|cc}
 x&y&f&\mathfrak H&x&y&f&\mathfrak H\\ \hline
 00&01&33&02&23&22&32&10\\
 00&04&32&03&23&33&33&40\\
 20&02&22&00&30&02&22&02\\
 20&03&23&00&30&03&23&03\\
 22&23&33&10&40&01&10&01\\
 22&32&32&40&40&04&10&04
\end{array}
\end{equation}
To see that all evaluations are defined, $f(x,y)f(x,-y)=31^2$
and $B_+^2=(j-1728)f^3$ are units at these points. In particular
the factorization of $M_6$ above shows that $B_-=-B_+$ throughout
this fibre, giving the constant value of $\mathfrak F$. Moreover,
at $x=2$ the values $N_0(2)=3240$ and $N_1(2)=1232$ give
$B_+=2y$ modulo $5$, so the factor $(x-2)^2$ in \eqref{eq:modelj}
gives $\mathfrak H=0$ on both branches. As a sample computation
away from $x=2$, at $(0,w_2)$
we have $\bar f=3+3w_2$, $\bar B_+=2w_2$ and
$\bar e(0)^3(0-2)^2=3$. Thus
$\overline{\mathfrak H}=3/(2w_2)=2w_2$.
The twelve pairs $(f,\mathfrak H)$ in the table are distinct.
\end{proof}

\begin{cor}[From a line to a point]\label{cor:modelline}
For an elliptic curve with good supersingular reduction at $5$ and
reduced invariant zero, the reduced marked point of $(E',C')$ is
the unique entry of \eqref{eq:modelredtable} with the pair of values
from \eqref{eq:f6} and \eqref{eq:modelHF}. As $C'$ ranges over the
$32$ geometric lines, the fibre sizes are ten threes and two ones.
\end{cor}

\begin{proof}
Use a short equation with unit discriminant. Since the reduced
invariant is zero, its linear coefficient vanishes modulo $5$ and
its constant coefficient is a unit. The preceding lemma applies.
The geometric lines specialize bijectively, as $31$ is invertible.
Two marked curves in the fibre are isomorphic exactly when an
automorphism of the reduced curve carries one line to the other.
On $Y_1^2=X_1^3+b'$ in characteristic five the group of automorphisms
fixing the origin consists of the scalings by sixth roots of unity
\cite[Theorem~III.10.1]{SilvermanAEC}. Signs act trivially on lines.
An automorphism of order three has characteristic polynomial
$T^2+T+1$ on $31$-torsion. Indeed it is killed by this polynomial
in the endomorphism ring and has determinant one by the Weil
pairing. The two primitive cube roots in $\F_{31}$ are distinct
and neither has square one. Hence there are two eigenlines and
the other thirty lines form ten orbits of size three.
\end{proof}

\subsection{The cuspidal coordinate by Frobenius and Riemann--Roch}\label{reduction:check}

For this calculation the Frobenius of the Jacobian is especially
useful. It turns multiplication by the projector onto the $5$-part
into a trace of two conjugate points. Most traces are fibres of
the hyperelliptic map. A single function accounts for the others.

\begin{prop}[Projection of a supersingular divisor class]\label{prop:modelrr}
Let $\bar t_0=[O_+-O_-]$ on the special fibre. For every point
$\bar P$ of \eqref{eq:modelredtable} there is a unique
$n(\bar P)\in\F_5$ satisfying
\begin{equation}\label{eq:nP}
 21[\bar P-\infty]=n(\bar P)\,\bar t_0
 \quad\text{in }J(\F_{25}).
\end{equation}
It admits the formula
\begin{equation}\label{eq:shortn}
 n(\bar P)=3-\tfrac12\operatorname{Tr}_{\F_{25}/\F_5}
                  \bigl(\overline{\mathfrak H}(\bar P)\bigr).
\end{equation}
In the order of the two halves of \eqref{eq:modelredtable}, the
values are
\[
\begin{array}{cc|r@{\qquad}cc|r}
 x&y&n(\bar P)&x&y&n(\bar P)\\\hline
 00&01&3&23&22&2\\
 00&04&3&23&33&4\\
 20&02&3&30&02&3\\
 20&03&3&30&03&3\\
 22&23&2&40&01&3\\
 22&32&4&40&04&3
\end{array}
\]
\end{prop}

\begin{proof}
Multiplication by $21$ projects to the $5$-primary subgroup by
\namedref{Lemma}{lem:model}(b), since $21\equiv1\bmod5$ and $21\equiv0\bmod7$.
That subgroup has order $25$, whereas $\bar t_0$ has order $5$ by
\namedref{Lemma}{lem:J5}. Thus uniqueness is immediate, but membership
in $\langle\bar t_0\rangle$ needs proof.

For $d\in J(\F_{25})$, the two identities $\Phi^2d=d$ and
$(\Phi^2-\Phi+[5])d=0$ give $\Phi d=6d$. Hence $3(1+\Phi)d=21d$.
Let $\sigma$ denote the fifth-power automorphism of $\F_{25}$.
The Abel--Jacobi map based at $O_-$ is defined over $\F_5$,
so it intertwines $\sigma$ on points with $\Phi$ on divisor classes.
Consequently
\begin{equation}\label{eq:traceprojector}
 21[\bar P-O_-]=3(1+\Phi)[\bar P-O_-]
               =3[\bar P+\sigma\bar P-2O_-].
\end{equation}
If $\bar P=(a,b)$ with $a\in\F_5$, the table gives $b^5=-b$.
The divisor of $x-a$ is then $\bar P+\sigma\bar P-O_+-O_-$,
so \eqref{eq:traceprojector} gives $n=3$ for these eight points.

For the remaining four points let $A_*(x)=x^4+x^3-x-2$ and
$h_*=A_*(x)+xy$. In $\F_5[x]$ we have
\[
 A_*^2-x^2s=-(x^2+x+1),\qquad
 A_*+x(4x+4)\equiv0\pmod{x^2+x+1}.
\]
The polynomial $A_*^2-x^2s$ is the norm of $h_*$ under the
hyperelliptic involution. The discriminant $-3=2$ of $x^2+x+1$
is a nonsquare in $\F_5$, so its roots $2\pm2w_2$ are conjugate
and simple. They are nonzero, and $s$ does not vanish at them.
At either root the congruence singles out the ordinate $y=4x+4$.
The conjugate factor $A_*-xy=-2xy$ there is a unit, so the zero
of $h_*$ is simple. The two zeros are $(22,23)$ and $(23,22)$ in the notation of
\eqref{eq:modelredtable}. At $O_+$ the leading term of $h_*$
is $2x^4$. At $O_-$ its order is $2$, since the other factor
$A_*-xy$ has order $-4$ there and the norm has order $-2$.
Writing $\bar P$ for either of the zeros, we have proved
\[
 \operatorname{div}(h_*)=\bar P+\sigma\bar P+2O_--4O_+ .
\]
Thus $[\bar P+\sigma\bar P-2O_-]=4\bar t_0$, and
\eqref{eq:traceprojector} gives $n=3\cdot4=2$ in $\F_5$. The two points
with opposite ordinates have coefficient $1-2=4$. Indeed for the
hyperelliptic involution $\iota$ the relation
$\bar P+\iota\bar P\sim O_++O_-$ gives
\[
 21[\iota\bar P-O_-]=21\bar t_0-21[\bar P-O_-]
                    =(1-n(\bar P))\bar t_0 .
\]
Finally $\tfrac12\operatorname{Tr}_{\F_{25}/\F_5}(a+bw_2)=a$.
For $\overline{\mathfrak H}$ the first digit is $0$ at the eight
points with rational abscissa, $1$ at the two zeros of $h_*$,
and $4=-1$ at their images under $\iota$.
This proves \eqref{eq:shortn} and the table.
\end{proof}

\paragraph{An independent check by sections of a divisor.}
The same calculation can be carried out without the trace identity
or the choice of $h_*$. We include the linear systems explicitly
since they test the sign of the cusp difference and the ordering
of the points independently of the Frobenius argument.

Work over $\F_{25}$. Write $\bar P=(a,b)$ and take the integer
representative $0\le n\le4$, with $m=21-n$.
Equation~\eqref{eq:nP} with this value of $n$ is equivalent to
principality of the divisor
\[
 21(\bar P)-n(O_+)-m(O_-).
\]
Let $L(D_1)$ denote the space of rational functions whose divisor
plus $D_1$ is effective, together with zero. At $O_+$ expand
$y=x^3\sum_{i\ge0}d_i x^{-i}$ with $d_0=1$.
An ordered basis of $L(n(O_+)+m(O_-))$ consists of
\begin{equation}\label{eq:modelrrbasis}
\begin{aligned}
 &x^i &&(0\le i\le n),\\
 &yx^j-\sum_{i=0}^{j+2-n}d_i x^{3+j-i} &&(0\le j\le m-3),
\end{aligned}
\end{equation}
in increasing order within each row. A sum with negative upper
limit is empty. The correction in the second row removes precisely
the terms of pole order greater than $n$ at $O_+$, and the order
of the pole at $O_-$ is at most $3+j\le m$. There are no other
poles. The $y$-coefficients give independence of the second row
modulo polynomials, and the first row is independent. The number
of functions is $(n+1)+(m-2)=20$. The degree of the divisor is
$21>2g-2$ with $g=2$. Our smooth proper curve is Gorenstein
and the dual line bundle twisted by the canonical divisor has
degree $2-21<0$, so it has no nonzero sections. Riemann--Roch
\cite[Tag 0BS6]{StacksModel} now gives dimension $21+1-2=20$.

Since $b\ne0$, the element $u=x-a$ is a parameter at $\bar P$.
Let $M_{a,b,n}$ be the matrix with $21$ rows and $20$ columns
whose columns are the coefficients of $u^0,\ldots,u^{20}$ in
\eqref{eq:modelrrbasis}. For either square root $r(t)$ of a series
$h(t)$ with chosen $r_0\ne0$ the recursion is
\[
 r_i=\frac{[t^i]h(t)-\sum_{l=1}^{i-1}r_l r_{i-l}}{2r_0}
 \qquad(1\le i\le20).
\]
Use $h(t)=t^6s(1/t)$, $r_0=1$ for $d_i$, and $h(t)=s(a+t)$,
$r_0=b$ for the series at $\bar P$. For example,
$(d_0,\ldots,d_6)=(1,1,0,4,3,0,3)$.
Write $r_h^{(a,b)}$ for the second series' coefficients and put
$B_{i,l}=\binom{i}{l}a^{i-l}$ if $0\le l\le i$, and $B_{i,l}=0$
otherwise. Row $l$ (numbered from zero) in the two blocks of columns
of $M_{a,b,n}$ has entries
\[
 B_{i,l},\qquad
 \sum_{h=0}^l r_h^{(a,b)} B_{j,l-h}
 -\sum_{h=0}^{j+2-n}d_h B_{3+j-h,l}.
\]
These are ordinary series coefficients. In characteristic five
taking successive derivatives instead would lose information
from order five onwards.

A nonzero kernel vector gives a function vanishing to order at least
$21$ at $\bar P$. As the poles have total degree at most $21$, this
forces the prescribed divisor. Conversely a function with that
divisor gives a kernel vector, and any two such functions differ
by a constant factor. Thus a nonzero kernel has dimension exactly one.

Here are explicit kernel vectors for the six Frobenius orbits.
The notation for field elements is that of \eqref{eq:modelredtable}.
Each vector is printed in two consecutive blocks of ten entries.
\begin{center}\small
\begin{tabular}{@{}ccr@{\quad}l@{\quad}l@{}}
\toprule
$a$&$b$&$n$&Entries $1$ through $10$&Entries $11$ through $20$\\
\midrule
00&01&3&03 44 33 13 20 33 44 22 12 00&04 34 34 01 14 21 23 02 31 10\\
20&02&3&20 21 20 00 03 21 22 31 44 40&43 34 23 31 24 00 40 43 21 10\\
22&23&2&20 10 32 30 14 04 13 10 00 14&24 42 31 11 32 12 24 22 24 10\\
22&32&4&30 10 44 10 03 30 24 04 00 41&23 43 01 01 21 03 12 20 24 10\\
30&02&3&10 22 20 30 01 12 24 03 34 41&04 12 31 32 00 22 11 02 44 10\\
40&01&3&00 13 11 12 04 01 13 10 42 14&03 22 11 30 42 14 04 01 13 10\\
\bottomrule
\end{tabular}
\end{center}
For example, at $(00,01)$ the constant term of each corrected
second-block function is zero except for $j=0$, where it is $w_2$.
Thus the first entry of the matrix product is
$3w_2+2w_2=0$. In every row of the table the recurrence gives
zero in all $21$ entries of the matrix product. The final vector
coordinate is one, proving nonvanishing.
The conjugate vectors are obtained by $w_2\mapsto-w_2$, which preserves
$n$ because the cusps are rational over $\F_5$. This proves the
table and determines all sixty ranks for the five possible $n$
at the twelve points. The one-dimensional kernel gives rank $19$
at the indicated value. A second value with nonzero kernel would
annihilate $\bar t_0$ by a nonzero difference modulo $5$, which
is impossible. Thus the other four ranks at each point are $20$.

\begin{lemma}[Verification by divisor addition]\label{lem:modelcantor}
The identities \eqref{eq:nP} can also be tested on a quintic model by
adding degree-zero divisors in the Jacobian, with the two cusps
represented by the affine points $(0,\pm1)$.
\end{lemma}

\begin{proof}
Modulo $5$ the polynomial $s$ factors as
\[
 (x^3+3x^2+4x+3)(x^3+4x^2+4).
\]
At $0,1,2,3,4$ their respective value lists are $(3,1,1,4,1)$
and $(4,4,3,2,2)$, so both are irreducible over $\F_5$.
Choose a root $\rho$ of the first cubic in $\F_{5^3}$ and extend
scalars to $\F_{5^6}$, which also contains $\F_{25}$. The substitution
$u=1/(x-\rho)$, $v=yu^3$ gives
\[
 v^2=G_5(u),\qquad G_5(u)=u^6s(\rho+1/u).
\]
As $s(\rho)=0$, the coefficient of $u^6$ vanishes and the
coefficient of $u^5$ is $s'(\rho)\ne0$. The five remaining distinct
roots of $s$ give five distinct finite roots of $G_5$.
The point over $\rho$
becomes the unique point $W$ at infinity, and $O_\pm$ map to
$(0,\pm1)$. Write $[R-W]$ for the class represented by the
Mumford pair $(u-u_R,v_R)$ for a finite point $R=(u_R,v_R)$.
For $\bar P=(a,b)$ put $R=((a-\rho)^{-1},b(a-\rho)^{-3})$.
The required comparison is
\[
 21\bigl([R-W]-[O_--W]\bigr)
 =n\bigl([O_+-W]-[O_--W]\bigr).
\]
In Cantor's addition law \cite[Sections~3--4]{Cantor} write the
two pairs as $(U_i,V_i)$, with $U_i$ monic, $U_i\mid G_5-V_i^2$
and $\deg V_i<\deg U_i$. Compute the monic common gcd
$d$ of $U_1,U_2,V_1+V_2$ and write it as
$d=h_1U_1+h_2U_2+h_3(V_1+V_2)$. The composed pair is
\[
 U=U_1U_2/d^2,\qquad
 V=\frac{h_1U_1V_2+h_2U_2V_1+h_3(V_1V_2+G_5)}{d}\pmod U .
\]
Here the curve has odd degree, its defining polynomial is squarefree
and $2$ is invertible. To check the formula with our sign convention,
let $D_i$ be the effective affine divisor cut out by $U_i,v-V_i$.
It has degree $\deg U_i$, and the pair represents
$[D_i-(\deg U_i)W]$. In $D_1+D_2$ the polynomial $d$ removes the
complete fibres of $u$. Indeed, away from the branch points two
opposite ordinates above a common root with multiplicities $e_1,e_2$
satisfy $V_1+V_2\equiv0$ to order at least $\min(e_1,e_2)$,
since $(V_1-V_2)(V_1+V_2)=V_1^2-V_2^2$ there and the first factor
is a unit. Equal nonzero ordinates contribute nothing to $d$.
At a branch point $G_5$ has a simple zero, so $U_i\mid G_5-V_i^2$
allows multiplicity at most one and two copies form a full fibre.
Each such fibre is equivalent to $2W$.

Let $N$ be the numerator in the expression for $V$. Modulo $d$ we
have $V_2=-V_1$ and $V_1^2=G_5$, hence $d\mid N$. Moreover
\[
 dv-N=h_1U_1(v-V_2)+h_2U_2(v-V_1)-h_3(v-V_1)(v-V_2)
\]
vanishes along $D_1+D_2$, with multiplicities. Dividing by $d$
leaves exactly the vanishing required on the residual divisor,
whose polynomial of abscissas is $U$. Reducing $N/d$ modulo $U$
preserves this vanishing. The remaining divisor contains no full
fibre, so these congruences at its abscissas give $U\mid G_5-V^2$.

If $\deg U>2$, replace $U$ by the monic associate of
$(G_5-V^2)/U$ and $V$ by $-V$ modulo the new $U$. In fact $v-V$
cuts out the current divisor and a complementary divisor whose
abscissas are the roots of this quotient with multiplicities.
Its only pole is at $W$, so taking the hyperelliptic conjugate
of the complement preserves the class. This also explains why
the leading coefficient of $G_5$ need not be one. For $m=\deg U>2$
the next degree is at most $\max(5,2m-2)-m<m$. The process ends
with $\deg U\le2$. Negation changes the sign of $V$.
The initial difference for a finite $R$ with
$u_R\ne0$ is represented by
\[
 [R-O_-]\ \longleftrightarrow\
 \left(u(u-u_R),\,1+\frac{v_R-1}{u_R}u\right),
\]
since $-[O_--W]=[O_+-W]$. The cusp difference itself is twice
$[O_+-W]$ and has pair
$(u^2,1+G_5'(0)u/2)$ by Taylor expansion at $(0,1)$.
For each row of \namedref{Proposition}{prop:modelrr}, form the
first pair and double it four times. Adding the fourth double,
the second double and the initial pair gives the multiple
$16+4+1=21$. Subtracting the indicated multiple of the cusp
difference gives $(1,0)$, the identity pair. Equality after extending the finite field is
equivalent to equality over $\F_{25}$ because the map on rational
points of $J$ is injective.
\end{proof}

\subsection{A calculation using only the special fibre}

The cuspidal projection and the value of $f$ enter the residual
logarithm with different precision requirements. The former uses
only the reduction of the point. For the latter we would ordinarily
lift every line modulo $25$. In the family below the coefficients
in the quotient equation supply the extra factor of $5$.

\begin{prop}[The first Kummer values from abscissas]\label{prop:modelKummer}
Take $B\in\Z_5^\times$ and $k\in\Z_5$. On
\[
 E'\colon Y_1^2=X_1^3+5kX_1+B
\]
let $C'$ be any geometric line of order $31$. On the reduced
curve choose one point from each of the fifteen nonzero pairs
modulo sign on the reduced line. Denote their abscissas by
$x_1,\ldots,x_{15}$, and put
\[
 S_i=\sum_{r=1}^{15}x_r^i,\qquad
 \bar h_{C'}(T)=\prod_{r=1}^{15}(T-x_r).
\]
Then $\bar h_{C'}\in\F_{25}[T]$. Use the unramified quadratic
extension of $\Q_5$ with residue field $\F_{25}$ and write
$\ell_v(u)=(u^{24}-1)/5\bmod5$ for its unit logarithm
as in \namedref{Lemma}{lem:twologs}. We have
\begin{equation}\label{eq:modelKummer}
\begin{aligned}
 (\bar f,\overline{\mathfrak H},\overline{\mathfrak F})(E',C')
 &=\left(\frac{\operatorname{disc}(\bar h_{C'})}{(-432\bar B^2)^{35}},
             \frac{S_1^3}{\bar B},1\right),\\
 \ell_v(f(E',C')^6)&=\frac{2S_3}{\bar B}+\bar k\frac{S_1}{\bar B}.
\end{aligned}
\end{equation}
In particular, writing $P=(E',C')$, the corrected local value is
\begin{equation}\label{eq:shortresidue}
 \ell_v(f(P))-3n(\bar P)
 =\frac{2S_3+\bar k S_1}{\bar B}
  +1-\operatorname{Tr}_{\F_{25}/\F_5}\left(\frac{S_1^3}{\bar B}\right).
\end{equation}
For a fixed reduced line the slope in $\bar k$ is $S_1/\bar B$.
\end{prop}

\begin{proof}
Cubing permutes $\F_5$, so on the special fibre there is one affine
point for each ordinate in $\F_5$. Including the origin gives
six points, so the Frobenius trace is $5+1-6=0$. The $5$-power
Frobenius $\pi$ therefore satisfies $\pi^2=[-5]$
\cite[Theorem~V.2.3.1]{SilvermanAEC}. Every line is stable under
$\pi^2$, which permutes the abscissas on that line. This proves
the field assertion for the coefficients of $\bar h_{C'}$ and
also gives $S_i\in\F_{25}$. Since the $31$-torsion is finite
\'etale over $\Z_5$, reduction identifies the geometric torsion
groups equivariantly. Thus the lifted line as a subgroup, and
hence $f(E',C')$, are defined over the unramified quadratic
extension of $\Q_5$. Individual generators may require a larger
unramified extension.

Write $a'=5k$ and let $\widehat S_i$ be the same power sums on the
lifted line. In V\'elu's formulas \cite{Velu} the contributions
of a pair of abscissa $X_1$ to the two sums to be multiplied by
$5$ and $7$ are $6X_1^2+2a'$ and $10X_1^3+6a'X_1+4B$,
respectively. Summing gives
\[
 a''=a'-30\widehat S_2-150a',\qquad
 b''=B-70\widehat S_3-42a'\widehat S_1-420B .
\]
In particular the term $-420B$ is $-7\cdot15\cdot4B$.
Thus $5\mid a''$ and $b''\equiv B\bmod5$.
The two discriminants modulo $5$ coincide with $-432\bar B^2$.
The first row of \eqref{eq:modelKummer} follows from
\eqref{eq:f6} and \eqref{eq:modelHF}, since $s_1=2\widehat S_1$
and $2\cdot2^3/31^3\equiv1\bmod5$.

For the second row, define $c=(1-b''/B)/5\bmod5$. The formula for
$b''$ gives
\[
 c=14S_3/\bar B+42\bar k S_1/\bar B+84\quad\text{in }\F_{25}.
\]
Both discriminants modulo $25$ are $-432$ times the square of their
respective constant coefficients, since the cubic terms in $a',a''$
vanish. In particular, for any lift $\widehat c$ of $c$,
\[
 \frac{\Delta(E')}{\Delta(E'/C')}
 \equiv(1-5\widehat c)^{-2}\equiv1+10\widehat c\pmod{25}.
\]
By \namedref{Lemma}{lem:twologs} its unit logarithm is $-2c$,
and $\ell_v(31)=\ell_v(1+5\cdot6)=-6=4$ in $\F_5$.
Applying \eqref{eq:f6} now gives
\[
 \ell_v(f^6)=12\ell_v(31)-2c
 =48-168-28S_3/\bar B-84\bar k S_1/\bar B .
\]
Reduction modulo $5$ gives \eqref{eq:modelKummer}. The dependence on the
torsion lifts has disappeared since each power sum in the formula
for $b''$ was multiplied by a multiple of $5$. Finally
$\ell_v(f^6)=6\ell_v(f)=\ell_v(f)$ in characteristic five.
Substituting $\overline{\mathfrak H}=S_1^3/\bar B$ in
\eqref{eq:shortn} and using $-9=1$ and $3/2=-1$ in $\F_5$
gives \eqref{eq:shortresidue}. For a global marked point over
a field satisfying \namedref{Lemma}{lem:cuspidal}, the projection
in \eqref{eq:nP} selects precisely the reduction of the summand
$n_v([P-\infty])t_0$ of \eqref{eq:decomp31}. In that case the
left side of \eqref{eq:shortresidue} is $\Lam_v([P-\infty])$.
\end{proof}

\begin{lemma}[Enumeration over a field of degree six]\label{lem:modelsix}
Let $\pi$ denote the $5$-power Frobenius of the original reduced
curve in \namedref{Proposition}{prop:modelKummer}. Its $32$ sets
of abscissas can be obtained on a quadratic twist over $\F_{5^6}$.
Transport $1+\pi$ to this twist by the twisting isomorphism.
Starting from one nonzero point of order $31$, the powers with
exponents $0,\ldots,31$ give exactly one generator for each line.
\end{lemma}

\begin{proof}
With $w_2^2=2$ as in \eqref{eq:modelredtable}, put $\omega_*=2+w_2$.
Then $\omega_*^2-4\omega_*+2=0$, $\omega_*^{12}=-1$ and
$\omega_*^8=2+3w_2\ne1$. Every proper divisor of $24$ divides
$8$ or $12$, so $\omega_*$ has order $24$.
It is neither a square nor a cube in $\F_{25}$. Adjoining
$t$ with $t^3=\omega_*$ gives $\F_{5^6}$ and $\omega_*$ remains
a nonsquare in this odd-degree extension.

Consider $\omega_* Y^2=X_1^3+\bar B$ over $\F_{5^6}$. The map to
the original special fibre is $Y_1=\sqrt{\omega_*}\,Y$, which leaves
the abscissa unchanged. On the original curve the sixth power
of $\pi$ equals $[-125]$. The $5^6$-power map negates
$\sqrt{\omega_*}$, so the Frobenius of the twist corresponds to $[125]$.
Its rational points are precisely the kernel of $[125]-[1]=[124]$.
This kernel is the direct sum of the $4$-torsion and the $31$-torsion
because $124=4\cdot31$ with coprime factors. Multiplication by $4$
kills the former and is invertible on the latter. One may therefore enumerate $X_1$,
extract a square root of $(X_1^3+\bar B)/\omega_*$ when it exists,
and stop at the first point whose quadruple is nonzero.
In the twisted coordinates the original $\pi$ has formula
$(X_1,Y)\mapsto(X_1^5,\omega_*^2Y^5)$.

The polynomial $T^2+5$ is irreducible over $\F_{31}$, since
$(-5)^{15}\equiv(-1)^5=-1\pmod{31}$. Thus $\F_{31}[\pi]$
on the $31$-torsion is a field of order $31^2$. The torsion space
has dimension one over it, so multiplication acts simply transitively
on nonzero vectors, and the action modulo scalars is simply transitive
on lines. The rule
$(a+b\pi)^2=(a^2-5b^2)+2ab\pi$ yields
\[
\begin{gathered}
 (1+\pi)^2=27+2\pi,\qquad
 (1+\pi)^4=27+15\pi,\qquad
 (1+\pi)^8=7+4\pi,\\
 (1+\pi)^{16}=25\pi,\qquad
 (1+\pi)^{32}=6 .
\end{gathered}
\]
The projective order is therefore $32$. In a basis $(P,\pi P)$
write $r$ for the slope of the vector $P+r\pi P$ and use
$\infty$ for the line of $\pi P$. Multiplication by $1+\pi$
sends $r$ to $(1+r)/(1-5r)$ with the usual projective conventions.
For each resulting generator $Q$, the abscissas of
$Q,[2]Q,\ldots,[15]Q$ are distinct and $[16]Q=-[15]Q$.
Two different lines cannot share an abscissa because the corresponding
points would agree up to sign. The resulting $32\cdot15=480$
abscissas therefore exhaust the nonzero $31$-torsion modulo sign.
\end{proof}

\section{Supersingular descent at five}\label{sec:inert5}

We start with the four maximal orders in \namedref{Table}{tab:D} for which both $5$ and $31$
are inert in the CM field $F$. Fix $C_0\subset E[31]$ and use
$K=\Q(C_0)$, $L=KF$, $G=\Gal(L/F)$, the reflection $\sigma_0$
fixing $C_0$ and the central involution $\tau$ of
\namedref{Lemma}{lem:lines}. In particular the hypotheses at the
start of \namedref{Section}{sec:reslog} hold for $K$ once we prove
$5\nmid h_K$. The order of discriminant $-28$ will enter through a rational
isogeny from the row of discriminant $-7$. At $5$ a marking of a
deformation and a Galois conjugate of a CM line involve different
actions. A congruence on special fibres commutes with Frobenius,
so the projective group $G_\pi$ of the linear centralizer of
$5$-Frobenius $\pi$ controls which markings are possible
by \namedref{Proposition}{prop:label}. The conjugates
of the known CM point are indexed by $G$. This distinction lets
us test a local deformation against global divisors without
assuming that the unknown curve has CM.

The proof has two arithmetic steps. First the localized units
leave only five pairs of markings and coefficients across the
four models. Then traces of CM points determine which cuspidal
corrections can occur together. The discriminant identity in
\namedref{Lemma}{lem:ssdiscquot} also determines the global Kummer
image and the Mordell--Weil ranks. The tangent argument uses
only its anti-invariant part.

\subsection{The four models and their marked discs}

A quadratic twist preserving the given congruence allows us
to fix the constant term of a short equation at $5$. This leaves
one coefficient to vary and makes its first digit comparable
across all embeddings of the line field.

\begin{definition}[Models and generators]\label{def:ssmodels}
Take $E$ from \namedref{Table}{tab:inert}, with Weierstrass coefficients
in the order $a_1,a_2,a_3,a_4,a_6$. Write $A_0=-27c_4$ and
$B_0=-54c_6$ for its short coefficients, with the invariants
of \namedref{Lemma}{lem:reference}. Put $k_0=A_0/5\bmod 5$.
Let $\theta=\sqrt{-2}$ for $D=-8$ and $\theta=(1+\sqrt D)/2$
otherwise. Denote its trace by $t_\theta$ and its norm by $N$.
The last column specifies an integer $v_\theta$ used to choose
$\gamma\in G$ represented by $1+v_\theta\theta$ on $31$-torsion.
\end{definition}

\begin{table}[htbp]\centering\small
\begin{tabular}{@{}rlrrrrr@{}}
\toprule
$D$ & $[a_1,a_2,a_3,a_4,a_6]$ & $j(E)$ & $k_0$ & $t_\theta$ & $N$ & $v_\theta$\\
\midrule
$-7$ & $[1,-1,0,-2,-1]$ & $-3375$ & $3$ & $1$ & $2$ & $2$\\
$-8$ & $[0,4,0,2,0]$ & $8000$ & $1$ & $0$ & $2$ & $1$\\
$-67$ & $[0,0,1,-7370,243528]$ & $-5280^3$ & $1$ & $1$ & $17$ & $4$\\
$-163$ & $[0,0,1,-2174420,1234136692]$ & $-640320^3$ & $1$ & $1$ & $41$ & $1$\\
\bottomrule
\end{tabular}
\caption{CM models from the tables of elliptic curves over $\Q$
\cite{LMFDB} and choices of generators.}\label{tab:inert}
\end{table}

\begin{lemma}[The two actions on the lines]\label{lem:ssactions}
Each model has good reduction $\widetilde E$ at $5$, with
$\widetilde E\colon y^2=x^3+\bar B_0$ and $5$-Frobenius $\pi$
satisfying $\pi^2=[-5]$. All $31$-torsion points are defined
over the unramified extension of degree $12$. Its residue field
will be denoted by $\kappa_{12}=\F_{5^{12}}$. On the set of lines the
groups $G=\langle\gamma\rangle$ and $G_\pi=\langle 1+\pi\rangle$
are distinct cyclic groups of order $32$, each acting simply
transitively. The projective action of $\pi$ inverts $G$ by
conjugation. We have $\tau=\gamma^{16}$. There are sixteen places
of $K$ above $5$, with residue field $\F_{25}$, exchanged in pairs
by $\tau$.
\end{lemma}
\begin{proof}
Substitution of the four sets of invariants gives, in table order,
\[
\begin{array}{r|rr}
D&A_0&B_0\\ \hline
-7&-2835&-71442\\
-8&-4320&96768\\
-67&-9551520&11362054032\\
-163&-2818048320&57579881513616 .
\end{array}
\]
The formula $j=1728\cdot 4A_0^3/(4A_0^3+27B_0^2)$ gives the stated
invariants. Thus $v_5(A_0)=1$, $5\nmid B_0$ and the short equation
is smooth over $\Z_5$. Cubing permutes $\F_5$, so there is one
abscissa for every ordinate on the affine special fibre. Including
the origin gives six points. The Frobenius equation is therefore
$\pi^2+[5]=0$. As $(-5)^3=-1\bmod31$, we get $\pi^{12}=1$ on
$\widetilde E[31]$. Finite \'etaleness identifies this torsion with
its lift to the unramified ring.

Both $-5$ and $D$ are nonsquares modulo $31$. Hence the algebras
generated on this torsion by $\pi$ and by $\theta$ are quadratic
fields over $\F_{31}$. Multiplication by the nonzero elements of
either field, modulo scalars, acts simply transitively on the lines.
In either projective group an element represented by $u$ has order
$32$ if its norm to $\F_{31}$ is a nonsquare. Indeed $u^{480}$ is
the fifteenth power of its norm, and $u^{16}$ is scalar exactly
when $u^{480}=1$. The norms of $1+v_\theta\theta$ are
$1+v_\theta t_\theta+v_\theta^2N$, congruent to $11,3,29,12$
respectively modulo $31$, and the norm of $1+\pi$ is $6$.
Each is a nonsquare. Since $5$ is inert, $\pi$ conjugates CM
endomorphisms to their conjugates in $F$ and thus inverts their
projective classes. In particular $\pi$ cannot centralize $G$,
whereas it centralizes $G_\pi$. The element $2\theta-t_\theta$
represents $\sqrt D$, hence the unique involution of $G$,
which is $\gamma^{16}$. This involution exchanges the two
line labels related by $\sqrt D$. It is distinct from the class of
$\pi$, which is $(1+\pi)^{16}$ in $G_\pi$ by uniqueness of the
involution there.
The assertions on $K$ follow from \namedref{Lemma}{lem:lines}.
\end{proof}

\begin{lemma}[Normalization of the supersingular disc]\label{lem:ssdisc}
If $A/\Q$ satisfies $A[31]\simeq E[31]$, so does its twist
$A^{(D)}$. Exactly one of the two admits an equation
\[
 \mathcal E^{\mathrm{ss}}_t\colon y^2=x^3+(A_0+t)x+B_0,\qquad t\in5\Z_5,
\]
over $\Z_5$. The parameter $t$ is unique.
\end{lemma}
\begin{proof}
The endomorphism $\sqrt D$ changes sign under the nontrivial
automorphism of $F/\Q$. Composing with the geometric identification
of $E$ with its $D$-twist gives a rational isogeny of degree
$|D|$, prime to $31$. Twisting the given torsion isomorphism by
the same character proves the first assertion.

By \namedref{Lemma}{lem:good}, $A$ has good reduction and $a_5(A)=0$.
Take a minimal short equation with coefficients $a',b'$. The
coefficient of $x^4$ in $(x^3+a'x+b')^2$ is $2a'$. Summing this
polynomial over $\F_5$ counts the sum of quadratic characters of
the cubic modulo $5$ by Euler's criterion. Indeed $\sum_x x^m$
vanishes in $\F_5$ for $0\le m\le6$ except at $m=4$, where it
equals $-1$. The sum of characters is therefore congruent to
$-2a'$. It equals $-a_5(A)$ over the integers,
so $5\mid a'$. Smoothness then forces $5\nmid b'$.
The sixth powers among $5$-adic units are exactly the units
congruent to $\pm1$ modulo $5$. Indeed the sixth-power map on
$\F_5^\times$ is squaring and each root lifts uniquely by Hensel's
lemma. The twist multiplies $b'$ by $D^3\equiv\pm2\bmod5$.
Exactly one ratio $b'/B_0$, $D^3b'/B_0$ is a sixth power.
Rename the coefficients of the selected curve $a',b'$.
Under $(x,y)\mapsto(u^2x,u^3y)$ they become $(a'u^4,b'u^6)$.
The two choices of $u$ with $u^6=B_0/b'$ differ by sign and give
the same $a'u^4$.
An isomorphism between short equations in characteristic zero
preserving the origin is a scaling, so there is no further choice
of the coefficient $A_0+t$.
\end{proof}

\begin{definition}[Markings and the first coefficient]\label{def:sslabels}
For the model of \namedref{Lemma}{lem:ssdisc} write
$k=(A_0+t)/5\bmod5$ and $\alpha_e=(1+\pi)^e\in G_\pi$ for
$0\le e<32$. A pair $(e,k)$ specifies the curve with coefficients
$(5k,B_0)$ modulo $25$ and, at the embedding corresponding to
$C'$, the unique lift of $\alpha_e C'$ as in \eqref{eq:label}.
Here the special fibres coincide, so we use $\beta=1$ in that formula.
The identity marking of $E$ is $(0,k_0)$.
\end{definition}

\subsection{Identifying the reduction of the CM action}\label{cmtraces:cert}

The supersingular curve has extra automorphisms. We recover the
CM subalgebra acting on its $31$-torsion by identifying the possible
kernels of degree $N$ and imposing two equations on the quotient maps.

\begin{lemma}[The two kernels in characteristic zero]\label{lem:ssaux}
In the short model, the union of the abscissas of the nonzero
points in $\ker\theta$ and $\ker\bar\theta$ is the root set of
a single rational irreducible factor of the $N$-torsion abscissa
polynomial. The factor degrees and the selected degree are
\[
\begin{array}{c|cccc}
 D&-7&-8&-67&-163\\ \hline
 \text{degrees of all factors}&1,2&1,2&16,128&40,800\\
 \text{degree of the required product}&2&1&16&40 .
\end{array}
\]
These abscissas remain distinct upon reduction at $5$.
\end{lemma}
\begin{proof}
The two endomorphisms $\theta$ and
$\bar\theta$ are conjugate over $\Q$, so the union of the abscissas of their
nonzero kernel points is defined over $\Q$. In the split cases the kernels
are distinct lines of $E[N]$, since the ideals $(\theta)$ and
$(\bar\theta)$ are coprime. In the ramified case $D=-8$ the two kernels
coincide.
For $N=2$ the polynomials are $(X-63)(X^2+63X+1134)$ and
$(X-48)(X^2+48X-2016)$. The two distinct conjugate kernels in the
first row give its quadratic factor. The invariant kernel in the
second row gives its linear factor. For $N=17,41$ the CM discriminants are $-67,-163$,
respectively. The order is maximal, $N$ is odd, $j(E)\ne0$ and
$D=t_\theta^2-4N\equiv1\bmod N$, so $N$ splits and does not
divide the conductor. By \cite[Proposition~1.14(i)]{Zywina}
the image on $E[N]$ has order $2(N-1)^2$ and is conjugate to
the split Cartan normalizer. To identify the axes in this
description, note that $E[N]$ is free of rank one over
$\OO/N\simeq\F_N\times\F_N$ by complex uniformization. The two
factors are the two kernels. Every Galois element preserves
or exchanges them by the action on CM endomorphisms. Their
unordered stabilizer already has order $2(N-1)^2$, hence is the
whole image. In particular all diagonal rescalings occur.
Modulo sign, the two coordinate axes give a single
orbit over $\Q$ of length $N-1$, and points with both coordinates
nonzero give an orbit of length $(N-1)^2/2$. In particular the required
factor is unambiguous. Good reduction and $5\nmid 2N$ preserve the
distinct abscissas of the pairs modulo sign, including singleton pairs
at $N=2$.
\end{proof}

\begin{lemma}[Separating the two kernels in characteristic five]\label{lem:sssep}
For $N$ odd the reduced kernel factors are precisely the monic
divisors over $\F_{25}$ of the selected factor, of degree $(N-1)/2$,
stable under doubling and tripling on abscissas. For $N=2$ the
individual roots of the selected factor specify the kernels.
\end{lemma}
\begin{proof}
Put $B=\bar B_0$, so the equation is $y^2=x^3+B$. The square of the
$5$-Frobenius acts on the auxiliary torsion by $[-5]$. Thus
each kernel is stable under this square and its monic abscissa
polynomial has coefficients in $\F_{25}$. To enumerate all
candidates without presupposing their irreducibility, group the
irreducible factors over $\F_{5^{12}}$ into orbits of coefficientwise
$25$th power and take products of total degree $(N-1)/2$ for odd $N$.
The test on a proposed product $h$ of degree $d$ is
\[
 D_m(X)^d\,h\bigl(U_m(X)/D_m(X)\bigr)\equiv0\pmod h
 \quad(m=2,3).
\]
Here $U_m/D_m$ is the abscissa of the multiple by $m$. The chord and
tangent laws give the following formulas, with
$R=X^3+B$ and $S_3^*=3X^4+12BX$,
\[
\begin{aligned}
 D_2&=4R, & U_2&=X^4-8BX,\\
 D_3&=(S_3^*)^2, & U_3&=X(S_3^*)^2-8R(X^6+20BX^3-8B^2).
\end{aligned}
\]
Both denominators are prime to $h$, since the orders of the points under
consideration are $17$ or $41$. The roots of a surviving polynomial are
therefore stable under the action on abscissas of
$\langle -1,-5,2,3\rangle\subset(\Z/N)^\times$. This is the whole
group because $5$ has order $16$ modulo $17$, and modulo $41$ the subgroup
generated by $-1,-5,2$ has order $20$ and does not contain $3$.
In fact $5^8=-1\bmod17$. Modulo $41$ we have $2^{10}=-1$,
$2^4\ne1$, $(-5)^{20}=1$ and $3^{20}=-1$. Thus the first three
generators give the subgroup of squares and $3$ gives its other coset.
A single abscissa thus gives a full orbit of length $(N-1)/2$ in the
same line. The two possible products are precisely the two reduced
CM kernels. The test at $3$ rules out combining fragments of the two
lines when $N=41$. For $N=2$ one simply takes the roots of the selected
factor. The numbers of candidate kernels in table order are $2,1,2,2$.
\end{proof}

\begin{lemma}[Removing the extra automorphisms]\label{lem:ssautom}
The normalized quotients by the kernels of \namedref{Lemma}{lem:sssep}
and the isomorphisms back to $\widetilde E$ determine the action of
$\theta$ on $\widetilde E[31]$ up to replacing it by $\bar\theta$.
They determine $G$ and $\tau$ uniquely.
\end{lemma}
\begin{proof}
For each kernel take the normalized quotient \cite{Velu} and run through
the isomorphisms back to the original special fibre. Let $\pi$ be
$5$-Frobenius. Choose any nonzero $P\in\widetilde E[31]$. By the irreducibility
of $X^2+5$ modulo $31$, the pair $P,\pi P$ is a basis.
For the composite endomorphism $T$ check the identities
\[
 T^2-t_\theta T+[N]=0,\qquad
 T\pi=\pi([t_\theta]-T)
\]
on \emph{both} basis vectors. These are tests on actual isogenies, since
the previous step identified actual cyclic kernels. The reductions of
the CM endomorphisms satisfy the identities by specialization and the
nontrivial action of Frobenius on $F$. They are defined over $\F_{25}$
and in particular occur among the choices over $\F_{5^{12}}$.

For uniqueness let $T_0$ be the true reduction for the chosen kernel.
Any other choice equals $uT_0$ for $u\in\mu_6$, since the
two maps have the same kernel and the residual invariant is zero
\cite[Theorem~III.10.1]{SilvermanAEC}. Write $\widehat T$ for
the dual. As $N$ is prime to $31$, the first identity on $31$-torsion
implies $[t_\theta]-T=[N]T^{-1}=\widehat T$. Hence
$\pi T\pi^{-1}=\widehat T$, and similarly for $T_0$. Since
$\pi u\pi^{-1}=u^5=u^{-1}$, comparison gives
$u^{-1}\widehat T_0=\widehat T_0u^{-1}$. Here all relations involving $\pi^{-1}$ or $T^{-1}$ are
identities on the two-dimensional $31$-torsion space. The polynomial
of $T_0$ is irreducible modulo $31$ because $(D/31)=-1$. Its centralizer is the
field $\F_{31^2}$. If $u\ne\pm1$, the polynomial of $u$ has two
distinct roots in $\F_{31}$ since $31\equiv1\bmod 6$. Its action
cannot be scalar since it has determinant one by the Weil pairing and
$u\mp1$ is a nonzero endomorphism of degree at most four. This contradicts
membership in that field. Of $T_0,-T_0$ only $T_0$ has the required
trace when $t_\theta=1$. When $t_\theta=0$ the two signs are conjugate.
In all four cases the surviving maps are conjugate, with the same
subalgebra $\F_{31}[T_0]$ and the same projective CM group. They yield
the same involution $\tau$ because $2T_0-t_\theta$ changes sign on
conjugation. Changing the generator of the cyclic group only reindexes
the traces.
\end{proof}

\subsection{Coordinates for the local calculations}

We now fix coordinates in which the two permutations and the
local unit classes can be recovered from small arrays. Only two
coefficients are needed for the value at each line, although
the individual generators of a line need a larger field.

\begin{definition}[Lines and residue coordinates]\label{def:sscoordinates}
Let $\xi$ be a root in $\kappa_{12}$ of the polynomial
\[
 H_{\kappa_{12}}(X)=X^{12}+2X^{11}+3X^{10}+2X^9+2X^8+X^7
                 +2X^5+X^4+2X^3+4X^2+2 .
\]
In the next display a string $d_0d_1\cdots d_{11}$ denotes
$\sum_{i=0}^{11}d_i\xi^i$. Take a point $P_*$ with the displayed
abscissa and either ordinate. Use the ordered basis $(P_*,\pi P_*)$
on $\widetilde E[31]$ and $(1,\omega)$ on $\F_{25}$.
The four entries of $T$ are listed in row order, with the
matrix acting on columns.
\[
\begin{array}{r|cc|c}
D & x(P_*) & \omega & T\\ \hline
-7   &443234410134&121201341300&(27,13,15,5)\\
-8   &443234410134&021201341300&(9,9,8,22)\\
-67  &131133334032&013103423400&(9,19,10,23)\\
-163 &232321223204&313103423400&(21,19,10,11)
\end{array}
\]
Index lines by $r$ from $0$ to $31$. For $0\le r<31$ the line
is $\langle P_*+r\pi P_*\rangle$, and line $31$ is
$\langle\pi P_*\rangle$. We write $r$ also for the line, so that
$\gamma r$ means the index of its image.
\end{definition}

\begin{lemma}[Coordinate verification]\label{lem:sscoords}
These prescriptions give bases, and $T$ is the matrix of one of
the two conjugate reductions of $\theta$. Thus the permutations
$\gamma$ and $\alpha_1$ are given respectively by
\[
 I+v_\theta T,\qquad I+\begin{pmatrix}0&-5\\1&0\end{pmatrix}
\]
on the projective line. Changing the choice of conjugate in the
first matrix replaces $\gamma$ by $\gamma^{-1}$.
\end{lemma}
\begin{proof}
Here are explicit tests for the field and point choices. Reducing
powers modulo $H_{\kappa_{12}}$ gives $X^{5^{12}}=X$ and
$\gcd(H_{\kappa_{12}},X^{5^i}-X)=1$ for $i=4,6$. This proves irreducibility
since every proper divisor of $12$ divides $4$ or $6$. Substitution
of the four strings for $\omega$ gives the respective minimal
polynomials
\[
 X^2+4X+2,\quad X^2+X+2,\quad X^2+3X+3,\quad X^2+2X+3 .
\]
For $x=x(P_*)$ one finds $(x^3+\bar B_0)^{(5^{12}-1)/2}=1$.
The doubling formula in \namedref{Lemma}{lem:sssep}, iterated five times,
returns $x$. To distinguish the sign of the ordinate, start at
$x_0=x$, set $x_{i+1}=(x_i^4-8\bar B_0x_i)/(4(x_i^3+\bar B_0))$
and multiply the five factors
\[
 \frac{3x_i^2(x_i-x_{i+1})}{2(x_i^3+\bar B_0)}-1,
 \qquad 0\le i\le4 .
\]
Each factor is the ratio of the new ordinate to the old. Their
product is $1$ in all four rows. Thus $[32]P_*=P_*$ and $P_*$
has exact order $31$. Irreducibility of the Frobenius polynomial
on this torsion makes $P_*,\pi P_*$ a basis.

For the matrix check, take each kernel obtained in
\namedref{Lemma}{lem:sssep}. Evaluate the normalized quotient on $P_*$
and $\pi P_*$ by adding to each coordinate of the input $R$ the
sum of the corresponding coordinate differences at $R+Q$ and $Q$,
over nonzero kernel points $Q$ \cite{Velu}. The terms for $Q,-Q$
combine to rational functions of $x(Q)$. One may sum these by
taking the trace modulo the kernel factor. If the quotient has
constant coefficient $B'$, the isomorphisms back have scalings
$u^6=\bar B_0/B'$ and send $(x,y)$ to $(u^2x,u^3y)$.
Testing the two identities of \namedref{Lemma}{lem:ssautom} gives
the displayed columns and their conjugates, obtained by
$T\mapsto t_\theta I-T$. For example, the columns at $D=-8$ are
$(9,8)^t$ and $(9,22)^t$ up to simultaneous sign.
Explicitly, to read either column list the $31$ multiples of
each basis vector and find the unique pair of indices whose
sum of multiples equals the computed image. The matrix of $\pi$
follows from $\pi^2=[-5]$. Finally
$(1+v_\theta\theta)(1+v_\theta\bar\theta)$ is a nonzero scalar
modulo $31$, proving the last assertion.
\end{proof}

\paragraph{A second verification by power series.}
\phantomsection\label{ss:formalcm}
One can check the four matrices without factoring any division
polynomial. We use the differential equation for the abscissa of an
isogeny and rational reconstruction, as in the algorithms of Elkies
and the series approach of Stark reviewed by Bostan, Morain, Salvy
and Schost \cite[Sections~4.2 and~6.2]{BMSS}. We spell out the
normalization because the endomorphism has a nontrivial multiplier
on differentials and the final residue characteristic is small.

Write $a=A_0$, $b=B_0$ and take the identification of the CM order
with endomorphisms in which $[\theta]^*(dx/(2y))=\theta\,dx/(2y)$.
The other identification replaces $\theta$ by $\bar\theta$.
Since $[\theta]$ commutes with negation, the abscissa of its value
at $(x,y)$ is a rational function $R_\theta(x)$. The ordinate
is $R_\theta'(x)y/\theta$, by pullback of the differential. Hence
\[
 R_\theta'(x)^2(x^3+ax+b)
   =\theta^2\bigl(R_\theta(x)^3+aR_\theta(x)+b\bigr).
\]
The parameter $-x/y$ at the origin is multiplied to first order
by $\theta$. Thus $R_\theta(x)$ has leading term $x/\theta^2$.
Put $s=1/x$ and $g(s)=\theta^2sR_\theta(1/s)=\sum_{j\ge0}c_js^j$,
so $c_0=1$. As $R_\theta'(x)=(g-sg')/\theta^2$, the equation becomes
\[
 (g-sg')^2(1+as^2+bs^3)
     =g^3+\theta^4as^2g+\theta^6bs^3 .
\]
For $j>0$, the coefficient of $c_j$ in degree $j$ of the left side
minus the right side is $2(1-j)-3=-(2j+1)$. Consequently $c_j$
is the coefficient of $s^j$ in that difference with
$g=\sum_{i<j}c_i s^i$, divided by $2j+1$. For example,
$c_1=0$, $c_2=a(1-\theta^4)/5$ and $c_3=b(1-\theta^6)/7$.
We divide in $\Q[\theta]$ using $\theta^2=t_\theta\theta-N$,
including when $5\mid 2j+1$. Only after cancellation do we reduce
the two rational coordinates modulo five.

To justify reduction, the curve has good reduction at $5$ and the
endomorphism extends over the local ring by the N\'eron mapping
property \cite{BLR}. Its multiplier is a unit because $5\nmid N$.
In the formal parameter $u=-x/y$, the functions $1/x$ and
$1/R_\theta(x)$ have the form $u^2$ times integral units, with
leading coefficients $1$ and $\theta^2$. They are invariant under
$u\mapsto-u$. Thus $s$ is an integral parameter in $u^2$, and the
series for $g$ has integral coefficients and specializes to that
of the reduced endomorphism. The computation also checks that each
coordinate in the basis $1,\theta$ has denominator prime to $5$.

The kernel of $[\theta]$ is contained in the finite \'etale
$N$-torsion. Under specialization its $N$ geometric points
remain distinct. Conversely every reduced kernel point lies in
the reduced $N$-torsion by $[\bar\theta][\theta]=[N]$ and lifts
to a kernel point by injectivity of specialization on this torsion.
The reduction is separable because its differential is nonzero.
It therefore has degree $N$, and so does its map on abscissas.
Indeed composing the degree-two abscissa map with the reduced
isogeny gives degree $2N$, and the same composite factors through
the source abscissa map. The induced map on abscissas has a simple pole at infinity. Thus
$R_\theta$ there has numerator and denominator of degrees $N$ and
$N-1$, and the reduced $g$ has the form $U_\theta(s)/V_\theta(s)$ with degrees
at most $N,N-1$ and $U_\theta(0)=V_\theta(0)=1$. Write $V_\theta(s)=1+\sum_{j=1}^{N-1}v_js^j$
and denote the reductions of the $c_j$ by $\widetilde c_j$.
For either root of $X^2-t_\theta X+N$ in $\F_{25}$ solve
\[
 \sum_{j=1}^{N-1} v_j\widetilde c_{m-j}=-\widetilde c_m
       \qquad(N+1\le m\le 2N-1)
\]
and take $U_\theta$ to be the truncation of $V_\theta g$ through degree $N$.
The systems have respectively $1,1,16,40$ pivots. The fraction
is forced by these $2N$ coefficients, since cross multiplication
of two candidates gives a difference of degree at most $2N-1$
divisible by $s^{2N}$. This explains the precisions $4,4,34,82$
used in the four rows.

For example at $D=-8$, $\theta^2=-2$, the coefficients
$(c_0,c_1,c_2,c_3)$ are $(1,0,2592,124416)$. Here
$v_1=-124416/2592=-48$ and
\[
 g(s)=\frac{1-48s+2592s^2}{1-48s},\qquad
 R_\theta(x)=-\frac12\left(x+\frac{2592}{x-48}\right).
\]
The finite pole is exactly the abscissa of the rational kernel
in \namedref{Lemma}{lem:ssaux}.

For completeness let $P=P_*$, $Q=\pi P$ and let $T$ act in the
ordered basis $(P,Q)$. For an invertible matrix $T'$ set
$\mathcal X(T')=(x(T'P),x(T'Q),x(T'(P+Q)))$.
Evaluate $xU_\theta(1/x)/(\theta^2 V_\theta(1/x))$ at the three input abscissas.
The resulting triples for the two roots, with multiplicity, are
$\mathcal X(T)$ and $\mathcal X(t_\theta I-T)$ in every row.
These evaluations can be made on $dY^2=X^3+\bar b$ with
$d=x(P)^3+\bar b$, using $(x(P),1)$ and $(x(P)^5,d^2)$, since
the original ordinate is $\sqrt d\,Y$. In these coordinates a
chord of slope $m$ through abscissas $x_1,x_2$ gives the sum
abscissa $dm^2-x_1-x_2$. No input belongs to the kernel because
$31\nmid N$. The first two abscissas determine the two image
vectors up to separate signs. Opposite choices of relative sign
would force $x(T'P+T'Q)=x(T'P-T'Q)$, hence $2T'P=0$ or $2T'Q=0$,
which is impossible. Thus the third abscissa leaves only simultaneous
sign. The trace fixes that sign if $t_\theta=1$, and the signs are
the two conjugates if $t_\theta=0$. This gives an independent check
of the matrices in \namedref{Definition}{def:sscoordinates}.

\begin{lemma}[Local coordinates]\label{lem:ssV}
The space $V$ identifies with the functions $z$ on the $32$ lines
with values in $\F_{25}$ that satisfy $z(\pi r)=z(r)^5$.
In these coordinates $(\tau z)(r)=z(\tau r)$ and $\Theta$ is
spanned by the indicators of the sixteen Frobenius pairs.
The spaces $V$, $V^-$, $\Theta$ and $\Theta^-$ have respective
dimensions $32,16,16,8$ over $\F_5$.
\end{lemma}
\begin{proof}
The two embeddings at one place have residues related by Frobenius.
Conversely either value specifies the other. There are sixteen
pairs, each supplying one independent element of $\F_{25}$, hence
$32$ coordinates over $\F_5$ even though we print $64$ digits.
Since the action of
$\tau$ commutes with Frobenius, precomposition gives its action
on this space. A cuspidal coordinate lies in $\F_5$ and takes the
same value at both embeddings of its place. Finally $\tau$ exchanges
pairs of places freely. At either place of such a pair one may
prescribe an arbitrary value in $\F_{25}$, or in $\F_5$ for
$\Theta$, and anti-invariance determines its value at the other.
\end{proof}

\begin{definition}[Local rows]\label{def:ssrows}
Use the coordinates of \namedref{Definition}{def:sscoordinates} and
record the coefficients of $1,\omega$ for line $r$ in columns
$2r,2r+1$, respectively. In expressions on the unramified ring
with residue field $\kappa_{12}$ use
$\ell(u)=(u^{5^{12}-1}-1)/5\bmod5$ on units.
For each $k\in\F_5$ let $\mathcal E_k$ denote the curve with
coefficients $(5k,B_0)$ modulo $25$, and $r_k$ the lift of $r$
to this curve. Put
\[
\begin{aligned}
 z_k(r)&=\ell\bigl(f(\mathcal E_k,r_k)^6\bigr),&
 w(r)&=\ell\bigl(W(r_{k_0})\bigr),\\
 s_\pi(r)&=z_{k_0+1}(r)-z_{k_0}(r),&
 b_{\alpha_e}(r)&=s_\pi(\alpha_e r).
\end{aligned}
\]
Here $W$ is the product of \namedref{Definition}{def:lineproducts}
on the given short model. We call $(e,k)$ \emph{admissible}
if the row $r\mapsto z_k(\alpha_e r)$ belongs to $\Sigma$.
\end{definition}

\begin{lemma}[First differences and localization]\label{lem:ssdiff}
The rows $z_k,w,s_\pi,b_{\alpha_e}$ belong to $V$. Every marked
global point satisfying the hypotheses of \namedref{Lemma}{lem:ssdisc} gives an admissible
pair after normalization whenever $5\nmid h_K$. For every $k$ we have
\[
 z_k=z_{k_0}+(k-k_0)s_\pi.
\]
For a global reference point on a family with label $\alpha_e$,
the tangent row of \namedref{Theorem}{th:tangent} is $b_{\alpha_e}$,
regardless of its initial $k$.
\end{lemma}
\begin{proof}
Each line is fixed by $\pi^2$, so its lifted subgroup is defined
over the unramified quadratic ring modulo $25$. All nonzero
$31$-torsion points have unit ordinate since their reductions are
neither the origin nor $2$-torsion points. Thus the product $W$
is a unit. The discriminants on both sides of the quotient have
unit reduction and \eqref{eq:f6} gives a unit as well.
For such a unit from degree two the quotient of exponents
\[
 \frac{5^{12}-1}{5^2-1}=\sum_{i=0}^5 25^i\equiv1\pmod5
\]
shows that $\ell$ agrees with the local map $\ell_v$.
Equivariance under Frobenius gives the asserted membership in
$V$, since $\alpha_e$ commutes with $\pi$.
Taking a sixth power does not change the logarithm modulo $5$.
By \eqref{eq:label} the row of the marked point is therefore
$\loc\delta$ of its difference with $\infty$. \namedref{Proposition}{prop:kummer}
gives membership in $\Sigma$ under the stated hypothesis.

For fixed $r$ finite \'etaleness lifts the subgroup over the
entire formal family. The pullback of $f^6$ is a power series
with unit constant term. After division by that constant, its
value at $t=5u$ is $1+5cu\bmod25$ for a fixed $c$.
Applying $\ell_v(1+5cu)=-\bar c\bar u$ gives the affine formula,
since $\bar u=k-k_0$. Consequently translating the origin to
any other parameter in $5\Z_5$ leaves the difference for an
increment of $5$ unchanged. Taking that difference at the lifted
line $\alpha_e r$ gives $b_{\alpha_e}$.
\end{proof}

The next identity links the local computations to a global
generation statement. Its proof uses the action of an odd-degree quotient on
$2$-torsion and the normalization in \eqref{eq:f6}. Here $W$ is
the product of squared ordinates, as it is for every model with
$\OO^\times=\{\pm1\}$.

\begin{lemma}[The discriminant of the quotient]\label{lem:ssdiscquot}
For any short equation in characteristic zero let
$W_y(C')=\prod_{Q\in\mathcal P(C')}y(Q)^2$, using one representative
of each nonzero pair modulo sign on the cyclic subgroup $C'$ of
order $31$. For the normalized quotient $E'=E/C'$ with the induced
differential,
\begin{equation}\label{eq:ssdiscquot}
 \Delta(E')=\frac{\Delta(E)^{31}}{16^{30}W_y(C')^4},
 \qquad
 f(E,C')^6=\frac{31^{12}16^{30}W_y(C')^4}{\Delta(E)^{30}}.
\end{equation}
\end{lemma}
\begin{proof}
Over an algebraic closure write the short equation as
$y^2=F_E(x)=\prod_{i=1}^3(x-e_i)$, put $T_i=(e_i,0)$ and let
$e_i'$ be the abscissa of its image. The quotient isogeny $\phi$
identifies the two groups of points of order dividing two, since
its degree is odd. Put $h(X)=\prod_Q(X-x(Q))$, with $Q$ running
over one representative of each nonzero pair in $C'$ modulo sign.
The abscissa of $\phi$ is a rational function $\Phi$ of $x$.
For $1\le j\le3$,
\[
 \Phi(X)-e_j'
  =(X-e_j)\frac{\prod_Q(X-x(Q+T_j))^2}{h(X)^2}.
\]
Indeed $x-e_j'$ on the target has divisor $2(\phi T_j)-2(O)$.
Pullback gives the translates $T_j+C'$ and the points of $C'$,
each with multiplicity two. Passing to abscissas pairs opposite
points. Ramification of the abscissa map at $T_j$ gives the single
factor $X-e_j$. The leading coefficient is one, since the
normalized isogeny pulls the parameter $-x/y$ back to a series
with linear coefficient one and $x$ has leading term $(-x/y)^{-2}$.

For $\{i,j,k\}=\{1,2,3\}$ the line through $Q$ and $T_j$ has
slope $y(Q)/(x(Q)-e_j)$. The addition law and $\sum_i e_i=0$ give
\[
 x(Q+T_j)=\frac{F_E(x(Q))}{(x(Q)-e_j)^2}-x(Q)-e_j
         =e_j+\frac{(e_j-e_i)(e_j-e_k)}{x(Q)-e_j}.
\]
Thus $e_i-x(Q+T_j)=(e_i-e_j)(x(Q)-e_k)/(x(Q)-e_j)$.
Evaluating the preceding product at $X=e_i$ yields
\[
 e_i'-e_j'=(e_i-e_j)^{31}
       \frac{h(e_k)^2}{h(e_i)^2h(e_j)^2}.
\]
Upon squaring and multiplying over $i<j$, each $h(e_i)$ occurs
with net exponent $4-8=-4$. Also
$\prod_i h(e_i)=(-1)^{45}\prod_Q y(Q)^2=-W_y(C')$.
The identity $\Delta(E)=16\prod_{i<j}(e_i-e_j)^2$ proves the
first formula, and \eqref{eq:f6} gives the second.
\end{proof}

\begin{lemma}[The local unit matrices]\label{lem:ssunitrows}
For $1\le i\le31$ form rows
\[
\begin{aligned}
 R_i(r)&=w(\gamma^i r)-w(r),\\
 \mathsf N_i(r)&=w(\gamma^i r)+w(\gamma^{-i}r)-2w(r).
\end{aligned}
\]
The rows $R_i$ represent the localizations of $U_{\gamma^i}$
over $L$, and the rows $\mathsf N_i$ those of their norms to $K$.
The local class of $31$ spans the constant $\F_5$-valued rows.
In particular, with $z=z_{k_0}$,
\begin{equation}\label{eq:sslocalW}
 z=3+4w,\qquad R_i(r)=4\bigl(z(\gamma^i r)-z(r)\bigr).
\end{equation}
\end{lemma}
\begin{proof}
Fix one embedding of $F$ above $5$. Each embedding of $K$ extends
uniquely to $L$ with that prescribed restriction to $F$.
The prime of $F$ above $5$ splits completely in $L/F$, since its
Frobenius acts as the scalar $\pi^2$ on the lines. Thus all $32$
places of $L$ occur once this way, with values in $\F_{25}$.
At the extension sending $C_0$ to $r$, the numerator of
$U_{\gamma^i}$ is the value of $W$ at $\gamma^i r$, and its
denominator is the value at $r$. This follows because the chosen
extensions restrict to the same embedding of $F$, so the action of
$\gamma$ under all of them is represented by the same matrix on
the reduced torsion. The rows $R_i$ therefore lie in the full
$32$-fold product of $\F_{25}$ for $L$. They need not separately
satisfy the condition defining $V$ for $K$.
The reflection $\sigma_0$ fixes $C_0$ and conjugates $\gamma$
to $\gamma^{-1}$. Taking the norm therefore adds $R_{-i}$ to
$R_i$, with indices read modulo $32$, by
\namedref{Lemma}{lem:lineintegral}. Indeed
$\gamma^i\pi=\pi\gamma^{-i}$ gives $R_i(\pi r)=R_{-i}(r)^5$,
so $\mathsf N_i$ belongs to $V$. Finally
$31=1+5\cdot6$ gives $\ell_v(31)=-1$. The discriminant of
the reference short equation and $16$ are units at $5$.
Their thirtieth powers have zero logarithm in $k_v$. Applying
$\ell_v$ to \eqref{eq:ssdiscquot} therefore gives
$z=-12+4w=3+4w$. Subtraction and $4^{-1}=4$ in $\F_5$
prove the other identity.
\end{proof}

\begin{lemma}[Three rows determining the first test]\label{lem:ssseeds}
\namedref{Table}{tab:ssrows} gives $R_1,z_{k_0},s_\pi$. It determines
all the unit rows and all the marked Kummer rows.
\end{lemma}

\begin{table}[htbp]\centering\scriptsize\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rrcc@{}}
\toprule
$D$&Row&Coefficient of $1$&Coefficient of $\omega$\\
\midrule
$-7$&$R_1$&$03233111242400043110102044323402$&$12020044014114030214334204133422$\\
$-7$&$z_{k_0}$&$41203212141442000031403223304110$&$10322100101014014324431043402324$\\
$-7$&$s_\pi$&$33313014043240114021441002200232$&$43322221032203400320233401312341$\\
\midrule
$-8$&$R_1$&$43343443111421303333012113411233$&$01401301104304141111103024423401$\\
$-8$&$z_{k_0}$&$14310402202120041223141410232443$&$34233213142113214234020241333242$\\
$-8$&$s_\pi$&$21130230020443014341124403012023$&$43322221032203400320233401312341$\\
\midrule
$-67$&$R_1$&$42440004330411232424130414133143$&$32123324233002032222302003324232$\\
$-67$&$z_{k_0}$&$01403211004423224101224312041243$&$40324401322313124113144421143241$\\
$-67$&$s_\pi$&$01133343231241042234004142020001$&$34142114120340101310243144440012$\\
\midrule
$-163$&$R_1$&$01334112431332340144244043130403$&$12304031411110213301142313131423$\\
$-163$&$z_{k_0}$&$44404132202121144313201402231020$&$23233224123342431232322140313203$\\
$-163$&$s_\pi$&$21130010000441342341424233012023$&$20411004132213144411040143041423$\\
\bottomrule
\end{tabular}
\caption{Local values in line order $0,\ldots,31$. Each digit is
one element of $\F_5$. The two entries for a line are read at the
same position in the two strings.}\label{tab:ssrows}
\end{table}

\begin{proof}
Work in $(\Z/25)[X]/(H_{\kappa_{12}})$, using the polynomial with its
displayed integer coefficients. For a generator of $r$, lift its
coordinates arbitrarily to $x,y$. On $\mathcal E_k$ replace $y$ by
\[
 y-\frac{y^2-x^3-5kx-B_0}{2y}.
\]
The numerator is divisible by $5$, so the new point satisfies the
equation modulo $25$. Multiply it by $125$. This fixes its reduction,
since $125\equiv1\bmod31$, and kills the difference from the
torsion lift since the kernel of reduction modulo $25$ is killed
by $5$. More explicitly, for a provisional lift $P$ and
the unique torsion lift $P_0$, one has $P-P_0$ in the tangent
group of the square-zero ideal $(5)/(25)$ and hence
$[125]P=[125]P_0=P_0$. Write $x_j$ for the abscissa of the $j$th multiple of
the resulting point, $1\le j\le15$. Direct multiplication gives
\[
 w(r)=\ell\left(\prod_{j=1}^{15}
 (x_j^3+5k_0x_j+B_0)\right)\quad(k=k_0).
\]
For $k=k_0,k_0+1$, put $a=5k$, $b=B_0$. The normalized quotient
has coefficients \cite{Velu}
\[
 \begin{aligned}
 a'&=a-10\sum_{j=1}^{15}(3x_j^2+a),\\
 b'&=b-14\sum_{j=1}^{15}(5x_j^3+3ax_j+2b).
 \end{aligned}
\]
By \eqref{eq:f6} the entry $z_k(r)$ is
$\ell(31^{12}(4a^3+27b^2)/(4(a')^3+27(b')^2))$.
Equivalently one can evaluate $z_k$ on the reduction by
\namedref{Proposition}{prop:modelKummer}. Taking the differences of \namedref{Definition}{def:ssrows}
and \namedref{Lemma}{lem:ssunitrows} gives the table. For instance
at $D=-8$, line $0$, the entries are respectively $4$,
$1+3\omega$ and $2+4\omega$. In fact $\bar B_0=3$ and summing the
fifteen reduced abscissas and their cubes gives
$S_1=1+2\omega$, $S_3=1+\omega$. Thus
$S_1/3=2+4\omega$ and $(2S_3+S_1)/3=1+3\omega$.
The matrix $I+T$ sends line $0$ to $8/10=7\bmod31$,
where $z_{k_0}(7)=2+3\omega$. Subtraction in
\eqref{eq:sslocalW} gives $R_1(0)=4$.
Finally the telescoping identity
$R_i(r)=\sum_{j=0}^{i-1}R_1(\gamma^j r)$ gives all $R_i$,
hence all $\mathsf N_i$. \namedref{Lemma}{lem:ssdiff} gives each marked row.
\end{proof}

\begin{prop}[The unit test and all admissible pairs]\label{prop:sssieve}
For each row of \namedref{Table}{tab:inert} we have $5\nmid h_Kh_L$,
and localization is injective on $\U_K^-$. Write $r_L,r_K$ for
the respective ranks of $(R_i)$ and $(\mathsf N_i)$, and
$d_\Sigma=\dim\Sigma$, $d_{\Sigma+\Theta}=\dim(\Sigma+\Theta)$.
The ranks and complete lists of admissible pairs are
\[
\begin{array}{r|rrrr|l}
D&r_L&r_K&d_\Sigma&d_{\Sigma+\Theta}&(e,k)\\ \hline
-7   &30&15&16&31&(0,3),\ (22,4)\\
-8   &30&15&16&31&(0,1)\\
-67  &31&16&17&32&(0,1)\\
-163 &31&16&17&32&(0,1).
\end{array}
\]
In every row $\dim\Sigma^-=8$ and $\Sigma^-\oplus\Theta^-=V^-$.
\end{prop}
\begin{proof}
For a list of rows over $\F_5$, process columns in increasing
order. In each column use the first remaining row with nonzero
entry there, scale its entry to one and subtract multiples to
clear that column in all other rows. Set the pivot row aside,
skipping the column if no such row exists. Reducing a test row
against this echelon basis gives zero exactly on the span.

Applying this elimination to the $31$ rows of each kind in
\namedref{Lemma}{lem:ssunitrows}, reconstructed from \namedref{Table}{tab:ssrows},
gives the first two columns. In the first two cases
$\sum_{i=1}^{31}(-1)^iR_i=0$ entry by entry. The rank $30$ makes
this the only relation up to scalar. Its exponents are those of
the quadratic character of $G$.

By \namedref{Lemma}{lem:smallquadratic} the fields
$K_0=\Q(\sqrt{217})$ and $\Q(\sqrt{62})$ associated with
these two relations have class number one.
\namedref{Proposition}{prop:classno} now applies in all four cases.
In particular the list $\mathcal R$ consisting of the $\mathsf N_i$ and
the constant row $1$ spans $\Sigma$. Counting pivots, first
for $\mathcal R$ and then after including the sixteen indicators
of \namedref{Lemma}{lem:ssV}, gives the next two columns. Replacing
each row $u(r)$ in these two tests by $u(r)-u(\tau r)$ gives
respectively $8$ and $16$ pivots in every case.
As $2$ is invertible, these are precisely the dimensions of
the minus parts. \namedref{Lemma}{lem:ssV} gives the direct sum.

Here is a second computation of the ranks which shows where the
defect of one comes from. Let $S$ act on all $\F_{25}$-valued rows
by $(Su)(r)=u(\gamma r)$. We work on the full space of functions,
since $S$ by itself need not preserve the Frobenius condition in
\namedref{Lemma}{lem:ssV}. For $z=z_{k_0}$, form two polynomials
$Z_0,Z_1$ of degree at most $31$ by
\[
 Z_0(X)+\omega Z_1(X)=\sum_{j=0}^{31} z(\gamma^{-j}0)X^j .
\]
Thus $S$ acts as multiplication by $X$ modulo $H=X^{32}-1$,
and $\tau=S^{16}$. The monic greatest common divisors are
\begin{equation}\label{eq:cyclicgcd}
\begin{array}{c|cc}
 D&\gcd(H,Z_0,Z_1)&\gcd(H,Z_1)\\ \hline
 -7,-8&X+1&X^2-1\\
 -67,-163&1&X-1 .
\end{array}
\end{equation}
For an explicit procedure, start with $r=0$, append the two
digits of $z(r)$ as the next coefficients and replace $r$ by the
image under the adjugate of $I+v_\theta T$ on the projective
line. After $32$ steps apply polynomial division to $H,Z_1$
until the remainder vanishes, normalize the last nonzero
remainder and repeat with $Z_0$. The resulting two entries are
the right and left columns, respectively.

To extract the ranks, use \eqref{eq:sslocalW}. In
$\F_5[X]/(H)$ the rows $R_i$ correspond, up to the factor $4$,
to $(X^i-1)(Z_0,Z_1)$. The multipliers span all functions
vanishing at $1$ on the set of $32$nd roots of unity after
scalar extension to $\overline{\F}_5$. Indeed $H$ is separable
and the $31$ differences span the kernel of evaluation at $1$.
Thus the additional loss of rank is exactly one when both
polynomials vanish at $-1$ and zero otherwise. For the norm rows
the multipliers are $X^i+X^{-i}-2$, spanning all inversion-invariant
functions vanishing at $1$ by averaging the preceding basis
under inversion. There are $17$ inversion orbits, the singletons
$1,-1$ and fifteen pairs. The norm rows have ranks $15$ or $16$
accordingly. Adjoining the constant row supplies the orbit $1$.
Projection onto the $\omega$-coefficient has kernel $\Theta$ on
$V$. The last column of \eqref{eq:cyclicgcd} shows that this
projection kills exactly the constant direction in $\Sigma$.
It follows that $\Sigma\cap\Theta$ is a line fixed by $\tau$.
Finally $X^{16}=-1$ on exactly eight inversion pairs, all
disjoint from $\{1,-1\}$. This proves $\dim\Sigma^-=8$ and
$\Sigma^-\cap\Theta^-=0$ directly. Scalar extension preserves
all these ranks.

For each $0\le e<32$, reduce $z_{k_0}\circ\alpha_e$ and
$s_\pi\circ\alpha_e$ against $\mathcal R$, obtaining $p_e$ and $q_e$.
The condition on $k$ is $p_e+(k-k_0)q_e=0$ by
\namedref{Lemma}{lem:ssdiff}. If $q_e\ne0$, its first nonzero coordinate
determines $k$ and all coordinates must then agree. If $q_e=0$,
all five values work exactly when $p_e=0$. The numbers of successful
tests in order $k=0,1,2,3,4$ are $(0,0,0,1,1)$ for $D=-7$ and
$(0,1,0,0,0)$ in each other case, with the exponents as displayed.
This accounts for all $32\cdot5$ pairs in each row.
For $D=-7$ the two surviving tangent rows already belong to
$\Sigma+\Theta$, as reducing each against that augmented list
gives zero. For $D=-67,-163$ this holds for every row because
the dimension of the sum is $32$.
\end{proof}

\subsection{The global traces and their residual logarithms}\label{sec:cmtraces}

The first test used every localized unit as a possible Kummer
class. To pass to the residual logarithm we need a divisor for
each class, since its reduction determines the correction.
The reflection fixing the chosen line supplies such divisors by
pairing the marked points on the same fibre.

\begin{definition}[Traces of marked CM points]\label{def:sstraces}
For $a\in G$ write
\[
 P_a=(E,aC_0)\in X(L),\qquad y_a=[P_a-\infty]\in J(L),\qquad
 \mathcal T_a=y_a+y_{a^{-1}} .
\]
\end{definition}

\begin{lemma}[Descent of the traces]\label{lem:cmpoints}
The classes $\mathcal T_a$ lie in $J(K)$, with
$\delta(\mathcal T_a)=f(P_a)f(P_{a^{-1}})$ modulo fifth powers.
Moreover
\[
 \sum_{a\in G} y_a=t_0,\qquad \prod_{a\in G}f(P_a)=31^{62}.
\]
If the $\loc\delta((1-\tau)\mathcal T_a)$ span $\Sigma^-$,
then $\delta$ gives an isomorphism
$(J(K)/\lam J(K))^-\longrightarrow\U_K^-$ and the
$(1-\tau)\mathcal T_a$ generate this quotient.
\end{lemma}
\begin{proof}
The reflection $\sigma_0$ generating $\Gal(L/K)$ fixes $C_0$
and sends $a$ to $a^{-1}$ by conjugation. Thus the degree-zero
divisor $P_a+P_{a^{-1}}-2(\infty)$ is defined over $K$.
By \namedref{Lemma}{lem:eval31}, the numerator is the product
of the two evaluations and the leading coefficient at $\infty$
contributes $1$. If $a\ne a^{-1}$ this product is a norm from
$L$ to $K$. If $a=a^{-1}$ the point is defined over $K$ and
occurs twice.

Since $j(E)$ differs from $0,1728$, the only automorphisms of
$E$ are $\pm1$, both acting trivially on every line. The $32$
points $P_a$ therefore comprise the fibre of the forgetful map
over $j(E)$, with multiplicity one. It is linearly equivalent to
the fibre $(\infty)+31(0)$ over the cusp. Subtracting
$32(\infty)$ gives $31t_0=t_0$. The pushforward of the divisor of
$f$ is zero since both cusps lie over the same cusp of $X(1)$.
Hence the norm of $f$ to the $j$-line is constant. Write
$q=\exp(2\pi i z)$ and $\zeta_{31}=\exp(2\pi i/31)$.
By \namedref{Lemma}{lem:unit31}, one branch contributes
$q^{-5}(1+O(q))$ at the cusp and the other
branches have values $31^2/f((z+j)/31)$, $0\le j<31$, by the
Fricke identity. Their leading terms multiply to
$31^{62}q^5\zeta_{31}^{5\sum_{j=0}^{30}j}=31^{62}q^5$.
This determines the constant and the asserted product.

By \namedref{Proposition}{prop:sssieve}, localization on $\U_K^-$
is injective. Its image is $\Sigma^-$, since taking minus parts
is exact over $\F_5$. If the listed rows span $\Sigma^-$, their
global classes therefore span $\U_K^-$. The Kummer injection of
\namedref{Proposition}{prop:kummer} is then surjective on the minus
parts, with the stated generators.
\end{proof}

\subsection{Kummer generators and ranks over the intermediate fields}\label{sec:kummerranks}

The relation between the units and the marked points can be seen
before localization. This matters for $D=-7,-8,-19$, where localization
kills a global unit. The last case uses
\namedref{Proposition}{prop:ordinaryunits}. In this subsection take
$E$ from \namedref{Table}{tab:inert} or take $E_{[-19]}$ from
\namedref{Section}{sec:split5}. In these five cases
$\OO^\times=\{\pm1\}$. Use a short equation for $E$ and
the corresponding products $W$ of \namedref{Definition}{def:lineproducts}.
Throughout, $S_M$ denotes the set of primes of a number field $M$
above $31$.

\begin{theorem}[Kummer image over all intermediate fields]\label{th:rankfields}
Let $D=-7,-8,-19,-67$ or $-163$, and let $K$ and $L$ be the
fields of \namedref{Lemma}{lem:lines} for the indicated model.
For every field $\Q\subseteq M\subseteq L$ with signature
$(r_1(M),r_2(M))$, evaluation induces an isomorphism
\[
 \delta_M\colon J(M)/\lam J(M)\xrightarrow{\ \sim\ }
 \OO_{M,S_M}^{\times}/(\OO_{M,S_M}^{\times})^5,\qquad
 \operatorname{rank}_{\Z}J(M)=2\bigl(r_1(M)+r_2(M)-1\bigr).
\]
Over $L$ the classes $y_a$ generate the quotient on the left.
Over $K$ it is generated by the traces $\mathcal T_a$.
\end{theorem}
\begin{proof}
\emph{Surjectivity over the projective field.}
The argument of \namedref{Lemma}{lem:cmpoints} for the fibre and the
reflection also applies to $E_{[-19]}$, since its invariant differs
from $0,1728$. Write $1$ for the identity of $G$. Division of
\eqref{eq:ssdiscquot} for $aC_0$ by its value for $C_0$ gives
\[
 \left(\frac{f(P_a)}{f(P_1)}\right)^6=U_a^4,\qquad
 \delta_L(y_a-y_1)=[U_a]^4 .
\]
Here $\delta_L$ initially denotes evaluation in
$L^\times/L^{\times5}$ as in \namedref{Lemma}{lem:eval31}.
Since $\lam J(L)\subseteq\varphi J'(L)$, this map descends to the
quotient by $\lam$ without any class group assumption. The second
equality uses $6\equiv1\bmod5$. A change of short model
scales every $W$ by the same factor, so the ratios are unchanged.
The local rank conditions in the proofs of
Propositions~\ref{prop:ordinaryunits} and~\ref{prop:sssieve} apply
to \namedref{Proposition}{prop:classno}. In particular $5\nmid h_L$,
and its proof gives a basis of the ordinary unit classes over $L$
consisting of $[U_a]$ for $a\ne1$.

The prime $31$ is totally ramified of degree $32$ in $K$ and
inert in $F$. In $L=KF$ each prime above $31$ therefore has
ramification index at least $32$ and residue degree at least two.
Since $[L:\Q]=64$, there is exactly one such prime and its
normalized valuation sends $31$ to $32$. Consequently the
$S_L$-unit classes have one extra generator, the class of $31$.
Indeed the valuation group of the $S_L$-units is a subgroup of
$\Z$ containing $32$, so the image of $32$ generates its quotient
modulo five. The kernel of this valuation consists of ordinary
units. Now $\delta_L(t_0)=[31]^2$ and $\sum_a y_a=t_0$.
Since $2$ and $4$ are invertible modulo five, the classes $y_a$
give all $S_L$-unit classes.

\emph{Passage to an intermediate field.}
Write $m=[L:M]$ and $H=\Gal(L/M)$. The extension $L/\Q$ is Galois
and $m\mid64$. Extension of ideals followed by norm is multiplication
by $m$ on class groups, so $\Cl(\OO_M)[5]=0$ and the same holds
after inverting $31$. Thus \namedref{Proposition}{prop:kummer} gives
injectivity of $\delta_M$, also for $M=L$. This step uses only
the injection of \namedref{Section}{sec:descent}. The additional
residue-field assumption at $31$ of \namedref{Section}{sec:reslog}
would fail over $L$, where the residue degree is two. Extension on $S_M$-unit
classes is injective by the same norm argument. Explicitly,
if an $S_M$-unit $u$ becomes $w^5$ over $L$, then
$u^m=N_{L/M}(w)^5$. The norm of $w$ is an $S_M$-unit and
$5\nmid m$, so $[u]=1$ already over $M$. For a class $u$ in
the target, choose $Y\in J(L)$ with $\delta_L(Y)$ equal to its
extension. If $c m\equiv1\bmod5$, then
\[
 Z=c\sum_{\sigma\in H}\sigma Y\in J(M),\qquad
 \delta_L(Z)=\delta_L(Y)^{cm}.
\]
Here $f$ is rational, so evaluation commutes with field extension
and with Galois action. Injectivity on extended unit classes gives
$\delta_M(Z)=u$. For $M=K$ the traces of the $y_a$ are precisely
$\mathcal T_a$. To see generation explicitly, write the chosen
$Y$ modulo $\lam J(L)$ as $\sum_a b_a y_a$ with $b_a\in\Z$.
Trace commutes with $\lam$, so then
$Z\equiv c\sum_a b_a\mathcal T_a\pmod{\lam J(K)}$. In particular
\begin{equation}\label{eq:sstracenorm}
 \delta_K(\mathcal T_a-\mathcal T_1)=[N_{L/K}U_a]^4 .
\end{equation}

\emph{The torsion contribution.}
There is one prime in $S_M$, and $M$ contains no primitive fifth
root of unity because $L$ is unramified at $5$. Dirichlet's unit
theorem \cite[Theorem~I.7.4]{Neukirch} and the valuation at this prime
give dimension
$r_1(M)+r_2(M)$ for the $S_M$-unit classes.
By \eqref{eq:kernel}, $J(M)[\lam]=C$ has order five.
Write $B=J(M)$ and $B_{\rm tor}$ for its torsion subgroup.
The Mordell--Weil theorem \cite[Theorem~16.7]{MilneAV} applies to
the abelian variety $J$ over the number field $M$, so
$B/B_{\rm tor}$ is free of finite rank $r$. On this lattice
$\lam^2=[5]$ gives $|\det\lam|=5^{r/2}$.
If $\lam b$ is torsion then so is $5b$, hence $b$ is torsion.
Thus $B_{\rm tor}\cap\lam B=\lam B_{\rm tor}$. The finite group
$B_{\rm tor}/\lam B_{\rm tor}$ has the same order as
$B_{\rm tor}[\lam]$, namely five. Indeed the order of the image of $\lam$ on the finite
subgroup is the order of the subgroup divided by the kernel size.
The exact sequence
\[
 0\longrightarrow B_{\rm tor}/\lam B_{\rm tor}
 \longrightarrow B/\lam B\longrightarrow
 (B/B_{\rm tor})/\lam(B/B_{\rm tor})\longrightarrow 0
\]
therefore yields
\[
 5^{r_1(M)+r_2(M)}=[B:\lam B]=5\cdot5^{r/2}.
\]
This proves the rank formula.
\end{proof}

\begin{proof}[Proof of \namedref{Theorem}{main:ranks}]
Each of these five invariants is different from $0,1728$, hence
every rational model is a quadratic twist of the indicated model
by \namedref{Lemma}{lem:quadratic} and its proof. A scalar twist
preserves the projective field and identifies the fields of the
corresponding lines inside $\overline{\Q}$. We may therefore
apply \namedref{Theorem}{th:rankfields}. The field $L$ contains
$F$, so its signature is $(0,32)$. That of $K$ is $(2,15)$ by
\namedref{Lemma}{lem:lines}. Put $K^+=K^{\langle\tau\rangle}$.
The embeddings of $K^+$ correspond to pairs of lines modulo $\tau$.
In cyclic coordinates on the $32$ lines, complex conjugation
acts as $i\mapsto b-i$ with $b$ even, since it fixes two lines.
On the quotient modulo $16$ it still fixes exactly two elements,
as $2i=b\bmod16$ has two solutions. Thus $K^+$ has signature
$(2,7)$. This gives ranks $62,32,16$ over $L,K,K^+$, respectively.
The fixed subgroup of $J(K)$ is $J(K^+)$. The two eigenspaces
split after tensoring with $\Q$, so $J(K)^-$ has rank $32-16=16$.

For $D=-28$, the rational degree-two isogeny described explicitly
in \namedref{Lemma}{lem:ss28} identifies the $31$-torsion of the
$-7$ model with that of a curve of invariant $255^3$. Every rational
curve of this invariant is a quadratic twist of the quotient.
Multiplication by a scalar character leaves the entire Galois action
on lines unchanged. Both the splitting field and the corresponding
line fields are therefore the ones already treated.
\end{proof}

\subsection{The Gaussian field of unordered pairs}\label{sec:gaussrank}

For a Gaussian curve, multiplication by $i$ identifies two points
of the modular curve obtained by marking different lines. Thus the
same construction of global divisor classes takes place over a
proper subfield of the projective division field. We give the rank
calculation there to make the effect of the extra automorphisms
explicit.

\begin{prop}[Ranks in the Gaussian case]\label{prop:gaussrank}
Take $E=E_c$ for $c\in\{1,2,3,6\}$ and use its fields $K,L$ and
central involution $\tau$ as in \namedref{Lemma}{lem:lines}.
Set $L'=L^{\langle\tau\rangle}$. For every $\Q\subseteq M\subseteq L'$
the map $\delta_M$ in \namedref{Theorem}{th:rankfields} is an
isomorphism and
\[
 \operatorname{rank}_{\Z}J(M)=2(r_1(M)+r_2(M)-1).
\]
In particular the ranks over $L'$ and the pair field
$K^{\langle\tau\rangle}$ are $30$ and $16$, respectively. The field
$L'$ is the common splitting field of the sixteen unordered pairs
for all quartic twists of $E_1$.
\end{prop}
\begin{proof}
Retain $\mathcal A,\mathcal B,U_a$ from
\namedref{Definition}{def:lineproducts} and write
$A_a=\mathcal A(aC_0)/\mathcal A(C_0)$.
The action of $i$ on abscissas gives
$\mathcal A(iC')=-\mathcal A(C')$ and
$\mathcal B(iC')=\mathcal B(C')^{-1}$. Thus
\[
  U_a\,\tau(U_a)=A_a^2,\qquad \tau(A_a)=A_a.
\]
In particular $A_a\in L'$ and every finite valuation of
$A_a^2$ vanishes by \namedref{Lemma}{lem:lineintegral}. Thus
$A_a$ is a unit of $L'$. The classes of the $U_a$
span the ordinary unit classes of $L$, by the rank $31$ in the proof of
\namedref{Proposition}{prop:ordinaryunits} and the proof of
\namedref{Proposition}{prop:classno}. Taking norms onto $L'$ gives
all ordinary unit classes there, since the norm on a class extended
from $L'$ is squaring. Hence the $[A_a]$ span that space.

Write $d$ for the class of $1+i$ in $G$. For a nonzero point $Q$
on a line $C'$ the group law with $[i](x,y)=(-x,iy)$ gives
\[
 x((1+i)Q)=\left(\frac{(i-1)y(Q)}{-2x(Q)}\right)^2
          =\frac{x(Q)^2+c}{2i\,x(Q)}.
\]
Here $x(Q)\ne0$ since $(0,0)$ has order two. If
$W_y(C')=\prod_{Q\in\mathcal P(C')}y(Q)^2$, then
\[
 W_y(C')=(2i)^{15}\mathcal A(C')^2\mathcal A(dC').
\]
In particular $W_y$ here denotes just the ordinate product, distinct
from the Gaussian product $W$ in \namedref{Definition}{def:lineproducts}.
Indeed $x(Q)^2x((1+i)Q)=y(Q)^2/(2i)$ and multiplication
by $1+i$ permutes the pairs modulo sign onto those of $dC'$,
since its degree is two. The proof of \namedref{Lemma}{lem:ssdiscquot}
applies to this ordinate product on every short equation. The two markings $aC_0$ and $iaC_0$
are isomorphic via $[i]$. Hence $\tau$ fixes the coarse point
$P_a=(E,aC_0)$, which belongs to $X(L')$ even though the individual
line need not descend. Taking ratios of the discriminant formula gives
\[
 \left(\frac{f(P_a)}{f(P_1)}\right)^6
       =\bigl(A_a^2\,d(A_a)\bigr)^4
       \quad\text{in }(L')^\times.
\]
Since $6\equiv1\bmod5$, in additive notation for classes this yields
\[
 \delta_{L'}([P_a-P_1])=4(2+d)[A_a].
\]
Indeed $d(A_a)=\mathcal A(daC_0)/\mathcal A(dC_0)$, and $d$
acts on $L'$ since $\tau$ is central. As $(1+i)^2=2i$,
we have $d^2=\tau$ in $G$ and $d^2=1$ on $L'$. Thus
$(2-d)(2+d)=3$ on this space. The inverse of $4(2+d)$
is $3(2-d)$ over $\F_5$, since $4\cdot3\cdot3=36\equiv1$.
Thus
these divisor classes supply every ordinary unit class.

There is a unique prime of $L$ above $31$ with ramification index
$32$ as in \namedref{Theorem}{th:rankfields}. Its restriction
to $L'$ is the unique prime there. Its inertia group has order
$16$ because $\tau$ belongs to the cyclic inertia group in $L$.
Consequently $2[31]=\delta_{L'}(t_0)$ supplies the remaining
valuation direction. We have $5\nmid h_L$ by
\namedref{Proposition}{prop:classno}. The norm, trace and lattice
arguments of \namedref{Theorem}{th:rankfields} now apply with $L'$
in place of $L$, since $L'/\Q$ is Galois of degree $32$, unramified
at five. Finally $L'$ contains $\Q(i)$, so its signature is $(0,16)$.
The pair field has signature $(2,7)$ by the same count of fixed
pairs as in the proof of \namedref{Theorem}{main:ranks}.

To identify $L'$, reduce the cyclic labels of the lines modulo $16$.
Only the rotations by $0$ and $16$ fix every pair. A reflection
$j\mapsto b-j$ cannot fix both $0$ and $1$ modulo $16$.
The kernel on pairs is therefore $\langle\tau\rangle$, and
\namedref{Lemma}{lem:pairfield} identifies the Galois sets for all
quartic twists.
\end{proof}

\subsection{Cuspidal corrections to the traces}

We now return to the four supersingular models. The rank formula
gives the size of the global quotient. To find its image on residue
discs, one must still compute the reduction of each trace at each
place above five. The following two rows separate the Kummer
evaluation from its cuspidal correction.

\begin{definition}[Rows for the two trace maps]\label{def:sstracerows}
For a line $r$ of the special fibre write
$n_r=n((\widetilde E,r))$ using \eqref{eq:nP}, and define
$z_{\rm tr}(r)=z_{k_0}(r)-3n_r$. For $0\le i\le16$ put
\[
\begin{aligned}
 M_i(r)&=z_{k_0}(\gamma^i r)+z_{k_0}(\gamma^{-i}r),\\
 L_i(r)&=z_{\rm tr}(\gamma^i r)+z_{\rm tr}(\gamma^{-i}r).
\end{aligned}
\]
\end{definition}

\begin{lemma}[The cuspidal contribution to a trace]\label{lem:lamga}
We have $M_i=\loc\delta(\mathcal T_{\gamma^i})$ and
$L_i=\Lam(\mathcal T_{\gamma^i})$. In the order of lines of
\namedref{Definition}{def:sscoordinates}, the values of $n_r$ are
\[
\begin{array}{r|l}
D & (n_0,\ldots,n_{31})\text{ as successive digits}\\\hline
-7,-8 & 34443343323223342324323333333333\\
-67   & 33443334234324322332333423333333\\
-163  & 32223323333343234343444333323333 .
\end{array}
\]
\end{lemma}
\begin{proof}
The summands $y_a$ need not belong to $J(K)$. Each is defined
over $K_a=\Q(aC_0)$, a conjugate of $K$. This field has the same
class number and local degrees as $K$. Thus \namedref{Lemma}{lem:cuspidal}
applied over $K_a$ gives the cuspidal component of its reduction
at every embedding. The residue group $J(\F_{25})$ has exponent
$35$ by \namedref{Lemma}{lem:model}. Multiplication by $21$ keeps its
$5$-part and kills its $7$-part. Therefore the coefficient of
$t_0$ in the local decomposition is exactly the coefficient defined
by \eqref{eq:nP} at the reduced point.

For a given $r$, take the fifteen abscissas of
\namedref{Lemma}{lem:ssseeds} and reduce them modulo $5$. Their doubled
sum gives the full sum of abscissas in \eqref{eq:modelHF}. Use
that formula with the normalized quotient coefficient and the
second equality of \eqref{eq:f6} to form the triple
$(f,\mathfrak H,\mathfrak F)$. By \namedref{Lemma}{lem:model}(c) this
selects a unique row of \eqref{eq:modelredtable}. Reading its entry
in \namedref{Proposition}{prop:modelrr} gives the displayed digits.
The multiplicities of the twelve modular points, before
passing to their possibly equal cuspidal digits, are two singletons
and ten triples,
as required by the ramification indices. The first two curves
have identical reduction and the same $P_*$, hence the same list.
One can also recover each entry without identifying the point on
the modular model. For $S_i(r)$ the sum of the $i$th powers of
the fifteen reduced abscissas, \eqref{eq:shortn} and
\eqref{eq:shortresidue} give
\[
\begin{aligned}
 n_r&=3-\tfrac12\operatorname{Tr}_{\F_{25}/\F_5}
           \bigl(S_1(r)^3/\bar B_0\bigr),\\
 z_{\rm tr}(r)&=(2S_3(r)+k_0S_1(r))/\bar B_0+1
          -\operatorname{Tr}_{\F_{25}/\F_5}
           \bigl(S_1(r)^3/\bar B_0\bigr).
\end{aligned}
\]

An embedding sending $C_0$ to $r$ extends to $L$ in two ways.
The images of the two lines in $\mathcal T_a$ are $ar,a^{-1}r$
in one order or the other. \namedref{Lemma}{lem:cmpoints} gives $M_i$
by taking local logarithms. The local fields of $K$, $K_a$ and $K_{a^{-1}}$ at the
chosen embeddings are all the same unramified quadratic extension
of $\Q_5$, since all three have residue degree two. Thus the two
cuspidal coefficients add in a single group by uniqueness of
\eqref{eq:decomp31}.
Subtracting three times their sum, as in \namedref{Lemma}{lem:reslog},
gives $L_i$. Finally $\mathcal T_a=\mathcal T_{a^{-1}}$,
so the indicated range of $i$ includes every trace.
\end{proof}

\begin{lemma}[Trace and Hecke identities]\label{lem:ssconsistency}
In every row we have
\[
 \sum_r n_r=1,\qquad \sum_r z_{k_0}(r)=3,\qquad
 \Lam(T_2 y_a)=3\Lam(y_a)\quad(a\in G),
\]
where the last identity is over the line field $K_a$.
\end{lemma}
\begin{proof}
At one embedding into the unramified quadratic completion,
the $32$ terms of each sum run over the full fibre. The first
identity follows by applying the additive projection onto the
cuspidal component to $\sum y_a=t_0$. The second follows by
applying $\ell_v$ to $31^{62}$, since $62\ell_v(31)=-62=3$
in $\F_5$. For the third, $2T_2=1+\lam$ and $\Lam$ kills
$\lam J(K_a)$, so $2\Lam(T_2y_a)=\Lam(y_a)$.
One can also evaluate $T_2y_a$ by summing the three marked
$2$-isogenous quotients before extracting the cuspidal correction.
Indeed $T_2$
takes the cusp $\infty$ to $3(\infty)$ and acts on $P_a$ by
those three quotients. Here $\pi^2=[-5]$ acts trivially on $\widetilde E[2]$, so all three
kernels are defined in the unramified quadratic completion.
Even if the three terms are permuted globally, the projection of
the sum can be computed there by applying $[21]$ to each reduced
class and adding. Only the sum is required to have its $5$-part
in the cuspidal line.
\end{proof}

\subsection{The exact anti-invariant image}

A dimension count alone cannot distinguish the two possible
outcomes of the tangent test. In each row the ambient bound
$\Sigma^-+\Theta^-$ already equals $V^-$. We therefore keep the
Kummer row and the correction row attached to the same trace,
then compute the subspace they generate together.

\begin{lemma}[Ranks and tangent minors]\label{lem:ssminors}
Let $M_{\rm tr}$ and $L_{\rm tr}$ have rows $M_i$ and $L_i$,
$0\le i\le16$, respectively. Write $M_{\rm tr}^-$ and $L_{\rm tr}^-$
for the matrices obtained by applying $1-\tau$ to each row.
Their ranks are
\[
\begin{array}{r|rrrr}
 D&M_{\rm tr}&L_{\rm tr}&M_{\rm tr}^-&L_{\rm tr}^-\\\hline
 -7,-8&16&15&8&8\\
 -67,-163&17&16&8&8 .
\end{array}
\]
Appending $(1-\tau)b_{\alpha_e}$ to $L_{\rm tr}^-$ raises its
rank to nine for each admissible pair $(e,k)$.
\end{lemma}
\begin{proof}
Use the entries $z_{k_0}$ from \namedref{Table}{tab:ssrows} and
subtract $3n_r$ from the first digit on each line to get $z_{\rm tr}$.
The two rows for exponent $i$ are obtained by adding entries
at the two indices $\gamma^{\pm i}r$ in these two arrays.
The minus operation subtracts from the entry at $r$ the one at
$\gamma^{16}r$. This gives the stated ranks by the elimination
of \namedref{Proposition}{prop:sssieve}.

For an independent rank calculation, \eqref{eq:sstracenorm} gives
$M_i-M_0=4\mathsf N_i$. Also
$\sum_{i=0}^{31}M_i=2\sum_r z_{k_0}(r)=1$ as a constant row,
extending the definition periodically. It follows that the $M_i$
span $\Sigma$ and their negative parts span $\Sigma^-$.
To pass from $M_i$ to $L_i$ one subtracts a row in $\Theta$,
which does not affect the coefficients of $\omega$. The latter
projection has rank $\dim\Sigma-1$ on the $M_i$ since
$\Sigma\cap\Theta$ consists of constant rows. The sum of the
values of $z_{\rm tr}$ is zero by \namedref{Lemma}{lem:ssconsistency}.
Hence $\sum_{i=0}^{31}L_i=0$. More precisely, repeat
\eqref{eq:cyclicgcd} with $z_{\rm tr}$ in place of $z$.
The second polynomial is unchanged. The first vanishes at $1$
since the sum is zero. At $-1$, in the cases $D=-7,-8$ where
the second vanishes, the contribution of $n$ is zero. Indeed
$\pi$ acts on the cyclic indices by $j\mapsto b-j$ with $b$
odd and $n_{\pi r}=n_r$, so the alternating sum of the $n_r$
vanishes. The joint greatest common divisor for $z_{\rm tr}$
therefore equals $X^2-1$ for $-7,-8$ and $X-1$ for $-67,-163$.
As $L_i=(S^i+S^{-i})z_{\rm tr}$, the count of inversion orbits
now gives ranks $15,16$, respectively, with eight negative
directions in each case. The relation
$(1-\tau)L_{16-i}=-(1-\tau)L_i$ also shows directly why the
first eight negative rows suffice, since the row at $i=8$ vanishes.

For explicit witnesses to
the lower bounds, retain the first eight rows of $L_{\rm tr}^-$
in order and append the row with entry
$s_\pi(\alpha_e r)-s_\pi(\alpha_e\gamma^{16}r)$ at $r$.
The following restrictions of the resulting matrix have the
indicated determinants in $\F_5$.
\begin{center}\small
\begin{tabular}{@{}rrrlrc@{}}
\toprule
$D$&$e$&$k$&Columns, starting at zero&$\det$&$c$\\\midrule
$-8$&$0$&$1$&$0,1,2,3,4,5,8,9,11$&$4$&$042432000$\\
$-7$&$0$&$3$&$0,1,2,3,4,5,16,17,19$&$2$&$241020040$\\
$-7$&$22$&$4$&$0,1,2,3,4,5,16,17,19$&$1$&$432040030$\\
$-67$&$0$&$1$&$0,1,2,3,11,14,15,16,17$&$1$&$104302044$\\
$-163$&$0$&$1$&$0,1,2,3,10,11,14,15,17$&$3$&$043121320$\\
\bottomrule
\end{tabular}
\end{center}
The last column is a separating functional that needs only
nine dot products to check. Read its digits from left to right
as a column vector $c$ over $\F_5$. If $A$ is the indicated
nine-column restriction, direct multiplication gives
$Ac=(0,0,0,0,0,0,0,0,1)^t$. Thus the linear form with these
coefficients on the listed columns vanishes on every negative
trace and takes the value one on the proposed tangent.
A change of torsion basis permutes the lines, and a change of
residue basis acts by the same invertible two-dimensional matrix
on each pair of columns. The particular minors depend on our choices,
but all the ranks are unchanged.
\end{proof}

\begin{theorem}[Supersingular descent by CM traces]\label{th:traces}
For each curve in \namedref{Table}{tab:inert} the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The spaces $\Sigma^-$ and $\Theta^-$ each have dimension
eight and $V^-=\Sigma^-\oplus\Theta^-$ has dimension sixteen.
\item The classes $(1-\tau)\mathcal T_a$ generate
$(J(K)/\lam J(K))^-\simeq\F_5^8$. The residual logarithm $\Lam$
is injective on this quotient and the eight rows
$(1-\tau)L_i$ for $0\le i\le7$ form a basis of its image $\Xi^-$.
\item For every pair $(e,k)$ in \namedref{Proposition}{prop:sssieve},
$(1-\tau)b_{\alpha_e}\notin\Xi^-$.
\end{enumerate}
\end{theorem}
\begin{proof}
Part (i) follows from \namedref{Lemma}{lem:ssV} and
\namedref{Proposition}{prop:sssieve}. In particular membership in
$\Sigma^-+\Theta^-$ imposes no restriction on a vector in $V^-$.
By \namedref{Lemma}{lem:lamga} the rows of $M_{\rm tr}^-$ are the localized
Kummer images of the anti-invariant traces. Their rank is eight
by \namedref{Lemma}{lem:ssminors}. They lie in $\Sigma^-$ by
\namedref{Proposition}{prop:kummer}, so they span it. The final assertion
of \namedref{Lemma}{lem:cmpoints} gives the generation in (ii) and
identifies the quotient with $\U_K^-$, which has dimension eight
by injectivity of localization there.

The rows of $L_{\rm tr}^-$ are the images of these same generators
under $\Lam$, by Lemmas~\ref{lem:reslog} and~\ref{lem:lamga}.
Equivariance and division by two in $\F_5$ give equality of the
image of the minus quotient with the minus part of the image.
The eight independent rows in \namedref{Lemma}{lem:ssminors} therefore
give a basis of $\Xi^-$ and show that the kernel is zero.
Explicitly, if a negative class has zero corrected row, its
localized Kummer row in $\Sigma^-$ equals its correction in
$\Theta^-$. Part (i) forces both to vanish. The Kummer injection
and the injectivity of localization on $\U_K^-$ then kill the
class. In particular this argument only requires injectivity on
the negative part in the two cases with $r_L=30$.
The increase in rank on adjoining the tangent row proves (iii).
\end{proof}

\begin{cor}[The full and negative residual images]\label{cor:ssrank}
In the four supersingular rows one has
\[
\begin{aligned}
 \dim_{\F_5}\Xi &=
  \begin{cases}
   15 & D=-7,-8,\\
   16 & D=-67,-163,
  \end{cases}\\
 \Xi^-&=\{s-3\nu(s):s\in\Sigma^-\},\qquad
 \nu((1-\tau)M_i)=\tfrac13(1-\tau)(M_i-L_i).
\end{aligned}
\]
Here $\nu\colon\Sigma^-\to\Theta^-$ is unique. The negative
Mordell--Weil rank is $16$.
\end{cor}
\begin{proof}
By \namedref{Theorem}{th:rankfields} the traces generate the full
quotient by $\lam$, even when localization loses a dimension.
Since $\Lam$ kills $\lam J(K)$, the $L_i$ span $\Xi$ and
\namedref{Lemma}{lem:ssminors} gives the first formula.
The localized negative Kummer image is all of $\Sigma^-$ by
\namedref{Theorem}{th:traces}. The direct sum in part (i) of that
theorem and the injectivity of localization in
\namedref{Proposition}{prop:sssieve} give the hypotheses of
\namedref{Corollary}{cor:graph}. Evaluating its map on the
generators gives the stated formula by \namedref{Lemma}{lem:lamga}.
Finally \eqref{eq:minus-rank} gives $2\cdot8=16$, in agreement
with the rank difference in \namedref{Theorem}{main:ranks}.
\end{proof}

\subsection{A worked certificate at discriminant \texorpdfstring{$-8$}{-8}}\label{sec:worked}

The case $D=-8$ exhibits both the loss of a global unit upon
localization and the recovery of a strict tangent test. We give
the complete restricted matrix to show how these two arithmetic
facts enter the identification of the rational twists.

\begin{prop}[The two curves at invariant $8000$]\label{prop:ss8}
Let
\[
 E_{[-8]}\colon y^2=x^3+4x^2+2x,\qquad
 E_{[-8]}'\colon y^2=x^3-8x^2+8x .
\]
Up to $\Q$-isomorphism these are exactly the elliptic curves
$A/\Q$ with $A[31]\simeq E_{[-8]}[31]$.
\end{prop}
\begin{proof}
The quotient of $y^2=x^3+ax^2+bx$ by the subgroup generated by
$(0,0)$ has coefficients $-2a,a^2-4b$. Thus the curves above are
$2$-isogenous over $\Q$, and the second is also the $(-2)$-twist of
the first. To pass to the short model first translate by $-4/3$,
obtaining coefficients $-10/3,56/27$. Multiplication by $6^4,6^6$
gives $A_0=-4320$, $B_0=96768$, with $A_0/5\equiv1\bmod5$.
All changes used here are integral isomorphisms at $5$.
The substitution $x=X-1$ in the original model gives
$y^2=X^3+X^2-3X+1$, the curve of conductor $256$ recorded as
\href{https://www.lmfdb.org/EllipticCurve/Q/256/a/2}{256.a2}
in \cite{LMFDB}. The conductor plays no role in the descent.
For the CM
endomorphism $\sqrt{-2}$ take the rational quotient map followed
by the isomorphism back dividing the coordinates by $-2$ and
$(\sqrt{-2})^3$. Indeed this endomorphism has degree two and
is sent to its negative by conjugation, so it has trace zero
and square $[-2]$. This specifies the sign of the square root
up to the conjugation already allowed.

By \namedref{Lemma}{lem:lines}, the field $K$ of a line has signature $(2,15)$, one place over
$31$ and sixteen quadratic places over $5$. An explicit equation
appears in \namedref{Section}{app:fields}. The quadratic direction in its
unit group comes from $K_0=\Q(\sqrt{62})$. For
$\varepsilon=63+8\sqrt{62}$, one has
\[
 N_{K_0/\Q}(\varepsilon)=1,\qquad
 \varepsilon^3\equiv-1\pmod{25\OO_{K_0}}.
\]
Indeed $63^2-62\cdot8^2=1$ and the two coefficients of
$\varepsilon^3$ in the basis $1,\sqrt{62}$ are
$63^3+3\cdot63\cdot8^2\cdot62=999999$ and
$3\cdot63^2\cdot8+8^3\cdot62=127000$.
Thus $\varepsilon^{24}\equiv1\bmod25$, which is precisely vanishing
of its local class at the unramified quadratic place over $5$.
Globally $\varepsilon$ is fundamental. The first positive solution
of $x^2-62y^2=1$ has $y=8$ by testing $1\le y\le8$, and the negative
Pell equation has no solution modulo $31$. Since $\OO_{K_0}=\Z[\sqrt{62}]$,
these two tests suffice. The ranks of local unit rows over $L$,
after norm to $K$ and after adjoining $31$ are respectively
$30,15,16$. By \namedref{Proposition}{prop:classno} the kernel on
$\U_K$ is generated by $U_*=\pm\varepsilon^{\pm9}$.
It is nonzero globally, and its local vanishing can also be
seen directly from the congruence above. Indeed on the principal
units of the unramified quadratic ring taking fifth powers
corresponds under the logarithm to multiplying $5\OO_v$ by $5$,
while it is invertible on roots of unity of order dividing $24$.
Thus $\varepsilon$ is locally a fifth power.

There are $160$ pairs in the first test. \namedref{Proposition}{prop:sssieve}
leaves $(0,1)$ only. Here $\dim(\Sigma\cap\Theta)=16+16-31=1$,
and the constant row $\loc\delta(t_0)$ spans that intersection.
Adjoining $b_{\alpha_0}$ from \namedref{Table}{tab:ssrows} to the rows
of $\Sigma+\Theta$ raises the rank from $31$ to $32$. Even so,
the injectivity assumption on all of $\U_K$ needed for
\namedref{Corollary}{cor:weaktangent} fails by the preceding calculation.
Projecting those two spaces to their minus parts gives all of $V^-$.
We can still exclude the tangent by computing the smaller image
of \namedref{Theorem}{th:traces}.

We give the determinant in full. Take the first eight rows
$(1-\tau)L_i$, $0\le i\le7$, and append $(1-\tau)b_{\alpha_0}$.
In columns $0,1,2,3,4,5,8,9,11$ the resulting matrix is
\[
 \begin{pmatrix}
2&4&2&1&0&3&2&2&1\\
1&4&4&4&0&0&4&3&3\\
2&1&3&4&1&3&0&3&2\\
3&2&4&0&3&0&4&1&3\\
1&2&0&3&0&0&1&4&0\\
1&1&2&2&3&0&0&1&1\\
3&4&0&1&4&4&0&1&2\\
3&1&2&0&4&0&0&2&3\\
4&3&2&3&2&1&0&4&2
 \end{pmatrix},
 \qquad \det\equiv4\pmod5 .
\]
For example, $\tau 0=25$, $n_0=n_{25}=3$ and the two values of
$z_{k_0}$ there are $1+3\omega$ and $\omega$. Thus the first
two entries are the coefficients of
$2(z_{\rm tr}(0)-z_{\rm tr}(25))=2+4\omega$. For the determinant
use row numbers $0,\ldots,8$ and at each step interchange the
current row with the first row at or below it having nonzero pivot.
Subtract multiples below the pivot without scaling its row. The
three interchanges are $(3,4)$, $(5,8)$ and $(6,7)$ in that order,
and the diagonal becomes $(2,2,3,4,4,3,4,3,3)$. Its product is
$1\bmod5$, hence the signed determinant is $-1=4$ in $\F_5$.
The determinant gives eight independent global images and a ninth
row outside their span. The dimension of the global minus
quotient is at most eight by the Kummer injection and injective
localization on $\U_K^-$. Hence the determinant alone also proves
injectivity of $\Lam$ there and the strict tangent exclusion.

Now normalize $A$ by \namedref{Lemma}{lem:ssdisc}. Its marked point
and $(E_{[-8]},C_0)$ have the identity label at every embedding.
\namedref{Theorem}{th:tangent} with $d=1$ forces the parameter difference
to vanish irrespective of its valuation. Thus $j(A)=8000$,
also before normalization. As $8000\ne0,1728$, the curve $A$
is a quadratic twist of $E_{[-8]}$. On restriction to $G_F$ the
two eigencharacters have quotient of order $32$ by
\namedref{Lemma}{lem:lines}. A quadratic character preserving the
unordered pair cannot interchange them, so it is trivial on
$G_F$. This gives only the trivial character and that of
$\Q(\sqrt{-2})$. The two displayed curves realize the two
possibilities via the rational $2$-isogeny. They are distinct over
$\Q$ since $-2$ is a nonsquare and the geometric
automorphisms for $j=8000$ are $\{\pm1\}$.
\end{proof}

\subsection{The second reference point and the remaining discs}

For $D=-7$ there are two admissible pairs. To apply the tangent
criterion in the second family we need a global base point
with the correct marking at every place. The rational subgroup
of order two supplies the required quotient, but the twist in
the normalization also changes the line.

\begin{lemma}[The marking at discriminant $-28$]\label{lem:ss28}
In the $D=-7$ row let $\phi\colon E\to E'$ be the quotient
by the subgroup generated by $(63,0)$ on the short equation.
Then $j(E')=255^3$, and the point
\[
 P'=(E',\phi(\tau C_0))\in X(K)
\]
is represented by a marking on $E'^{(-7)}$ with pair $(22,4)$.
\end{lemma}
\begin{proof}
The factorization in \namedref{Lemma}{lem:ssaux} gives the rational
point of order two. With $A_0=-2835$, $B_0=-71442$, put
$u_2=3\cdot63^2+A_0=9072$. The normalized quotient has coefficients
\[
 (A_2,B_2)=(A_0-5u_2,B_0-7\cdot63u_2)
        =(-48195,-4072194)
\]
by V\'elu's formulas \cite{Velu}. Substitution in the formula
for $j$ gives $255^3$.
First map $E$ to $E^{(D)}$ by the twist isogeny associated to
$\sqrt D$, then apply $\phi^{(D)}$. This rational composite has
degree $14$ and so identifies the $31$-torsion modules. Under
the geometric identification of the target with $E'$ the image
of $C_0$ becomes $\phi(\sqrt D C_0)=\phi(\tau C_0)$.
Quadratic twisting preserves a geometric marked isomorphism
class since the ambiguity of sign preserves the line. This
proves the assertion about the point of the coarse curve.

The ratio $B_0/B_2$ is $18\bmod25$, hence is not a sixth
power. Dividing by $D^3$ makes it a sixth power in $\Z_5^\times$.
For a unit $u$ satisfying $u^6=B_0/(D^3B_2)$ the scaled twist
has constant coefficient $B_0$ and linear coefficient
\[
 A_1=D^2u^4A_2=A_2(B_0/B_2)^{2/3}.
\]
Cubing is a bijection of $\Z_5^\times$ by Hensel's lemma and
the bijection modulo $5$. Indeed $D u^2$ is the unique cube root of $B_0/B_2$.
The cube root of $18$ modulo $25$ is $7$, since
$7^3=343\equiv18$. Thus $A_1\equiv(-48195)\cdot49
\equiv5\cdot24\equiv20\bmod25$. Hence $k=4$.
The rational composite gives a marked global point, so its pair
is admissible by \namedref{Lemma}{lem:ssdiff} and
\namedref{Proposition}{prop:sssieve}. The only admissible exponent at
$k=4$ is $22$, as claimed.
\end{proof}

\begin{cor}[Possible rational twists at the base models]\label{cor:ssmodels}
Fix a row of \namedref{Table}{tab:inert} and suppose
$A[31]\simeq E[31]$. If $j(A)=j(E)$, then $A$ is
$\Q$-isomorphic to $E$ or $E^{(D)}$. In the row $D=-7$,
if $j(A)=255^3$ the possibilities
are $E'$ and $E'^{(-7)}$. All these possibilities occur.
\end{cor}
\begin{proof}
None of the indicated invariants is $0$ or $1728$, so equality
of invariants gives a quadratic twist. In the second case $\phi$
identifies the torsion modules, and we may compare twists of $E'$
instead of twists of $E$. In either case the ratio of the two
characters over $F$ has order $32$. As in \namedref{Proposition}{prop:ss8},
a quadratic twisting character preserving the module must be
trivial on $G_F$. The two resulting twists of $E$ are related
by the rational isogeny of degree $|D|$ in
\namedref{Lemma}{lem:ssdisc}. Both twists of $E'$ are obtained by
applying the corresponding twists of $\phi$.
\end{proof}

\begin{proof}[Proof of \namedref{Theorem}{main:supersingular}]
First fix a model from \namedref{Table}{tab:inert}. Take a rational
elliptic curve $A$ with $A[31]\simeq E[31]$ and normalize it by
\namedref{Lemma}{lem:ssdisc}, twisting by $D$ if necessary. Denote the
normalized curve by $A^\natural$ and choose the resulting
$\GQ$-isomorphism $\iota\colon E[31]\to A^\natural[31]$.
It gives the point $\mathcal P=(A^\natural,\iota C_0)$ of $X(K)$.
By \eqref{eq:label} its parameter $t$ and exponent $e$ are common
to every embedding of $K$. \namedref{Lemma}{lem:ssdiff} and
\namedref{Proposition}{prop:sssieve} show that its pair is $(0,k_0)$
or, only for $D=-7$, $(22,4)$.

For the first pair take the global reference point
$\mathcal D=(E,C_0)$ and $t_*=0$. For the second take
$\mathcal D=P'$ of \namedref{Lemma}{lem:ss28} and $t_*=A_1-A_0$.
At the place corresponding to the pair of lines containing $r$,
consider the equation with coefficients $(A_0+t_*+h,B_0)$
and the lift of $\alpha_e r$. Finite \'etaleness gives a family
over $\OO_v[[h]]$, with the conjugate line giving its conjugate
embedding. The family takes the value $\mathcal D$ at $h=0$ and
$\mathcal P$ at the same $h=t-t_*$ at every place. This common
translation is important at the second point since the original
coefficient there differs from $A_0$.

By \namedref{Lemma}{lem:ssdiff} the tangent row is $b_{\alpha_e}$.
\namedref{Theorem}{th:traces} gives both injectivity of $\Lam$ on the
minus quotient and $(1-\tau)b_{\alpha_e}\notin\Xi^-$. To see explicitly how the finite test controls all digits, assume
$h=t-t_*\ne0$. Since the two values have the same $k$, write
$h=5^su$ with $s\ge2$ and $u\in\Z_5^\times$. The class
$R=(1-\tau)[\mathcal P-\mathcal D]$ is formal at every place
over five. By \namedref{Lemma}{lem:discscale}, its formal components
admit division by $\lam^{2(s-1)}$ and the local Kummer row
after division is $\bar u(1-\tau)b_{\alpha_e}$. In detail, if
$Y_v$ divides the unprojected difference at $v$ as in that lemma,
the divided component at $v$ is
$Y_v-\tau Y_{\tau^{-1}v}$. Evaluation commutes with this transport
and $\bar u$ is common to all places. Exact division
in \namedref{Proposition}{prop:division} forces this row to belong
to $\Xi^-$. The corresponding functional of
\namedref{Lemma}{lem:ssminors} takes the nonzero value $\bar u$
on it, a contradiction. This is \namedref{Theorem}{th:tangent}
with $d=1$ and proves $t=t_*$ for arbitrary precision.
Consequently $j(A)=j(A^\natural)=j(E)$ or, in the second case,
$j(A)=255^3$. In both cases $A$ has CM by an order in $F$.
\namedref{Lemma}{lem:twist} gives the desired rational isogeny for
the original $A$, with the possibilities explicitly listed in
\namedref{Corollary}{cor:ssmodels}.

Finally every curve over $\Q$ with one of the four base
invariants is a quadratic twist of its base model. Twisting both
members of the congruence by that character reduces to the case
just proved, and twisting back preserves the rational isogeny.
Every curve of discriminant $-28$ is a twist of $E'$ in
\namedref{Lemma}{lem:ss28}. The corresponding twist of the rational
$2$-isogeny identifies its $31$-torsion with that of a twist of
the $-7$ model. Applying the preceding case and composing the
isogenies proves the assertion for this last order as well.
\end{proof}

\section{Proof of the classification and the Frey curve}\label{sec:proofI}

The descent has determined which curves can occur. We now recover
the isogeny class of the original curve, keep track of the map on
torsion, and count rational points on each of the two full-level
twists. The distinction between a linear and a projective congruence
will matter for the Frey curve because the modular method permits
quadratic twisting.

\subsection{From the three cases to the classification}

The only implication requiring case distinctions is the passage from
a linear congruence to an isogeny. The higher powers of $31$ and the
projective statement then follow uniformly.

\begin{proof}[Proof of \namedref{Theorem}{main:classification}]
Assume \textup{(i)}. \namedref{Lemma}{lem:reference} gives the thirteen
possibilities in \namedref{Table}{tab:D}. For $D=-3,-12,-27,-11,-43$
apply \namedref{Proposition}{prop:split31}. For $D=-4,-16,-19$
apply \namedref{Theorem}{main:ordinary}. For $D=-7,-28,-8,-67,-163$
apply \namedref{Theorem}{main:supersingular}. Each result gives a rational isogeny
for the actual pair of curves, including the twists, so \textup{(ii)}
holds.

\namedref{Lemma}{lem:converse} proves \textup{(ii)} implies \textup{(iii)}.
For \textup{(iii)} implies \textup{(iv)}, let $\phi:A\to E$ have
degree $d$ prime to $31$. On $31^n$-torsion the inverse is
$[u]\widehat\phi$ for any integer $u$ with $ud\equiv1\bmod31^n$,
since $\widehat\phi\phi=[d]_A$ and $\phi\widehat\phi=[d]_E$
\cite[Section~III.6]{SilvermanAEC}. Conversely, even a single
isomorphism at $31^n$ identifies the subgroups killed by $31$,
giving \textup{(i)}.

For the projective assertion, choose bases and a lift
$M\in\mathrm{GL}_2(\F_{31})$ of a projective conjugacy. For each
$g\in\GQ$ there is a unique scalar $\chi(g)$ such that
\[
 \rho_{A,31}(g)=\chi(g) M\rho_{E,31}(g)M^{-1}.
\]
Multiplying two such equalities proves that $\chi$ is a character.
It is continuous because both representations factor through a common
finite quotient. The determinants are equal by Galois equivariance of
the Weil pairing, so $\chi(g)^2=1$. Choose $d$ with $\chi$ the
character of $\Q(\sqrt d)$ and use $d=1$ if $\chi$ is trivial.
For a twisting isomorphism $\theta:E\to E^{(d)}$ we have
$g(\theta)=\chi(g)\theta$. Thus
$\theta^{-1}\rho_{E^{(d)},31}(g)\theta=\chi(g)\rho_{E,31}(g)$.
The map $M\theta^{-1}$ now gives a linear congruence to $A$. This twist still has CM.
The equivalence just proved gives a rational isogeny between $A$
and $E^{(d)}$. Conversely such an isogeny gives a linear congruence
to the twist by the implication \textup{(ii)} $\Rightarrow$ \textup{(i)}, and the scalar
character disappears in the projective action.
\end{proof}

For a linear congruence the conclusion also controls information
at primes other than $31$. Write $T_\ell B=\varprojlim_n B[\ell^n]$
with transition maps $[\ell]$, and put
$V_\ell B=T_\ell B\otimes_{\Z_\ell}\Q_\ell$.

\begin{cor}[Global invariants from the residual module]\label{cor:globalinvariants}
If $E/\Q$ has CM and $A[31]\simeq E[31]$, then for every prime
$\ell$ there are $\GQ$-equivariant isomorphisms
\[
 V_\ell A\simeq V_\ell E\quad\text{over $\Q_\ell$},
 \qquad T_{31}A\simeq T_{31}E\quad\text{over $\Z_{31}$}.
\]
The two curves have equal Hasse--Weil $L$-functions and equal
Mordell--Weil ranks over $\Q$.
\end{cor}
\begin{proof}
Choose $\phi:A\to E$ of degree $d$ prime to $31$ by
\namedref{Theorem}{main:classification}. On $V_\ell$ the two
compositions with $\widehat\phi$ are multiplication by $d$, so
$d^{-1}V_\ell\widehat\phi$ is an inverse. This inverse is integral
at $31$. The identical argument applies to
$A(\Q)\otimes_\Z\Q\to E(\Q)\otimes_\Z\Q$, proving equality of ranks.

For each prime $q$, take $\ell\ne q$. The
N\'eron--Ogg--Shafarevich criterion
\cite[Theorem~VII.7.1]{SilvermanAEC} detects good reduction by
triviality of inertia on $T_\ell$, equivalently on $V_\ell$.
At a good prime the common trace $a_q$ of arithmetic Frobenius
therefore gives the same local polynomial $1-a_qT+qT^2$.
At a bad prime, both curves have integral $j$ since they have CM
and are defined over $\Q$. In a minimal local equation the relations
$v_q(\Delta)>0$ and $j=c_4^3/\Delta$ force $v_q(c_4)>0$, including
the case $c_4=0$. The reduction is additive by
\cite[Proposition~VII.5.1]{SilvermanAEC}, so both local polynomials
are $1$. This proves equality of every Euler factor.
\end{proof}

We next determine the ambiguity in the isomorphism on torsion.
At level $31$ the square class of the degree of a single isogeny
already decides which Weil multipliers can occur.

\begin{cor}[The multiplier and higher levels]\label{cor:powers}
Let $E/\Q$ have CM and let $A$ be in its rational isogeny class.
For any $\Q$-isogeny $\phi:E\to A$ of degree prime to $31$, all
isomorphisms $E[31]\to A[31]$ of Galois modules have multiplier
$\deg\phi$ modulo squares. More generally every such isomorphism at
level $31^n$ is the restriction of $\phi$ times a unit modulo $31^n$.
\end{cor}
\begin{proof}
Extend scalars to $\overline{\F}_{31}$. The eigenspace of a
commuting endomorphism for any one of its eigenvalues is nonzero
and Galois stable. By \namedref{Lemma}{lem:inertia} it is the
whole space. Thus the endomorphism is scalar, and for a matrix
over $\F_{31}$ this scalar belongs to $\F_{31}$. This is the
absolute irreducibility form of Schur's lemma. We check the higher
level assertion by induction. In compatible bases a commuting
matrix $U$ modulo $31^n$ is scalar modulo $31$. For $n>1$
choose an integral lift $a$ of this scalar and write
$U=aI+31V$. Commuting with each Galois matrix implies that $V$
commutes modulo $31^{n-1}$, since the commutator multiplied by
$31$ vanishes modulo $31^n$. The inductive hypothesis makes $V$
scalar at that level, so $U$ is scalar modulo $31^n$.
Composing the given map with the inverse of $\phi$ on torsion
now gives a scalar $u$ which is a unit because the composite is
invertible. Functoriality of the pairing
\cite[Proposition~III.8.2]{SilvermanAEC} and
$\widehat\phi\phi=[\deg\phi]$ give
\[
 e_{31,A}(u\phi P,u\phi Q)
       =e_{31,E}(P,\widehat\phi\phi Q)^{u^2}
       =e_{31,E}(P,Q)^{u^2\deg\phi}.
\]
For example the degree-two isogeny in the $-8$ class has square
multiplier, since $8^2\equiv2\bmod31$.
\end{proof}

\subsection{Rational points on both full-level twists}\label{sec:fulllevel}
Fix $\epsilon=1$ or $-1$ in $\F_{31}^\times$. Let
$X_E^\epsilon(31)$ denote the compactified twist whose noncuspidal
points classify pairs $(A,\alpha)$ with
$\alpha:E[31]\to A[31]$ an isomorphism of multiplier \emph{equal}
to $\epsilon$. Isomorphisms of pairs act on the target and respect
$\alpha$. Write $+$ and $-$ for the two choices. Since $31\equiv3\bmod4$,
$-1$ represents the nonsquare class. Rescaling the marking by a
fixed scalar identifies any other choice of multiplier in the same
square class. These conventions agree with
\cite[Sections~3.1--3.3]{FMlocal}. Inverting the marking gives the
opposite direction used in \cite[Section~4]{FNS} since
$\epsilon^{-1}=\epsilon$.

\begin{cor}[The two twists of genus $1001$]\label{cor:modularpoints}
Let $E/\Q$ have CM of discriminant $D$. Neither twist has a rational
cusp. Put $N_\pm=\#X_E^\pm(31)(\Q)$. In the exceptional rows use
$B_b:y^2=x^3+b$ and $E_a:y^2=x^3+ax$ as above. Then
\[
\begin{array}{clc}
D&\text{condition}&(N_+,N_-)\\ \hline
-11,-43 &\text{all}&(1,1)\\
-3 & b\in\Q^{\times3}\text{ or }4b\in\Q^{\times3}&(2,2)\\
-3 & \text{otherwise}&(1,1)\\
-12,-27 &\text{all}&(2,2)\\ \hline
-4 & a\in\Q^{\times2}\cup(-\Q^{\times2})&(4,0)\\
-4 &\text{otherwise}&(2,0)\\
-16,-7,-28 &\text{all}&(4,0)\\
-8,-19,-67,-163 &\text{all}&(2,0)
\end{array}
\]
For each target $A$ of the appropriate sign, choose an isogeny
$\phi:E\to A$ of degree $d$ prime to $31$. The corresponding
point is represented by $(A,u\phi|_{E[31]})$ with
$u^2=\epsilon/d$ in $\F_{31}$.
\end{cor}
\begin{proof}
\emph{The curve and the boundary.}
Over $\overline\Q$, fix a basis of $E[31]$ with primitive
pairing value $\zeta$. Sending it to its image by the marking
gives an ordered basis with pairing $\zeta^\epsilon$ on the target.
This identifies the twist with one connected full-level curve
$X(31)$ \cite[Sections~3.2--3.3]{FMlocal}. Its covering of the $j$-line has degree
$|\mathrm{PSL}_2(\F_{31})|=31(31^2-1)/2=14880$.
Indeed the reduction of $\mathrm{SL}_2(\Z)$ is surjective since
elementary matrices lift, and the scalar signs act trivially.
A matrix in the principal congruence subgroup $\Gamma(31)$ has
trace $2$ modulo $31$, which excludes
the elliptic traces $0,\pm1$. The cusp at infinity has width $31$
by reducing the translation matrix, and normality gives the same
width at every cusp. Thus there are $14880/31=480$ geometric cusps.
The genus formula \cite[Theorem~3.1.1]{DS} gives
\[
 g=1+\frac{14880}{12}-\frac{480}{2}=1001.
\]
We can exclude rational cusps directly. On either twist, changing
the marking by precomposition with $h^{-1}$ gives an action of
$H=\mathrm{SL}(E[31])/\{\pm I\}$ over $\overline\Q$. This
preserves the multiplier and extends to the smooth compactification.
On a fibre with $j\ne0,1728,\infty$ it is simply transitive
because the ratio of two markings on the same target has determinant one,
and the only geometric automorphisms of the target are the signs.
Since $|H|=14880$ equals the degree of the cover, the extension of
function fields is Galois with group $H$. The stabilizer of a geometric
cusp has order $31$, its ramification index. Such a subgroup
fixes a unique line in $E[31]$. Indeed a generator lifts, after
a choice of sign, to a nonidentity matrix $U$ with $U^{31}=I$.
In characteristic $31$ its minimal polynomial is $(T-1)^2$,
so the unique line is $\ker(U-I)$.

Galois acts on $H$ by conjugation through $\rho_{E,31}$, as
follows by applying $g\in\GQ$ to $\alpha h^{-1}$. A rational
cusp would therefore have a Galois-stable stabilizer, and its
unique line would be Galois stable. This contradicts
\namedref{Lemma}{lem:inertia}. Compare the general cusp criterion
in \cite[Proposition~3.4]{FMlocal}.

\emph{Descent and multiplicity.}
The moduli interpretation over $\Q$ applies also at $j=0,1728$.
To see why no field-of-moduli ambiguity intervenes, an automorphism
$h$ of a geometric pair must fix all $31$-torsion. If $h\ne1$,
complex uniformization gives $\deg(h-1)=|\zeta-1|^2\le4$ for a
root of unity $\zeta\ne1$. Its kernel cannot contain $31^2$ points.
Thus a Galois-fixed geometric isomorphism class has unique
isomorphisms from its conjugates.

For an explicit descent we use the one-dimensional Hilbert theorem 90
argument. Take a finite Galois field $M/\Q$ over
which a short equation $A:Y^2=X^3+aX+b$, the marking and all
the isomorphisms from conjugate pairs are defined. Such a field
exists since the pair has finitely many conjugates. For
$g\in\Gal(M/\Q)$ write the unique isomorphism
$ {}^gA\to A$ respecting the markings as
$s_{u_g}:(X,Y)\mapsto(u_g^2X,u_g^3Y)$. Uniqueness gives
$u_{gh}=u_g g(u_h)$. Choose $t\in M$ with
$w=\sum_h u_h h(t)\ne0$ by linear independence of the
distinct field automorphisms. To see the independence, a shortest
nonzero relation $\sum_h c_h h(t)=0$ for every $t$ would have at
least two nonzero coefficients, say at $h_1,h_2$. Pick $b_0$ with
$h_1(b_0)\ne h_2(b_0)$. Subtracting $h_1(b_0)$ times this relation
from the one evaluated at $b_0t$ gives a shorter nonzero relation.
The cocycle identity now gives
\[
 g(w)=\sum_h g(u_h)(gh)(t)
     =u_g^{-1}\sum_h u_{gh}(gh)(t)=u_g^{-1}w.
\]
Since $u_g^4g(a)=a$ and $u_g^6g(b)=b$, the equation with
coefficients $a/w^4,b/w^6$ is rational. Its marking
$s_{1/w}\alpha$ is fixed by $g$ since $s_{u_g}{}^g\alpha=\alpha$.
Finally a geometric isomorphism between two rational pairs is
itself rational by uniqueness. This proves descent and injectivity
on rational isomorphism classes even at the exceptional invariants.

By \namedref{Theorem}{main:classification} the only targets are
the rational curves in the isogeny class of $E$.
For a fixed target, \namedref{Corollary}{cor:powers} gives all
markings in the form $u\phi|_{E[31]}$. There are precisely two
solutions $u,-u$ when $\epsilon/d$ is a square, and none otherwise.
The two solutions define the same point via $[-1]$ on the target.
Consequently each rational isomorphism class contributes exactly
one point to exactly one twist.

\emph{Signs and counts.}
For counts restricted to CM targets compare the exact results in
\cite[Theorem~1.1.1]{Leyland} and the lower bounds in
\cite[Theorem~1.1.3]{Leyland}.
In the inert rows $|D|$ is a square modulo $31$ because
$(D/31)=(-1/31)=-1$. Also $2=8^2\bmod31$.
For $D=-8,-19,-67,-163$ the two targets of
\namedref{Lemma}{lem:quadratic} are related by degree $|D|$.
For $D=-7,-28$, \namedref{Lemma}{lem:ss28} and
\namedref{Corollary}{cor:ssmodels} add a degree-two quotient and
its quadratic twist, giving four distinct targets. For $D=-4$
the two curves with invariant $1728$ are related by a degree-two
map. Exactly when $a$ is a square up to sign there are also two
targets at $66^3$, reached by compositions of degree-two maps
by \namedref{Lemma}{lem:gaussianclasses}. The two latter targets
are distinct because they differ by the nonsquare twist $-1$
at a nonexceptional invariant. Every curve of discriminant $-16$
is reached in such a four-element class. Twisting both ends or
reversing a map by duality preserves its degree. Thus every point
in these rows has positive sign, regardless of the starting model.

In the split rows $(|D|/31)=-1$. For $D=-11,-43$ the
two targets of \namedref{Lemma}{lem:quadratic} therefore have
opposite signs. For $D=-3$, the curves $B_b$ and $B_{-27b}$ are
related by a degree-three map and $(3/31)=-1$, since $3^{15}\equiv -1\bmod31$. The extra pair of
\namedref{Proposition}{prop:sextic} occurs precisely under the
displayed cube condition. Its two members differ by the CM field
twist, so their signs are opposite as well. A curve of discriminant
$-12$ or $-27$ belongs to one of these four-element classes.
If a new reference $E'$ maps to $E$ by a rational
isogeny of degree $d'$ prime to $31$, compose with it to obtain
maps from $E'$ to the same targets. Their degrees are $d'd$ in
place of $d$. Thus changing reference multiplies every sign by
$(d'/31)$, leaving equal counts unchanged. This proves the table.
\end{proof}

For example, for the reference $B_1$ the two points on the positive
twist have targets $B_1$ and $Y^2=X^3-15X+22$, related by the
quotient with kernel generated by $(-1,0)$. The two negative targets
are their $(-3)$-twists. The Gaussian example relevant to the Frey
curve has only two points in total, both on the positive twist.

\begin{cor}[The full projective class at conductor $288$]\label{cor:projective288}
Let $E_3:Y^2=X^3+3X$ and $E_{-12}:Y^2=X^3-12X$.
An elliptic curve $A/\Q$ has $A[31]\simeq E_3[31]$ exactly when
it is rationally isomorphic to one of these two curves. Its
projective representation is conjugate to that of $E_3$ exactly
when $A$ is a quadratic twist of one of them. For a fixed
$d\in\Q^\times$ the curves with module $E_3^{(d)}[31]$ are
precisely $E_3^{(d)}$ and $E_{-12}^{(d)}$ up to rational isomorphism.
\end{cor}
\begin{proof}
\namedref{Theorem}{th:Ec} for $c=3$ supplies the two models. Explicitly
the rational subgroup generated by $(0,0)$ gives the degree-two
isogeny between them. The degree is prime to $31$, so both
curves give the required module. Conversely the second family
at invariant $66^3$ cannot occur, since neither $3$ nor $-3$
is a square in $\Q$.

For a projective congruence the lifting argument in the proof of
\namedref{Theorem}{main:classification} gives a character with values in $\{\pm1\}$.
Twist $A$ by this character. The resulting curve has a linear
congruence to $E_3$ and therefore is one of the two curves just
listed. Twisting again recovers $A$. Conversely twists act by scalar
characters and hence preserve projectivizations. Finally a congruence
to $E_3^{(d)}$ becomes a congruence to $E_3$ after twisting both
curves by $d$, and this operation is its own inverse.
\end{proof}

\subsection{Application to signature \texorpdfstring{$(2,3,31)$}{(2,3,31)}}
The projective statement eliminates a CM reference model without
choosing a twist of the Frey curve. We first examine the information
available at one prime. We then prove the global exclusion and
compare it with the list obtained by level lowering.

The local test concerns $E_3:Y^2=X^3+3X$, the curve $288\mathrm a1$
in the list of \cite[Lemma~2.3]{FNS}. In this subsection $E_3$
also denotes its reduction at a prime $q>3$ when the ground field
is $\F_q$.
A scalar action on torsion gives a congruence of traces modulo
$31^2$, which is strong enough to recover an integer trace at
the primes below.

\begin{lemma}[A scalar Frobenius test]\label{lem:scalarprime}
Let $q>3$ be prime with $q=a^2+31^2$, $0<a\le104$,
$a_q(E_3)=2c$ for $c=\pm a$, and $31\nmid a$.
Suppose $x,y,z\in\F_q$ satisfy $x^2+y^3=z^{31}$ with $z\ne0$,
and let $d\in\F_q^\times$. If Frobenius on the $31$-torsion of
\[
 B:Y^2=X^3+3yd^2X-2xd^3
\]
is conjugate over $\F_{31}$ to Frobenius on the $31$-torsion of the reduction of $E_3$ at $q$, then
$x=0$ and $z$ is a square in $\F_q$.
\end{lemma}
\begin{proof}
The curve $B$ is smooth since its discriminant
$-1728d^6(x^2+y^3)=-1728d^6z^{31}$ is nonzero. Here $q>31$
and $a$ is even, so $q\equiv1\bmod4$. Choose $i\in\F_q$
with $i^2=-1$. The automorphism $\jmath:(X,Y)\mapsto(-X,iY)$
of $E_3$ satisfies $\jmath^2=[-1]$ and commutes with its
$q$-power Frobenius $\pi_3$. The characteristic equation of
Frobenius \cite[Chapter~V]{SilvermanAEC} gives
\[
 (\pi_3-[c])^2=[c^2-q]=[-31^2].
\]
Since the two endomorphisms commute,
$(\pi_3-[c]-[31]\jmath)(\pi_3-[c]+[31]\jmath)=0$.
A product of two nonzero endomorphisms cannot vanish, since both
would be surjective isogenies. Hence $\pi_3=[c]\pm[31]\jmath$,
which acts as $c$ on $E_3[31]$.

If $\pi$ denotes Frobenius of $B$ and $T$ its trace, the conjugacy
hypothesis implies that $\pi-[c]$ kills $B[31]$. Factoring through
the separable map $[31]$ by \cite[Corollary~III.4.11]{SilvermanAEC}
gives $\pi-[c]=[31]\beta$ for an endomorphism $\beta$.
Here $\pi\ne[c]$ since $q\ne c^2$. Multiplication by the dual,
using $\pi+\widehat\pi=[T]$ and $\pi\widehat\pi=[q]$, gives
\[
 31^2\deg\beta=\deg(\pi-[c])=q-cT+c^2=31^2+c(2c-T).
\]
Since $31\nmid c$, we have $T\equiv2c\bmod31^2$.
Hasse's bound \cite[Theorem~V.1.1]{SilvermanAEC} gives
\[
 |T-2c|\le2\sqrt q+2a\le 2\sqrt{11777}+208<426<31^2 .
\]
Thus $T=2c$. Substitution of $\pi=[c]+[31]\beta$ into
$\pi^2-[2c]\pi+[q]=0$ gives $[31^2](\beta^2+[1])=0$, hence
$\beta^2=[-1]$. An automorphism of order four forces $j(B)=1728$
in characteristic greater than three \cite[Theorem~III.10.1]{SilvermanAEC}.
Thus the constant coefficient $-2xd^3$ vanishes, so $x=0$ and
$y\ne0$.

In fact $yd^2$ is a fourth power in $\F_q$. Choose
$u\in\overline{\F}_q$ with $u^4=yd^2$.
The scaling $s_u:(X,Y)\mapsto(u^2X,u^3Y)$ identifies $E_3$
with $B$ and satisfies
\[
 s_u^{-1}\pi s_u=s_{u^{q-1}}\pi_3 .
\]
On $31$-torsion the left side and $\pi_3$ both act by the
nonzero scalar $c$. Hence $s_{u^{q-1}}$ fixes the full $31$-torsion.
Here $(u^{q-1})^4=1$. A nonidentity fourth-root scaling has at
most four fixed geometric points, since it forces $Y=0$ on
the affine locus. Therefore $u^{q-1}=1$ and $u\in\F_q^\times$.
It follows that $y=(u^2/d)^2$ and then that $z$ is a square by
taking quadratic characters in $z^{31}=y^3$.
\end{proof}

\begin{example}[Ten independent local tests]\label{ex:scalarprime}
The following list gives $(q,a_q(E_3))$ to which the lemma
applies. In every case $a_q(E_3)^2\not\equiv(q+1)^2\bmod31$.
\[
\begin{array}{c|rrrrr}
 q&977&1061&1217&1361&1637\\
 a_q&8&-20&32&-40&52\\ \hline
 q&2897&3461&5861&6737&11777\\
 a_q&-88&100&-140&152&-208
\end{array}
\]
\end{example}
\begin{proof}
For each entry test divisibility by the primes up to $\lfloor\sqrt
q\rfloor\le108$. Set $a=|a_q|/2$ and check $q-a^2=961$.
For a point count form the set $S_q=\{i^2\bmod q:1\le i\le
(q-1)/2\}$. In the list $t^3+3t$ for $0\le t<q$, count $+1$
for an entry in $S_q$, $0$ for zero and $-1$ otherwise. The
negative sum gives the second row of each block since there
is one point at infinity. Finally, using $c^2=a^2$ and
$q\equiv a^2\bmod31$ gives
$(q+1)^2-4c^2\equiv (a^2-1)^2\bmod31$. In the displayed order
the residues are $8,5,18,16,18,14,20,1,19,16$, all nonzero.
\end{proof}

\begin{cor}[The scalar tests on a primitive triple]\label{cor:scalartriple}
Let $x,y,z$ be nonzero relatively prime integers satisfying
$x^2+y^3=z^{31}$. Let $q$ be a prime as in
\namedref{Lemma}{lem:scalarprime} with
$a_q(E_3)^2\not\equiv (q+1)^2\bmod31$. Suppose the twist of
$Y^2=X^3+3yX-2x$ by an integer $d$ prime to $q$ has $31$-torsion
isomorphic to $E_3[31]$ over $\Q_q$. Then $q\nmid z$ and $q\mid x$.
If $z=ms^6$ with $m,s\in\Z$, then $(m/q)=1$.
\end{cor}
\begin{proof}
If $q\mid z$, primitivity gives $q\nmid y$. The twisted equation
has discriminant $-1728d^6z^{31}$ and $c_4=-144yd^2$ a unit.
A decrease in the discriminant valuation by $12k>0$ would
decrease the valuation of $c_4$ by $4k$, contradicting integrality.
The equation is thus minimal with multiplicative reduction
\cite[Proposition~VII.5.1]{SilvermanAEC}. In the split case,
Tate uniformization \cite[Section~V.5]{Silverman} represents the
points by multiplicative coordinates modulo powers of a Tate
parameter $t$. The $31$-torsion is generated by $\mu_{31}$ and
the class of $t^{1/31}$, whose conjugates differ from it by roots
of unity. Hence the semisimplification has characters $1$ and the
cyclotomic character. The nonsplit case twists both by the
unramified quadratic character.
Thus the square of the Frobenius trace is $(1+q)^2$ modulo $31$,
contrary to the hypothesis. Hence the model has good reduction at
$q$. Since $q\ne31$, the torsion comparison specializes to the
one in \namedref{Lemma}{lem:scalarprime} by prime-to-$q$
specialization \cite[Section~VII.3]{SilvermanAEC}. It gives $q\mid x$ and
$(z/q)=1$. As $q\nmid s$, $s^6$ is a nonzero square modulo $q$,
which gives the last assertion.
\end{proof}

We now use the classification to eliminate projective CM
congruences over $\Q$ without choosing auxiliary primes.

\begin{cor}[Exclusion of projective CM congruences]\label{cor:frey}
Let $x,y,z$ be nonzero integers with $\gcd(x,y,z)=1$ and
$x^2+y^3=z^{31}$. Set $F_{x,y}:Y^2=X^3+3yX-2x$.
For every elliptic curve $E/\Q$ with CM, the projective representations
of $F_{x,y}[31]$ and $E[31]$ are not conjugate in
$\mathrm{PGL}_2(\F_{31})$. In particular no quadratic twist of
$F_{x,y}$ is congruent modulo $31$ to such an $E$.
\end{cor}
\begin{proof}
Suppose there is projective conjugacy. \namedref{Theorem}{main:classification}
makes $F_{x,y}$ isogenous to a twist of $E$, so its geometric
endomorphism algebra is imaginary quadratic. In particular its
invariant belongs to \namedref{Table}{tab:D} and is integral. Directly
from the short equation, as in \cite[(2.2)]{FNS},
$c_4=-48(3y)=-144y$ and
$4(3y)^3+27(-2x)^2=108(y^3+x^2)$. Hence
\[
 \Delta(F_{x,y})=-1728z^{31},\qquad j(F_{x,y})=1728y^3/z^{31}.
\]
A prime dividing both $y$ and $z$ would divide $x$, so $\gcd(y,z)=1$.
Integrality implies $|z|^{31}\mid1728=2^6 3^3$, hence $z=\pm1$.
Put $u=zy$. Since $z=\pm1$, we have $z^{31}=z=z^{-1}$ and
$y=zu$. Thus $j=1728u^3$ and $x^2=z(1-u^3)$.
Among the thirteen entries of \namedref{Table}{tab:D}, those at
$D=-12,-27,-11,-16,-7,-28,-8$ have respective remainders
$432,1536,64,648,81,1215,1088$ modulo $1728$. Dividing the other
six entries by $1728=12^3$ and taking cube roots gives precisely
\[
 u\in\{0,1,-8,-80,-440,-53360\}.
\]
The first two values force $y=0$ or $x=0$. For the other four,
$1-u^3>0$, whence $z=1$. In the displayed order of the four
negative values, reduce $1-u^3$ modulo $5,11,13,13$, respectively.
The residues are $3,6,6,6$, all nonsquares in their respective fields.
Indeed the nonzero squares modulo $5,11,13$ are respectively
$\{1,4\}$, $\{1,3,4,5,9\}$ and $\{1,3,4,9,10,12\}$.
This contradicts $x^2=1-u^3$. Quadratic twisting changes the linear
representation by a scalar character and therefore leaves the
projective representation unchanged.
\end{proof}

\begin{cor}[The curve of conductor $288$]\label{cor:288}
For such a solution no quadratic twist of $F_{x,y}$ has the
$31$-torsion module of $Y^2=X^3+3X$ (Cremona label
$288\mathrm a1$, see \cite{LMFDB}).
\end{cor}
\begin{proof}
The displayed curve has invariant $1728$, so \namedref{Corollary}{cor:frey}
applies. Alternatively \namedref{Theorem}{th:Ec} with $c=3$ forces the
invariant of the twist, hence also of $F_{x,y}$, to equal $1728$.
The formula for $j(F_{x,y})$ then gives $y^3=z^{31}$, forcing $x=0$.
\end{proof}

\begin{cor}[The remaining reference classes]\label{cor:fivebranches}
For a triple as in \namedref{Corollary}{cor:frey}, a quadratic twist
of $F_{x,y}$ admits a symplectic congruence at $31$ to a curve
with one of the Cremona labels
\[
 54\mathrm a2,\qquad 96\mathrm a1,\qquad
 864\mathrm a1,\qquad 864\mathrm b1,\qquad 864\mathrm c1 .
\]
The first possibility may equivalently be written as an
anti-symplectic congruence to $54\mathrm a1$.
\end{cor}
\begin{proof}
Here $31$ is prime, $31\ge11$, and primitivity and $xyz\ne0$
are precisely the hypotheses of
\cite[Proposition~2.4 and Theorem~5.1]{FNS}. The proposition gives
irreducibility. The row $31\equiv7\bmod24$ of the theorem gives
the five displayed labels together with $27\mathrm a1$ and
$288\mathrm a1$, all with positive sign. The last two curves have
invariants $0$ and $1728$. Both are excluded by
\namedref{Corollary}{cor:frey}. Inverting a marking replaces
its multiplier by its reciprocal, preserving its square class. In fact the exclusion of
$27\mathrm a1$ already follows from \cite[Lemma~6.1(1)]{FNS}
because $31\equiv1\bmod3$. Part~(2) of that lemma requires
$p\equiv1\bmod4$ and so does not eliminate $288\mathrm a1$ here.

For the change of label, take the short model
$Y^2=X^3+189X+702$ of $54\mathrm a1$
(\href{https://www.lmfdb.org/EllipticCurve/Q/54/a/3}{$54.\mathrm a3$}
in \cite{LMFDB}). Its third division polynomial, by the tangent
calculation in \namedref{Proposition}{prop:sextic}, factors as
\[
 3X^4+1134X^2+8424X-35721
 =3(X-3)(X+9)(X^2-6X+441).
\]
The two points of abscissa $3$
together with the identity give a rational subgroup. Its quotient
by V\'elu's formulas \cite{Velu} has coefficients
\[
 \begin{aligned}
 189-10(3\cdot3^2+189)&=-1971,\\
 702-14(5\cdot3^3+3\cdot189\cdot3+2\cdot702)&=-44658.
 \end{aligned}
\]
This is the short model of $54\mathrm a2$
(\href{https://www.lmfdb.org/EllipticCurve/Q/54/a/1}{$54.\mathrm a1$}
in \cite{LMFDB}). Both the
isogeny and its dual have multiplier $3$ on $31$-torsion, a
nonsquare. Composition therefore interchanges the signs.
\end{proof}

The five labels are alternatives for the residual representation.
The exclusion argument places no bound on the number of solutions
within any one of these non-CM classes. In particular one of them
already contains a solution.

\begin{example}[Scope of the exclusion]\label{ex:knownsol}
The triples $(\pm3,-2,1)$ are primitive nonzero solutions outside
the CM cases.
\end{example}
\begin{proof}
Their left hand side is $9-8=1$. Their invariant is
$1728(-2)^3=-13824$, absent from \namedref{Table}{tab:D}.
In the convention $Y^2=X^3+3yd^2 X-2xd^3$ for the twist by $d$,
take $d=-2$ for $x=3$ and $d=2$ for $x=-3$. Both give
$Y^2=X^3-24X+48$, the model of $864\mathrm b1$
in \cite[after Proposition~2.4]{FNS}.
\end{proof}

\section{Conclusions}
The classification at $31$ rests on two pieces of information that
are absent from a condition on the Cartan normalizer alone. A single
congruence constrains the conjugate markings simultaneously. The
cuspidal correction then makes it possible to compare the surviving
local deformations with an explicitly generated global image. The
distinction is most visible for discriminant $-8$, where localization
loses an ordinary unit and the uncorrected anti-invariant bound
imposes no condition on a tangent.

The distinction between local and global information also explains
why the descent gives two kinds of conclusions. The dimensions of
the global Kummer quotients yield the formula for the rank of
$J_0(31)$ over intermediate fields in \namedref{Theorem}{main:ranks}.
For the classification one needs the position of their corrected
local images. Once the isogeny class is known, the scalar centralizer
of the residual representation determines the individual points on
both full-level twists in \namedref{Corollary}{cor:modularpoints}.
At conductor $288$, for example, the two rational points of the
positive twist represent the two curves of the opening paragraph.

Two separate questions remain. One is to determine the rational
points of the full nonsplit Cartan curve at this level. The other is
to treat prescribed modules when neither elliptic curve has CM.
The use of elliptic units and of explicitly marked CM traces
explains the present scope of the argument. The application to the
Frey curve does not settle the non-CM branches of signature $(2,3,31)$.

\section{Code and reproducibility}\label{sec:code}

The finite calculations enter the argument at three main points. They
certify ranks of localized units, identify the marked residue
families that survive the first test and separate their tangents
from the global image. Each calculation below is linked to the
statement that uses it. All of the global implications are proved
in the preceding sections.

\subsection{Archive and execution}
The companion software (version 1.0.0) is
\emph{Congruences modulo 31 to elliptic curves with complex multiplication
--- code and certificates}, \doi{10.5281/zenodo.25214432}.
It contains the source programs, fifteen numerical certificates,
reference transcripts, a dependency list, citation metadata and SHA-256
manifests. All paths below are relative to the extracted directory \texttt{CM31/}.
The archive includes all finite input data.

The reference run used 64-bit Linux, CPython 3.12.16, PARI/GP 2.17.2
with \texttt{cypari2} 2.2.4 and \texttt{cysignals} 1.12.6
\cite{PARI}, and SymPy 1.14.0 \cite{SymPy} with \texttt{mpmath}
1.3.0. With PARI/GP and its development files installed, run these
commands in a clean Python environment with assertions enabled.
\begin{verbatim}
python3 -m pip install -r requirements.txt
python3 -B reproduce.py --all
\end{verbatim}
The largest PARI stack reservation is $2\cdot10^9$ bytes per process.
All arithmetic in the finite tests is exact. The reference run used a CPU. Ranks are taken over finite fields. The driver checks the manifests and works in temporary
directories. A full successful run ends with
\begin{verbatim}
All fifteen JSON files reproduced byte for byte.
\end{verbatim}
The two phases can be run separately with
\texttt{python3 -B reproduce.py} and
\texttt{python3 -B rebuild\_split.py}. The first regenerates the
six files in \texttt{data/}, compares them with the supplied copies
and runs the four verifiers for ordinary reduction. The second
reconstructs the nine files of \texttt{split/} starting from the
source programs, including the initial torsion points. The names
\texttt{split} and \texttt{inert} in the archive refer to the
auxiliary prime $5$ in the nonsplit cases at $31$.

\subsection{Correspondence with the proof}
\paragraph{Global data.}
In \texttt{code/}, \texttt{cm\_table.py} checks the thirteen
invariants, the two traces, the splitting tests and the elementary
residue obstructions of \namedref{Corollary}{cor:frey}. The auxiliary real
quadratic class numbers are also checked by certification of the
number field data. The proof of the class group assertion for the
larger fields uses the index formula of \namedref{Section}{sec:units}.
The calculation of the modular functions is in
\texttt{x031\_model.py}. The five norm polynomials of
\namedref{Section}{app:fields} are reconstructed in
\texttt{line\_fields.py}. In the order $-7,-8,-19,-67,-163$ their
irreducibility tests use $11,3,11,17,43$.

\paragraph{Ordinary reduction.}
The four programs \texttt{verify\_cm.py}, \texttt{verify\_more.py},
\texttt{verify\_jets.py} and \texttt{verify19.py} in \texttt{split/}
are called by \texttt{code/run\_split\_checks.py}. They test the
relations, the ranks, the surviving labels and the paired expansions
of \namedref{Section}{sec:split5}. The second calculation in
\texttt{code/audit\_split.py} compares the line data for $E_3$
entry by entry in the fixed coordinates, repeats the calculation
with a different torsion point, checks the $-19$ case in a new
basis and compares the $32$ quadratic coefficients modulo $125$
for each of $E_1,E_2$. The program \texttt{code/split\_lines.py}
compares $800$ values and $160$ slopes across the five single-line
families of $E_1,E_2,E_6$. Some of these comparisons use the same
torsion seeds. Changing a basis may change line indices, so the
comparison with a fresh point uses ranks and geometric identities.

\paragraph{Supersingular reduction.}
The routines in \texttt{code/cmlocal.py} implement torsion lifting,
quotients, Kummer evaluation and finite linear algebra.
The driver calls \texttt{code/inert.py} to construct the four certificates
with the CM action in the specified bases. It repeats the calculation
with a second seed. The programs
\texttt{code/verify\_inert.py} and \texttt{code/tangent\_minors.py}
check the linear algebra and the five determinants. In the order
$(-8,0),(-7,0),(-7,22),(-67,0),(-163,0)$ of the pairs $(D,e)$
the determinants are $4,2,1,1,3$ in $\F_5$.

The separate calculation in \texttt{code/independent\_check.py}
checks the sixty Riemann--Roch ranks at the twelve points, the six
kernel vectors and their conjugates. It compares $128$ reductions,
$640$ local Kummer values and $128$ slopes in characteristic five.
The two calculations share the reference models and modular
polynomials. To compare line lists, the second calculation tests the
$32$ cyclic shifts and the eight possible primitive generators of
$\F_{25}^\times$ against the five values per line. Both compatible
alignments for each discriminant agree on the slopes, the fibres
and the cuspidal coordinates.

\subsection{Reading the certificates}
For a check restricted to one part of the argument, the following
transcripts in \texttt{logs/} give the intermediate outputs. The
first column identifies the mathematical claim being tested. The
last column gives a numerical condition to compare before inspecting
individual entries.
\begin{center}\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}p{39mm}p{46mm}p{55mm}@{}}
\toprule
Claim & Transcript & Check\\\midrule
\ref{prop:modelpolynomials}, line fields & \texttt{line\_fields.log} & Five degrees equal to $32$\\
\ref{prop:ordinaryunits}, units & \texttt{audit\_split.log} & Ranks $31,30$ for $E_3,E_{[-19]}$\\
\ref{prop:ordinarytests}, labels & \texttt{split\_lines.log} & $6,4,4$ pairs across the families for $E_1,E_2,E_6$\\
\ref{prop:pairtests}, pairs & \texttt{run\_split\_checks.log} & Augmented ranks $18$\\
\ref{prop:modelrr}, reductions & \texttt{independent\_check.log} & $12$ points, $60$ ranks\\
\ref{prop:sssieve}, survivors & \texttt{verify\_inert.log} & Five pairs across four models\\
\ref{lem:ssminors}, tangents & \texttt{tangent\_minors.log} & Five nonzero minors of order nine\\
\bottomrule
\end{tabular}
\end{center}
The two phase transcripts are \texttt{reproduce.log} and
\texttt{rebuild\_split.log}. Neither timings nor the literal names
of finite-field generators enter a proof.

\subsection{Further checks on the displayed formulas}

The archive includes four additional checks that use only the
Python standard library. Run them together with
\begin{verbatim}
python3 -B extra/run_checks.py
\end{verbatim}
The full driver with \texttt{--all} also executes these checks.
To compare the numerical rows directly with the source of the
article, place that source beside the extracted directory and run
\begin{verbatim}
python3 -B extra/run_checks.py --tex ../Frey_Mazur_31_CM.tex
\end{verbatim}
The script \texttt{extra/extract\_rows.py} selects the four short
models, four choices of coordinates and matrices, twelve seed rows,
three strings of cuspidal coordinates and five determinant witnesses.
The comparison uses these $28$ rows in their original order and
basis, as recorded in \texttt{tables/rows.txt}.

The first program, \texttt{ordinary\_minors.py}, reads the ordinary data and recomputes membership for
$1120$ single-line and $480$ pair candidates. It checks $15$ unit
minors and $32$ tangent minors. The second, \texttt{check\_supersingular\_rows.py}, reconstructs the
supersingular test from the printed rows, including all $640$
candidates, five determinants and separating linear functionals.
These counts refer to labelled finite inputs. Distinct labels
can describe the same rational curve.

The third, \texttt{check\_cm\_action.py}, implements the
\hyperref[ss:formalcm]{power-series verification} of the four
CM matrices. It uses $4,4,34,82$ coefficients for
$D=-7,-8,-67,-163$, respectively. In each case the program
reconstructs both conjugate rational functions. It also computes
$480$ distinct abscissas over the $32$ lines in the printed basis
and checks the first unit row, the Kummer values, the slopes and
the cuspidal row without reading the JSON certificates.

The fourth, \texttt{finite\_crosscheck.py}, uses arithmetic in prime fields and in quadratic
rings modulo $25$. It checks the norm witnesses in
Lemmas~\ref{lem:smallquadratic}--\ref{lem:unitwitness} and counts
points at each prime of \namedref{Example}{ex:scalarprime}.
For each of nine reference equations, at one good prime with full
rational $31$-torsion, it constructs a basis and checks the first
identity of \eqref{eq:ssdiscquot} on all $32$ lines by an independent
quotient computation. For the four Gaussian models it also checks
the factorization of the ordinate product in
\namedref{Proposition}{prop:gaussrank}. These specializations test
the constants and normalizations in identities proved algebraically.

\subsection{Extent of the checks and provenance}
The full run from a clean extraction reproduced all fifteen files
byte for byte and passed all four ordinary verifiers.
The transcripts \texttt{logs/full.log} and
\texttt{logs/supplementary.log} record the full run and the
four supplementary checks, respectively.
A change of finite-field conventions or of software versions can
change the encoding, even when the underlying identities agree.
The assertions certify finite identities. The geometric arguments,
the index comparison, the division theorems and the passage from one
digit to an entire disc require the proofs in the text. This is a
research preprint with computer-assisted calculations. It has not
been peer reviewed or formally verified in Lean. AI tools assisted
with developing and checking arguments, programming, numerical
cross-checks and preparation of the manuscript.


\clearpage


\begin{thebibliography}{99}\raggedright
\bibitem{MazIsog} B. Mazur, \emph{Rational isogenies of prime degree}, Invent. Math. \textbf{44} (1978), 129--162. \doi{10.1007/BF01390348}.
\bibitem{Frey} G. Frey, \emph{On ternary equations of Fermat type and relations with elliptic curves}, in G. Cornell, J. H. Silverman and G. Stevens (eds.), Modular Forms and Fermat's Last Theorem, Springer, 1997, 527--548.
\bibitem{Darmon} H. Darmon, \emph{Serre's conjectures}, in Seminar on Fermat's Last Theorem, CMS Conf. Proc. \textbf{17}, Amer. Math. Soc., 1995, 135--153.
\bibitem{Studnia} E. Studnia, \emph{Congruences modulo $23$ to $y^2=x^3-23$ are trivial}, preprint, \href{https://arxiv.org/abs/2507.20801v2}{arXiv:2507.20801v2}.
\bibitem{Billerey} N. Billerey, \emph{On some remarkable congruences between two elliptic curves}, preprint, \href{https://arxiv.org/abs/1605.09205}{arXiv:1605.09205}.
\bibitem{Fisher17} T. Fisher, \emph{On pairs of $17$-congruent elliptic curves}, preprint, \href{https://arxiv.org/abs/2106.02033}{arXiv:2106.02033}.
\bibitem{CF} J. E. Cremona, N. Freitas, \emph{Global methods for the symplectic type of congruences between elliptic curves}, Rev. Mat. Iberoam. \textbf{38} (2022), 1--32. \doi{10.4171/RMI/1269}.
\bibitem{FNS} N. Freitas, B. Naskr\k{e}cki and M. Stoll, \emph{The generalized Fermat equation with exponents $2$, $3$, $n$}, Compos. Math. \textbf{156} (2020), 77--113. \doi{10.1112/S0010437X19007693}.
\bibitem{Jaswal} M. Jaswal, \emph{New exponents for the generalized Fermat equation $x^2+y^3=z^n$}, \href{https://manvirjaswal.github.io/papers/x2-y3-zn/}{preprint}, 1 October 2026. \doi{10.5281/zenodo.23088578}.
\bibitem{PSS} B. Poonen, E. F. Schaefer and M. Stoll, \emph{Twists of $X(7)$ and primitive solutions to $x^2+y^3=z^7$}, Duke Math. J. \textbf{137} (2007), 103--158. \doi{10.1215/S0012-7094-07-13714-1}.
\bibitem{Faltings} G. Faltings, \emph{Endlichkeitss\"atze f\"ur abelsche Variet\"aten \"uber Zahlk\"orpern}, Invent. Math. \textbf{73} (1983), 349--366. \doi{10.1007/BF01388432}. Erratum, Invent. Math. \textbf{75} (1984), 381.
\bibitem{Silverman} J. H. Silverman, \emph{Advanced Topics in the Arithmetic of Elliptic Curves}, Graduate Texts in Mathematics \textbf{151}, Springer, 1994. \doi{10.1007/978-1-4612-0851-8}.
\bibitem{Zywina} D. Zywina, \emph{On the possible images of the mod $\ell$ representations associated to elliptic curves over $\Q$}, preprint, \href{https://arxiv.org/abs/1508.07660}{arXiv:1508.07660}.
\bibitem{Cox} D. A. Cox, \emph{Primes of the Form $x^2+ny^2$: Fermat, Class Field Theory, and Complex Multiplication}, 2nd ed., Wiley, 2013.
\bibitem{Leyland} R. Leyland, \emph{Isomorphisms of Galois Representations of CM Elliptic Curves}, Ph.D. thesis, Queen's University, Kingston, 2020. \href{https://qspace.library.queensu.ca/bitstreams/59f9e6ee-89c8-4120-b2e9-cdf4e401b87e/download}{Queen's University repository}.
\bibitem{BP} Yu. Bilu, P. Parent, \emph{Serre's uniformity problem in the split Cartan case}, Ann. of Math. \textbf{173} (2011), 569--584. \doi{10.4007/annals.2011.173.1.13}.
\bibitem{BPR} Yu. Bilu, P. Parent, M. Rebolledo, \emph{Rational points on $X_0^+(p^r)$}, Ann. Inst. Fourier \textbf{63} (2013), 957--984. \doi{10.5802/aif.2781}.
\bibitem{BBM} A. Bajolet, Yu. Bilu and B. Matschke, \emph{Computing integral points on $X_{\rm ns}^+(p)$}, Algebra Number Theory \textbf{15} (2021), 569--608. \doi{10.2140/ant.2021.15.569}.
\bibitem{Baran} B. Baran, \emph{An exceptional isomorphism between modular curves of level 13}, J. Number Theory \textbf{145} (2014), 273--300. \doi{10.1016/j.jnt.2014.05.017}.
\bibitem{BDMTV13} J. S. Balakrishnan, N. Dogra, J. S. M\"uller, J. Tuitman, J. Vonk, \emph{Explicit Chabauty--Kim for the split Cartan modular curve of level 13}, Ann. of Math. \textbf{189} (2019), 885--944. \doi{10.4007/annals.2019.189.3.6}.
\bibitem{BDMTV17} J. S. Balakrishnan, N. Dogra, J. S. M\"uller, J. Tuitman, J. Vonk, \emph{Quadratic Chabauty for modular curves: algorithms and examples}, Compos. Math. \textbf{159} (2023), 1111--1152. \doi{10.1112/S0010437X23007170}.
\bibitem{HLLMP} S. Hashimoto, G. M. Lido, D. Lombardo, N. Mascot and P. Parent, \emph{Equationless quadratic Chabauty for non-split Cartan modular curves}, preprint, \href{https://arxiv.org/abs/2608.10919}{arXiv:2608.10919}.
\bibitem{Li} Y. Li, \emph{Frey--Mazur for a moving family of CM elliptic curves}, preprint, \href{https://hexagonmath.org/2612.02044v1}{Hexagon 2612.02044v1}, 2026.
\bibitem{ZY} Y. Zhang and Y. Yang, \emph{An explicit conditional bound for the Frey--Mazur conjecture over $\Q$}, preprint, \href{https://hexagonmath.org/2612.02051v1}{Hexagon 2612.02051v1}, 2026.
\bibitem{BT} B. Bakker and J. Tsimerman, \emph{$p$-torsion monodromy representations of elliptic curves over geometric function fields}, Ann. of Math. \textbf{184} (2016), 709--744. \doi{10.4007/annals.2016.184.3.2}.
\bibitem{Maz} B. Mazur, \emph{Modular curves and the Eisenstein ideal}, Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{47} (1977), 33--186. \doi{10.1007/BF02684339}.
\bibitem{Schaefer} E. F. Schaefer, \emph{Computing a Selmer group of a Jacobian using functions on the curve}, Math. Ann. \textbf{310} (1998), 447--471. \doi{10.1007/s002080050156}.
\bibitem{Stoll} M. Stoll, \emph{Chabauty without the Mordell--Weil group}, in G. B\"ockle, W. Decker and G. Malle (eds.), Algorithmic and Experimental Methods in Algebra, Geometry, and Number Theory, Springer, Cham, 2017, 623--663. \href{https://arxiv.org/abs/1506.04286v2}{arXiv:1506.04286v2}.
\bibitem{SilvermanAEC} J. H. Silverman, \emph{The Arithmetic of Elliptic Curves}, 2nd ed., Graduate Texts in Mathematics \textbf{106}, Springer, 2009. \doi{10.1007/978-0-387-09494-6}.
\bibitem{LMFDB} The LMFDB Collaboration, \emph{The $L$-functions and modular forms database}, newform orbit 31.2.a.a and elliptic curves over $\Q$. \url{https://www.lmfdb.org}.
\bibitem{SerreGal} J.-P. Serre, \emph{Propri\'et\'es galoisiennes des points d'ordre fini des courbes elliptiques}, Invent. Math. \textbf{15} (1972), 259--331. \doi{10.1007/BF01405086}.
\bibitem{ST} J.-P. Serre and J. Tate, \emph{Good reduction of abelian varieties}, Ann. of Math. (2) \textbf{88} (1968), 492--517.
\bibitem{Velu} J. V\'elu, \emph{Isog\'enies entre courbes elliptiques}, C. R. Acad. Sci. Paris S\'er. A \textbf{273} (1971), 238--241.
\bibitem{DS} F. Diamond and J. Shurman, \emph{A First Course in Modular Forms}, Graduate Texts in Mathematics \textbf{228}, Springer, 2005.
\bibitem{Miyake} T. Miyake, \emph{Modular Forms}, Springer Monographs in Mathematics, Springer, 2006. \doi{10.1007/3-540-29593-3}.
\bibitem{DR} P. Deligne and M. Rapoport, \emph{Les sch\'emas de modules de courbes elliptiques}, in Modular Functions of One Variable II, Lecture Notes in Mathematics \textbf{349}, Springer, 1973, 143--316.
\bibitem{Raynaud} M. Raynaud, \emph{Sch\'emas en groupes de type $(p,\dots,p)$}, Bull. Soc. Math. France \textbf{102} (1974), 241--280. \doi{10.24033/bsmf.1779}.
\bibitem{MilneAV} J. S. Milne, \emph{Abelian Varieties}, version 2.00, 2008. \url{https://www.jmilne.org/math/CourseNotes/AV.pdf}.
\bibitem{BLR} S. Bosch, W. L\"utkebohmert and M. Raynaud, \emph{N\'eron Models}, Ergebnisse der Mathematik und ihrer Grenzgebiete (3) \textbf{21}, Springer, 1990. \doi{10.1007/978-3-642-51438-8}.
\bibitem{Ligozat} G. Ligozat, \emph{Courbes modulaires de genre $1$}, Bull. Soc. Math. France, M\'emoire \textbf{43} (1975), 5--80.
\bibitem{BL} S. Bosch and W. L\"utkebohmert, \emph{Degenerating abelian varieties}, Topology \textbf{30} (1991), 653--698.
\bibitem{PapRab} M. Papikian and J. Rabinoff, \emph{Optimal quotients of Jacobians with toric reduction and component groups}, Canad. J. Math. \textbf{68} (2016), 1362--1381. \doi{10.4153/CJM-2016-009-9}.
\bibitem{Neukirch} J. Neukirch, \emph{Algebraic Number Theory}, Grundlehren der mathematischen Wissenschaften \textbf{322}, Springer, 1999.
\bibitem{SiegelUnits} C. L. Siegel, \emph{Lectures on Advanced Analytic Number Theory}, notes by S. Raghavan, Tata Institute of Fundamental Research, Lectures on Mathematics \textbf{23}, 1961. \href{https://mathweb.tifr.res.in/Documents/Publications/Lectures/tifr23.pdf}{TIFR edition}.
\bibitem{Ramachandra} K. Ramachandra, \emph{Some applications of Kronecker's limit formulas}, Ann. of Math. (2) \textbf{80} (1964), 104--148. \doi{10.2307/1970494}.
\bibitem{Robert} G. Robert, \emph{Unit\'es elliptiques et formules pour le nombre de classes des extensions ab\'eliennes d'un corps quadratique imaginaire}, M\'em. Soc. Math. France \textbf{36} (1973). \doi{10.24033/msmf.119}.
\bibitem{GillardRobert} R. Gillard and G. Robert, \emph{Groupes d'unit\'es elliptiques}, Bull. Soc. Math. France \textbf{107} (1979), 305--317. \doi{10.24033/bsmf.1899}.
\bibitem{KubertLang} D. S. Kubert and S. Lang, \emph{Modular Units}, Grundlehren der mathematischen Wissenschaften \textbf{244}, Springer, 1981. \doi{10.1007/978-1-4757-1741-9}.
\bibitem{LangElliptic} S. Lang, \emph{Elliptic Functions}, 2nd ed., Graduate Texts in Mathematics \textbf{112}, Springer, 1987. \doi{10.1007/978-1-4612-4752-4}.
\bibitem{Washington} L. C. Washington, \emph{Introduction to cyclotomic fields}, 2nd ed., Graduate Texts in Mathematics \textbf{83}, Springer, 1997. \doi{10.1007/978-1-4612-1934-7}.
\bibitem{StacksLift} The Stacks Project Authors, \emph{The Stacks Project}, Henselian local rings, Lemmas 10.153.7 and 10.153.9, Tags \href{https://stacks.math.columbia.edu/tag/04GK}{04GK} and \href{https://stacks.math.columbia.edu/tag/04GM}{04GM}.
\bibitem{OggHyp} A. P. Ogg, \emph{Hyperelliptic modular curves}, Bull. Soc. Math. France \textbf{102} (1974), 449--462. \doi{10.24033/bsmf.1789}.
\bibitem{Murabayashi} N. Murabayashi, \emph{On normal forms of modular curves of genus 2}, Osaka J. Math. \textbf{29} (1992), 405--418. \doi{10.18910/8956}.
\bibitem{Galbraith} S. D. Galbraith, \emph{Equations for Modular Curves}, D.Phil. thesis, University of Oxford, 1996. \href{https://www.math.auckland.ac.nz/~sgal018/thesis.pdf}{Author's copy}.
\bibitem{CesModel} K. \v{C}esnavi\v{c}ius, \emph{A modular description of $X_0(n)$}, Algebra Number Theory \textbf{11} (2017), 2001--2089. \doi{10.2140/ant.2017.11.2001}.
\bibitem{StacksModel} The Stacks Project Authors, \emph{The Stacks Project}, Tags \href{https://stacks.math.columbia.edu/tag/0C6B}{0C6B} and \href{https://stacks.math.columbia.edu/tag/0BS6}{0BS6}.
\bibitem{Cantor} D. G. Cantor, \emph{Computing in the Jacobian of a hyperelliptic curve}, Math. Comp. \textbf{48} (1987), 95--101. \doi{10.1090/S0025-5718-1987-0866101-0}.
\bibitem{BMSS} A. Bostan, F. Morain, B. Salvy and \'E. Schost, \emph{Fast algorithms for computing isogenies between elliptic curves}, Math. Comp. \textbf{77} (2008), 1755--1778. \doi{10.1090/S0025-5718-08-02066-8}.
\bibitem{FMlocal} N. Freitas and D. Mocanu, \emph{Local points on twists of $X(p)$}, preprint, \href{https://arxiv.org/abs/2509.04294v1}{arXiv:2509.04294v1}.
\bibitem{PARI} The PARI Group, \emph{PARI/GP}, version 2.17.2, Universit\'e de Bordeaux. \url{https://pari.math.u-bordeaux.fr/} Python binding \texttt{cypari2}, version 2.2.4, \url{https://github.com/sagemath/cypari2}.
\bibitem{SymPy} A. Meurer et al., \emph{SymPy: symbolic computing in Python}, PeerJ Computer Science \textbf{3} (2017), e103. \doi{10.7717/peerj-cs.103}.
\end{thebibliography}
\end{document}